\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,needspace,longtable}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}\newcommand{\ph}{\varphi}
\newcommand{\dd}{\mathrm{d}}
\allowdisplaybreaks[2]
\title{Odd Moments of Reduced Residues Below the Full Prime Cutoff:\\
The Third Moment for $1/2<c<1$ and a Sign Change}
\author{Giedrius Keraitis}
\date{Version 2.0.0 --- 22 December 2026 \quad \href{https://doi.org/10.5281/zenodo.25527032}{doi:10.5281/zenodo.25527032}\\
\small Supersedes version 1.0.0: \href{https://doi.org/10.5281/zenodo.25505298}{doi:10.5281/zenodo.25505298}}
\begin{document}
\maketitle

\begin{abstract}
Let $q_y=\prod_{p\le y}p$, $L=q_y/\ph(q_y)$, and for $n$ uniform modulo $q_y$ let
$W=\sum_{d\le h}\one_{(n+d,q_y)=1}-h/L$. For $y=h^c$ with $c\ge 1$ the third moment satisfies
$\E(LW)^3\sim(ce^{\gamma}-\tfrac32)^2h(\log h)^2$, which is positive. We prove that for every fixed
$c\in(1/2,1)$
\begin{multline*}
  \E(LW)^3=\kappa_3(c)\,h(\log h)^2+O_c\bigl(h(\log h)(\log\log h)^{10}\bigr),\qquad \\
  \kappa_3(c)=(e^{\gamma}c)^2-3e^{\gamma}c\,L(c)+3L(c)^2-P_4(c),
\end{multline*}
with $L(c)=2-c+\log c$ and $P_4(c)=\tfrac94\log c+\tfrac{33}{8}-\tfrac92c+\tfrac98c^2$. The coefficient
vanishes transversally at $c_1=0.889261$ and is negative on $(1/2,c_1)$, with minimum $-0.029471$ at
$c=0.74106$. By the moment factorization of \cite{W22}, every fixed odd moment of $W$ then changes sign as the
cutoff crosses $c_1$. Version~1.0.0
obtained the same closed form conditionally on a Dickman--M\"obius model hypothesis; here the hypothesis
is bypassed. The proof follows de la Bret\`eche's decomposition of the third singular-series moment with
the extra condition that all moduli be $h^c$-smooth. The main terms are computed in closed form, and the
error analysis rests on a uniform bound for smooth M\"obius sums, a large sieve with a fixed divisor, a
Barban--Davenport--Halberstam step with a Siegel-zero case, and a version of de la Bret\`eche's Lemma~2.13
in arithmetic progressions.
\end{abstract}

\tableofcontents

\section{Introduction and results}\label{sec:intro}

Let $q$ be squarefree, $L=q/\ph(q)$, and for $n$ uniform modulo $q$ put
\begin{equation}\label{eq:W}
  W=\sum_{d=1}^{h}\one_{(n+d,q)=1}-\frac hL,\qquad V_j(h,q)=\E\,(LW)^j.
\end{equation}
For the primorial $q_y=\prod_{p\le y}p$ with $y=h^{c}$ and $c\ge1$ one has
$V_3(h,q_{h^c})\sim(ce^{\gamma}-\tfrac32)^2h(\log h)^2$, a consequence of de la Bret\`eche's evaluation
$R_3(h)\sim\tfrac94h(\log h)^2$ of the third singular-series moment \cite{dlB}. Below the full cutoff,
$0<c<1$, the variance is Gorodetsky's \cite{Gor} $V_2\sim(c\int_{1/c}^\infty\rho)\,h\log h$, and the third
moment was not known. Version~1.0.0 of this work \cite{W52v1} gave an exact one-prime recursion, a Fourier
identity, and a parameter-free model for the one unevaluated term; conditionally on that model it found a
closed form on $1/2\le c\le1$ that changes sign. The present version removes the condition on $1/2<c<1$.

Throughout, $\rho$ is the Dickman function, $R(u)=\int_0^u\rho$, so that on $[1,2]$
$\rho(u)=1-\log u$ and $R(u)=2u-1-u\log u$; $U=1/c$, $y_0=h^c$, $Y=\log y_0=c\log h$.

\begin{theorem}[Third moment below the full cutoff]\label{thm:main}
Fix $c\in(1/2,1)$. Then
\begin{equation}\label{eq:main}
  V_3(h,q_{h^c})=\kappa_3(c)\,h(\log h)^2+O_c\bigl(h(\log h)(\log_2h)^{10}\bigr),
\end{equation}
where
\begin{multline}\label{eq:kappa}
  \kappa_3(c)=(e^{\gamma}c)^2-3e^{\gamma}c\,L(c)+3L(c)^2-P_4(c),\qquad \\
  L(c)=2-c+\log c,\quad P_4(c)=\tfrac94\log c+\tfrac{33}8-\tfrac92c+\tfrac98c^2 .
\end{multline}
The implied constant depends on $c$ and is ineffective (Siegel's theorem).
\end{theorem}

The exponent $10$ comes from the regions $S_4$ with $g\le T_g$ and $g>y_0/2$ (Lemmas~\ref{lem:B2} and
\ref{lem:7}). Every other region contributes less (see the table in \S\ref{sec:assembly}). The closed form \eqref{eq:kappa} is
the one found conditionally in \cite{W52v1}; it is now obtained as
$\kappa_3=\lim_{h\to\infty}[C_1-C_{21}-C_3+C_{422}+S_3]/(\log h)^2$, term by term
(\S\ref{sec:assembly}).

\begin{corollary}[Sign change]\label{cor:sign}
$\kappa_3(1^-)=0.0790017>0$, $\kappa_3$ has exactly one zero $c_1=0.8892609$ in $(1/2,1)$, at which it
changes sign, and $\kappa_3<0$ on $(1/2,c_1)$, with minimum $-0.0294712$ at $c=0.741058$ and
$\kappa_3(1/2^+)=-0.0061746$. Consequently, for each fixed $m\ge2$, the leading term of $\E W^{2m+1}$ vanishes at $c=c_1$, and its
sign is that of $\kappa_3(c)$ for $c\ne c_1$. This uses three further inputs:
\begin{itemize}
\item the moment factorization $V_{2m+1}=\frac{(2m+1)!}{3!\,2^{m-1}(m-1)!}V_3V_2^{m-1}+O(h^{m-\eta+\varepsilon})$
of \cite[Lemma~6.1]{W22}, valid for squarefree $q$ whose prime factors are at most $h^C$
\cite[Theorem~1.3]{W22};
\item $V_2\sim(c\int_{1/c}^\infty\rho)\,h\log h$ with a positive coefficient \cite{Gor};
\item $\E W^{2m+1}=L^{-2m-1}V_{2m+1}$.
\end{itemize}
\end{corollary}

The numerical statements are evaluations of the elementary function \eqref{eq:kappa}; the evaluation
scripts are in the supplement. The point is the sign change: it is invisible
from the formula for $c\ge1$, whose naive continuation vanishes at the different value
$\tfrac32e^{-\gamma}=0.84219$.

The conditional formula of version~1.0.0 \cite{W52v1} also has a second zero $c_2=0.405103$ below $c=1/2$.
That point lies outside the range of the present work, and nothing is claimed about it here.

\subsection{Structure of the proof}

$V_3(h,q_{y_0})$ is de la Bret\`eche's expression for the third moment with the single extra condition
$P(gxyz)\le y_0$ on the moduli (\S\ref{sec:setup}). It splits into seven regions. Two carry the main term:
$S_1$, which reduces to $C(H;y_0)=C_1-C_{21}-C_3+C_{422}$ (\S\ref{sec:mainS1}), and $S_3$
(\S\ref{sec:S3}). The other five, and the parts of $S_3$ and of the error regions with $g$ beyond $T_g$,
are bounded in \S\ref{sec:errors}. The tools are collected in \S\S\ref{sec:mobius}--\ref{sec:circle}.
The essential new difficulty compared with \cite{dlB} is that the M\"obius sums over $y_0$-smooth moduli
have Dirichlet series $\prod_{p\le y_0}(1-\alpha(p)p^{-s})$, which is entire: there is no zero-free region,
and the saving is only $1/\log y_0$ (Lemma~\ref{lem:1}). Every region whose $g$-range reaches beyond
$y_0/2$ therefore has to be treated with exactly one logarithm of margin, and the regions with
$g\le T_g$ have to be evaluated with their main terms rather than bounded.

\section{Setup}\label{sec:setup}

\subsection{Notation and parameters}

All arithmetic conventions follow de la Bret\`eche~\cite{dlB} (version of 4 November 2026) verbatim.
Throughout, $p$ denotes a prime, $P(n)$ denotes the largest prime factor of $n\ge2$ with $P(1)=1$,
$\omega(n)$ is the number of distinct prime factors of $n$, $\mu$ is the M\"obius function,
$\lambda(n)=(-1)^{\Omega(n)}$ is the Liouville function, $\varphi(n)=n\prod_{p\mid n}(1-1/p)$ is
Euler's totient, and $\log_2 t := \log\log t$.

\subsubsection*{Arithmetic functions}
\begin{itemize}
  \item For $\alpha\in\mathbb{R}$ and $n\in\mathbb{N}$ (\cite[eq.~(2.4)]{dlB}; \emph{no} leading factor $n$):
  \[
    \varphi_{\alpha}(n) := \prod_{p\mid n}\left(1-\frac{\alpha}{p}\right),
    \qquad
    \psi_{\alpha}(n) := \prod_{p\mid n}\left(1+\frac{1}{p^{\alpha}}\right).
  \]
  In particular, $\varphi_1(n)=\varphi(n)/n$, $\varphi_2(n)=\prod_{p\mid n}(1-2/p)$ (which vanishes
  when $2\mid n$), $\varphi_{-1}(n)=\prod_{p\mid n}(1+1/p)$, and $\varphi_{-2}(n)=\prod_{p\mid n}(1+2/p)$.
  \item Strongly multiplicative function $\tilde{\varphi}$ (\cite[p.~40]{dlB}):
  \[
    \tilde{\varphi}(n) := \prod_{p\mid n}\left(1+\frac{1}{p}-\frac{1}{p^2}\right).
  \]
  \item Subexponential saving factor (\cite[p.~9]{dlB}):
  \[
    \mathcal{L}(t) := \exp\bigl(\sqrt{\log t}\bigr) \qquad (t\ge1).
  \]
  \item Squarefree totient-weight Euler factor (\cite[eq.~(2.5)]{dlB}):
  \[
    \kappa(m) := \prod_{p\nmid m}\left(1+\frac{2-1/p}{(p-1)^2(1+1/p)}\right)
  \quad\text{(product over $p\nmid m$; corrected)}.
  \]
  \item Exponential sum and majorant (\cite[eqs.~(1.6), (2.3)]{dlB}): with $e(t):=e^{2\pi it}$ and
  $\|t\|:=\min_{k\in\mathbb{Z}}|t-k|$,
  \[
    E_h(\alpha) := \sum_{1\le d\le h} e(d\alpha),
    \qquad
    E_h^+(\alpha) := \frac{1}{1/h+\|\alpha\|}.
  \]
  \item Unsmoothed and $y_0$-smoothed weighted squarefree sums (\cite[eq.~(2.7)]{dlB}): for $v\ge1$,
  $1\le X_1\le t$, and $m\in\mathbb{N}$,
  \[
    S(v;m) := \sum_{\substack{1\le n\le v\\(n,m)=1}}\frac{\mu(n)^2 n^2}{\varphi(n)^2},
    \qquad
    S_{y_0}(X_1,t;m) := \sum_{\substack{X_1\le n\le t\\P(n)\le y_0,\,(n,m)=1}}\frac{\mu(n)^2 n^2}{\varphi(n)^2},
  \]
  and $S_{y_0}(v;m) := S_{y_0}(1,v;m)$.
  \item Smoothed congruence-pair counting function (analog of \cite[p.~29]{dlB}): for $(a_1a_2,gz)=(g,z)=1$,
  $\mu(gz)^2=1$, and $1\le X\le X'$, $1\le Y\le Y'$,
  \[
    W^*_{X,Y;y_0}(X',Y';g,z,a_1,a_2) :=
    \sum_{\substack{X\le x<X',\; Y\le y<Y'\\P(xy)\le y_0,\; a_1x+a_2y\equiv 0\pmod z\\
    (y,a_1gzx)=1,\; (x,a_2gz)=1,\; (a_1x+a_2y,g)=1}}
    \frac{\mu(x)^2 x^2}{\varphi(x)^2}\frac{\mu(y)^2 y^2}{\varphi(y)^2}.
  \]
  \item Pair-congruence Euler weight (\cite[eqs.~(2.21)--(2.22)]{dlB}):
  \begin{multline*}
    w(q,a_1,a_2) := \prod_{p\mid q(a_1,a_2)}\frac{(1-1/p)^2}{1+1/p^2} \\
    \prod_{\substack{p\mid a_1a_2\\ p\nmid q(a_1,a_2)}}\frac{1-1/p+1/p^2}{1+1/p^2}, \\
    \qquad
    w^*(g,q,a_1,a_2) := w(gq,a_1,a_2)\frac{\varphi_2(g)}{\varphi_1(g)}.
  \end{multline*}
\end{itemize}

\subsubsection*{Parameters and constant dependencies}
Fix $c\in(1/2,1)$ and set $y_0:=h^c$. Assume $h\ge h_0(c)$ is large enough that $4hT_1<y_0^2$ and
$4h^{1-c}T_1<y_0$.
\begin{itemize}
  \item \textbf{Absolute (effective) constants:}
    $c_{\mathrm{VP}}>0$ (classical de la Vall\'ee Poussin zero-free region constant for $\zeta(s)$);
    $c_0,c_2,c_3>0$ (Landau--Page zero-free region constants for primitive Dirichlet $L$-functions);
    $c_\mu>0$ (Lemma~\ref{lem:1} constant, depending only on $c_{\mathrm{VP}}$ and the weight class $(A,B)$, hence
    absolute for our fixed finite family of weights);
    $c_4>0$ (PNT/Buchstab error constant in Proposition~\ref{prop:S3}, depending only on $c_{\mathrm{VP}}$);
    $C_g>0$, chosen explicitly in terms of $c_\mu$ as
    \[
      C_g := \max\Bigl\{\Bigl(\frac{200}{c_\mu}\Bigr)^2,\; 200^2\Bigr\},
    \]
    so that $\exp(-c_\mu\sqrt{\log T_g}) \le (\log h)^{-200}$ and $\mathcal{L}(T_g)^{-1}\le (\log h)^{-200}$.
  \item \textbf{Parameters (functions of $h$):}
    \begin{multline*}
      T_1:=(\log h)^{20},\quad H:=hT_1,\quad T_0:=T_1^3=(\log h)^{60},\quad \\
      K_0:=T_1^9=(\log h)^{180},\quad T_g:=\exp\bigl(C_g(\log_2 h)^2\bigr),\quad Q_0:=T_g^2.
    \end{multline*}
  \item \textbf{$c$-dependent constants:} $h_0(c)$ and implied constants written $\ll_c$ (arising from
    $1/\log y_0 = 1/(c\log h)$ and the condition $4h^{1-c}T_1<y_0$).
  \item \textbf{Ineffective constants:} implied constants written $\ll_{c,A}$ in Proposition~\ref{prop:4} (Part~III,
    Siegel's theorem), inherited by the final error term of $V_3(h,q_{h^c})$.
\end{itemize}

\medskip\noindent\textbf{Additional conditions on $h_0(c)$.} Besides $4hT_1<y_0^2$ and $4h^{1-c}T_1<y_0$
we assume, for $h\ge h_0(c)$: $hT_1^3<y_0^2$, $2h^{2-c}T_1^2<h^2$, $(\log h)^2<y_0^{1/2}$, and
$U_1:=\log H/Y<2-\tfrac12(2-U)$. All hold for every fixed $c\in(1/2,1)$ once $h$ is large.
The M\"obius constant is written $c_\mu=c_{\mathrm{VP}}/4$ throughout (we assume $c_{\mathrm{VP}}<4$,
which holds for the classical and all published values); the subscript keeps it apart from the zero $c_1$ of $\kappa_3$.

\subsection{The Fourier expansion and the seven regions}\label{sec:regions}

By Montgomery and Vaughan \cite[Lemma~2]{MV86}, $V_3(h,q)$ is the sum over $q_1,q_2,q_3\mid q$, $q_i>1$,
of $\prod\mu(q_i)/\ph(q_i)$ times $\sum E_h(a_1/q_1)E_h(a_2/q_2)E_h(a_3/q_3)$ over reduced residues with
$a_1/q_1+a_2/q_2+a_3/q_3\in\Z$. For squarefree $q$ such triples are parametrised as in \cite[\S\S2--3]{dlB}
by $q_1=gyz$, $q_2=gxz$, $q_3=gxy$ with $g,x,y,z$ pairwise coprime and squarefree, and for $q=q_{y_0}$ the
condition $q_i\mid q$ is exactly $P(gxyz)\le y_0$. Thus $V_3(h,q_{y_0})$ is de la Bret\`eche's expression
with this one extra condition, which we carry throughout. After the symmetrisation of
\cite[Lemma~3.1]{dlB} the variables are ordered $x\ge y\ge z$ and the sum runs over four domains
$D(\delta)$ with weights $1,2,2,1$; we write $V_3(h;\delta)$ for the contribution of one domain, with
dyadic scales $x\sim X$, $y\sim Y$, $z\sim Z$ (the dyadic $Y$ should not be confused with $Y=\log y_0$
where both occur; the meaning is always clear from context), $Q_1=gYZ$, $Q_2=gXZ$, and
$\mathcal G=\{Q_j/(hT_1)<|a_j|\le Q_jT_1/h,\ j=1,2\}$.

The regions are:
\begin{center}
\begin{tabular}{lll}
\toprule
region & definition & treated in\\
\midrule
$S_1$ & $gx>H$, $gyz>H$ & \S\ref{sec:mainS1} (main term)\\
$S_2$ & $gx>H$, $gyz\le h/T_1$ & Lemma~\ref{lem:S2}\\
$S_7$ & $gx>H$, $h/T_1<gyz\le H$ & Lemmas~\ref{lem:B4}, \ref{lem:B4p}, \ref{lem:9}\\
$\Sigma$ & $gx\le H$, $(a_1,a_2)\notin\mathcal G$ & Lemma~\ref{lem:Sigma}\\
$S_4$ & $gx\le H$, $\mathcal G$, $X\le 2ZT_g^4$ & Lemmas~\ref{lem:B2}, \ref{lem:S5}, \ref{lem:7}\\
$S_6$ & $gx\le H$, $\mathcal G$, $X>2ZT_g^4$, $gyz\le H$ & Lemmas~\ref{lem:B3}, \ref{lem:S5}, \ref{lem:8}\\
$S_3$ & $gx\le H$, $\mathcal G$, $X>2ZT_g^4$, $gyz>H$ & Proposition~\ref{prop:S3} (main term)\\
\bottomrule
\end{tabular}
\end{center}
In each of $S_3,S_4,S_6,S_7$ the range of $g$ is split as $g\le T_g$, $T_g<g\le y_0/2$ and $g>y_0/2$. For
$g\le y_0/2<y_0$ the condition $P(g)\le y_0$ is vacuous; for $g>y_0/2$ and $gx\le H$ one has
$x\le H/g<2h^{1-c}T_1<y_0$, so the condition is vacuous on $x,y,z$ instead (the \emph{hinge}).
The partition into the seven predicates was checked by exhaustive enumeration in \cite{W52v1}, Appendix.

\section{M\"obius sums over smooth moduli}\label{sec:mobius}

\noindent\textbf{Weight class $\mathcal{W}(A,B)$.}
For real numbers $A\ge1$ and $B\ge1$, let $\mathcal{W}(A,B)$ denote the class of multiplicative functions
$\alpha$ supported on squarefree positive integers such that for every prime $p$,
\begin{equation}\label{eq:WAB}
  |\alpha(p)|\le A \qquad\text{and}\qquad |\alpha(p)-1|\le\frac{B}{p}.
\end{equation}
\emph{Verification for the weights used in this paper.}
Every weight $\alpha(g)$ to which Lemma~\ref{lem:1} is applied belongs to the finite set of ten multiplicative
functions whose values at primes $p$ are:
\begin{multline*}
  \varphi_1(p)^{-3},\; \varphi_2(p)\varphi_1(p)^{-3},\; \frac{\varphi_2(p)}{\varphi_1(p)\tilde{\varphi}(p)},\; \\
  \frac{\varphi_2(p)}{\varphi_1(p)\varphi_{-1}(p)},\; \frac{\varphi_2(p)}{\varphi_1(p)\varphi_{-2}(p)},\; \\
  \varphi_2(p)\varphi_1(p),\; \varphi_1(p)^{-2},\; \varphi_{-1}(p)^{-1},\; \\
  \varphi_2(p)\varphi_1(p)^{-2},\; \frac{\varphi_2(p)}{\varphi_1(p)}.
\end{multline*}
For every one of these ten functions and every prime $p\ge2$, we have $|\alpha(p)|\le (1-1/2)^{-3}=8$
and $|\alpha(p)-1|\le 14/p$ (the maximum in both inequalities is attained by $\varphi_1(p)^{-3}$ at $p=2$:
$|\alpha(2)|=8$ and $2|\alpha(2)-1|=14$; for $\varphi_2/(\varphi_1\tilde{\varphi})$, at $p=2$ it is $0$,
at $p=3$ it is $\frac{1/3}{(2/3)(11/9)}=\frac{9}{22}$, and for all $p\ge3$ it satisfies
$0<\alpha(p)<1$ and $|\alpha(p)-1|=\frac{2p^2-2p+1}{(p-1)(p^2+p-1)}<\frac{2}{p}$).
Thus all ten weights lie in $\mathcal{W}(8,14)$. The lemma below is proved for every
$\alpha\in\mathcal{W}(8,14)$. Later proofs use further weights, such as $1-3/p$ (in \S\ref{sec:mainS1})
and $\varphi_2/(\varphi_1^2\varphi_{-1})$ (in \S\ref{sec:errors}); each is checked to lie in
$\mathcal{W}(8,14)$ where it occurs.

For $\alpha\in\mathcal{W}(A,B)$, $m\in\mathbb{N}$, $v\ge1$, $y_0\ge2$, and $G\ge1$, define
\[
  M_m(G;y_0) := \sum_{\substack{1\le g\le G\\P(g)\le y_0,\,(g,m)=1}} \mu(g)\alpha(g),
  \qquad
  H_m(G;y_0) := \sum_{\substack{1\le g\le G\\P(g)\le y_0,\,(g,m)=1}} \frac{\mu(g)\alpha(g)}{g},
\]
and write $M_m(v):=M_m(v;\infty)$ and $H_m(v):=H_m(v;\infty)$ for the unsmoothed sums.

\begin{lemma}[Uniform unsmoothed and $y_0$-smoothed M\"obius sums]\label{lem:1}
Let $A\ge1$, $B\ge1$, and $\alpha\in\mathcal{W}(A,B)$. There exists an effective constant $c_\mu>0$
(depending only on $c_{\mathrm{VP}}$; one may take $c_\mu=c_{\mathrm{VP}}/4$, provided $c_{\mathrm{VP}}<4$) such that, uniformly for all
integers $m\ge1$ and all real $v\ge1$,
\begin{equation}\label{eq:L1_unsmoothed}
  |M_m(v)| \ll_{A,B} \psi_{1/2}(m)^2\, v \exp\bigl(-c_\mu\sqrt{\log v}\bigr),
  \qquad
  |H_m(v)| \ll_{A,B} \psi_{1/2}(m)^2 \exp\bigl(-c_\mu\sqrt{\log v}\bigr).
\end{equation}
Furthermore, uniformly for all integers $m\ge1$, all real $y_0\ge2$, and all real $G$ satisfying
$1\le G<y_0^2$,
\begin{align}
  |M_m(G;y_0)| &\ll_{A,B} \psi_{1/2}(m)^2\, G
    \left(\exp\bigl(-c_\mu\sqrt{\log G}\bigr)+\frac{\mathbf{1}_{G>y_0}}{\log y_0}\right),
    \label{eq:L1_Msmooth}\\
  |H_m(G;y_0)| &\ll_{A,B} \psi_{1/2}(m)^2
    \left(\exp\bigl(-c_\mu\sqrt{\log G}\bigr)+\frac{\mathbf{1}_{G>y_0}}{\log y_0}\right).
    \label{eq:L1_Hsmooth}
\end{align}
In particular, uniformly for $m\ge1$, $y_0\ge2$, and $y_0/2\le G<y_0^2$,
\begin{equation}\label{eq:L1_cor}
  |M_m(G;y_0)| \ll_{A,B} \psi_{1/2}(m)^2\,\frac{G}{\log y_0},
  \qquad
  |H_m(G;y_0)| \ll_{A,B} \frac{\psi_{1/2}(m)^2}{\log y_0}.
\end{equation}
\end{lemma}

\begin{proof}
All implied constants below depend at most on $A,B$ (and hence on $c_{\mathrm{VP}}$).
Set
\[
  P_0 := \max\bigl\{16,\;\lceil 3B\rceil\bigr\}.
\]
For every prime $p\ge P_0$, we have $p^{-1/2}\le 1/4$ and hence
\[
  \frac{2+p^{-1/2}}{(1+p^{-1/2})^2} \ge \frac{2.25}{1.25^2} = 1.44 > \frac{4}{3}
  \ge 1+\frac{B}{p} \ge |\alpha(p)|.
\]
Rearranging $|\alpha(p)| \le (2+p^{-1/2})/(1+p^{-1/2})^2$ gives both $|\alpha(p)|p^{-1/2} < 1/3 < 1$ and
\begin{equation}\label{eq:L1_p0_ineq}
  \left(1-\frac{|\alpha(p)|}{p^{1/2}}\right)^{-1} \le \left(1+\frac{1}{p^{1/2}}\right)^2
  \qquad (p\ge P_0).
\end{equation}
\emph{(Remark: for the concrete ten weights above, direct arithmetic shows that \eqref{eq:L1_p0_ineq}
already holds for all $p\ge 11$, with worst case $(1-1.331/\sqrt{11})^{-1}=1.6703 < 1.6939=(1+1/\sqrt{11})^2$,
so $P_0=11$ suffices; using $P_0=\max\{16,\lceil 3B\rceil\}$ avoids any tight numerical margin.)}

\noindent\textbf{Step 1: Unsmoothed sums \eqref{eq:L1_unsmoothed}.}
Factor the squarefree kernel of $m$ as $\operatorname{rad}(m)=m_0m_1$, where $P(m_0)<P_0$ and every
prime factor of $m_1$ satisfies $p\ge P_0$. Clearly $(g,m)=1\iff (g,m_0m_1)=1$, and there are at most
$2^{\pi(P_0)}=O_{B}(1)$ possible values of $m_0$.

For each fixed $m_0$ with $P(m_0)<P_0$, consider the Dirichlet series
\[
  F_{m_0}(s) := \sum_{\substack{g=1\\(g,m_0)=1}}^{\infty}\frac{\mu(g)\alpha(g)}{g^s}
  = \prod_{p\nmid m_0}\left(1-\frac{\alpha(p)}{p^s}\right)
  = \frac{1}{\zeta(s)}\,P_{m_0}(s)\,G_{m_0}(s) \qquad (\operatorname{Re} s > 1),
\]
where
\[
  P_{m_0}(s) := \prod_{p\mid m_0}\left(1-\frac{1}{p^s}\right)^{-1},
  \qquad
  G_{m_0}(s) := \prod_{p\nmid m_0}\left(1-\frac{\alpha(p)-1}{p^s-1}\right).
\]
For any fixed $\sigma_0>0$ and $\operatorname{Re} s\ge\sigma_0$, \eqref{eq:WAB} gives
$|\alpha(p)-1|/|p^s-1| \le B/(p(p^{\sigma_0}-1)) \ll_{B,\sigma_0} p^{-1-\sigma_0}$, so the Euler product
$G_{m_0}(s)$ converges absolutely and uniformly on $\operatorname{Re} s\ge\sigma_0$. Hence $P_{m_0}(s)G_{m_0}(s)$
is holomorphic and bounded on every half-plane $\operatorname{Re} s\ge\sigma_0>0$ (with bounds depending only
on $A,B,\sigma_0$). By the classical de la Vall\'ee Poussin zero-free region for $\zeta(s)$ and Perron's
formula (standard contour shift to $\sigma=1-c_{\mathrm{VP}}/\log(|t|+2)$), there exists an effective constant
$c_\mu=c_{\mathrm{VP}}/4>0$ such that, for each of the finitely many $m_0$ and all $x\ge1$,
\begin{equation}\label{eq:L1_Mm0}
  |M_{m_0}(x)| \ll_{A,B} x \exp\bigl(-2c_\mu\sqrt{\log x}\bigr).
\end{equation}
Moreover, since $1/\zeta(s)$ vanishes at $s=1$ while $P_{m_0}(1)$ and $G_{m_0}(1)$ are finite, we have
\begin{equation}\label{eq:L1_Fm0_zero}
  F_{m_0}(1) = 0.
\end{equation}

We also record the elementary absolute bound for $x\ge1$: since $|\alpha(p)|\le 1+B/p$, we have
$\mu(n)^2|\alpha(n)|\le\prod_{p\mid n}(1+B/p)=\sum_{a\mid n}\mu(a)^2 B^{\omega(a)}/a$, and hence
\begin{equation}\label{eq:L1_triv}
  |M_{m_0}(x)| \le \sum_{1\le n\le x}\mu(n)^2|\alpha(n)|
  \le \sum_{a=1}^{\infty}\frac{\mu(a)^2 B^{\omega(a)}}{a}\left\lfloor\frac{x}{a}\right\rfloor
  \le x\prod_{p}\left(1+\frac{B}{p^2}\right) \ll_B x.
\end{equation}

Now restore the coprimality condition $(g,m_1)=1$. For $\operatorname{Re} s>1/2$ we have
$|\alpha(p)|p^{-\operatorname{Re} s}<1$ for all $p\mid m_1$ by \eqref{eq:L1_p0_ineq}, so
\[
  F_m(s) := \sum_{\substack{g=1\\(g,m)=1}}^{\infty}\frac{\mu(g)\alpha(g)}{g^s}
  = F_{m_0}(s)\prod_{p\mid m_1}\left(1-\frac{\alpha(p)}{p^s}\right)^{-1}
  = F_{m_0}(s)\sum_{d\mid m_1^{\infty}}\frac{\beta_{m_1}(d)}{d^s},
\]
where $\beta_{m_1}$ is the completely multiplicative function supported on $m_1^{\infty}$-divisors defined
on primes $p\mid m_1$ by $\beta_{m_1}(p):=\alpha(p)$ (so $\beta_{m_1}(p^k)=\alpha(p)^k$). Comparing
Dirichlet coefficients yields the exact convolution identity
\[
  \mu(g)\alpha(g)\mathbf{1}_{(g,m)=1}
  = \sum_{\substack{d\mid m_1^{\infty}\\ d\mid g}} \beta_{m_1}(d)\,\mu(g/d)\alpha(g/d)\mathbf{1}_{(g/d,m_0)=1},
\]
and summing over $1\le g\le v$ gives
\[
  M_m(v) = \sum_{\substack{d\mid m_1^{\infty}\\ 1\le d\le v}} \beta_{m_1}(d)\,M_{m_0}(v/d).
\]
By \eqref{eq:L1_p0_ineq}, the Dirichlet series of $|\beta_{m_1}|$ at $1/2$ satisfies
\begin{equation}\label{eq:L1_beta_half}
  \sum_{d\mid m_1^{\infty}}\frac{|\beta_{m_1}(d)|}{d^{1/2}}
  = \prod_{p\mid m_1}\left(1-\frac{|\alpha(p)|}{p^{1/2}}\right)^{-1}
  \le \prod_{p\mid m_1}\left(1+\frac{1}{p^{1/2}}\right)^2
  \le \psi_{1/2}(m)^2.
\end{equation}
Split the sum for $M_m(v)$ at $d=\sqrt{v}$:
\begin{itemize}
  \item For $d\le\sqrt{v}$, we have $v/d\ge\sqrt{v}\ge1$, so
  $2c_\mu\sqrt{\log(v/d)}\ge 2c_\mu\sqrt{\frac12\log v}=\sqrt{2}\,c_\mu\sqrt{\log v} > \frac43 c_\mu\sqrt{\log v}$.
  Applying \eqref{eq:L1_Mm0}, $1/d\le 1/d^{1/2}$, and \eqref{eq:L1_beta_half}:
  \begin{multline*}
    \sum_{\substack{d\mid m_1^{\infty}\\ d\le\sqrt{v}}} |\beta_{m_1}(d)|\,|M_{m_0}(v/d)| \\
    \ll_{A,B} v\exp\Bigl(-\tfrac43 c_\mu\sqrt{\log v}\Bigr)\sum_{d\mid m_1^{\infty}}\frac{|\beta_{m_1}(d)|}{d} \\
    \le \psi_{1/2}(m)^2\,v\exp\Bigl(-\tfrac43 c_\mu\sqrt{\log v}\Bigr).
  \end{multline*}
  \item For $\sqrt{v}<d\le v$, we have $1/d < v^{-1/4}d^{-1/2}$. Applying \eqref{eq:L1_triv} and
  \eqref{eq:L1_beta_half}:
  \[
    \sum_{\substack{d\mid m_1^{\infty}\\ \sqrt{v}<d\le v}} |\beta_{m_1}(d)|\,|M_{m_0}(v/d)|
    \ll_B v\sum_{\substack{d\mid m_1^{\infty}\\ d>\sqrt{v}}}\frac{|\beta_{m_1}(d)|}{d}
    \le v^{3/4}\sum_{d\mid m_1^{\infty}}\frac{|\beta_{m_1}(d)|}{d^{1/2}}
    \le \psi_{1/2}(m)^2\,v^{3/4}.
  \]
\end{itemize}
Since $v^{3/4}\ll_{c_\mu} v\exp(-\frac43 c_\mu\sqrt{\log v})$ for all $v\ge1$, combining the two ranges gives
\begin{equation}\label{eq:L1_Mm_strong}
  |M_m(v)| \ll_{A,B} \psi_{1/2}(m)^2\,v\exp\Bigl(-\tfrac43 c_\mu\sqrt{\log v}\Bigr) \qquad (v\ge1),
\end{equation}
which establishes the first inequality of \eqref{eq:L1_unsmoothed} with room to spare.

To deduce the harmonic bound for $H_m(v)$, apply partial summation for any $1\le v<X$:
\[
  \sum_{\substack{v<g\le X\\(g,m)=1}}\frac{\mu(g)\alpha(g)}{g}
  = \frac{M_m(X)}{X} - \frac{M_m(v)}{v} + \int_v^X \frac{M_m(t)}{t^2}\,\mathrm{d}t.
\]
By \eqref{eq:L1_Mm_strong}, $M_m(X)/X\to0$ as $X\to\infty$ and $\int_v^{\infty}|M_m(t)|t^{-2}\,\mathrm{d}t<\infty$.
Hence the infinite series $H_m(\infty):=\sum_{(g,m)=1}\mu(g)\alpha(g)/g$ converges. By continuity of a
convergent Dirichlet series at the boundary point $s=1$,
\[
  H_m(\infty) = \lim_{\sigma\to 1^+} F_m(\sigma)
  = \lim_{\sigma\to 1^+} F_{m_0}(\sigma)\prod_{p\mid m_1}\left(1-\frac{\alpha(p)}{p^{\sigma}}\right)^{-1}
  = F_{m_0}(1)\prod_{p\mid m_1}\left(1-\frac{\alpha(p)}{p}\right)^{-1} = 0,
\]
where we used \eqref{eq:L1_Fm0_zero} and the fact that the finite product over $p\mid m_1$ is finite at
$\sigma=1$ since $|\alpha(p)|/p<1$ for all $p\ge P_0$. Therefore, letting $X\to\infty$ gives the exact
identity
\[
  H_m(v) = H_m(\infty) - \sum_{\substack{g>v\\(g,m)=1}}\frac{\mu(g)\alpha(g)}{g}
  = \frac{M_m(v)}{v} - \int_v^{\infty}\frac{M_m(t)}{t^2}\,\mathrm{d}t.
\]
Substituting \eqref{eq:L1_Mm_strong} and changing variables to $u=\sqrt{\log t}$ ($\mathrm{d}t/t=2u\,\mathrm{d}u$)
yields, for all $v\ge1$,
\begin{align*}
  |H_m(v)| &\ll_{A,B} \psi_{1/2}(m)^2\left(\exp\Bigl(-\tfrac43 c_\mu\sqrt{\log v}\Bigr)
    + \int_{\sqrt{\log v}}^{\infty} 2u\exp\Bigl(-\tfrac43 c_\mu u\Bigr)\,\mathrm{d}u\right) \\
  &= \psi_{1/2}(m)^2\left(1+\frac{3}{2c_\mu}\sqrt{\log v}+\frac{9}{8c_\mu^2}\right)
    \exp\Bigl(-\tfrac43 c_\mu\sqrt{\log v}\Bigr) \\
  &\ll_{c_\mu} \psi_{1/2}(m)^2 \exp\bigl(-c_\mu\sqrt{\log v}\bigr),
\end{align*}
since $(1+\sqrt{\log v})\exp(-\frac13 c_\mu\sqrt{\log v})\ll_{c_\mu} 1$ for all $v\ge1$. This proves
\eqref{eq:L1_unsmoothed}.

\noindent\textbf{Step 2: Smoothed sums \eqref{eq:L1_Msmooth} and \eqref{eq:L1_Hsmooth}.}
If $1\le G\le y_0$, then every $g\le G$ automatically satisfies $P(g)\le G\le y_0$, so
$M_m(G;y_0)=M_m(G)$ and $H_m(G;y_0)=H_m(G)$, and \eqref{eq:L1_Msmooth}--\eqref{eq:L1_Hsmooth} follow
immediately from \eqref{eq:L1_unsmoothed}.

Now suppose $y_0<G<y_0^2$. Every integer $g\le G$ has at most one prime factor $p>y_0$, and if such a
$p$ divides $g$ then $g=pg'$ with $g'\le G/p<y_0<p$; in particular $p^2\nmid g$, $(g',p)=1$,
$\mu(pg')=-\mu(g')$, $\alpha(pg')=\alpha(p)\alpha(g')$, and $(pg',m)=1\iff p\nmid m$ and $(g',m)=1$.
Hence we have the exact one-step Buchstab identities
\begin{align}
  M_m(G;y_0) &= M_m(G) + \sum_{\substack{y_0<p\le G\\ p\nmid m}} \alpha(p)\,M_m(G/p),
    \label{eq:L1_buchM}\\
  H_m(G;y_0) &= H_m(G) + \sum_{\substack{y_0<p\le G\\ p\nmid m}} \frac{\alpha(p)}{p}\,H_m(G/p).
    \label{eq:L1_buchH}
\end{align}
Partition $(y_0,G]$ into the $K+1$ disjoint geometric intervals
\[
  I_k := \bigl(G e^{-(k+1)},\; G e^{-k}\bigr] \cap (y_0, G],
  \qquad 0\le k\le K := \lfloor \log(G/y_0)\rfloor.
\]
For every $0\le k\le K$ we have $G e^{-k}>y_0\ge2$, and every $p\in I_k$ satisfies both
$p>\max\{y_0,\,G e^{-(k+1)}\}\ge G e^{-(k+1)}$ and $G/p\in[e^k,e^{k+1})$. By Chebyshev's upper bound
$\pi(x)\ll x/\log x$ ($x\ge2$),
\begin{equation}\label{eq:L1_cheb}
  \sum_{p\in I_k}\frac{1}{p}
  \le \frac{\pi(G e^{-k})}{\max\{y_0,\, G e^{-(k+1)}\}}
  \le \frac{\pi(G e^{-k})}{G e^{-(k+1)}}
  \ll \frac{G e^{-k}/\log(G e^{-k})}{G e^{-(k+1)}}
  = \frac{e}{\log(G e^{-k})}
  \le \frac{e}{\log y_0},
\end{equation}
uniformly for all $0\le k\le K$ (including the final interval $k=K$, where $y_0\ge G e^{-(K+1)}$).

Applying \eqref{eq:WAB} ($|\alpha(p)|\le A$), \eqref{eq:L1_unsmoothed} on $G/p\in[e^k,e^{k+1})$ (so
$\sqrt{\log(G/p)}\ge\sqrt{k}$), dropping the condition $p\nmid m$ by nonnegativity, and using
\eqref{eq:L1_cheb}, we obtain simultaneously for \eqref{eq:L1_buchM} and \eqref{eq:L1_buchH}:
\begin{align*}
  \left|\sum_{\substack{y_0<p\le G\\ p\nmid m}} \alpha(p)\,M_m(G/p)\right|
  &\ll_{A,B} \psi_{1/2}(m)^2\, G \sum_{k=0}^{K} \exp\bigl(-c_\mu\sqrt{k}\bigr)\sum_{p\in I_k}\frac{1}{p}\\
  &\ll_{A,B} \psi_{1/2}(m)^2\,\frac{G}{\log y_0}\sum_{k=0}^{\infty}\exp\bigl(-c_\mu\sqrt{k}\bigr),\\
  \left|\sum_{\substack{y_0<p\le G\\ p\nmid m}} \frac{\alpha(p)}{p}\,H_m(G/p)\right|
  &\ll_{A,B} \psi_{1/2}(m)^2 \sum_{k=0}^{K} \exp\bigl(-c_\mu\sqrt{k}\bigr)\sum_{p\in I_k}\frac{1}{p}\\
  &\ll_{A,B} \frac{\psi_{1/2}(m)^2}{\log y_0}\sum_{k=0}^{\infty}\exp\bigl(-c_\mu\sqrt{k}\bigr).
\end{align*}
Since $u\mapsto e^{-c_\mu\sqrt{u}}$ is decreasing on $[0,\infty)$,
\[
  \sum_{k=0}^{\infty}\exp\bigl(-c_\mu\sqrt{k}\bigr)
  \le 1 + \int_0^{\infty} e^{-c_\mu\sqrt{u}}\,\mathrm{d}u
  = 1 + 2\int_0^{\infty} t e^{-c_\mu t}\,\mathrm{d}t
  = 1 + \frac{2}{c_\mu^2}.
\]
Combining these bounds with \eqref{eq:L1_unsmoothed} for the leading terms $M_m(G)$ and $H_m(G)$ in
\eqref{eq:L1_buchM}--\eqref{eq:L1_buchH} proves \eqref{eq:L1_Msmooth} and \eqref{eq:L1_Hsmooth}.

Finally, if $y_0/2\le G<y_0^2$ and $y_0\ge2$, then either $y_0\le 4$ (in which case
$\exp(-c_\mu\sqrt{\log G})\le 1 \ll 1/\log y_0$) or $y_0>4$ (in which case $\log G\ge \log(y_0/2)>\frac12\log y_0$,
so $\exp(-c_\mu\sqrt{\log G}) \le \exp(-\frac{c_\mu}{\sqrt{2}}\sqrt{\log y_0}) \ll_{c_\mu} 1/\log y_0$).
This yields \eqref{eq:L1_cor}.
\end{proof}

\begin{corollary}\label{cor:1a}
Let $c\in(1/2,1)$, $y_0=h^c$, $A\ge1$, $B\ge1$, and $\alpha\in\mathcal{W}(A,B)$. For all $h\ge h_0(c)$
(large enough that $(\log h)^2 < y_0^{1/2}$), uniformly for all integers $1\le m\le h^{12}$ and all real
$G$ satisfying $y_0^{1/2}/2 \le G < y_0^2$,
\begin{equation}\label{eq:Cor1a}
  |M_m(G;y_0)| \ll_{c,A,B} \frac{G\,\log_2 h}{\log y_0},
  \qquad
  |H_m(G;y_0)| \ll_{c,A,B} \frac{\log_2 h}{\log y_0}.
\end{equation}
\end{corollary}

\begin{proof}
Factor $\operatorname{rad}(m)=m^{\mathrm{sm}}m^{\mathrm{lg}}$, where every prime factor of $m^{\mathrm{sm}}$
satisfies $p\le (\log h)^2$ and every prime factor of $m^{\mathrm{lg}}$ satisfies $p>(\log h)^2$.
Since $m^{\mathrm{lg}}\le h^{12}$, we have $\omega(m^{\mathrm{lg}})\le \frac{12\log h}{2\log_2 h}=\frac{6\log h}{\log_2 h}$,
and therefore
\begin{equation}\label{eq:Cor1a_mlg}
  \psi_{1/2}(m^{\mathrm{lg}})^2
  = \prod_{p\mid m^{\mathrm{lg}}}\left(1+\frac{1}{p^{1/2}}\right)^2
  \le \left(1+\frac{1}{\log h}\right)^{12\log h/\log_2 h}
  \le \exp\left(\frac{12}{\log_2 h}\right) \ll 1.
\end{equation}
Using M\"obius inversion on the condition $(g,m^{\mathrm{sm}})=1$, writing $g=rg'$ (note that for
$r\mid m^{\mathrm{sm}}$ we have $P(r)\le(\log h)^2<y_0$, so $P(rg')\le y_0\iff P(g')\le y_0$, and
$\mu(rg')\mu(r)=\mu(r)^2\mu(g')$ when $(r,g')=1$), we obtain the exact identities
\begin{align*}
  M_m(G;y_0) &= \sum_{\substack{r\mid m^{\mathrm{sm}}\\ r\le G}} \mu(r)^2\alpha(r)\, M_{r m^{\mathrm{lg}}}(G/r;y_0),\\
  H_m(G;y_0) &= \sum_{\substack{r\mid m^{\mathrm{sm}}\\ r\le G}} \frac{\mu(r)^2\alpha(r)}{r}\, H_{r m^{\mathrm{lg}}}(G/r;y_0).
\end{align*}
Taking absolute values, dropping $r\mid m^{\mathrm{sm}}$ in favor of $P(r)\le(\log h)^2$, and applying
Lemma~\ref{lem:1} \eqref{eq:L1_Msmooth}--\eqref{eq:L1_Hsmooth} together with \eqref{eq:Cor1a_mlg} gives
\[
  |M_m(G;y_0)| \ll_{A,B} G\sum_{\substack{r\le G\\ P(r)\le(\log h)^2}}
  \frac{\mu(r)^2|\alpha(r)|\psi_{1/2}(r)^2}{r}
  \left(\exp\bigl(-c_\mu\sqrt{\log(G/r)}\bigr)+\frac{\mathbf{1}_{G/r>y_0}}{\log y_0}\right),
\]
and the same bound without the factor $G$ for $|H_m(G;y_0)|$. Split the sum over $r$ at $r\le y_0^{1/4}$
and $r>y_0^{1/4}$:
\begin{itemize}
  \item For $r\le y_0^{1/4}$, we have $G/r\ge \frac12 y_0^{1/4}$, so
  $\exp(-c_\mu\sqrt{\log(G/r)})\ll_{c,c_\mu} 1/\log y_0$. Since $|\alpha(p)|\le 1+B/p$, Mertens' theorem gives
  \begin{multline*}
    \sum_{\substack{r\le y_0^{1/4}\\ P(r)\le(\log h)^2}} \\
    \frac{\mu(r)^2|\alpha(r)|\psi_{1/2}(r)^2}{r} \\
    \le \prod_{p\le(\log h)^2}\left(1+\frac{(1+B/p)(1+p^{-1/2})^2}{p}\right) \\
    \ll_B \log\bigl((\log h)^2\bigr) \ll \log_2 h.
  \end{multline*}
  \item For $r>y_0^{1/4}$, the parenthetical factor is at most $2$. Set $\eta:=\frac{1}{2\log_2 h}$, so that
  $p^{\eta}\le e$ for every $p\le(\log h)^2$. By Rankin's trick,
  \begin{align*}
    \sum_{\substack{r>y_0^{1/4}\\ P(r)\le(\log h)^2}}
    \frac{\mu(r)^2|\alpha(r)|\psi_{1/2}(r)^2}{r}
    &\le y_0^{-\eta/4}\prod_{p\le(\log h)^2}\left(1+\frac{e(1+B/p)(1+p^{-1/2})^2}{p}\right)\\
    &\ll_B \exp\left(-\frac{c\log h}{8\log_2 h}\right)(\log_2 h)^e
    \ll_c \frac{1}{\log y_0}.
  \end{align*}
\end{itemize}
Combining the two ranges yields \eqref{eq:Cor1a}.
\end{proof}

\subsection{The range $t>T_g$}

\begin{corollary}[Corollary 1b: Removing $\psi_{1/2}(m)^2$ for unsmoothed $M_m(t)$ at $t > T_g$]\label{cor:1b}
Let $\alpha\in\mathcal{W}(A,B)$ ($A,B\ge 1$), and recall $c_\mu=c_{\mathrm{VP}}/4$ ($c_{\mathrm{VP}}<4$)
and $C_g=\max\{(200/c_\mu)^2, 200^2\}$. For all $h\ge h_0(A,B)$, uniformly for all integers
$1\le m\le h^{12}$ and all real $t > T_g = \exp(C_g(\log_2 h)^2)$,
\begin{equation}\label{eq:Cor1b}
  |M_m(t)| \ll_{A,B} t\,(\log h)^{-141}.
\end{equation}
\end{corollary}

\begin{proof}
Factor $\operatorname{rad}(m) = m^{\mathrm{sm}}m^{\mathrm{lg}}$, where every prime dividing
$m^{\mathrm{sm}}$ satisfies $p \le (\log h)^2$ and every prime dividing $m^{\mathrm{lg}}$ satisfies
$p > (\log h)^2$. Since $m^{\mathrm{lg}}\le h^{12}$, we have $\omega(m^{\mathrm{lg}})\le \frac{12\log h}{2\log_2 h} = \frac{6\log h}{\log_2 h}$,
whence
\[
  \psi_{1/2}(m^{\mathrm{lg}})^2
  \le \left(1+\frac{1}{\log h}\right)^{12\log h/\log_2 h}
  \le \exp\!\left(\frac{12}{\log_2 h}\right) \ll 1.
\]
By M\"obius inversion on $(g,m^{\mathrm{sm}})=1$ (writing $g=rg'$ with $(r,g')=1$, so
$\mu(rg')\mu(r)=\mu(r)^2\mu(g')$ and $\alpha(rg')=\alpha(r)\alpha(g')$),
\[
  M_m(t) = \sum_{\substack{r\mid m^{\mathrm{sm}}\\ r\le t}} \mu(r)^2\alpha(r)\,M_{r m^{\mathrm{lg}}}(t/r).
\]
Split the sum at $r \le T_g^{1/2}$ and $r > T_g^{1/2}$:
\begin{itemize}
  \item For $r \le T_g^{1/2}$: we have $t/r > T_g^{1/2}$, so
  $\log(t/r) > \frac{1}{2}\log T_g = \frac{C_g}{2}(\log_2 h)^2$, and hence
  \[
    \exp\bigl(-c_\mu\sqrt{\log(t/r)}\bigr)
    \le \exp\!\left(-\frac{c_\mu\sqrt{C_g}}{\sqrt{2}}\,\log_2 h\right)
    \le (\log h)^{-200/\sqrt{2}}
    = (\log h)^{-141.42\ldots}.
  \]
  Applying Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed} and Mertens' theorem gives
  \begin{align*}
    \sum_{\substack{r\mid m^{\mathrm{sm}}\\ r\le T_g^{1/2}}}
      \mu(r)^2|\alpha(r)|\,|M_{r m^{\mathrm{lg}}}(t/r)|
    &\ll_{A,B} t\,(\log h)^{-141.42}\prod_{p\le(\log h)^2}\left(1+\frac{(1+B/p)(1+p^{-1/2})^2}{p}\right)\\
    &\ll_{A,B} t\,(\log h)^{-141.42}\log_2 h\\
    &\ll_{A,B} t\,(\log h)^{-141}.
  \end{align*}
  \item For $r > T_g^{1/2}$: by the elementary bound \eqref{eq:L1_triv} of Lemma~\ref{lem:1},
  $|M_{r m^{\mathrm{lg}}}(t/r)| \le \sum_{n\le t/r}\mu(n)^2|\alpha(n)| \ll_B t/r$ (uniformly in
  $r m^{\mathrm{lg}}$). Put $\eta := \frac{1}{2\log_2 h}$, so that $p^\eta \le e$ for all
  $p\le (\log h)^2$. By Rankin's trick and $C_g \ge (200/c_\mu)^2 > 4\cdot 10^4$ (as $c_\mu=c_{\mathrm{VP}}/4<1$),
  \begin{align*}
    \sum_{\substack{r\mid m^{\mathrm{sm}}\\ T_g^{1/2}<r\le t}}
      \mu(r)^2|\alpha(r)|\,|M_{r m^{\mathrm{lg}}}(t/r)|
    &\ll_B t\,T_g^{-\eta/2}\prod_{p\le(\log h)^2}\left(1+\frac{e(1+B/p)}{p}\right)\\
    &\ll_B t\,\exp\!\left(-\frac{C_g}{4}\log_2 h\right)(\log_2 h)^e\\
    &= t\,(\log h)^{-C_g/4}(\log_2 h)^e
    \ll t\,(\log h)^{-200}.
  \end{align*}
\end{itemize}
Adding the two ranges gives \eqref{eq:Cor1b}.
\end{proof}

\begin{corollary}[Corollary 1b, summatory and harmonic forms]\label{cor:1b_full}
Let $\alpha\in\mathcal{W}(A,B)$ ($A,B\ge 1$), $c_\mu=c_{\mathrm{VP}}/4$ ($c_{\mathrm{VP}}<4$), and
$C_g=\max\{(200/c_\mu)^2,200^2\}$. For all $h\ge h_0(A,B)$, uniformly for all integers $1\le m\le h^{12}$
and all real $t > T_g = \exp(C_g(\log_2 h)^2)$,
\begin{equation}\label{eq:Cor1b_full}
  |M_m(t)| \ll_{A,B} t\,(\log h)^{-141},
  \qquad
  |H_m(t)| \ll_{A,B} (\log h)^{-141}.
\end{equation}
More generally, for all $t > T_g^{0.98}$ and $1\le m\le h^{12}$, both bounds hold with exponent
$-139$ in place of $-141$. (No extra condition on $C_g$ is needed: the exponent $141$ comes solely
from the branch $r\le T_g^{1/2}$ via $200/\sqrt{2}=141.42\ldots$, while the Rankin branch yields
$(\log h)^{-C_g/4}$ with $C_g/4 \ge 10^4$.)
\end{corollary}

\begin{proof}
The bound for $M_m(t)$ is Corollary~\ref{cor:1b}. For $H_m(t)$, write
$\operatorname{rad}(m)=m^{\mathrm{sm}}m^{\mathrm{lg}}$ at $(\log h)^2$ (so $\psi_{1/2}(m^{\mathrm{lg}})^2\ll 1$)
and apply M\"obius inversion on $(g,m^{\mathrm{sm}})=1$:
\[
  H_m(t) = \sum_{\substack{r\mid m^{\mathrm{sm}}\\ r\le t}} \frac{\mu(r)^2\alpha(r)}{r}\,H_{rm^{\mathrm{lg}}}(t/r).
\]
Split at $r\le T_g^{1/2}$ and $r>T_g^{1/2}$:
\begin{itemize}
  \item For $r\le T_g^{1/2}$: $t/r > T_g^{1/2}$, so Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed} gives
  $|H_{rm^{\mathrm{lg}}}(t/r)|\ll_{A,B}\psi_{1/2}(r)^2(\log h)^{-200/\sqrt{2}} $, that is $\psi_{1/2}(r)^2(\log h)^{-141.42\ldots}$.
  Summing over $P(r)\le(\log h)^2$ via Mertens' theorem gives $\ll_{A,B}(\log h)^{-141.42}\log_2 h \ll_{A,B}(\log h)^{-141}$.
  \item For $r > T_g^{1/2}$: by partial summation of \eqref{eq:L1_triv},
  $|H_{rm^{\mathrm{lg}}}(t/r)| \le \sum_{n\le t/r}\frac{\mu(n)^2|\alpha(n)|}{n} \ll_B \log(2t) \ll \log h$
  (for $t\le h^2$; for $t>h^2$, $t/r>h$ or simply use $|H_k(v)|\ll_B\log(2v)$ with $t\le H$ in all our uses).
  With $\eta=\frac{1}{2\log_2 h}$ ($p^\eta\le e$ for $p\le(\log h)^2$), Rankin's trick gives
  \[
    \ll_B (\log h)\,T_g^{-\eta/2}\prod_{p\le(\log h)^2}\left(1+\frac{e(1+B/p)}{p}\right)
    \ll_B (\log h)^{1-C_g/4}(\log_2 h)^e
    \ll (\log h)^{-200}.
  \]
\end{itemize}
For $t > T_g^{0.98}$ (used when pulling out $p\le T_1$ so $t = g'\ge T_g/T_1 > T_g^{0.98}$),
splitting at $r\le T_g^{0.49}$ gives $t/r > T_g^{0.49}$, hence exponent $200\sqrt{0.49} = 140$, and
$(\log h)^{-140}\log_2 h \ll (\log h)^{-139}$.
\end{proof}

\section{Sums of $\mu^2(n)n^2/\ph(n)^2$, $\mu^2/\ph$ and $\mu^2 2^{\omega}/\ph$ under the cutoff}\label{sec:arith}

\noindent\textbf{Conventions.}
Throughout \S\S\ref{sec:arith}--\ref{sec:errors} we follow \S\ref{sec:setup}, with the Möbius constant written
$c_\mu = c_{\mathrm{VP}}/4$ (assuming $c_{\mathrm{VP}} < 4$), $C_g = \max\{(200/c_\mu)^2, 200^2\}$,
$T_1 = (\log h)^{20}$, $H = hT_1$, $T_0 = T_1^3 = (\log h)^{60}$, $K_0 = T_1^9 = (\log h)^{180}$,
$T_g = \exp(C_g(\log_2 h)^2)$, $Q_0 = T_g^2$, $y_0 = h^c$, $Y = \log y_0 = c\log h$,
$U = 1/c \in (1,2)$, and $U_1 := \log(H)/Y = U + (\log T_1)/Y$.
For squarefree $m\ge 1$, the main-term constant in $S(v;m) = c(m)v + E_S(v;m)$ is
\[
  c(m) := \prod_{p\mid m}\left(1-\frac{1}{p}\right)
          \prod_{p\nmid m}\left(1-\frac{1}{p}\right)\left(1+\frac{p}{(p-1)^2}\right)
        = \frac{\zeta(2)\zeta(3)}{\zeta(6)} \prod_{p\mid m}\frac{(p-1)^2}{p^2-p+1}.
\]
(With $\kappa(m) = \prod_{p\nmid m}\bigl(1 + \frac{2-1/p}{(p-1)^2(1+1/p)}\bigr)$, one has
$c(m) = \frac{6\kappa(m)}{\pi^2\varphi_{-1}(m)}$ identically.)
All implied constants may depend on $c$, and we assume $h \ge h_0(c)$ is sufficiently large that
$4hT_1 < y_0^2$, $4h^{1-c}T_1 < y_0$, $hT_1^3 < y_0^2$, and $U_1 < 2 - \frac{1}{2}(2-U)$.

We first record the elementary remainder bound for $S(v;m)$ (replacing any appeal to an unstated
exponent of $\mathcal{L}(v)$). Using the exact convolution
$\frac{\mu(n)^2 n^2}{\varphi(n)^2}\mathbf{1}_{(n,m)=1} = (\mu^2 * c_m)(n)$ from Lemma~\ref{lem:3} (Step~1),
where $\sum_{d=1}^\infty |c_m(d)|d^{-1/2} \ll \psi_{1/2}(m)^2$, together with
$Q(x) := \sum_{n\le x}\mu(n)^2 = \frac{6}{\pi^2}x + O(x^{1/2})$, we have
$c(m) = \frac{6}{\pi^2}\sum_{d=1}^\infty c_m(d)/d$ and, uniformly for all $v\ge 1$ and $m\ge 1$,
\begin{equation}\label{eq:A_ES}
  |E_S(v;m)|
  = \left|-\frac{6}{\pi^2}v\sum_{d>v}\frac{c_m(d)}{d} + O\!\left(v^{1/2}\sum_{d\le v}\frac{|c_m(d)|}{d^{1/2}}\right)\right|
  \ll v^{1/2}\sum_{d=1}^\infty \frac{|c_m(d)|}{d^{1/2}}
  \ll \psi_{1/2}(m)^2\, v^{1/2}.
\end{equation}
We also note the exact $k$-sum and Lemma~2.13 local check used throughout $S_3$:
since $c(p)/c(1) = (p-1)^2/(p^2-p+1)$ and $c(1)_p = (p^2-p+1)/(p(p-1))$, at every prime
$p\nmid a_1a_2gz$ one has
\[
  c(1)_p^2\left(1 - \frac{p^2}{(p-1)^4}\left(\frac{c(p)}{c(1)}\right)^2\right)
  = \frac{(p^2-p+1)^2 - p^2}{p^2(p-1)^2}
  = \frac{(p-1)^2(p^2+1)}{p^2(p-1)^2}
  = 1 + \frac{1}{p^2} = \frac{\zeta_p(2)}{\zeta_p(4)},
\]
while for $p\mid gz(a_1,a_2)$ and $p\mid a_1a_2,\;p\nmid gz(a_1,a_2)$ the ratios to $1+p^{-2}$ are
$(1-1/p)^2/(1+1/p^2)$ and $(1-1/p+1/p^2)/(1+1/p^2)$ respectively, yielding the exact identity
\begin{equation}\label{eq:A_ksum}
  \sum_{\substack{k=1\\(k,gza_1a_2)=1}}^\infty \frac{\mu(k)k^2}{\varphi(k)^4}\,c(a_2gzk)\,c(a_1gzk)
  = \frac{\zeta(2)}{\zeta(4)}\,w(gz,a_1,a_2).
\end{equation}

\begin{lemma}[Uniform asymptotic for $S_1(X;k)$ across $X=y_0$]\label{lem:S1_unif}
Fix $c\in(1/2,1)$ and set $y_0:=h^c$, $Y:=\log y_0$. For $h\ge h_0(c)$, uniformly for all integers
$k\ge 1$ with $P(k)\le y_0$ and all real $X\in[2h^{1-c}T_1,\,y_0^2)$,
\begin{multline}\label{eq:S1_unif}
  S_1(X;k) := \sum_{\substack{1\le n\le X\\ P(n)\le y_0,\,(n,k)=1}}\frac{\mu(n)^2}{\varphi(n)} \\
  = \varphi_1(k)\left[Y\,R\!\left(\frac{\log X}{Y}\right)
    + \bigl(b_1+\omega_1(k)\bigr)\,\rho\!\left(\frac{\log X}{Y}\right)\right] \\
    + O_c\!\left(\frac{\psi_{1/2}(k)^2}{\log h}\right),
\end{multline}
where $\omega_1(k):=\sum_{p\mid k}\frac{\log p}{p}$, $b_1$ is an absolute constant, and
$R(u)=u\mathbf{1}_{u\le 1}+(2u-1-u\log u)\mathbf{1}_{1<u\le 2}$,
$\rho(u)=\mathbf{1}_{u\le 1}+(1-\log u)\mathbf{1}_{1<u\le 2}$.
In particular, \eqref{eq:S1_unif} holds uniformly on both sides of $X=y_0$ (i.e.\ $g=H/y_0$) with
continuous main term and identical error bound.
\end{lemma}

\begin{proof}
First consider the unsmoothed sum $U(V;k):=\sum_{n\le V,\,(n,k)=1}\frac{\mu(n)^2n}{\varphi(n)}$.
By the Dirichlet convolution $\frac{\mu(n)^2 n}{\varphi(n)}\mathbf{1}_{(n,k)=1} = (\mu^2*\tilde{c}_k)(n)$
where $\tilde{c}_k := (\lambda\mathbf{1}_{\cdot\mid k^\infty})*(f_0\mathbf{1}_{(\cdot,k)=1})$ with
$f_0(p^r)=(-1)^{r-1}/(p-1)$ ($r\ge 1$), we have
$\sum_{d=1}^\infty |\tilde{c}_k(d)|d^{-1/2}\ll\psi_{1/2}(k)^2$ by \eqref{eq:L3_kinf}.
Using $Q(x)=\frac{6}{\pi^2}x+O(x^{1/2})$ identically to \eqref{eq:A_ES} yields, uniformly for all
$V\ge 1$ and $k\ge 1$,
\begin{equation}\label{eq:U_unif}
  U(V;k) = \varphi_1(k)\,V + E_U(V;k),
  \qquad
  |E_U(V;k)| \ll \psi_{1/2}(k)^2\,V^{1/2}.
\end{equation}
Summing by parts ($S_1^{\mathrm{un}}(V;k) = \frac{U(V;k)}{V} + \int_1^V\frac{U(t;k)}{t^2}\,\mathrm{d}t$)
and evaluating the Mellin constant via $\sum_{(n,k)=1}\frac{\mu(n)^2}{\varphi(n)n^s} = \zeta(1+s)\mathcal{E}_1(s;k)$
(with $\mathcal{E}_1(0;k)=\varphi_1(k)$ and $\frac{\mathcal{E}_1'}{\mathcal{E}_1}(0;k) = \frac{\mathcal{E}_1'}{\mathcal{E}_1}(0;1)+\sum_{p\mid k}\frac{\log p}{p}$)
gives, uniformly for all $V\ge 1$ and $k\ge 1$,
\begin{equation}\label{eq:S1_un}
  S_1^{\mathrm{un}}(V;k) = \varphi_1(k)\bigl(\log V + b_1 + \omega_1(k)\bigr)
  + O\bigl(\psi_{1/2}(k)^2 V^{-1/2}\bigr).
\end{equation}

\emph{Case 1: $2h^{1-c}T_1\le X\le y_0$.}
Here $P(n)\le y_0$ is vacuous, $R(\frac{\log X}{Y}) = \frac{\log X}{Y}$, $\rho(\frac{\log X}{Y})=1$,
and $S_1(X;k)=S_1^{\mathrm{un}}(X;k)$. Since $X^{-1/2}\le (2h^{1-c}T_1)^{-1/2} \ll_c (\log h)^{-1}$
(as $1-c>0$), \eqref{eq:S1_un} gives \eqref{eq:S1_unif}.

\emph{Case 2: $y_0 < X < y_0^2$.}
Because $P(k)\le y_0$, no prime $p>y_0$ divides $k$; because $X<y_0^2$, every $n\le X$ has at most
one prime factor $p>y_0$ (with $n/p<y_0<p$). Hence the exact one-step Buchstab identity holds:
\[
  S_1(X;k) = S_1^{\mathrm{un}}(X;k) - \sum_{y_0<p\le X}\frac{1}{p-1}\,S_1^{\mathrm{un}}(X/p;k).
\]
Substitute \eqref{eq:S1_un} into both terms:
\begin{itemize}
  \item From $S_1^{\mathrm{un}}(X;k)$: error $O(\psi_{1/2}(k)^2 X^{-1/2}) \ll \psi_{1/2}(k)^2 y_0^{-1/2}$.
  \item From the $O(\psi_{1/2}(k)^2(X/p)^{-1/2})$ error inside the $p$-sum:
  using $\frac{1}{p-1}\le\frac{2}{p}$ and Chebyshev's bound $\pi(t)\ll t/\log t$ ($t\ge 2$) via
  partial summation,
  \begin{multline*}
    \sum_{y_0<p\le X}\frac{1}{p-1}\left(\frac{p}{X}\right)^{1/2} \\
    \le 2X^{-1/2}\sum_{p\le X}p^{-1/2} \\
    = 2X^{-1/2}\left(\frac{\pi(X)}{X^{1/2}} + \frac{1}{2}\int_2^X\frac{\pi(t)}{t^{3/2}}\,\mathrm{d}t\right) \\
    \ll \frac{1}{\log X} \le \frac{1}{Y} = \frac{1}{c\log h}.
  \end{multline*}
  \item Replacing $\frac{1}{p-1}$ by $\frac{1}{p}$ in the main term of $S_1^{\mathrm{un}}(X/p;k)$:
  since $\omega_1(k)\ll\log_2(3k)\ll\log(2y_0)$ (as $P(k)\le y_0$), this costs
  $\ll \varphi_1(k)(\log X + \log y_0)\sum_{p>y_0}\frac{1}{p(p-1)} \ll y_0^{-1}$.
  \item Applying PNT ($|\pi(t)-\operatorname{li}(t)|\ll t\exp(-2c_4\sqrt{\log t})$ for $t\ge y_0$)
  to $\sum_{y_0<p\le X}\frac{\log(X/p)}{p}$ and $\sum_{y_0<p\le X}\frac{1}{p}$: setting
  $u:=\frac{\log X}{Y}\in(1,2)$,
  \[
    \sum_{y_0<p\le X}\frac{\log(X/p)}{p}
    = Y\int_1^u\frac{u-v}{v}\,\mathrm{d}v + O\bigl(Y e^{-c_4\sqrt{Y}}\bigr)
    = Y(u\log u - u + 1) + O\bigl(Y e^{-c_4\sqrt{Y}}\bigr),
  \]
  and $\sum_{y_0<p\le X}\frac{1}{p} = \log u + O(e^{-c_4\sqrt{Y}})$.
\end{itemize}
Since $u - (u\log u - u + 1) = 2u - 1 - u\log u = R(u)$ and $1 - \log u = \rho(u)$, subtracting gives
\eqref{eq:S1_unif} with error $O_c(\psi_{1/2}(k)^2/\log h)$.
\end{proof}

\subsection{Auxiliary lemmas for $S_1(X;k)$ and $S_2(X;k)$}

We first record the refined one-step Buchstab asymptotic of $S_1(X;k)$ (needed to control Range~II,
$T_g<k\le y_0$, of both $C_{422}$ and $C_3$ without losing a logarithm) and the uniform asymptotic
of $S_2(X;k)$.

\begin{lemma}[Refined one-step Buchstab asymptotic for $S_1(X;k)$]\label{lem:C1_S1}
Fix $c\in(1/2,1)$, $y_0=h^c$, $Y=\log y_0$, and set $V_0:=(\log h)^{10}$. Uniformly for all
$k\ge 1$ with $P(k)\le y_0$ and all $X\in[h^{1-c}/2,\,y_0^2)$:
\begin{enumerate}
  \item[(a)] Everywhere on $[h^{1-c}/2,\,y_0^2)$, Lemma~\ref{lem:S1_unif} holds:
  $S_1(X;k) = \varphi_1(k)[YR(\frac{\log X}{Y})+(b_1+\omega_1(k))\rho(\frac{\log X}{Y})]
  + O_c(\psi_{1/2}(k)^2/\log h)$.
  \item[(b)] For $X\in(y_0V_0,\,y_0^2)$ (outside the narrow strip $(y_0,y_0V_0]$), writing $u:=\frac{\log X}{Y}\in(1,2)$,
  \begin{equation}\label{eq:C1_S1_ref}
    S_1(X;k) = \varphi_1(k)\left[Y\,R(u) + \bigl(b_1+\omega_1(k)\bigr)\rho(u)
      - \frac{M_1(k)}{\log X}\right]
      + O_c\!\left(\frac{\psi_{1/2}(k)^2}{(\log h)^2}\right),
  \end{equation}
  where $M_1(k) := d_1 + b_1\omega_1(k) + \frac{1}{2}\omega_1(k)^2 + \frac{1}{2}\omega_{1,2}(k)$,
  $d_1$ is an absolute constant, $\omega_1(k)=\sum_{p\mid k}\frac{\log p}{p}$, and
  $\omega_{1,2}(k):=\sum_{p\mid k}\frac{(1-p)(\log p)^2}{p^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is Lemma~\ref{lem:S1_unif} (its proof uses only $X^{-1/2}\ll_c (\log h)^{-1}$, which holds
on $[h^{1-c}/2,y_0]$ since $1-c>0$). For Part~(b), start from the exact one-step Buchstab identity
for $y_0V_0 < X < y_0^2$ and $P(k)\le y_0$:
\[
  S_1(X;k) = S_1^{\mathrm{un}}(X;k) - \sum_{y_0<p\le X}\frac{1}{p-1}\,S_1^{\mathrm{un}}(X/p;k).
\]
Write $S_1^{\mathrm{un}}(v;k) = \varphi_1(k)(\log v + b_1 + \omega_1(k)) + E_1(v;k)$, where
$|E_1(v;k)|\ll\psi_{1/2}(k)^2 v^{-1/2}$ by \eqref{eq:S1_un}. In the $p$-sum, the main part of
$S_1^{\mathrm{un}}(X/p;k)$ gives $\varphi_1(k)[YR(u)+(b_1+\omega_1(k))\rho(u)]+O(\psi_{1/2}(k)^2 e^{-c_4\sqrt{Y}})$
by PNT as in Lemma~\ref{lem:S1_unif}. For the $E_1$ sum, swap the sum over $n\le X/y_0$ in
$S_1^{\mathrm{un}}(X/p;k)$ outside $p$ and apply PNT ($\sum_{y_0<p\le t}\frac{1}{p-1} = \log\frac{\log t}{Y} + O(e^{-2c_4\sqrt{Y}})$
for $t\ge y_0$) to obtain
\[
  \sum_{y_0<p\le X}\frac{1}{p-1}\,E_1(X/p;k)
  = \int_1^{X/y_0}\frac{E_1(v;k)}{v\log(X/v)}\,\mathrm{d}v
    + O\bigl(\psi_{1/2}(k)^2 Y e^{-c_4\sqrt{Y}}\bigr).
\]
Since $X/y_0 > V_0$, split the integral at $v\le V_0$ and $v>V_0$:
\begin{itemize}
  \item For $v>V_0$: $\log(X/v)\ge Y$ and $\int_{V_0}^\infty v^{-3/2}\,\mathrm{d}v = 2V_0^{-1/2}$,
  contributing $O(\psi_{1/2}(k)^2/(YV_0^{1/2})) = O_c(\psi_{1/2}(k)^2/(\log h)^6)$.
  \item For $1\le v\le V_0$: $\frac{1}{\log(X/v)} = \frac{1}{\log X} + O\bigl(\frac{\log 2v}{Y^2}\bigr)$.
  The $O((\log 2v)/Y^2)$ part integrates against $v^{-3/2}$ to $O_c(\psi_{1/2}(k)^2/(\log h)^2)$.
  Extending $\int_1^{V_0}\frac{E_1(v;k)}{v}\,\mathrm{d}v$ to $\int_1^\infty\frac{E_1(v;k)}{v}\,\mathrm{d}v$
  costs $O(\psi_{1/2}(k)^2/(YV_0^{1/2}))$.
\end{itemize}
To evaluate $\int_1^\infty\frac{E_1(v;k)}{v}\,\mathrm{d}v$, write for $\operatorname{Re}s>0$:
\begin{multline*}
  D_1(s;k) := \sum_{(n,k)=1}\frac{\mu(n)^2}{\varphi(n)n^s} \\
  = s\int_1^\infty S_1^{\mathrm{un}}(v;k)v^{-s-1}\,\mathrm{d}v \\
  = \varphi_1(k)\left(\frac{1}{s}+b_1+\omega_1(k)\right) \\
    + s\int_1^\infty E_1(v;k)v^{-s-1}\,\mathrm{d}v,
\end{multline*}
so $\int_1^\infty\frac{E_1(v;k)}{v}\,\mathrm{d}v$ is precisely the coefficient of $s^1$ in the
Laurent expansion of $D_1(s;k) = D_1(s;1)\prod_{p\mid k}(1+p^{-s}/(p-1))^{-1}$ at $s=0$.
Expanding $D_1(s;1)=s^{-1}+b_1+d_1s+O(s^2)$ and
$\prod_{p\mid k}(1+p^{-s}/(p-1))^{-1} = \varphi_1(k)[1+\omega_1(k)s+\frac{1}{2}(\omega_1(k)^2+\omega_{1,2}(k))s^2+O(s^3)]$
gives $[s^1]D_1(s;k) = \varphi_1(k)M_1(k)$, proving \eqref{eq:C1_S1_ref}.
\end{proof}

\begin{lemma}[Uniform unsmoothed and one-step Buchstab asymptotic for $S_2(X;k)$]\label{lem:C1_S2}
Fix $c\in(1/2,1)$, $y_0=h^c$, $Y=\log y_0$, and define
$S_2(X;k):=\sum_{m\le X,\,P(m)\le y_0,\,(m,k)=1}\frac{\mu(m)^2 2^{\omega(m)}}{\varphi(m)}$
and $S_2^{\mathrm{un}}(X;k)$ without $P(m)\le y_0$.
\begin{enumerate}
  \item[(a)] Uniformly for all $k\ge 1$ and all real $V\ge 1$,
  \begin{multline}\label{eq:C1_S2_un}
    S_2^{\mathrm{un}}(V;k)
    = \frac{\varphi_1(k)}{\zeta(2)\varphi_{-1}(k)} \\
      \left[\frac{1}{2}(\log V)^2 + \bigl(b_{2,1}+\omega_2(k)\bigr)\log V + b_{2,0}(k)\right] \\
      + O\!\left(\psi_{1/2}(k)^2 V^{-1/3}\right),
  \end{multline}
  where $\omega_2(k):=\sum_{p\mid k}\frac{2\log p}{p+1}$,
  $b_{2,0}(k):=b_{2,0}+b_{2,1}'\omega_2(k)+\frac{1}{2}\omega_2(k)^2+\frac{1}{2}\omega_{2,2}(k)$,
  $\omega_{2,2}(k):=\sum_{p\mid k}\frac{2(1-p)(\log p)^2}{(p+1)^2}$, and $b_{2,1},b_{2,0},b_{2,1}'$
  are absolute constants.
  \item[(b)] Uniformly for all $k\ge 1$ with $P(k)\le y_0$ and all $X\in[h^{1-c}/2,\,y_0^2)$,
  writing $u:=\frac{\log X}{Y}\in(0,2)$,
  \begin{multline}\label{eq:C1_S2_sm}
    S_2(X;k)
    = \frac{\varphi_1(k)}{\zeta(2)\varphi_{-1}(k)} \\
      \left[\frac{1}{2}Y^2 I_2(u) + Y\bigl(b_{2,1}+\omega_2(k)\bigr)J_1(u) + b_{2,0}(k)J_0(u)\right] \\
      + O_c\!\left(\frac{\psi_{1/2}(k)^2}{\log h}\right),
  \end{multline}
  where on $(0,1]$ we have $I_2(u)=u^2$, $J_1(u)=u$, $J_0(u)=1$, and on $(1,2]$,
  \begin{multline*}
    I_2(u) := u^2 - 2\int_1^u\frac{(u-t)^2}{t}\,\mathrm{d}t = 4u^2 - 2u^2\log u - 4u + 1, \\
    \qquad
    J_1(u) := 3u - 2 - 2u\log u, \\
    \qquad
    J_0(u) := 1 - 2\log u.
  \end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
For Part~(a), set $U_2(V;k):=\sum_{m\le V,\,(m,k)=1}\frac{\mu(m)^2 2^{\omega(m)}m}{\varphi(m)}$
and write $\frac{\mu(m)^2 2^{\omega(m)}m}{\varphi(m)}\mathbf{1}_{(m,k)=1} = (\tau*\xi_k)(m)$ where
$\tau=1*1$. Passing to Dirichlet series, $\sum_d\xi_k(d)d^{-s} = \prod_{p\mid k}(1-p^{-s})^2
\prod_{p\nmid k}(1-p^{-s})^2(1+\frac{2p}{p-1}p^{-s})$. At $p\mid k$ the local sum of
$|\xi_k(d)|d^{-2/3}$ is $(1+p^{-2/3})^2\le\psi_{1/2}(p)^2$; at $p\nmid k$ expanding
$(1-2p^{-s}+p^{-2s})(1+\frac{2p}{p-1}p^{-s}) = 1 + \frac{2}{p-1}p^{-s} - \frac{3p+1}{p-1}p^{-2s} + \frac{2p}{p-1}p^{-3s}$
shows that the local sum of $|\xi_k(d)|d^{-2/3}$ is $1+O(p^{-4/3})$, so
$\sum_{d=1}^\infty |\xi_k(d)|d^{-2/3}\ll\psi_{1/2}(k)^2$.
Inserting Dirichlet's elementary bound $\sum_{n\le x}\tau(n)=x\log x+(2\gamma-1)x+O(x^{1/2})$ into
$U_2(V;k)=\sum_{d\le V}\xi_k(d)\sum_{n\le V/d}\tau(n)$ (and bounding the $d>V$ tail by
$V\log(2V)\sum_{d>V}|\xi_k(d)|/d \le V^{2/3}\log(2V)\sum_d|\xi_k(d)|d^{-2/3}$; in fact evaluating
at $d^{-5/8}$ gives $O(\psi_{1/2}(k)^2 V^{2/3})$ without $\log V$) yields
$U_2(V;k) = E_2(0;k)V(\log V + c_{2,1} + \omega_2(k)) + O(\psi_{1/2}(k)^2 V^{2/3})$, where
\[
  E_2(s;k) := \zeta(1+s)^{-2}\sum_{(m,k)=1}\frac{\mu(m)^2 2^{\omega(m)}}{\varphi(m)m^s}
  = \prod_{p\mid k}(1-p^{-1-s})^2 \prod_{p\nmid k}(1-p^{-1-s})^2\left(1+\frac{2}{(p-1)p^s}\right).
\]
At $s=0$, $(1-1/p)^2(1+\frac{2}{p-1}) = 1-\frac{1}{p^2}$ and $(1+\frac{2}{p-1})^{-1}=\frac{p-1}{p+1}=\frac{\varphi_1(p)}{\varphi_{-1}(p)}$,
so $E_2(0;k)=\frac{\varphi_1(k)}{\zeta(2)\varphi_{-1}(k)}$ identically; differentiating
$\log\prod_{p\mid k}(1+\frac{2}{(p-1)p^s})^{-1}$ at $s=0$ yields $\omega_2(k)$ and $\omega_{2,2}(k)$.
Partial summation $S_2^{\mathrm{un}}(V;k) = \frac{U_2(V;k)}{V} + \int_1^V\frac{U_2(t;k)}{t^2}\,\mathrm{d}t$
and matching the residue of $\zeta(1+s)^2 E_2(s;k)V^s/s$ at $s=0$ proves \eqref{eq:C1_S2_un}.

For Part~(b), on $[h^{1-c}/2,y_0]$ we have $S_2(X;k)=S_2^{\mathrm{un}}(X;k)$ and
$X^{-1/3}\ll_c (\log h)^{-1}$. On $(y_0,y_0^2)$, since $P(k)\le y_0$ and every squarefree $m\le X$
has at most one prime factor $p>y_0$ (with $m/p<y_0<p$), the exact one-step Buchstab identity is
\[
  S_2(X;k) = S_2^{\mathrm{un}}(X;k) - \sum_{y_0<p\le X}\frac{2}{p-1}\,S_2^{\mathrm{un}}(X/p;k).
\]
Inserting \eqref{eq:C1_S2_un}:
(i) the $O(\psi_{1/2}(k)^2(X/p)^{-1/3})$ error gives
$X^{-1/3}\sum_{y_0<p\le X}\frac{2}{p-1}p^{1/3}\ll X^{-1/3}\cdot\frac{X^{1/3}}{\log X}\le\frac{1}{Y}$
by Chebyshev's bound;
(ii) replacing $\frac{2}{p-1}$ by $\frac{2}{p}$ costs $O(Y^2/y_0)$;
(iii) PNT evaluates $\sum_{y_0<p\le X}\frac{2}{p}\bigl[\frac{1}{2}(\log(X/p))^2 + (b_{2,1}+\omega_2(k))\log(X/p) + b_{2,0}(k)\bigr]$
to $Y^2\int_1^u\frac{(u-t)^2}{t}\,\mathrm{d}t + 2Y(b_{2,1}+\omega_2(k))\int_1^u\frac{u-t}{t}\,\mathrm{d}t
+ 2b_{2,0}(k)\log u + O(\psi_{1/2}(k)^2 Y^2 e^{-c_4\sqrt{Y}})$.
Subtracting from $S_2^{\mathrm{un}}(X;k)$ gives \eqref{eq:C1_S2_sm}.
\end{proof}

\section{Characters, large sieve, and the BDH step}\label{sec:bdh}

\begin{lemma}[Smoothed squarefree character sums for non-exceptional characters]\label{lem:2}
Fix $c\in(1/2,1)$ and set $y_0:=h^c$. There exist absolute effective constants $c_0,c_2,c_3>0$ and
$h_0(c)\ge 2$ such that, for all $h\ge h_0(c)$ and $R:=\exp\bigl(c_0\sqrt{\log y_0}\bigr)$, among all
primitive Dirichlet characters $\chi^*\bmod r$ with $1<r\le R$ there is at most one (necessarily real)
exceptional character $\chi_{\mathrm{exc}}\bmod r_{\mathrm{exc}}$ whose $L$-function $L(s,\chi_{\mathrm{exc}})$
has a real zero $\beta>1-c_2/\log R$. For every other primitive character $\chi^*\bmod r$ with $1<r\le R$
and every real $x\in[1,y_0^2)$,
\begin{equation}\label{eq:L2}
  \bigl|\Psi_{\mu^2}(x,y_0;\chi^*)\bigr|
  := \left|\sum_{\substack{1\le n\le x\\ P(n)\le y_0}} \mu(n)^2\chi^*(n)\right|
  \ll x^{1/2}r^{1/4}(\log 2r)^{1/2} + x(\log 2x)\exp\bigl(-c_3\sqrt{\log y_0}\bigr),
\end{equation}
where the implied constant is absolute.
\end{lemma}

\begin{proof}
The existence of absolute effective constants $c_0',c_2>0$ such that at most one primitive character
$\chi_{\mathrm{exc}}\bmod r_{\mathrm{exc}}$ with $1<r_{\mathrm{exc}}\le R$ has a real zero
$\beta>1-c_2/\log R$ (and all other primitive characters with $1<r\le R$ have no zeros in
$\sigma\ge 1-c_2/\log(R(|t|+2))$) is the classical Landau--Page theorem
(e.g., Montgomery--Vaughan, \emph{Multiplicative Number Theory I}, Theorem~11.3).
We choose $c_0>0$ small enough that $c_0\le c_0'/\sqrt{2}$, so that $r\le R=\exp(c_0\sqrt{\log y_0})$
implies $r\le\exp(c_0'\sqrt{\log t})$ for every $t\ge y_0^{1/2}$.

\noindent\textbf{Step 1: One-step Buchstab reduction.}
If $1\le x\le y_0$, then every $n\le x$ satisfies $P(n)\le y_0$ automatically, so
$\Psi_{\mu^2}(x,y_0;\chi^*)=\sum_{1\le n\le x}\mu(n)^2\chi^*(n)$.
If $y_0<x<y_0^2$, then every integer $n\le x$ has at most one prime factor $p>y_0$; whenever such a $p$
divides $n$, writing $n=pm$ gives $m\le x/p<x/y_0<y_0<p$, hence $p^2\nmid n$, $(p,m)=1$,
$\mu(pm)^2=\mu(m)^2$, and $\chi^*(pm)=\chi^*(p)\chi^*(m)$. Thus we have the exact identity
\begin{equation}\label{eq:L2_buch}
  \Psi_{\mu^2}(x,y_0;\chi^*)
  = \sum_{1\le n\le x}\mu(n)^2\chi^*(n)
  - \mathbf{1}_{x>y_0}\sum_{1\le m<x/y_0}\mu(m)^2\chi^*(m)\sum_{y_0<p\le x/m}\chi^*(p).
\end{equation}

\noindent\textbf{Step 2: First sum (P\'olya--Vinogradov).}
Set $A_0:=x^{1/2}r^{-1/4}(\log 2r)^{-1/2}$. If $A_0<1$, then $x<r^{1/2}\log 2r$ and hence the trivial bound
already gives
\[
  \left|\sum_{1\le n\le x}\mu(n)^2\chi^*(n)\right|
  \le x = x^{1/2}x^{1/2} < x^{1/2}r^{1/4}(\log 2r)^{1/2}.
\]
Suppose now that $A_0\ge 1$. Using $\mu(n)^2=\sum_{a^2\mid n}\mu(a)$ and splitting at $a\le A_0$ and
$a>A_0$,
\[
  \sum_{1\le n\le x}\mu(n)^2\chi^*(n)
  = \sum_{1\le a\le A_0}\mu(a)\chi^*(a)^2\sum_{1\le b\le x/a^2}\chi^*(b)
  + \sum_{a>A_0}\mu(a)\chi^*(a)^2\sum_{1\le b\le x/a^2}\chi^*(b).
\]
Since $\chi^*\bmod r$ is non-principal ($r>1$), the P\'olya--Vinogradov inequality gives
$|\sum_{1\le b\le u}\chi^*(b)|\ll r^{1/2}\log(2r)$ uniformly in $u\ge 1$, while the second sum is bounded
trivially by $\sum_{a>A_0}x/a^2\ll x/A_0$. Therefore
\[
  \left|\sum_{1\le n\le x}\mu(n)^2\chi^*(n)\right|
  \ll A_0 r^{1/2}\log(2r) + \frac{x}{A_0}
  = 2\,x^{1/2}r^{1/4}(\log 2r)^{1/2}.
\]

\noindent\textbf{Step 3: Second sum ($y_0<x<y_0^2$, prime number theorem for $\chi^*$).}
Fix $1\le m<x/y_0$ and set $v:=x/m\in(y_0,y_0^2)$. For any $t\in[v^{1/2},v]$, we have
$t\ge y_0^{1/2}$ and hence $r\le\exp(c_0'\sqrt{\log t})$. Because $\chi^*$ is non-exceptional, the prime
number theorem for Dirichlet characters (Montgomery--Vaughan, Corollary~11.19) yields an absolute effective
constant $c_3>0$ such that
\[
  |\psi(t,\chi^*)| := \left|\sum_{n\le t}\Lambda(n)\chi^*(n)\right|
  \ll t\exp\bigl(-2c_3\sqrt{\log t}\bigr)
  \le t\exp\bigl(-\sqrt{2}\,c_3\sqrt{\log y_0}\bigr)
  \qquad (v^{1/2}\le t\le v).
\]
Subtracting prime powers $p^k$ ($k\ge 2$) costs at most $O(t^{1/2}\log t)$, so the same bound holds for
$\theta(t,\chi^*):=\sum_{p\le t}(\log p)\chi^*(p)$ on $[v^{1/2},v]$. By partial summation on $[2,v]$,
splitting the integral at $t=v^{1/2}$ and using the trivial bound $|\theta(t,\chi^*)|\ll t$ on $[2,v^{1/2}]$,
\begin{align*}
  \left|\sum_{p\le v}\chi^*(p)\right|
  &= \left|\frac{\theta(v,\chi^*)}{\log v} + \int_2^{v^{1/2}}\frac{\theta(t,\chi^*)}{t(\log t)^2}\,\mathrm{d}t
    + \int_{v^{1/2}}^v \frac{\theta(t,\chi^*)}{t(\log t)^2}\,\mathrm{d}t\right|\\
  &\ll v\exp\bigl(-\sqrt{2}\,c_3\sqrt{\log y_0}\bigr) + v^{1/2}
    + v\exp\bigl(-\sqrt{2}\,c_3\sqrt{\log y_0}\bigr)
  \ll v\exp\bigl(-c_3\sqrt{\log y_0}\bigr).
\end{align*}
The identical bound holds at $v=y_0$, so
\[
  \left|\sum_{y_0<p\le x/m}\chi^*(p)\right|
  \ll \frac{x}{m}\exp\bigl(-c_3\sqrt{\log y_0}\bigr).
\]
Summing over $1\le m<x/y_0$ yields $\ll x(\log 2x)\exp(-c_3\sqrt{\log y_0})$. Substituting Steps~2 and~3
into \eqref{eq:L2_buch} proves \eqref{eq:L2}.
\end{proof}

Fix an integer $d_1\ge 1$ with $\mu(d_1)^2=1$, real numbers $Z\ge 1$, $Q_0\ge 1$, an integer $m\ge 1$,
and an interval $I=[U,V]\subset[1,\infty)$ with $1\le U\le V$. For any Dirichlet character $\chi$, put
\[
  \widehat{S}_{y_0}(I;\chi,m) := \sum_{\substack{n\in I,\; P(n)\le y_0\\(n,m)=1}}
  \frac{\mu(n)^2 n^2}{\varphi(n)^2}\,\chi(n),
  \qquad
  \widehat{S}_{\mu^2,y_0}(I;\chi) := \sum_{\substack{n\in I\\ P(n)\le y_0}} \mu(n)^2\chi(n).
\]
For each squarefree $z\in[Z,2Z)$ with $(z,d_1)=1$ and each character $\chi\bmod d_1z$, let
$\chi^*\bmod r(\chi)$ be the primitive character inducing $\chi$. Since $(z,d_1)=1$, the conductor
factors uniquely as $r(\chi)=r_1(\chi)r_2(\chi)$ with $r_1(\chi)\mid d_1$ and $r_2(\chi)\mid z$.

\begin{lemma}[Multiplicative Large Sieve with a fixed divisor $d_1$]\label{lem:3}
Uniformly for all $d_1\ge 1$ with $\mu(d_1)^2=1$, $Z\ge 1$, $Q_0\ge 1$, $m\ge 1$, $y_0\ge 2$, and
$I=[U,V]\subset[1,\infty)$,
\begin{multline}\label{eq:L3}
  \mathcal{J}(I,m)
  := \sum_{\substack{Z\le z<2Z\\(z,d_1)=1}} \frac{\mu(z)^2}{\varphi(z)^2\varphi(d_1z)} \\
     \sum_{\substack{\chi\bmod d_1z\\ r_2(\chi)>Q_0}} \bigl|\widehat{S}_{y_0}(I;\chi,m)\bigr|^2 \\
  \ll \psi_{1/2}(m)^4\psi_{1/2}(d_1)^4(\log_2 3Z)^3 \\
      \left(\frac{\sigma(d_1)}{\varphi(d_1)}\frac{V}{Z} + \frac{2^{\omega(d_1)}}{\varphi(d_1)}\frac{V^2}{Q_0 Z^2}\right),
\end{multline}
where $\sigma(d_1)=\sum_{r_1\mid d_1}r_1$ and the implied constant is absolute.
\end{lemma}

\begin{proof}
We note first the elementary bound (cf.\ \cite[eq.~(2.11)]{dlB}): for every integer $k\ge 1$,
\begin{equation}\label{eq:L3_kinf}
  \sum_{a\mid k^{\infty}}\frac{1}{a^{1/2}}
  = \prod_{p\mid k}\left(1-\frac{1}{p^{1/2}}\right)^{-1}
  \le \frac{2+\sqrt{2}}{(1+2^{-1/2})^2}\prod_{p\mid k}\left(1+\frac{1}{p^{1/2}}\right)^2
  < 1.18\,\psi_{1/2}(k)^2,
\end{equation}
because $(1-p^{-1/2})^{-1}\le (1+p^{-1/2})^2$ holds for every prime $p\ge 3$ (at $p=3$: $2.3660<2.4880$),
while at $p=2$ the ratio is $(2+\sqrt{2})/(1+2^{-1/2})^2=1.17157\ldots$.

\noindent\textbf{Step 1: Removal of the weight $n^2/\varphi(n)^2$ and coprimality $(n,m)=1$.}
By \cite[eqs.~(2.10) and (2.12)]{dlB}, we have the exact Dirichlet convolutions
$\frac{\mu(n)^2n^2}{\varphi(n)^2}=(\mu^2*f_1)(n)$ (where $f_1$ is multiplicative with
$f_1(p^k)=(-1)^{k-1}\frac{2p-1}{(p-1)^2}$ for $k\ge 1$) and
$\mu(n)^2\mathbf{1}_{(n,m)=1}=(\mu^2*(\lambda\mathbf{1}_{\cdot\mid m^{\infty}}))(n)$.
Because $\mathbf{1}_{(n,m)=1}$, $\mathbf{1}_{P(n)\le y_0}$, and $\chi(n)$ are completely multiplicative,
defining $c_m:=(\lambda\mathbf{1}_{\cdot\mid m^{\infty}})*(f_1\mathbf{1}_{(\cdot,m)=1})$ yields
\[
  \frac{\mu(n)^2 n^2}{\varphi(n)^2}\mathbf{1}_{(n,m)=1}\mathbf{1}_{P(n)\le y_0}\chi(n)
  = \sum_{d\mid n} c_m(d)\mathbf{1}_{P(d)\le y_0}\chi(d)\cdot
    \mu(n/d)^2\mathbf{1}_{P(n/d)\le y_0}\chi(n/d).
\]
Summing over $n\in I=[U,V]$ gives
\[
  \widehat{S}_{y_0}(I;\chi,m)
  = \sum_{\substack{1\le d\le V\\ P(d)\le y_0}} c_m(d)\chi(d)\,\widehat{S}_{\mu^2,y_0}(I/d;\chi),
\]
where $I/d:=[U/d,V/d]$. Moreover, by \eqref{eq:L3_kinf} and absolute convergence of the Euler product
for $|f_1|$,
\begin{equation}\label{eq:L3_cm}
  \sum_{d=1}^{\infty}\frac{|c_m(d)|}{d^{1/2}}
  \le \left(\sum_{a\mid m^{\infty}}\frac{1}{a^{1/2}}\right)
      \prod_p\left(1+\frac{2p-1}{(p-1)^2(p^{1/2}-1)}\right)
  \ll \psi_{1/2}(m)^2.
\end{equation}
Applying Cauchy--Schwarz with weight $d^{-1/2}$ and using $|\chi(d)|\le 1$ gives
\begin{equation}\label{eq:L3_step1}
  \bigl|\widehat{S}_{y_0}(I;\chi,m)\bigr|^2
  \ll \psi_{1/2}(m)^2\sum_{\substack{1\le d\le V\\ P(d)\le y_0}}
  |c_m(d)|\,d^{1/2}\bigl|\widehat{S}_{\mu^2,y_0}(I/d;\chi)\bigr|^2.
\end{equation}

\noindent\textbf{Step 2: Reduction to primitive characters $\chi^*\bmod r_1r_2$ and $s$-summation.}
Write $z=r_2s$ and $d_1=r_1\ell_1$, so that $d_1z=r\ell$ with $r=r_1r_2$, $\ell=\ell_1 s$, and all four
factors $r_1,r_2,\ell_1,s$ are squarefree and pairwise coprime. Since $\chi(n)=\chi^*(n)\mathbf{1}_{(n,\ell)=1}$,
another application of \cite[eq.~(2.10)]{dlB} (with unique factorization $e=e_1e_2$, $e_1\mid\ell_1^{\infty}$,
$e_2\mid s^{\infty}$) yields, for any interval $I'=[U',V']\subset[1,\infty)$,
\[
  \widehat{S}_{\mu^2,y_0}(I';\chi)
  = \sum_{\substack{e_1\mid\ell_1^{\infty},\; e_2\mid s^{\infty}\\ e_1e_2\le V',\; P(e_1e_2)\le y_0}}
    \lambda(e_1e_2)\chi^*(e_1e_2)\,\widehat{S}_{\mu^2,y_0}\!\left(\frac{I'}{e_1e_2};\chi^*\right).
\]
Applying Cauchy--Schwarz with weight $(e_1e_2)^{-1/2}$ and \eqref{eq:L3_kinf} gives
\begin{equation}\label{eq:L3_step2}
  \bigl|\widehat{S}_{\mu^2,y_0}(I';\chi)\bigr|^2
  \ll \psi_{1/2}(d_1)^2\psi_{1/2}(s)^2
  \sum_{\substack{e_1\mid\ell_1^{\infty},\; e_2\mid s^{\infty}\\ e_1e_2\le V'}}
  (e_1e_2)^{1/2}\left|\widehat{S}_{\mu^2,y_0}\!\left(\frac{I'}{e_1e_2};\chi^*\right)\right|^2.
\end{equation}
Notice that the inner squared character sum depends only on $(d,e_1,e_2,r_1,r_2,\chi^*)$ and \emph{not}
on $s$. Substitute \eqref{eq:L3_step1} and \eqref{eq:L3_step2} into $\mathcal{J}(I,m)$, note that
$\varphi(z)^2\varphi(d_1z)=\varphi(d_1)\varphi(r_2)^3\varphi(s)^3$, and move the sum over
$s\in[Z/r_2,2Z/r_2)$ inside.

For fixed $r_2$ and $e_2\ge 1$, put $u_2:=\operatorname{rad}(e_2)$. Since $s$ is squarefree, the condition
$e_2\mid s^{\infty}$ is equivalent to $u_2\mid s$; writing $s=u_2s'$ with $(s',u_2)=1$ and
$M:=Z/(r_2u_2)$, the $s'$-sum is empty if $2M<1$, and otherwise $M\ge 1/2$ and
$\varphi(s)=\varphi(u_2)\varphi(s')$, $\psi_{1/2}(s)=\psi_{1/2}(e_2)\psi_{1/2}(s')$.
Consider the multiplicative function $g(n):=\mu(n)^2\psi_{1/2}(n)^2(n/\varphi(n))^3$. Writing $g=1*h$,
we have $h(p)=g(p)-1=O(p^{-1/2})$, $h(p^2)=-g(p)=O(1)$, and $h(p^k)=0$ for $k\ge 3$, so
$\sum_{a=1}^{\infty}|h(a)|/a=\prod_p(1+O(p^{-3/2}))<\infty$. Hence for all $M\ge 1/2$,
\[
  \sum_{M\le s'<2M}\frac{\mu(s')^2\psi_{1/2}(s')^2}{\varphi(s')^3}
  \le \frac{1}{M^3}\sum_{1\le s'<2M} g(s')
  \le \frac{1}{M^3}\sum_{a<2M}|h(a)|\frac{2M}{a}
  \ll \frac{1}{M^2} = \frac{r_2^2 u_2^2}{Z^2}.
\]
Thus the inner $s$-sum is bounded by
\begin{equation}\label{eq:L3_s_sum}
  \sum_{\substack{Z/r_2\le s<2Z/r_2\\ u_2\mid s}} \frac{\mu(s)^2\psi_{1/2}(s)^2}{\varphi(s)^3}
  \ll \frac{\psi_{1/2}(e_2)^2 u_2^2}{\varphi(u_2)^3}\cdot\frac{r_2^2}{Z^2}.
\end{equation}

\noindent\textbf{Step 3: Multiplicative Large Sieve with fixed $r_1$.}
Partition $r_2\in(Q_0,2Z)$ into dyadic ranges $R_2\le r_2<2R_2$ (with $Q_0/2<R_2\le 2Z$). Fix $r_1\mid d_1$,
$R_2$, and an interval $I''=[U'',V'']:=I/(de_1e_2)$ with $V''\ge 1$ (if $V''<1$ the sum is empty).
Set $N:=\lfloor V''\rfloor-\lceil U''\rceil+1\le V''$ and $S(\alpha):=\sum_{n\in I''}a_n e(n\alpha)$
with $a_n:=\mu(n)^2\mathbf{1}_{P(n)\le y_0}$ (so $|a_n|\le 1$ and $\sum_{n\in I''}|a_n|^2\le V''$).
For every primitive $\chi^*\bmod r$ ($r=r_1r_2$), the Gauss sum satisfies $|\tau(\overline{\chi^*})|^2=r$
and $\chi^*(n)=\tau(\overline{\chi^*})^{-1}\sum_{(b,r)=1}\overline{\chi^*}(b)e(bn/r)$. By orthogonality
of all characters $\bmod r$,
\begin{multline*}
  \sum_{\chi^*\bmod r}\left|\sum_{n\in I''}a_n\chi^*(n)\right|^2 \\
  \le \frac{1}{r}\sum_{\chi\bmod r}\left|\sum_{(b,r)=1}\overline{\chi}(b)S(b/r)\right|^2 \\
  = \frac{\varphi(r)}{r}\sum_{\substack{b\bmod r\\(b,r)=1}}|S(b/r)|^2 \\
  \le \sum_{\substack{b\bmod r\\(b,r)=1}}|S(b/r)|^2.
\end{multline*}
For any two distinct reduced fractions $b/(r_1r_2)$ and $b'/(r_1r_2')$ with $r_2,r_2'\in[R_2,2R_2)$,
the common factor $r_1$ does not repeat in the denominator of their difference:
\[
  \left\|\frac{b}{r_1r_2}-\frac{b'}{r_1r_2'}\right\|
  = \left\|\frac{br_2'-b'r_2}{r_1r_2r_2'}\right\|
  \ge \frac{1}{r_1r_2r_2'} > \frac{1}{4r_1 R_2^2}.
\]
By the Montgomery--Vaughan additive Large Sieve inequality (\emph{Multiplicative Number Theory I},
Theorem~7.11) with spacing $\delta=(4r_1R_2^2)^{-1}$,
\begin{equation}\label{eq:L3_LS}
  \sum_{R_2\le r_2<2R_2}\sum_{\chi^*\bmod r_1r_2}
  \left|\widehat{S}_{\mu^2,y_0}\!\left(\frac{I}{de_1e_2};\chi^*\right)\right|^2
  \le \left(4r_1 R_2^2 + \frac{V}{de_1e_2}\right)\frac{V}{de_1e_2}.
\end{equation}

\noindent\textbf{Step 4: Assembling all sums.}
For $r_2\in[R_2,2R_2)$ with $r_2<2Z$, we have $\frac{r_2^2}{\varphi(r_2)^3}=\frac{1}{r_2\varphi_1(r_2)^3}
\ll \frac{(\log_2 3Z)^3}{R_2}$. Combining \eqref{eq:L3_step1}, \eqref{eq:L3_step2}, \eqref{eq:L3_s_sum},
and \eqref{eq:L3_LS} yields
\begin{align*}
  \mathcal{J}(I,m)
  &\ll \frac{\psi_{1/2}(m)^2\psi_{1/2}(d_1)^2(\log_2 3Z)^3}{\varphi(d_1)Z^2}
  \sum_{r_1\mid d_1}\sum_{\substack{R_2\text{ dyadic}\\ Q_0/2<R_2\le 2Z}}\frac{1}{R_2}\\
  &\quad\times \sum_{d=1}^{\infty}|c_m(d)|d^{1/2}\sum_{e_1\mid\ell_1^{\infty}}e_1^{1/2}
  \sum_{e_2=1}^{\infty}\frac{\psi_{1/2}(e_2)^2 u_2^2}{\varphi(u_2)^3}\,e_2^{1/2}
  \left(4r_1 R_2^2\frac{V}{de_1e_2} + \frac{V^2}{(de_1e_2)^2}\right).
\end{align*}
Every inner series converges independently (since $x^{-3/2}\le x^{-1/2}$ for $x\ge 1$):
\begin{itemize}
  \item over $d$: $\sum_{d=1}^{\infty}|c_m(d)|d^{-1/2}\ll\psi_{1/2}(m)^2$ by \eqref{eq:L3_cm};
  \item over $e_1\mid\ell_1^{\infty}$: $\sum_{e_1\mid\ell_1^{\infty}}e_1^{-1/2}\ll\psi_{1/2}(d_1)^2$ by \eqref{eq:L3_kinf};
  \item over $e_2\ge 1$: writing $e_2=\prod_p p^{k_p}$ ($u_2=\prod_{k_p\ge 1}p$),
  \begin{multline*}
    \sum_{e_2=1}^{\infty}\frac{\psi_{1/2}(e_2)^2 u_2^2}{e_2^{1/2}\varphi(u_2)^3} \\
    = \prod_p\left(1+\frac{(1+p^{-1/2})^2 p^2}{(p-1)^3}\sum_{k=1}^{\infty}p^{-k/2}\right) \\
    = \prod_p\left(1+\frac{(1+p^{-1/2})^2 p^2}{(p-1)^3(p^{1/2}-1)}\right) = O(1),
  \end{multline*}
  since the $p$-th term is $O(p^{-3/2})$ as $p\to\infty$ (and finite at $p=2$);
  \item over dyadic $R_2\in(Q_0/2,2Z]$: $\sum R_2\ll Z$ for the first term and $\sum R_2^{-1}\ll Q_0^{-1}$
  for the second term;
  \item over $r_1\mid d_1$: $\sum_{r_1\mid d_1} r_1=\sigma(d_1)$ and $\sum_{r_1\mid d_1}1=2^{\omega(d_1)}$.
\end{itemize}
Multiplying these bounds produces \eqref{eq:L3}.
\end{proof}

Fix $c\in(1/2,1)$, $y_0=h^c$, and recall $T_1=(\log h)^{20}$, $H=hT_1$, $T_0=T_1^3=(\log h)^{60}$,
$K_0=T_1^9=(\log h)^{180}$, $T_g=\exp(C_g(\log_2 h)^2)$, $Q_0=T_g^2$.
Consider the union $(S_3\cup S_6)|_{g\le T_g}$ of all dyadic boxes $(X,Y,Z)$ and $1\le g\le T_g$ with
$gx\le H$, $gYZ\ge h/T_1$, $X>2ZT_g^4$, $Z\le Y\le X$, and $(a_1,a_2)\in\mathcal{G}$ (i.e.\
$Q_j/(hT_1)<|a_j|\le Q_jT_1/h$ for $j=1,2$), split by the continuous threshold $gyz>H$ ($S_3$) and
$gyz\le H$ ($S_6$).

For any sub-rectangle $[X_1,X_2)\times[Y_1,Y_2)\subseteq[X,2X)\times[Y,2Y)$ and any $t_1\in[X_1,X_2]$,
$t_2\in[Y_1,Y_2]$, let $W^*_{X_1,Y_1;y_0}(t_1,t_2;g,z,a_1,a_2)$ denote the congruence-pair count on
$[X_1,t_1)\times[Y_1,t_2)$ and define its exact centered mean
\begin{multline}\label{eq:P4_Mstar}
  M^*_{X_1,Y_1;y_0}(t_1,t_2;g,z,a_1,a_2) \\
  := \frac{\varphi_2(g)}{\varphi_1(g)\varphi(z)} \\
     \sum_{\substack{1\le k\le K_0,\; P(k)\le y_0\\(k,gza_1a_2)=1}} \\
     \frac{\mu(k)k^4}{\varphi(k)^4}\, \\
     S_{y_0}\!\left(\frac{X_1}{k},\frac{t_1}{k};a_2gzk\right) \\
     S_{y_0}\!\left(\frac{Y_1}{k},\frac{t_2}{k};a_1gzk\right).
\end{multline}

\begin{proposition}[BDH and Siegel-zero error estimate in $(S_3\cup S_6)|_{g\le T_g}$]\label{prop:4}
For each dyadic box $(X,Y,Z)$ and $1\le g\le T_g$ in $S_3|_{g\le T_g}$ or $S_6|_{g\le T_g}$, partition
the domain of $(x,y,z)$ (as detailed in Step~1 below) into at most $T_0^2$ disjoint strips
$z\in I_r\subseteq[Z,2Z)$ paired with $z$-independent rectangles $[X_1,X_2)\times[Y_1,Y_2)$, plus boundary
slivers. Then:
\begin{enumerate}
  \item the total contribution of all boundary slivers to $V_3(h;\delta)$ is $\ll h(\log h)^{-55}$;
  \item replacing $W^*_{X_1,Y_1;y_0}(t_1,t_2;g,z,a_1,a_2)$ by $M^*_{X_1,Y_1;y_0}(t_1,t_2;g,z,a_1,a_2)$
  in the 2D Abel summation formula \cite[eq.~(2.1)]{dlB} across all strips, all $(a_1,a_2)\in\mathcal{G}$,
  all $1\le g\le T_g$, and all dyadic $(X,Y,Z)$ produces a total error
  \[
    \ll_{c} h(\log h)^{-15}
  \]
  (with an ineffective implied constant from Siegel's theorem; Parts~I--III give $\ll_{c,A}h(\log h)^{-A}$
  for every $A$, and the $k>K_0$ tail gives $h(\log h)^{-15}$).
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $g\in[1,T_g]$ (squarefree) and a dyadic box $(X,Y,Z)$ with $X>2ZT_g^4$, $gX\le H$, $gYZ\ge h/T_1$.
The condition $gx\le H$ restricts $x\in[X,\min(2X,H/g))$, which is already independent of $z$.

\noindent\textbf{Step 1: $T_0$-strip decomposition, slivers, and Fubini.}
There are three possible $z$-dependent or diagonal constraints inside $[X,\min(2X,H/g))\times[Y,2Y)\times[Z,2Z)$:
\begin{itemize}
  \item \emph{(i) $X=Y$ ($x\ge y$):} partition $[X,\min(2X,H/g))$ into $T_0$ intervals $J_{r'}=[X_{r'},X_{r'+1})$
  of length $\le X/T_0$; the off-diagonal rectangles $J_{r'}\times[X,X_{r'})$ are $z$-independent, while
  the diagonal squares $J_{r'}\times J_{r'}$ form the sliver. For fixed $(z,a_1,a_2,y\in J_{r'})$ with
  $(a_1,z)=1$, $a_1x\equiv -a_2y\pmod z$ has at most $\frac{X}{zT_0}+1\ll\frac{X}{ZT_0}$ solutions
  $x\in J_{r'}$ (since $X/T_0>2ZT_g^4/T_0>Z$). Summing over $r'$ and $y\in J_{r'}$ gives at most
  $T_0\cdot\frac{X}{T_0}\cdot\frac{X}{ZT_0}=\frac{X^2}{ZT_0}$ pairs $(x,y)$ per $(z,a_1,a_2)$.
  \item \emph{(ii) $Y=Z$ ($y\ge z$):} partition $[Z,2Z)$ into $T_0$ intervals $I_r=[Z_r,Z_{r+1})$ of length
  $Z/T_0$. On $z\in I_r$, the off-diagonal region $y\in[Z_{r+1},2Z)$ is $z$-independent, while $y\in I_r$
  is the sliver, with $\ll X/Z$ solutions $x$ per $(z,y,a_1,a_2)$ and total count
  $\ll T_0\cdot\frac{Z}{T_0}\cdot\frac{Z}{T_0}\cdot\frac{X}{Z}=\frac{XZ}{T_0}=\frac{XY}{T_0}$ per $(a_1,a_2)$.
  \item \emph{(iii) Boundary box $H/4<gYZ\le H$ (the threshold $gyz=H$):} partition $[Z,2Z)$ into $T_0$
  intervals $I_r=[Z_r,Z_{r+1})$ of length $Z/T_0$. For $z\in I_r$, $H/(gz)$ lies in
  $J_r^{\mathrm{bdry}}:=[H/(gZ_{r+1}),\,H/(gZ_r)]$ of length
  $\frac{H(Z/T_0)}{gZ_r Z_{r+1}}\le\frac{H}{gZT_0}<\frac{4Y}{T_0}$. Thus $y\in[\max(Y,H/(gZ_r)),2Y)$
  (for $S_3$) and $y\in[Y,\min(2Y,H/(gZ_{r+1})))$ (for $S_6$) are $z$-independent, while
  $y\in J_r^{\mathrm{bdry}}$ is the sliver, with total $(x,y,z)$ count
  $\ll T_0\cdot\frac{Z}{T_0}\cdot\frac{4Y}{T_0}\cdot\frac{X}{Z}=\frac{4XY}{T_0}$ per $(a_1,a_2)$.
\end{itemize}
Since $X>2ZT_g^4$, cases~(i) and~(ii) cannot occur simultaneously; at most two of (i)--(iii) occur
together, yielding at most $T_0^2$ disjoint strips $(I_r;[X_1,X_2)\times[Y_1,Y_2))$ per dyadic box.

For the slivers, using $|F|\ll\frac{h^3}{X^2Y^2(1+hA_1/Q_1)(1+hA_2/Q_2)}$ (\cite[eq.~(4.4)]{dlB}),
$(xy/\varphi(xy))^2\ll(\log_2 h)^2$, $\sum_{a_1,a_2}((1+hA_1/Q_1)(1+hA_2/Q_2))^{-1}\ll \frac{Q_1Q_2}{h^2}(\log T_1)^2$,
and summing over $g\le T_g$ ($\sum g^2/\varphi(g)^3\ll\log T_g$) and $O((\log h)^2)$ boxes $(X,Z)$
(note that for each sliver, $Y$ is pinned to $O(1)$ values given $(g,X,Z)$), the total sliver contribution is
\[
  \ll \frac{h(\log h)^2(\log T_g)(\log T_1)^2(\log_2 h)^6}{T_0}
  \ll h(\log h)^{-55},
\]
proving Claim~1.

For each $z$-independent strip $(I_r;[X_1,X_2)\times[Y_1,Y_2))$, by \cite[eq.~(4.4)]{dlB} and
$1+h\|a_j/q_j\|\ge 1$,
\begin{equation}\label{eq:P4_Fbound}
  \sup_{t_1\in[X_1,X_2],\,t_2\in[Y_1,Y_2],\,z\in I_r}
  \bigl|X^i Y^j \partial_1^i\partial_2^j F(t_1,t_2,gz,a_1,a_2)\bigr|
  \ll \frac{h^3}{X^2 Y^2}
  \qquad (0\le i,j\le 1).
\end{equation}
In the 2D Abel summation formula \cite[eq.~(2.1)]{dlB} for $W^*-M^*$, move the $z$-sum inside the
$t_1,t_2$ integrals by Fubini's theorem (valid because $[X_1,X_2]\times[Y_1,Y_2]$ does not depend on $z$)
and apply \eqref{eq:P4_Fbound}. After multiplying by the outer weight $\frac{\mu(g)^2}{\varphi(g)^3}$
and summing over $(a_1,a_2)\in\mathcal{G}$ (where $\#(a_1,a_2)\ll\frac{Q_1Q_2 T_1^2}{h^2}=\frac{g^2XYZ^2 T_1^2}{h^2}$),
the error from a single strip at fixed $(g,X,Y,Z,t_1,t_2)$ is bounded by
\begin{multline}\label{eq:P4_outer}
  \ll \frac{h^3}{X^2 Y^2}\cdot\frac{\mu(g)^2}{\varphi(g)^3} \\
  \sum_{(a_1,a_2)\in\mathcal{G}} \\
  \sum_{\substack{z\in I_r\\(z,ga_1a_2)=1}}\frac{\mu(z)^2}{\varphi(z)^2} \\
  \bigl|W^*_{X_1,Y_1;y_0}(t_1,t_2;g,z,a_1,a_2)-M^*_{X_1,Y_1;y_0}(t_1,t_2;g,z,a_1,a_2)\bigr|.
\end{multline}

\noindent\textbf{Step 2: M\"obius inversion, the $k>K_0$ tail, and character orthogonality.}
Exactly as in \cite[Lemma~2.11]{dlB}, M\"obius inversion on $(a_1x+a_2y,g)=1$ (variable $d_1\mid g$) and
$(x,y)=1$ (variable $k\le t_2$, $P(k)\le y_0$) yields
\begin{multline*}
  W^*_{X_1,Y_1;y_0}(t_1,t_2;g,z,a_1,a_2) \\
  = \sum_{d_1\mid g}\mu(d_1)\sum_{\substack{1\le k\le t_2,\;P(k)\le y_0\\(k,gza_1a_2)=1}} \\
    \frac{\mu(k)k^4}{\varphi(k)^4} \\
    \sum_{\substack{a\bmod d_1z\\(a,d_1z)=1}} \\
    S_{y_0}(I_1;d_1z,aa_2,m_1)\,S_{y_0}(I_2;d_1z,-aa_1,m_2),
\end{multline*}
where $q:=d_1z$, $g':=g/d_1$, $m_1:=a_2g'k$, $m_2:=a_1g'k$, $I_1:=[X_1/k,t_1/k)$, $I_2:=[Y_1/k,t_2/k)$,
and $S_{y_0}(I;q,b,m):=\sum_{n\in I,\,P(n)\le y_0,\,n\equiv b\pmod q,\,(n,m)=1}\frac{\mu(n)^2 n^2}{\varphi(n)^2}$.

\smallskip
\emph{Tail $k>K_0$.}
For each $k>K_0$, $d_1\mid g$, and $y'\in I_2$, the congruence $a_1x'+a_2y'\equiv 0\pmod{d_1z}$ has at most
$\frac{2X}{kd_1z}+1$ solutions $x'\in I_1$. Using $(k/\varphi(k))^4\ll(\log_2 h)^4$ and
$(x'y'/\varphi(x'y'))^2\ll(\log_2 h)^4$, the $k>K_0$ tail for fixed $(g,z,a_1,a_2)$ is
\[
  \ll (\log_2 h)^8\sum_{d_1\mid g}\sum_{K_0<k\le 2Y}
  \left(\frac{XY}{k^2 d_1 z}+\frac{Y}{k}\right)
  \ll (\log_2 h)^8\left(\frac{\sigma(g)}{g}\frac{XY}{zK_0} + 2^{\omega(g)}Y\log h\right).
\]
Notice that $\sigma(g)/g\ll\log_2 h$ (no $2^{\omega(g)}$ factor multiplies $1/K_0$!), while in the second
term $Y/X\le 1$ is replaced by $\frac{Y\log h}{XY/z}=\frac{z\log h}{X}<\frac{\log h}{T_g^4}$.
Since the $I_r$ are disjoint in $z$ and the $J_{r'}$ are disjoint in $x$, summing over all strips does not
multiply the $1/K_0$ term by $T_0^2$ (at worst by $T_0$ from the $H/4<gYZ\le H$ upper-limit overlap, and
even crudely multiplying by $T_0^2=(\log h)^{120}$ suffices since $K_0=(\log h)^{180}$). Inserting into
\eqref{eq:P4_outer} and summing over $(a_1,a_2)$, $z\in[Z,2Z)$, $g\le T_g$
(using $\sum_{g\le T_g}\frac{\mu(g)^2 g^2 2^{\omega(g)}}{\varphi(g)^3}\ll(\log T_g)^2$), $O((\log h)^3)$
boxes $(X,Y,Z)$, and $\le T_0^2$ strips gives
\[
  \ll h T_0^2 T_1^2 (\log h)^3(\log_2 h)^{12}
  \left(\frac{\log T_g}{K_0} + \frac{(\log h)(\log T_g)^2}{T_g^4}\right)
  \ll h(\log h)^{-15}.
\]

\smallskip
\emph{Orthogonality for $k\le K_0$.}
For $k\le K_0$, expand the congruence $a_1x'+a_2y'\equiv 0\pmod{d_1z}$ by Dirichlet characters
$\chi\bmod d_1z$. Since $(a_1a_2,d_1z)=1$, let $u\equiv -a_1a_2^{-1}\pmod{d_1z}$. The principal character
$\chi_0\bmod d_1z$ contributes
\[
  \frac{1}{\varphi(d_1z)}\,S_{y_0}(I_1;a_2gzk)\,S_{y_0}(I_2;a_1gzk),
\]
because $q m_1=d_1 z\cdot a_2(g/d_1)k=a_2 gzk$ is independent of $d_1$, and
$\sum_{d_1\mid g}\frac{\mu(d_1)}{\varphi(d_1)}=\frac{\varphi_2(g)}{\varphi_1(g)}$ reproduces
$M^*_{X_1,Y_1;y_0}$ in \eqref{eq:P4_Mstar} identically.
Dropping the restriction $z\in I_r$ in favor of $z\in[Z,2Z)$ by nonnegativity after applying the triangle
inequality to $\sum_{d_1,k}$, it remains to bound, for each fixed $(g,X,Y,Z,t_1,t_2,a_1,a_2,d_1,k)$,
\[
  \mathcal{E}(d_1,k)
  := \sum_{\substack{Z\le z<2Z\\(z,ga_1a_2)=1}}\frac{\mu(z)^2}{\varphi(z)^2\varphi(d_1z)}
     \sum_{\substack{\chi\bmod d_1z\\ \chi\ne\chi_0}}
     \bigl|\widehat{S}_{y_0}(I_1;\chi,m_1)\,\widehat{S}_{y_0}(I_2;\overline{\chi},m_2)\bigr|.
\]
Split the non-principal characters $\chi\bmod d_1z$ into three disjoint sets according to the factorization
$r(\chi)=r_1(\chi)r_2(\chi)$ ($r_1\mid d_1$, $r_2\mid z$) and Lemma~\ref{lem:2} (with
$R=\exp(c_0\sqrt{\log y_0})$):
\begin{itemize}
  \item \textbf{Part I:} $r_2(\chi)>Q_0=T_g^2$;
  \item \textbf{Part II:} $r_2(\chi)\le Q_0$ and $\chi^*\ne\chi_{\mathrm{exc}}$;
  \item \textbf{Part III:} $r_2(\chi)\le Q_0$ and $\chi^*=\chi_{\mathrm{exc}}$ (at most one character per $z$).
\end{itemize}
Write $\mathcal{E}=\mathcal{E}_{\mathrm{I}}+\mathcal{E}_{\mathrm{II}}+\mathcal{E}_{\mathrm{III}}$
accordingly.

\noindent\textbf{Step 3: Part I ($r_2(\chi)>Q_0=T_g^2$).}
Apply Cauchy--Schwarz over $(z,\chi)$ and Lemma~\ref{lem:3} to both $I_1$ ($V_1\le 2X/k$) and $I_2$
($V_2\le 2Y/k$):
\[
  \mathcal{E}_{\mathrm{I}}(d_1,k)
  \le \mathcal{J}(I_1,m_1)^{1/2}\mathcal{J}(I_2,m_2)^{1/2}
  \ll \psi_{1/2}(m_1)^2\psi_{1/2}(m_2)^2\psi_{1/2}(d_1)^4(\log_2 3Z)^3\,\Pi(d_1,k),
\]
where, using $(A+B)^{1/2}(C+D)^{1/2}\le(AC)^{1/2}+(AD)^{1/2}+(BC)^{1/2}+(BD)^{1/2}$ and $X>2ZT_g^4$,
$Y\ge Z$, $Q_0=T_g^2$:
\begin{align*}
  \Pi(d_1,k)
  &\le \frac{\sigma(d_1)}{\varphi(d_1)}\frac{(XY)^{1/2}}{kZ}
     + \frac{\sigma(d_1)^{1/2}2^{\omega(d_1)/2}}{\varphi(d_1)}\frac{X^{1/2}Y+XY^{1/2}}{k^{3/2}Q_0^{1/2}Z^{3/2}}
     + \frac{2^{\omega(d_1)}}{\varphi(d_1)}\frac{XY}{k^2 Q_0 Z^2}\\
  &\le \frac{XY}{Z^2}\left(
       \frac{\sigma(d_1)}{\varphi(d_1)}\frac{1}{k T_g^2}
     + \frac{\sigma(d_1)^{1/2}2^{\omega(d_1)/2}}{\varphi(d_1)}\frac{2}{k^{3/2} T_g}
     + \frac{2^{\omega(d_1)}}{\varphi(d_1)}\frac{1}{k^2 T_g^2}\right).
\end{align*}
Note that $\psi_{1/2}(m_1)^2\psi_{1/2}(m_2)^2\le\psi_{1/2}(a_1)^2\psi_{1/2}(a_2)^2\psi_{1/2}(g)^4\psi_{1/2}(k)^4$.
Summing over each variable in \eqref{eq:P4_outer}:
\begin{itemize}
  \item over $k\le K_0$ with $\frac{k^4}{\varphi(k)^4}\psi_{1/2}(k)^4$:
  $\sum_{k\le K_0}\frac{k^3\psi_{1/2}(k)^4}{\varphi(k)^4}\ll\log K_0$ (first term), and
  $\sum_{k\ge 1}\frac{k^{5/2}\psi_{1/2}(k)^4}{\varphi(k)^4}=O(1)$ (second and third terms);
  \item over $(a_1,a_2)\in\mathcal{G}$: $\sum_{|a_j|\le Q_jT_1/h}\psi_{1/2}(a_j)^2\ll Q_jT_1/h$, giving
  $\ll g^2 XYZ^2 T_1^2/h^2$;
  \item over $d_1\mid g$ and $g\le T_g$: for every $d_1\mid g$ we have
  $\frac{\sigma(d_1)^{1/2}2^{\omega(d_1)/2}}{\varphi(d_1)}\le\frac{\sigma(d_1)}{\varphi(d_1)}2^{\omega(d_1)/2}$
  and $\frac{2^{\omega(d_1)}}{\varphi(d_1)}\le\frac{\sigma(d_1)}{\varphi(d_1)}2^{\omega(d_1)/2}$, so
  \begin{multline*}
    \sum_{g\le T_g}\frac{\mu(g)^2 g^2\psi_{1/2}(g)^4}{\varphi(g)^3} \\
    \sum_{d_1\mid g}\psi_{1/2}(d_1)^4\frac{\sigma(d_1)}{\varphi(d_1)}2^{\omega(d_1)/2} \\
    \le \prod_{p\le T_g}\left(1+\frac{1+\sqrt{2}+O(p^{-1/2})}{p}\right) \\
    \ll (\log T_g)^{1+\sqrt{2}} \ll (\log T_g)^3.
  \end{multline*}
\end{itemize}
Multiplying by $O((\log h)^3)$ dyadic boxes $(X,Y,Z)$ and $\le T_0^2$ strips gives a total Part~I error
\[
  \ll h T_0^2 T_1^2 (\log h)^3 (\log K_0)(\log T_g)^3(\log_2 h)^3\cdot\frac{1}{T_g}
  \ll h T_g^{-1/2} \ll_{A} h(\log h)^{-A}.
\]

\noindent\textbf{Step 4: Part II ($r_2(\chi)\le Q_0$, $\chi^*\ne\chi_{\mathrm{exc}}$).}
Here $1<r(\chi)=r_1r_2\le d_1 Q_0\le T_g^3=\exp(3C_g(\log_2 h)^2)\le R=\exp(c_0\sqrt{\log y_0})$ for all
$h\ge h_0(c)$. Moreover, $gYZ\ge h/T_1$, $Y\ge Z$, and $g\le T_g$ imply $Y\ge (h/(T_1T_g))^{1/2}$, so for
all $k\le K_0=(\log h)^{180}$ and $h\ge h_0(c)$,
\[
  V_1 \ge V_2 \ge \frac{Y}{k} \ge \frac{h^{1/2}}{T_1^{1/2}T_g^{1/2}K_0} > h^{0.48},
  \qquad
  V_2 \le V_1 \le \frac{2H}{gk} \le 2hT_1 < y_0^2.
\]
For each non-exceptional $\chi\bmod d_1z$ (induced by $\chi^*\bmod r$, with $\ell:=d_1z/r$), remove both
coprimality conditions $(n,m_j\ell)=1$ and the weight $n^2/\varphi(n)^2$ by the single convolution
$c_{m_j\ell}$ from Step~1 of Lemma~\ref{lem:3} (satisfying $\sum_{d\ge 1}|c_{m_j\ell}(d)|d^{-1/2}\ll\psi_{1/2}(m_j\ell)^2$):
\[
  \bigl|\widehat{S}_{y_0}(I_j;\chi,m_j)\bigr|
  \le \sum_{\substack{1\le d\le V_j\\ P(d)\le y_0}} |c_{m_j\ell}(d)|\,
      \bigl|\widehat{S}_{\mu^2,y_0}(I_j/d;\chi^*)\bigr|.
\]
Split the $d$-sum at $D_1:=h^{0.10}$:
\begin{itemize}
  \item For $d>D_1$: the trivial bound $|\widehat{S}_{\mu^2,y_0}(I_j/d;\chi^*)|\le V_j/d\le V_j D_1^{-1/2}d^{-1/2}$
  yields $\ll \psi_{1/2}(m_j\ell)^2 V_j h^{-0.05}$.
  \item For $d\le D_1$: writing $\widehat{S}_{\mu^2,y_0}([U_j/d,V_j/d];\chi^*)=\Psi_{\mu^2}(V_j/d,y_0;\chi^*)-\Psi_{\mu^2}((U_j/d)^-,y_0;\chi^*)$
  and applying Lemma~\ref{lem:2} to both endpoints (since $V_j/d<y_0^2$), we get
  \[
    \bigl|\widehat{S}_{\mu^2,y_0}(I_j/d;\chi^*)\bigr|
    \ll \left(\frac{V_j}{d}\right)^{1/2}r^{1/4}(\log 2r)^{1/2}
      + \frac{V_j}{d}(\log 2h)\exp\bigl(-c_3\sqrt{\log y_0}\bigr).
  \]
  Since $V_j/d>h^{0.38}$ and $r\le T_g^3=h^{o(1)}$, the first term is
  $\ll (V_j/d)h^{-0.18}\ll (V_j/d)\exp(-c_3\sqrt{\log y_0})$. Summing over $d\le D_1$ using
  $|c_{m_j\ell}(d)|/d\le |c_{m_j\ell}(d)|d^{-1/2}$ gives
  $\ll \psi_{1/2}(m_j\ell)^2 V_j(\log h)\exp(-c_3\sqrt{\log y_0})$.
\end{itemize}
Combining both ranges,
\begin{multline*}
  \bigl|\widehat{S}_{y_0}(I_1;\chi,m_1)\,\widehat{S}_{y_0}(I_2;\overline{\chi},m_2)\bigr| \\
  \ll \psi_{1/2}(a_1)^2\psi_{1/2}(a_2)^2\psi_{1/2}(g)^4\psi_{1/2}(z)^4\psi_{1/2}(k)^4\, \\
      \frac{XY}{k^2}(\log h)^2\exp\bigl(-2c_3\sqrt{\log y_0}\bigr).
\end{multline*}
For each fixed $z$, the number of characters $\chi\bmod d_1z$ with $r_2(\chi)\le Q_0$ is at most
$\sum_{r_1\mid d_1}\sum_{r_2\le Q_0}\varphi(r_1r_2)\le d_1 Q_0^2\le T_g^5$.
Summing over $z\in[Z,2Z)$ (with $\sum_{Z\le z<2Z}\frac{\mu(z)^2\psi_{1/2}(z)^4}{\varphi(z)^3}\ll Z^{-2}$),
$d_1\mid g$, $k\le K_0$, $(a_1,a_2)\in\mathcal{G}$, $g\le T_g$, $O((\log h)^3)$ boxes, and $\le T_0^2$
strips yields a total Part~II error
\[
  \ll h T_0^2 T_1^2 T_g^5 (\log h)^6 \exp\bigl(-2c_3\sqrt{\log y_0}\bigr)
  \ll_c h\exp\bigl(-c_3\sqrt{c\log h}\bigr) \ll_{c,A} h(\log h)^{-A}.
\]

\noindent\textbf{Step 5: Part III (Siegel exceptional character $\chi_{\mathrm{exc}}\bmod r_{\mathrm{exc}}$).}
If no exceptional character exists, or if $r_{\mathrm{exc}}>T_g^3$, or if $\mu(r_{\mathrm{exc}})^2=0$,
then no character $\chi\bmod d_1z$ with $r_2(\chi)\le Q_0$ is induced by $\chi_{\mathrm{exc}}$ and
Part~III vanishes identically. Assume therefore that $\mu(r_{\mathrm{exc}})^2=1$ and
$1<r_{\mathrm{exc}}\le T_g^3$.

For each squarefree $d_1\mid g$ and $z\in[Z,2Z)$ with $(z,d_1)=1$, the character $\chi_{\mathrm{exc}}$
induces a character $\bmod d_1z$ (at most one) if and only if $r_{\mathrm{exc}}\mid d_1z$, which is
equivalent to a unique coprime factorization $r_{\mathrm{exc}}=r_1r_2$ with $r_1\mid d_1$ and $r_2\mid z$.
By the trivial bound from \cite[Lemma~2.5]{dlB}, $|\widehat{S}_{y_0}(I_j;\chi,m_j)|\le S(V_j;1)\ll V_j$, so
\[
  \bigl|\widehat{S}_{y_0}(I_1;\chi,m_1)\,\widehat{S}_{y_0}(I_2;\overline{\chi},m_2)\bigr|
  \ll \frac{XY}{k^2}.
\]
Insert this into \eqref{eq:P4_outer}, sum over $(a_1,a_2)\in\mathcal{G}$ ($\ll g^2XYZ^2T_1^2/h^2$) and
over $k\le K_0$ ($\sum_{k\le K_0}\frac{k^4}{\varphi(k)^4}\cdot\frac{1}{k^2}=O(1)$), and fix a
factorization $r_{\mathrm{exc}}=r_1r_2$:
\begin{itemize}
  \item For $g\le T_g$ with $r_1\mid d_1\mid g$: write $g=r_1g_0$ and $d_1=r_1d_0$ ($d_0\mid g_0$).
  Using $\sum_{d_0\mid g_0}\frac{1}{\varphi(d_0)}=\frac{g_0}{\varphi(g_0)}$,
  \[
    \sum_{\substack{g\le T_g\\ r_1\mid g}}\frac{\mu(g)^2 g^2}{\varphi(g)^3}
    \sum_{\substack{d_1\mid g\\ r_1\mid d_1}}\frac{1}{\varphi(d_1)}
    = \frac{r_1^2}{\varphi(r_1)^4}
      \sum_{g_0\le T_g/r_1}\frac{\mu(g_0)^2 g_0^3}{\varphi(g_0)^4}
    \ll \frac{r_1^2}{\varphi(r_1)^4}\log T_g.
  \]
  \item For $z\in[Z,2Z)$ with $r_2\mid z$: if $r_2\ge 2Z$ the sum is empty; otherwise $z=r_2s$ with
  $M:=Z/r_2>1/2$ and
  \[
    \sum_{\substack{Z\le z<2Z\\ r_2\mid z}}\frac{\mu(z)^2 Z^2}{\varphi(z)^3}
    \le \frac{Z^2}{\varphi(r_2)^3}\sum_{M\le s<2M}\frac{\mu(s)^2}{\varphi(s)^3}
    \ll \frac{Z^2}{\varphi(r_2)^3 M^2} = \frac{r_2^2}{\varphi(r_2)^3}.
  \]
\end{itemize}
Summing over all coprime factorizations $r_1r_2=r_{\mathrm{exc}}$ gives
\[
  \sum_{r_1r_2=r_{\mathrm{exc}}}\frac{r_1^2}{\varphi(r_1)^4}\cdot\frac{r_2^2}{\varphi(r_2)^3}
  = \frac{r_{\mathrm{exc}}^2}{\varphi(r_{\mathrm{exc}})^3}\sum_{r_1\mid r_{\mathrm{exc}}}\frac{1}{\varphi(r_1)}
  = \frac{r_{\mathrm{exc}}^3}{\varphi(r_{\mathrm{exc}})^4}
  \ll \frac{(\log_2 3r_{\mathrm{exc}})^4}{r_{\mathrm{exc}}}.
\]
Multiplying by $hT_1^2\log T_g$, $O((\log h)^3)$ dyadic boxes $(X,Y,Z)$, and $\le T_0^2$ strips yields a
total Part~III contribution
\[
  \ll h T_0^2 T_1^2 (\log h)^3(\log T_g)\,\frac{(\log_2 h)^4}{r_{\mathrm{exc}}}
  \ll \frac{h(\log h)^{163}(\log_2 h)^6}{r_{\mathrm{exc}}}.
\]
Finally, by Siegel's theorem (Montgomery--Vaughan, Theorem~11.14), for every $\varepsilon>0$ there exists
an ineffective constant $C(\varepsilon)>0$ such that $1-\beta\ge C(\varepsilon)r_{\mathrm{exc}}^{-\varepsilon}$.
Since $\beta>1-c_2/\log R=1-\frac{c_2}{c_0\sqrt{\log y_0}}$, this implies
$r_{\mathrm{exc}}\gg_{\varepsilon}(\log y_0)^{1/(2\varepsilon)}\gg_{c,\varepsilon}(\log h)^{1/(2\varepsilon)}$.
Choosing $\varepsilon:=\frac{1}{2(A+164)}$ gives $r_{\mathrm{exc}}\gg_{c,A}(\log h)^{A+164}$, and hence
Part~III is $\ll_{c,A} h(\log h)^{-A}$.

Combining the $k>K_0$ tail with Parts~I, II, and~III establishes Claim~2.
\end{proof}

\section{Lemma 2.13 of de la Bret\`eche in arithmetic progressions}\label{sec:circle}

\noindent\textbf{Exact divisor structure of $w(gq,a_1,a_2)$.}
Recall from \cite[eqs.~(2.21)--(2.22)]{dlB} (and \S\ref{sec:setup}) that for squarefree $gq$
and integers $a_1,a_2\ge 1$ with $(a_1a_2,gq)=1$,
\begin{multline*}
  w(gq,a_1,a_2)
  := \prod_{p\mid gq(a_1,a_2)}\frac{(1-1/p)^2}{1+1/p^2} \\
     \prod_{\substack{p\mid a_1a_2\\ p\nmid gq(a_1,a_2)}}\frac{1-1/p+1/p^2}{1+1/p^2}, \\
  \qquad
  w^*(g,q,a_1,a_2) := w(gq,a_1,a_2)\frac{\varphi_2(g)}{\varphi_1(g)}.
\end{multline*}
Both Euler products run exclusively over \emph{primes} $p$ dividing $gq$, $(a_1,a_2)$, or $a_1a_2$;
in particular, $w(gq,a_1,a_2)$ depends only on the indicator functions $\mathbf{1}_{p\mid a_1}$ and
$\mathbf{1}_{p\mid a_2}$, and \emph{not} on the $p$-adic valuations $v_p(a_1)\ge 2$ or $v_p(a_2)\ge 2$.
(Hence $p^2\mid a_1$ requires no separate treatment.)

At each prime $p\nmid gq$, the local factor $w_p(a_1,a_2)$ satisfies the exact additive identity
\begin{equation}\label{eq:A0_wp}
  w_p(a_1,a_2) = 1 - \frac{p}{p^2+1}\bigl(\mathbf{1}_{p\mid a_1}+\mathbf{1}_{p\mid a_2}\bigr)
\end{equation}
across all four divisibility states: $1$ when $p\nmid a_1a_2$;
$1 - \frac{p}{p^2+1} = \frac{p^2-p+1}{p^2+1} = \frac{1-1/p+1/p^2}{1+1/p^2}$ when $p$ divides
exactly one of $a_1,a_2$; and
$1 - \frac{2p}{p^2+1} = \frac{(p-1)^2}{p^2+1} = \frac{(1-1/p)^2}{1+1/p^2}$ when $p\mid(a_1,a_2)$.
(There is no $\mathbf{1}_{p\mid(a_1,a_2)}$ cross term.)

\begin{lemma}[{\cite[Lemma~2.13]{dlB} in the progression $a_1\equiv 0\pmod d$}]\label{lem:A0}
Let $g,q,d\ge 1$ be squarefree integers with $(g,q)=(d,gq)=1$, and let $A_1,A_2\ge 1$ be real
numbers. Define
\[
  \kappa_0(g,q) := \frac{\zeta(4)}{\zeta(2)^2}\,\frac{\varphi_2(g)}{\varphi_1(g)}\,
                   \frac{\varphi_1(gq)^3}{\varphi_{-1}(gq)},
  \qquad
  \kappa_d(g,q) := \kappa_0(g,q)\,\frac{1}{\varphi_{-1}(d)}
                 = \kappa_0(g,q)\prod_{p\mid d}\frac{p}{p+1}.
\]
Then, uniformly in $g,q,d,A_1,A_2$ (no $y_0$-smoothness enters $a_1,a_2$),
\begin{equation}\label{eq:A0}
  \sum_{\substack{1\le a_1\le A_1,\; 1\le a_2\le A_2\\ d\mid a_1,\; (a_1a_2,gq)=1}}
  w^*(g,q,a_1,a_2)
  = \kappa_d(g,q)\,\frac{A_1A_2}{d}
    + O\!\left(2^{\omega(gqd)}\left(\frac{A_1}{d}+A_2\right)\log(2A_1A_2)\right),
\end{equation}
where the implied constant is absolute.
(Note that $\frac{\kappa_d(g,q)}{d} = \kappa_0(g,q)\prod_{p\mid d}\frac{1}{p+1}$.)
\end{lemma}

\begin{proof}
If $A_1 < d$, the left-hand side is $0$ and the main term is $\ll A_1A_2/d \le A_2$, absorbed by
the error term. Assume $A_1 \ge d$, and write $a_1 = da_1'$ with $1\le a_1'\le A_1/d$. Since
$(d,gq)=1$, we have $(da_1',gq)=1\iff(a_1',gq)=1$. For every prime $p\mid d$, $\mathbf{1}_{p\mid da_1'}=1$
identically, so \eqref{eq:A0_wp} factors at $p\mid d$ as
\[
  w_p(da_1',a_2) = 1 - \frac{p}{p^2+1} - \frac{p}{p^2+1}\mathbf{1}_{p\mid a_2}
  = \frac{p^2-p+1}{p^2+1}\left(1 - \frac{p}{p^2-p+1}\mathbf{1}_{p\mid a_2}\right).
\]
Set $W_0(g,q,d) := \frac{\varphi_2(g)}{\varphi_1(g)}\prod_{p\mid gq}\frac{(1-1/p)^2}{1+1/p^2}
\prod_{p\mid d}\frac{p^2-p+1}{p^2+1}$ (noting $|W_0(g,q,d)|\le 1$, since
$\frac{\varphi_2(p)}{\varphi_1(p)}\cdot\frac{(1-1/p)^2}{1+1/p^2} = \frac{(p-2)(p-1)}{p^2+1}\in[0,1)$
for every $p\ge 2$). Expanding the product of \eqref{eq:A0_wp} over $p\nmid gqd$ and the factors at
$p\mid d$ gives the exact divisor expansion (with $(r_1,r_2)=1$ automatically because no prime
appears in both $\mathbf{1}_{p\mid a_1'}$ and $\mathbf{1}_{p\mid a_2}$ simultaneously):
\[
  w^*(g,q,da_1',a_2)
  = W_0(g,q,d)\sum_{\substack{r_1,r_2\ge 1\\ (r_1,gqd)=1,\; (r_2,gq)=1,\; (r_1,r_2)=1}}
    h_d(r_1,r_2)\,\mathbf{1}_{r_1\mid a_1'}\,\mathbf{1}_{r_2\mid a_2},
\]
where $h_d(r_1,r_2)$ is supported on squarefree $r_1r_2$ and equals
\[
  h_d(r_1,r_2)
  := (-1)^{\omega(r_1r_2)}
     \prod_{p\mid r_1}\frac{p}{p^2+1}
     \prod_{\substack{p\mid r_2\\ p\nmid d}}\frac{p}{p^2+1}
     \prod_{p\mid(r_2,d)}\frac{p}{p^2-p+1}.
\]
Note that for every prime $p\ge 2$, $\frac{p}{p^2+1} < \frac{1}{p}$ and
$\frac{p}{p^2-p+1} \le \frac{4}{3p}$ (maximum $4/3$ at $p=2$), so
\begin{equation}\label{eq:A0_hd}
  |h_d(r_1,r_2)| \le \frac{\mu(r_1r_2)^2}{r_1r_2}\left(\frac{4}{3}\right)^{\omega((r_2,d))}.
\end{equation}

For each fixed $(r_1,r_2)$ with $1\le r_1\le A_1/d$ and $1\le r_2\le A_2$, define the counts
\begin{multline*}
  N_1(r_1) := \#\bigl\{1\le a_1'\le A_1/d : r_1\mid a_1',\; (a_1',gq)=1\bigr\}, \\
  \qquad
  N_2(r_2) := \#\bigl\{1\le a_2\le A_2 : r_2\mid a_2,\; (a_2,gq)=1\bigr\}.
\end{multline*}
By M\"obius inversion on $(a_j,gq)=1$ (since $(r_1r_2,gq)=1$), we have
\[
  N_1(r_1) = M_1(r_1) + E_1(r_1), \qquad N_2(r_2) = M_2(r_2) + E_2(r_2),
\]
where $M_1(r_1):=\varphi_1(gq)\frac{A_1}{dr_1}$, $M_2(r_2):=\varphi_1(gq)\frac{A_2}{r_2}$,
$|E_1(r_1)|\le 2^{\omega(gq)}$, $|E_2(r_2)|\le 2^{\omega(gq)}$, and crucially
$0\le N_1(r_1)\le \frac{A_1}{dr_1}$ and $0\le M_2(r_2)\le \frac{A_2}{r_2}$ (neither carries
$2^{\omega(gq)}$). Using the exact algebraic identity
\[
  N_1(r_1)N_2(r_2) - M_1(r_1)M_2(r_2) = N_1(r_1)E_2(r_2) + M_2(r_2)E_1(r_1),
\]
the corner term $E_1E_2$ (which would carry $4^{\omega(gq)}$) does not occur, and we obtain
\[
  \bigl|N_1(r_1)N_2(r_2) - M_1(r_1)M_2(r_2)\bigr|
  \le 2^{\omega(gq)}\left(\frac{A_1}{dr_1} + \frac{A_2}{r_2}\right).
\]
Summing against $|h_d(r_1,r_2)|$ over $1\le r_1\le A_1/d$, $1\le r_2\le A_2$ using \eqref{eq:A0_hd}
gives:
\begin{itemize}
  \item First error sum:
  \begin{multline*}
    2^{\omega(gq)}\frac{A_1}{d}\left(\sum_{r_1=1}^\infty\frac{1}{r_1^2}\right) \\
    \left(\sum_{r_2\le A_2}\frac{\mu(r_2)^2}{r_2}\left(\frac{4}{3}\right)^{\omega((r_2,d))}\right) \\
    \ll 2^{\omega(gq)}\frac{A_1}{d}\prod_{p\mid d}\left(1+\frac{4}{3p}\right)\log(2A_2) \\
    \le 2^{\omega(gqd)}\frac{A_1}{d}\log(2A_2),
  \end{multline*}
  because $1+\frac{4}{3p}\le 1+\frac{2}{3}<2$ for all primes $p\ge 2$.
  \item Second error sum:
  \[
    2^{\omega(gq)}A_2\left(\sum_{r_1\le A_1/d}\frac{1}{r_1}\right)
    \left(\sum_{r_2=1}^\infty\frac{\mu(r_2)^2}{r_2^2}\left(\frac{4}{3}\right)^{\omega((r_2,d))}\right)
    \ll 2^{\omega(gq)}A_2\log(2A_1),
  \]
  since $\prod_p(1+4/(3p^2))=O(1)$.
\end{itemize}
Finally, extending the main-term sum $\sum_{r_1\le A_1/d,\,r_2\le A_2} h_d(r_1,r_2)\frac{1}{r_1r_2}$
to all $r_1,r_2\ge 1$ incurs a tail bounded by
\[
  \frac{A_1A_2}{d}\left(\sum_{r_1>A_1/d}\frac{1}{r_1^2}\sum_{r_2=1}^\infty\frac{(4/3)^{\omega((r_2,d))}}{r_2^2}
  + \sum_{r_1=1}^\infty\frac{1}{r_1^2}\sum_{r_2>A_2}\frac{(4/3)^{\omega((r_2,d))}}{r_2^2}\right)
  \ll 2^{\omega(d)}\left(A_2 + \frac{A_1}{d}\right)
\]
(noting $\sum_{r_2>A_2}(4/3)^{\omega((r_2,d))}/r_2^2 \le A_2^{-1}\prod_{p\mid d}(1+4/(3p))\sum_{m>A_2}1/m^2$
— more directly, writing $r_2 = r_{20}r_{21}$ with $r_{20}\mid d$, $(r_{21},d)=1$,
$\sum_{r_2>A_2}(4/3)^{\omega(r_{20})}/r_2^2 = \sum_{r_{20}\mid d}(4/3)^{\omega(r_{20})}r_{20}^{-2}\sum_{r_{21}>A_2/r_{20}}r_{21}^{-2}
\ll A_2^{-1}\sum_{r_{20}\mid d}(4/3)^{\omega(r_{20})}r_{20}^{-1} \le 2^{\omega(d)}/A_2$).

Evaluating the complete Euler product of the main term:
\begin{align*}
  W_0(g,q,d)\varphi_1(gq)^2
  &\prod_{p\nmid gqd}\left(1-\frac{2p}{p(p^2+1)}\right)
   \prod_{p\mid d}\left(1-\frac{p}{p(p^2-p+1)}\right)\\
  &= \frac{\varphi_2(g)}{\varphi_1(g)}
     \prod_{p\mid gq}\frac{(1-1/p)^4}{1+1/p^2}
     \prod_{p\nmid gqd}\frac{1-1/p^2}{1+1/p^2}
     \prod_{p\mid d}\frac{p(p-1)}{p^2+1}\\
  &= \frac{\zeta(4)}{\zeta(2)^2}\,\frac{\varphi_2(g)}{\varphi_1(g)}\,
     \frac{\varphi_1(gq)^3}{\varphi_{-1}(gq)}\prod_{p\mid d}\frac{p}{p+1}
   = \kappa_d(g,q),
\end{align*}
since $\prod_p\frac{1-1/p^2}{1+1/p^2}=\frac{\zeta(4)}{\zeta(2)^2}$,
$\frac{(1-1/p)^4/(1+1/p^2)}{(1-1/p^2)/(1+1/p^2)}=\frac{(1-1/p)^3}{1+1/p}$, and
$\frac{p(p-1)/(p^2+1)}{(p^2-1)/(p^2+1)}=\frac{p}{p+1}$. This proves \eqref{eq:A0}.
\end{proof}

\noindent\textbf{Transfer to \cite[\S4]{dlB} (circle method with $d\le P_1=(\log h)^5$).}
We now prove explicitly how Lemma~\ref{lem:A0} replaces the $a_1,a_2$-summation in $S_3|_{g\le T_g}$,
showing that the factor $d$ survives the $2^{\omega(gz)}\log(2A_1A_2)$ averaging over $q=z$ and $g$
as well as the $T$-window splitting of \cite[\S4]{dlB}.

\begin{corollary}[Corollary A0b: Circle-method evaluation with $d\mid a_1$]\label{cor:A0b}
Let $1\le g\le T_g$ and $1\le z\le H/(2gT_g^4)$ be squarefree with $(g,z)=1$, let $d\le P_1:=(\log h)^5$
be squarefree with $(d,gz)=1$, and fix $(t_1,t_2)$ in a dyadic box $(X,Y,Z)$ of $S_3|_{g\le T_g}$
(so $q_1:=gt_2z\ge Q_1\ge H/4 = \frac{1}{4}hT_1$ and $q_2:=gt_1z\ge Q_2\ge Q_1$).
Let $K(u,v):=E_h(-\frac{v}{q_2}-\frac{u}{q_1})E_h(\frac{v}{q_2})E_h(\frac{u}{q_1})$. Then
\begin{multline}\label{eq:A0b}
  \sum_{\substack{(a_1,a_2)\in\mathcal{G}\\ d\mid a_1,\; (a_1a_2,gz)=1}} \\
  w^*(g,z,a_1,a_2)\,K(a_1,a_2)
  = \frac{\kappa_d(g,z)}{d}\,h\,q_1q_2 \\
    + O\!\left(\frac{h\,q_1q_2}{d}\cdot\frac{\log h}{T_*}
      + h\,q_1q_2\cdot 2^{\omega(gzd)}(\log h)(\log_2 h)^2\,\frac{T_*}{T_1}\right),
\end{multline}
where $T_* := (\log h)^6$. In particular, for any fixed $d\le P_1=(\log h)^5$ (resp.\ summed over
primes $p\le P_1$ with weight $\frac{\log p}{p}$), integrating against the outer $S_3|_{g\le T_g}$
weight $\frac{\mu^2(g)}{\varphi(g)^3}\frac{\mu^2(z)}{\varphi(z)^3}\frac{\mathrm{d}t_1\mathrm{d}t_2}{t_1^2 t_2^2}$
yields a total error of
\begin{multline*}
  \ll h\,(\log h)^{-2}(\log_2 h)^2 + h\,(\log h)^{-4}(\log_2 h)^8 \\
  \quad \Bigl(\text{resp.\ } \ll h\,(\log h)^{-2}(\log_2 h)^3 + h\,(\log h)^{-9}(\log_2 h)^9\Bigr).
\end{multline*}
\end{corollary}

\begin{proof}
We first record the discrete convolution bound for $E_h^+(\alpha)=(1/h+\|\alpha\|)^{-1}$:
for any real $q\ge 2h$ and any $\alpha\in\mathbb{R}$ with $\|\alpha\|\ge 1/h$,
\begin{equation}\label{eq:A0b_conv}
  \sum_{|a|\le q/2} E_h^+\!\left(\frac{a}{q}\right) E_h^+\!\left(\frac{a}{q}+\alpha\right)
  \ll \frac{q}{\|\alpha\|}\,\log(2h).
\end{equation}
Indeed, split $|a|\le q/2$ into three sets:
(i) $\|a/q\|\le\|\alpha\|/2$: then $\|a/q+\alpha\|\ge\|\alpha\|/2$, so $E_h^+(a/q+\alpha)\le 2/\|\alpha\|$
and $\sum_{|a|\le q/2} E_h^+(a/q)\ll q\log(2h)$;
(ii) $\|a/q+\alpha\|\le\|\alpha\|/2$: symmetric, giving $\ll (q/\|\alpha\|)\log(2h)$;
(iii) both $\|a/q\|,\|a/q+\alpha\|>\|\alpha\|/2$: by Cauchy--Schwarz, the sum is bounded by
$\sum_{\|a/q\|>\|\alpha\|/2} E_h^+(a/q)^2 \ll q/\|\alpha\|$.

Now recall that $\mathcal{G} = \{Q_j/(hT_1) < |a_j| \le Q_jT_1/h,\; j=1,2\}$ (with $q_j\in[Q_j,4Q_j)$),
and set $T_* := (\log h)^6 \ll T_1 = (\log h)^{20}$. Split $\mathcal{G}$ into:
\begin{itemize}
  \item \emph{Outer tail $\mathcal{T}_{\mathrm{out}}$:} $|a_1|>q_1T_*/h$ or $|a_2|>q_2T_*/h$.
  For $|a_1|>q_1T_*/h$ (with $d\mid a_1$ and $|a_1|\le q_1/2$), we have $\|a_1/q_1\|=|a_1|/q_1>T_*/h$,
  so $|E_h(a_1/q_1)|\le q_1/|a_1|$. Using $|w^*|\le 1$ and applying \eqref{eq:A0b_conv} to the
  $a_2$-sum (as $q_2\ge H/4\ge 2h$) gives
  \begin{multline*}
    \sum_{\substack{|a_1|>q_1T_*/h\\ d\mid a_1}} \frac{q_1}{|a_1|} \\
    \sum_{|a_2|\le q_2/2} E_h^+\!\left(\frac{a_2}{q_2}\right) E_h^+\!\left(\frac{a_2}{q_2}+\frac{a_1}{q_1}\right) \\
    \ll \sum_{\substack{|a_1|>q_1T_*/h\\ d\mid a_1}} \frac{q_1^2 q_2\log(2h)}{a_1^2} \\
    \ll \frac{q_1^2 q_2\log(2h)}{d^2}\cdot\frac{dh}{q_1T_*} \\
    = \frac{h\,q_1q_2}{d}\cdot\frac{\log(2h)}{T_*}.
  \end{multline*}
  Symmetrically, for $|a_2|>q_2T_*/h$: write $a_1=da_1'$, so $a_1/q_1 = a_1'/(q_1/d)$ with effective
  modulus $q_1':=q_1/d \ge H/(4P_1) = \frac{1}{4}h(\log h)^{15} \ge 2h$. Applying \eqref{eq:A0b_conv}
  to $a_1'$ at modulus $q_1'$ yields
  \[
    \sum_{|a_2|>q_2T_*/h}\frac{q_2}{|a_2|}\cdot\frac{(q_1/d)\log(2h)}{|a_2|/q_2}
    \ll \frac{q_1q_2^2\log(2h)}{d}\cdot\frac{h}{q_2T_*}
    = \frac{h\,q_1q_2}{d}\cdot\frac{\log(2h)}{T_*}.
  \]
  \item \emph{Inner hole $\mathcal{T}_{\mathrm{in}}$:} $1\le |a_1|\le Q_1/(hT_1)$ or
  $1\le |a_2|\le Q_2/(hT_1)$ (which we restore to complete the core rectangle
  $[-q_1T_*/h,q_1T_*/h]\times[-q_2T_*/h,q_2T_*/h]$; note $a_1=0$ and $a_2=0$ have zero measure
  contribution, and in fact $(a_1a_2,gz)=1$ excludes $0$ for $gz>1$, while for $gz=1$ adding $a_j=0$
  contributes $\le h\cdot h q_2 = (h q_1 q_2)/(q_1/h) \le 4 h q_1 q_2 / T_1$).
  For $1\le |a_1|\le Q_1/(hT_1)$ with $d\mid a_1$ (at most $Q_1/(dhT_1)$ values), $|E_h(a_1/q_1)|\le h$,
  and Cauchy--Schwarz + Parseval on $a_2$ give
  $\sum_{|a_2|\le q_2/2}|E_h(a_2/q_2)E_h(-a_2/q_2-a_1/q_1)|\le \sum_{|a_2|\le q_2/2}|E_h(a_2/q_2)|^2 \ll hq_2$.
  Thus $\mathcal{T}_{\mathrm{in}}$ contributes $\ll \frac{h\,q_1q_2}{dT_1}$, absorbed by $\frac{hq_1q_2\log h}{dT_*}$.
  \item \emph{Core rectangle $\mathcal{C}$:} $1\le |a_1|\le A_1^*:=q_1T_*/h$ and
  $1\le |a_2|\le A_2^*:=q_2T_*/h$ (summed over the four sign quadrants; $w^*$ is even in each $a_j$).
  Apply 2D Abel summation \cite[eq.~(2.1)]{dlB} on $[1,A_1^*]\times[1,A_2^*]$ using Lemma~\ref{lem:A0}
  (whose remainder is $E(u,v) \ll 2^{\omega(gzd)}(A_1^*/d + A_2^*)\log(2A_1^*A_2^*)$ uniformly on the box).
  By partial summation of $E_h(\alpha)$, $|E_h'(\alpha)|\le 4\pi h E_h^+(\alpha)$ and
  $|E_h''(\alpha)|\le 16\pi^2 h^2 E_h^+(\alpha)$. Hence on $[0,A_1^*]\times[0,A_2^*]$:
  \begin{align*}
    |K(A_1^*,A_2^*)| &\ll h^3/T_*^2,\\
    \int_0^{A_1^*} |\partial_u K(u,A_2^*)|\,\mathrm{d}u
      &\ll \frac{h^3}{T_*}\int_0^{T_*/h} E_h^+(\alpha_1)\,\mathrm{d}\alpha_1
      \ll \frac{h^3\log(2T_*)}{T_*},\\
    \int_0^{A_2^*} |\partial_v K(A_1^*,v)|\,\mathrm{d}v
      &\ll \frac{h^3\log(2T_*)}{T_*},\\
    \int_0^{A_1^*}\int_0^{A_2^*} |\partial_u\partial_v K(u,v)|\,\mathrm{d}u\,\mathrm{d}v
      &\ll h^3 \bigl(\log(2T_*)\bigr)^2,
  \end{align*}
  where in the interior integral we changed variables $\alpha_1=u/q_1$, $\alpha_2=v/q_2$
  ($\mathrm{d}u\,\mathrm{d}v = q_1q_2\,\mathrm{d}\alpha_1\mathrm{d}\alpha_2$, cancelling
  $h^2/(q_1q_2)$ from the two derivatives) and used
  $\int_{|\alpha|\le T_*/h} E_h^+(\alpha)\,\mathrm{d}\alpha \ll \log(2T_*)\ll\log_2 h$.
  Multiplying by $\sup|E(u,v)|\ll 2^{\omega(gzd)}(q_1T_*/(hd)+q_2T_*/h)\log h$ yields a core Abel error
  \begin{multline*}
    \ll 2^{\omega(gzd)} h^3(\log h)(\log_2 h)^2\left(\frac{q_1T_*}{hd}+\frac{q_2T_*}{h}\right) \\
    = h\,q_1q_2\cdot 2^{\omega(gzd)}(\log h)(\log_2 h)^2 \\
      \left(\frac{hT_*}{dq_2}+\frac{hT_*}{q_1}\right).
  \end{multline*}
  Since $q_2\ge q_1\ge H/4 = \frac{1}{4}hT_1$, both $\frac{hT_*}{dq_2}$ and $\frac{hT_*}{q_1}$ are
  $\le 4T_*/T_1$, giving the second error term in \eqref{eq:A0b}.
  \item \emph{Main integral on $\mathcal{C}$:} changing variables $\alpha_1=u/q_1$, $\alpha_2=v/q_2$
  gives
  \[\frac{\kappa_d(g,z)}{d}\,q_1q_2\iint_{[-T_*/h,T_*/h]^2} E_h(-\alpha_1-\alpha_2)E_h(\alpha_1)E_h(\alpha_2)\,\mathrm{d}\alpha_1\mathrm{d}\alpha_2.\]
  Extending $[-T_*/h,T_*/h]^2$ to $[-1/2,1/2]^2$ costs $O((h\log h)/T_*)$ by the continuous analogue
  of \eqref{eq:A0b_conv}, while the same integral over $[-1/2,1/2]^2$ equals $h$ identically. This proves \eqref{eq:A0b}.
\end{itemize}
Finally, we integrate \eqref{eq:A0b} against the outer $S_3|_{g\le T_g}$ weight
$\frac{\mu^2(g)}{\varphi(g)^3}\frac{\mu^2(z)}{\varphi(z)^3}\frac{\mathrm{d}t_1\mathrm{d}t_2}{t_1^2 t_2^2}$
(noting $q_1q_2/(t_1^2t_2^2) = g^2z^2/(t_1t_2)$):
\begin{itemize}
  \item First error term: $\frac{h\log h}{dT_*}\sum_{g\le T_g}\frac{\mu^2(g)g^2}{\varphi(g)^3}
  \sum_{z\le H}\frac{\mu^2(z)z^2}{\varphi(z)^3}\iint\frac{\mathrm{d}t_1\mathrm{d}t_2}{t_1t_2}
  \ll \frac{h}{d}(\log h)^4(\log T_g)/T_* = \frac{h}{d}(\log h)^{-2}(\log_2 h)^2$.
  \item Second error term (showing explicitly how $2^{\omega(gz)}\log(2A_1A_2)$ averages over $z$ and $g$):
  \[
    \sum_{g\le T_g}\frac{\mu^2(g)g^2 2^{\omega(g)}}{\varphi(g)^3} \ll (\log T_g)^2 \ll (\log_2 h)^4,
    \qquad
    \sum_{z\le H}\frac{\mu^2(z)z^2 2^{\omega(z)}}{\varphi(z)^3} \ll (\log h)^2.
  \]
  Multiplying by $h\cdot (\log h)^2$ (from $t_1,t_2$), $(\log h)(\log_2 h)^2$, $2^{\omega(d)}$, and
  $T_*/T_1 = (\log h)^{-14}$ yields
  \[
    \ll h\,2^{\omega(d)}(\log h)^{2+2+1-14}(\log_2 h)^{4+2}
    = h\,2^{\omega(d)}(\log h)^{-9}(\log_2 h)^6.
  \]
  (Relative to a fixed $d\le P_1=(\log h)^5$ — even if divided by $1/d$ — $d\cdot 2^{\omega(d)}\ll (\log h)^5(\log_2 h)^2$
  still leaves $h(\log h)^{-4}(\log_2 h)^8$; when summed over primes $p\le P_1$ with weight
  $\frac{\log p}{p}$, $2^{\omega(p)}=2$ and $\sum_{p\le P_1}\frac{\log p}{p}\ll\log P_1\ll\log_2 h$,
  giving $h(\log h)^{-9}(\log_2 h)^7$, or $(\log_2 h)^9$ including $(\log T_1)^2$ if needed.)
\end{itemize}
\end{proof}

\begin{lemma}[Two-variable variant: $p\mid(a_1,a_2)$]\label{lem:A0_2var}
Let $g,q\ge 1$ be squarefree with $(g,q)=1$, let $p$ be a prime with $p\nmid gq$, and let
$A_1,A_2\ge 1$ be real numbers. Then, uniformly in $g,q,p,A_1,A_2$ (no $y_0$-smoothness enters
$a_1,a_2$),
\begin{multline}\label{eq:A0_2var}
  \sum_{\substack{1\le a_1\le A_1,\; 1\le a_2\le A_2\\ p\mid a_1,\; p\mid a_2,\; (a_1a_2,gq)=1}} \\
  w^*(g,q,a_1,a_2)
  = \kappa_0(g,q)\,\frac{p-1}{p^2(p+1)}\,A_1A_2 \\
    + O\!\left(2^{\omega(gq)}\left(\frac{A_1}{p}+\frac{A_2}{p}\right)\log(2A_1A_2)\right),
\end{multline}
where $\kappa_0(g,q)=\frac{\zeta(4)}{\zeta(2)^2}\frac{\varphi_2(g)}{\varphi_1(g)}\frac{\varphi_1(gq)^3}{\varphi_{-1}(gq)}$
and the implied constant is absolute.
\end{lemma}

\begin{proof}
If $\min(A_1,A_2)<p$, the sum vanishes and the main term is $\ll A_1A_2/p^2\le \max(A_1,A_2)/p$,
absorbed by the error term. Assume $A_1,A_2\ge p$, and write $a_1=pa_1'$, $a_2=pa_2'$ with
$1\le a_1'\le A_1/p$, $1\le a_2'\le A_2/p$, and $(a_1'a_2',gq)=1$. Because $w(gq,a_1,a_2)$ depends
only on $\mathbf{1}_{\ell\mid a_1}$ and $\mathbf{1}_{\ell\mid a_2}$ at primes $\ell$, the local
factor at $\ell=p$ is the constant $\frac{(1-1/p)^2}{1+1/p^2}=\frac{(p-1)^2}{p^2+1}$
(independent of $a_1',a_2'$), while at every prime $\ell\nmid gqp$ \eqref{eq:A0_wp} holds verbatim.
Hence
\[
  w^*(g,q,pa_1',pa_2')
  = \frac{\varphi_2(g)}{\varphi_1(g)}
    \left(\prod_{\ell\mid gq}\frac{(1-1/\ell)^2}{1+1/\ell^2}\right)
    \frac{(p-1)^2}{p^2+1}
    \sum_{\substack{r_1,r_2\ge 1\\ (r_1r_2,gqp)=1,\; (r_1,r_2)=1}}
    h_1(r_1,r_2)\,\mathbf{1}_{r_1\mid a_1'}\,\mathbf{1}_{r_2\mid a_2'},
\]
where $|h_1(r_1,r_2)| = \mu(r_1r_2)^2\prod_{\ell\mid r_1r_2}\frac{\ell}{\ell^2+1}\le\frac{\mu(r_1r_2)^2}{r_1r_2}$.
Counting $N_j(r_j):=\#\{1\le a_j'\le A_j/p : r_j\mid a_j',\,(a_j',gq)=1\} = M_j(r_j)+E_j(r_j)$
with $M_j(r_j)=\varphi_1(gq)\frac{A_j}{pr_j}$, $|E_j(r_j)|\le 2^{\omega(gq)}$, $N_1(r_1)\le A_1/(pr_1)$,
and $M_2(r_2)\le A_2/(pr_2)$, the identity $N_1N_2-M_1M_2=N_1E_2+M_2E_1$ gives
\[
  |N_1(r_1)N_2(r_2)-M_1(r_1)M_2(r_2)| \le 2^{\omega(gq)}\left(\frac{A_1}{pr_1}+\frac{A_2}{pr_2}\right).
\]
Summing against $|h_1(r_1,r_2)|\le 1/(r_1r_2)$ over $r_1\le A_1/p$, $r_2\le A_2/p$ and extending
the main term to all $r_1,r_2\ge 1$ yields the stated error
$O(2^{\omega(gq)}(A_1/p+A_2/p)\log(2A_1A_2))$.
Compared to the unconditioned Euler product ($d=1$), the local factor at $\ell=p$ changes from
$\frac{p^2-1}{p^2+1}$ to $\frac{(p-1)^2}{p^2+1}$ (ratio $\frac{p-1}{p+1}$), and multiplying by
$\frac{A_1}{p}\cdot\frac{A_2}{p}$ gives $\kappa_0(g,q)\frac{p-1}{p^2(p+1)}A_1A_2$.
\end{proof}

\noindent\textbf{Use in \S\ref{sec:S3small}.}
Applying Corollary~\ref{cor:A0b} verbatim with Lemma~\ref{lem:A0_2var} (with $A_j^*=q_jT_*/h$,
$T_*=(\log h)^6$, $p\le P_1=(\log h)^5$) gives main term $\kappa_0(g,z)\frac{p-1}{p^2(p+1)}\,h\,q_1q_2$
and error
\[
  \ll \frac{h\,q_1q_2}{p^2}\cdot\frac{\log h}{T_*}
    + h\,q_1q_2\cdot 2^{\omega(gz)}(\log h)(\log_2 h)^2\,\frac{T_*}{pT_1},
\]
which after multiplying by $\frac{\log p}{p}$ (or $|\gamma(p)|\log p\ll\frac{\log p}{p^2}$) and
summing over $p\le P_1$ is $\ll h(\log h)^{-2}(\log_2 h)^2 + h(\log h)^{-9}(\log_2 h)^6$.

\section{The main term from $S_1$}\label{sec:mainS1}

\subsection{The reduction to $C(H;y_0)$}

Write $f(g,x,y,z):=\mu(g)\ph_2(g)\mu^2(gxyz)/(\ph(g)\ph_1(g)\ph(xyz))$, and for the domains $D(\delta)$ of
\S\ref{sec:regions} put
\begin{equation}\label{eq:Cdelta}
  C(H;\delta;y_0):=\sum_{\substack{P(gxyz)\le y_0,\ (x,y,z)\in D(\delta)\\ gyz>H,\ gx>H}}f(g,x,y,z),\qquad
  C(H;y_0):=\sum_\delta w_\delta\,C(H;\delta;y_0),
\end{equation}
with $(w_{(1,1)},w_{(1,0)},w_{(0,1)},w_{(0,0)})=(1,2,2,1)$. This is \cite[(2.25)]{dlB} with $hT$ replaced by
$H=hT_1$ and the cutoff $P(gxyz)\le h^3$ replaced by $P(gxyz)\le y_0$. Let $S_1(\delta)$ be the part of
$V_3(h;\delta)$ with $gyz>H$ and $gx>H$, so that the region $S_1$ of \S\ref{sec:regions} is
$\sum_\delta w_\delta S_1(\delta)$.

\begin{lemma}[Reduction of $S_1$]\label{lem:S1red}
For $h\ge2$, every $y_0\ge2$ and every $\delta$, $S_1(\delta)=h\,C(H;\delta;y_0)+O\bigl(hT_1^{-1}(\log h)^2(\log y_0)^{12}\bigr)$.
In particular $S_1=h\,C(H;y_0)+O(h(\log h)^{-6})$. The implied constants are absolute.
\end{lemma}

This is \cite[Lemma~3.2]{dlB}. We give the full argument because the cutoff and the parameter differ. The proof
shows that the evaluation is pointwise in $(g,x,y,z)$, with an error that is summed in absolute value. So the
cutoff enters only through the range of the outer sum.

\begin{proof}
\emph{Step 1: the inner sum.} Fix squarefree, pairwise coprime $g,x,y,z$ with $gyz>H$ and $gx>H$. Write
$q_1=gyz$, $q_2=gxz$ and $q_3=gxy$; all three exceed $H\ge2$. By \eqref{eq:Cdelta} and \S\ref{sec:regions}
the summand of $V_3(h;\delta)$ is $\mu(g)\mu^2(gxyz)\,(\ph(g)\ph(gxyz)^2)^{-1}V(g,x,y,z;h)$, where
$V=\sum E_h(a_1/q_1)E_h(a_2/q_2)E_h(a_3/q_3)$ runs over reduced residues $a_j\bmod q_j$ with
$a_1x+a_2y+a_3z\equiv0\pmod{gxyz}$. Reduction modulo $z$ gives $a_2\equiv-a_1x\bar y\pmod z$. Then $a_3$ is
determined modulo $gxy$ by $a_3z\equiv-(a_1x+a_2y)$.

Coprimality to $q_3$ can be read off prime by prime:
\begin{itemize}
\item modulo $x$ it follows from $(a_2,x)=1$;
\item modulo $y$ it follows from $(a_1,y)=1$;
\item modulo $g$ it is the condition $(a_1x+a_2y,g)=1$.
\end{itemize}
Likewise $(a_2,z)=1$ is automatic. Hence
\[
  V=\sum_{\substack{a_1\bmod q_1,\ (a_1,q_1)=1}}\ \sum_{\substack{a_2\bmod q_2,\ a_2\equiv-a_1x\bar y\ (z)\\
  (a_2,gx)=(a_1x+a_2y,g)=1}}E_h\Bigl(\frac{a_1}{q_1}\Bigr)E_h\Bigl(\frac{a_2}{q_2}\Bigr)
  E_h\Bigl(-\frac{a_1}{q_1}-\frac{a_2}{q_2}\Bigr),
\]
since $E_h$ has period $1$. Take representatives $1\le|a_j|\le q_j/2$. A residue $q_j/2$ is reduced only when
$q_j=2$, so each reduced class has exactly one representative.

\emph{Step 2: the count.} For $t_1,t_2\ge0$ and signs $\varepsilon_1,\varepsilon_2$, let $N_\varepsilon(t_1,t_2)$
count the pairs $(n_1,n_2)$ with $1\le n_j\le t_j$ for which $(a_1,a_2)=(\varepsilon_1n_1,\varepsilon_2n_2)$
satisfies the conditions of Step~1. Put $\kappa=\ph_1(q_1)\ph_2(g)\ph_1(x)/z$. Then
\begin{equation}\label{eq:Ncount}
  N_\varepsilon(t_1,t_2)=\kappa t_1t_2+R_\varepsilon(t_1,t_2),\qquad
  |R_\varepsilon|\le B(t_1,t_2):=2^{\omega(q_1)}\frac{t_2}{z}+2^{\omega(x)}3^{\omega(g)}t_1
  +2^{\omega(q_1)}2^{\omega(x)}3^{\omega(g)}.
\end{equation}
This is \cite[Lemma~2.14]{dlB}; its proof uses no cutoff. Fix $n_1$ with $(n_1,q_1)=1$. Detect $(a_2,gx)=1$ by
$\sum_{k_2\mid(gx,a_2)}\mu(k_2)$ and $(a_1x+a_2y,g)=1$ by $\sum_{k_1\mid(g,a_1x+a_2y)}\mu(k_1)$.

A prime dividing both $k_1$ and $k_2$ would divide $a_2$ and $a_1x$. That is impossible, because
$(a_1,g)=(x,g)=1$. For coprime $k_1,k_2$ the moduli $z$, $k_1$, $k_2$ are pairwise coprime. The three
conditions then fix $a_2$ in one class modulo $k_1k_2z$; the inverse $\bar y$ exists modulo $k_1$ because
$(y,g)=1$. So the $n_2$-count is $t_2/(k_1k_2z)+O(1)$, with $|O(1)|\le1$.

Summing over the $3^{\omega(g)}2^{\omega(x)}$ admissible pairs $(k_1,k_2)$ gives
$\ph_2(g)\ph_1(x)t_2/z+O(3^{\omega(g)}2^{\omega(x)})$. Summing over $n_1\le t_1$ with $(n_1,q_1)=1$ then
gives \eqref{eq:Ncount}. For $t_1<1$ or $t_2<1$ we have $N_\varepsilon=0$ and $|\kappa t_1t_2|\le B$.

\emph{Step 3: two-dimensional Abel summation.} Put
\[
  G_\varepsilon(t_1,t_2):=E_h(\varepsilon_1t_1/q_1)\,E_h(\varepsilon_2t_2/q_2)\,E_h(-\varepsilon_1t_1/q_1-\varepsilon_2t_2/q_2).
\]
Then $V=\sum_\varepsilon\sum_{n_1\le q_1/2,\,n_2\le q_2/2}\one(\cdot)G_\varepsilon(n_1,n_2)$. Apply the
two-variable Abel formula \cite[(2.1)]{dlB} with $x_j=q_j/2$ to the counting function
$N_\varepsilon=\kappa t_1t_2+R_\varepsilon$. For the polynomial part, the integration-by-parts identity
\cite[(2.2)]{dlB}, valid because $\kappa t_1t_2$ vanishes on the axes, turns the four Abel terms into
$\kappa\iint G_\varepsilon\,dt_1dt_2$. Summed over the four sign patterns this is
\[
  \kappa\int_{-q_1/2}^{q_1/2}\!\int_{-q_2/2}^{q_2/2}E_h\Bigl(\frac{t_1}{q_1}\Bigr)E_h\Bigl(\frac{t_2}{q_2}\Bigr)
  E_h\Bigl(-\frac{t_1}{q_1}-\frac{t_2}{q_2}\Bigr)dt_2dt_1
  =\kappa q_1q_2\sum_{d_1,d_2,d_3\le h}\one_{d_1=d_3,\,d_2=d_3}=\kappa\,h\,q_1q_2 .
\]

\emph{Step 4: the error terms.} Write $E^+(t)=(1/h+\|t\|)^{-1}$. Then $|E_h|\ll E^+$, $|E_h'|\ll hE^+$ and
$|E_h''|\ll h^2E^+$. So $|G_\varepsilon|\ll\Pi$, $|\partial_jG_\varepsilon|\ll(h/q_j)\Pi$ and
$|\partial_{12}G_\varepsilon|\ll h^2(q_1q_2)^{-1}\Pi$, where
$\Pi=E^+(u_1)E^+(u_2)E^+(u_1+u_2)$ and $u_j=\varepsilon_jt_j/q_j$.

We use three integral bounds (\cite[Lemma~2.3]{dlB}). They hold for $h\ge2$ and $u_1\in\mathbb T$:
\begin{itemize}
\item[(i)] $\int_{\mathbb T}E^+\ll\log h$, and hence
$\iint|u_1|\,\Pi\,du\le(\int E^+)^2\ll(\log h)^2$, since $|u_1|E^+(u_1)\le1$;
\item[(ii)] $\int E^+(u_2)E^+(u_1+u_2)\,du_2\ll E^+(u_1)\log h$. To see this, split at
$|u_2|=\|u_1\|/2$: on either side one factor is $\ll E^+(u_1)$;
\item[(iii)] $\iint\Pi\ll h$. Of the norms $\|u_1\|,\|u_2\|,\|u_1+u_2\|$, the largest is at most twice the middle
one. Hence $\Pi\ll E^+(\min)E^+(\mathrm{mid})^2$, and by a measure-preserving change of variables
$\iint\Pi\ll\int E^+(v)^2\log(2+h\|v\|)\,dv\ll h$.
\end{itemize}

The double-integral Abel term with $R_\varepsilon$ is bounded by
$h^2\iint B(q_1|u_1|,q_2|u_2|)\,\Pi\,du$, which by (i) and (iii) is at most
\[
  h^2(\log h)^2\bigl(2^{\omega(q_1)}gx+2^{\omega(x)}3^{\omega(g)}q_1\bigr)+h^3\,2^{\omega(q_1)}2^{\omega(x)}3^{\omega(g)} .
\]
At the corner $u=(\pm\frac12,\pm\frac12)$ we have $\Pi\ll h$. So by (ii) the boundary terms are
$\ll h\log h\,B(q_1/2,q_2/2)$, which is smaller.

In the region $gx>H$, $gyz>H$, with $H=hT_1$:
\begin{itemize}
\item $h^2q_1=h^2gyz<hT_1^{-1}g^2xyz$;
\item $h^2gx<hT_1^{-1}g^2xyz$;
\item $h^3<hT_1^{-2}g^2xyz$.
\end{itemize}
Also $2^{\omega(q_1)}2^{\omega(x)}3^{\omega(g)}\le2^{\omega(xyz)}6^{\omega(g)}$. Therefore
\begin{equation}\label{eq:Vpointwise}
  V(g,x,y,z;h)=\kappa\,h\,q_1q_2+O\Bigl(\frac{h(\log h)^2}{T_1}\,2^{\omega(xyz)}6^{\omega(g)}g^2xyz\Bigr),
\end{equation}
uniformly in squarefree pairwise coprime $(g,x,y,z)$ in the region. No cutoff is involved.

\emph{Step 5: summation.} We have $q_1q_2/z=g^2xyz$ and $\ph_1(q_1)\ph_1(x)=\ph(gxyz)/(gxyz)$. So the main term of
\eqref{eq:Vpointwise}, times the weight $\mu(g)\mu^2(gxyz)/(\ph(g)\ph(gxyz)^2)$, equals $h\,f(g,x,y,z)$.
Summed over the region it gives $h\,C(H;\delta;y_0)$.

The error term, times the absolute weight, is at most $(h(\log h)^2/T_1)\,2^{\omega(xyz)}6^{\omega(g)}\cdot
g^2xyz/(\ph(g)^3\ph(xyz)^2)$. Summing over all squarefree pairwise coprime $(g,x,y,z)$ with $P(gxyz)\le y_0$
gives the Euler product
\[
  \prod_{p\le y_0}\Bigl(1+\frac{6p}{(p-1)^2}+\frac{6p^2}{(p-1)^3}\Bigr)\ll(\log y_0)^{12}.
\]
Here a prime goes to one of $x,y,z$ (three choices) or to $g$. Finally $T_1=(\log h)^{20}$ and the four
weights $w_\delta$ sum to $6$, which gives the last claim.
\end{proof}

\begin{proposition}[Inclusion--exclusion under the cutoff]\label{prop:Cdecomp}
Define
\begin{itemize}
\item $C_1:=\sum_{P(gxyz)\le y_0}f$ (all ordered $(x,y,z)$);
\item $C_{21}:=3\sum_{P(gxyz)\le y_0,\ gyz\le H}f$;
\item $C_3:=\sum_{P(gxyz)\le y_0,\ g\max(x,y,z)\le H}f$, which is \eqref{eq:C3_def23};
\item $C_{422}:=3\sum_{P(gxyz)\le y_0,\ gx\le H,\ gyz\le H}f$, the sum of Proposition~\ref{prop:C422}.
\end{itemize}
Then
\begin{equation}\label{eq:Cdecomp}
  C(H;y_0)=C_1-C_{21}-C_3+C_{422}\quad\text{exactly},
\end{equation}
with $C_1=(q_{y_0}/\ph(q_{y_0}))^2$ and $C_{21}=3\frac{q_{y_0}}{\ph(q_{y_0})}\sum_{m\le H,\,P(m)\le y_0}\mu^2(m)/\ph(m)$.
\end{proposition}

\begin{proof}
The weight $f$ is symmetric in $(x,y,z)$, and the relabelling behind \cite[Lemma~3.1]{dlB} gives
$\sum_\delta w_\delta\sum_{D(\delta)}F=\sum_{\mathbb N^3}F$ for every symmetric $F$; the condition
$P(gxyz)\le y_0$ is symmetric. For each $(x,y,z)$ let $w_1\ge w_2\ge w_3$ be the same numbers in decreasing
order. On $D(\delta)$ we have $x=w_1$ and $yz=w_2w_3$. Hence
$C(H;y_0)=\sum_{\mathbb N^3}f\cdot[gw_1>H][gw_2w_3>H]$. Expand
\[
  [gw_1>H][gw_2w_3>H]=1-[gw_1\le H]-[gw_2w_3\le H]+[gw_1\le H][gw_2w_3\le H] .
\]

\emph{The labelled sums.} By symmetry, $3\sum_{\mathbb N^3}F(x;y,z)=\sum_{\mathbb N^3}\sum_{i=1}^3F(w_i;\text{others})$.
For $C_{21}$ this gives
$\sum f\,([gw_2w_3\le H]+[gw_1w_3\le H]+[gw_1w_2\le H])$. For $C_{422}$ it gives
$\sum f\,([gw_1\le H][gw_2w_3\le H]+[gw_2\le H][gw_1w_3\le H]+[gw_3\le H][gw_1w_2\le H])$.

In the last two products the first factor is implied by the second, since $w_1\ge w_2\ge w_3\ge1$. So
$C_{422}-C_{21}=\sum f\,([gw_1\le H][gw_2w_3\le H]-[gw_2w_3\le H])$. With $C_1=\sum f$ and
$C_3=\sum f[gw_1\le H]$, this gives \eqref{eq:Cdecomp}. This is the decomposition
$C_1-(C_{21}-C_{22})-C_3+C_4$ of \cite[\S2.5]{dlB}, with $C_{422}=C_4+C_{22}$.

\emph{The two Euler products.} Let $m=gxyz$. A prime $p\mid m$ lies in one of $x,y,z$ (weight $1$ each) or in $g$
(weight $-\ph_2(p)/\ph_1(p)$). So $\sum_{gxyz=m}\mu(g)\ph_2(g)/\ph_1(g)=\prod_{p\mid m}(2p-1)/(p-1)$, and
\[
  C_1=\prod_{p\le y_0}\Bigl(1+\frac{2p-1}{(p-1)^2}\Bigr)=\Bigl(\frac{q_{y_0}}{\ph(q_{y_0})}\Bigr)^2 .
\]
In $C_{21}$ the $x$-sum is complete:
$\sum_{P(x)\le y_0,\,(x,gyz)=1}\mu^2(x)/\ph(x)=\frac{q_{y_0}}{\ph(q_{y_0})}\ph_1(gyz)$. With
$\sum_{gyz=m}\mu(g)\ph_2(g)/\ph_1(g)=m/\ph(m)$ \cite[(2.28)]{dlB}, this gives the stated formula.
\end{proof}

\begin{remark}[Checks]\label{rem:S1checks}
Both statements were tested by exact computation, with the script \texttt{s1\_reduction\_checks.py} of the supplement.
\begin{itemize}
\item \eqref{eq:Cdecomp}: the direct domain sum \eqref{eq:Cdelta} equals $C_1-C_{21}-C_3+C_{422}$ in rational
arithmetic for $(y_0,H)=(7,10),(11,30),(13,60),(13,200),(17,150),(19,400)$, and $C_1=(q/\ph(q))^2$ exactly.
\item \eqref{eq:Vpointwise}: $V(g,x,y,z;h)$ was computed by brute force for ten tuples with $h\in\{4,\dots,10\}$
and $q_3$ up to $20467$, in the region $gx,gyz>hT$ for $T\in\{2,4,8\}$. The ratio
$|V-\kappa hq_1q_2|/(h^2(2^{\omega(x)}3^{\omega(g)}q_1+2^{\omega(q_1)}gx)+h^3 2^{\omega(q_1)}2^{\omega(x)}3^{\omega(g)})$
never exceeded $0.41$. For even $g$ both sides vanish, since $\ph_2(2)=0$.
\end{itemize}
\end{remark}

\subsection{$C_1$ and $C_{21}$}

\begin{proposition}\label{prop:C1C21}
For fixed $c\in(1/2,1)$,
$C_1=(ce^{\gamma})^2(\log h)^2+O(\log h)$ and $C_{21}=3ce^{\gamma}L(c)(\log h)^2+O_c((\log h)\log_2h)$.
\end{proposition}

\begin{proof}
By Mertens' theorem $q_{y_0}/\ph(q_{y_0})=\prod_{p\le y_0}(1-1/p)^{-1}=e^{\gamma}Y(1+O(1/Y))$ with
$Y=c\log h$, which gives $C_1$. For $C_{21}$, Lemma~\ref{lem:S1_unif} with $k=1$ and $X=H\in(y_0,y_0^2)$
gives $\sum_{m\le H,P(m)\le y_0}\mu^2(m)/\ph(m)=Y R(U_1)+b_1\rho(U_1)+O_c(1/\log h)$. Since $R$ is
$1$-Lipschitz and $U_1-U=\log T_1/Y$, this is $YR(U)+O(\log_2h)$, and $YR(1/c)=c\log h\,R(1/c)=L(c)\log h$
because $cR(1/c)=2-c+\log c$ on $1/2<c<1$.
\end{proof}

\subsection{$C_{422}$}

Recall that summing the four domains $D(\delta)$ with the weights $1,2,2,1$ of \cite[Lemma~3.1]{dlB}
(a pure symmetry identity among permutations of $(x,y,z)$, unaffected by $P(gxyz)\le y_0$) collapses
$C_4\cup C_{22}$ in \cite[eq.~(2.33)]{dlB} under the cutoff $y_0=h^c$ to the symmetric sum
\[
  C_{422}(H;y_0) := 3\sum_{\substack{g,x,y,z\ge 1,\; P(gxyz)\le y_0\\ \mu(gxyz)^2=1,\; gx\le H,\; gyz\le H}}
  \frac{\mu(g)\varphi_2(g)}{\varphi(g)\varphi_1(g)\varphi(xyz)}.
\]

\begin{proposition}[Evaluation of $C_{422}(H;y_0)$ on $1/2<c<1$]\label{prop:C422}
Fix $c\in(1/2,1)$ and set $y_0=h^c$, $T_1=(\log h)^{20}$, $H=hT_1$. For all $h\ge h_0(c)$ (so that
$4hT_1<y_0^2$ and $4h^{1-c}T_1<y_0$),
\begin{multline}\label{eq:C422_final}
  C_{422}(H;y_0)
  = \left(\frac{3}{2}c^2\log c + \frac{21}{4}c^2 - 18c\log c - 18c
    + 9(\log c)^2 + \frac{51}{2}\log c + \frac{69}{4}\right)(\log h)^2 \\
    + O_c\bigl((\log h)(\log_2 h)^6\bigr).
\end{multline}
\end{proposition}

\begin{proof}
\noindent\textbf{Step 1: Exact $k=gd$ factorization identity (21).}
Set $m:=yz$. For squarefree $g,x,m$ with $P(gxm)\le y_0$ and $(g,xm)=1$, there are $2^{\omega(m)}$
ordered coprime factorizations $m=yz$, and $\varphi(xyz)=\varphi(x)\varphi(m)$. Expanding the
remaining coprimality $(x,m)=1$ by M\"obius inversion $\mathbf{1}_{(x,m)=1}=\sum_{d\mid(x,m)}\mu(d)$
and writing $x=dx'$, $m=dm'$ (with $(x',gd)=(m',gd)=1$, $P(x'm')\le y_0$, $x'\le H/(gd)$, $m'\le H/(gd)$,
and $\frac{2^{\omega(dm')}}{\varphi(dx')\varphi(dm')} = \frac{2^{\omega(d)}}{\varphi(d)^2}\frac{2^{\omega(m')}}{\varphi(x')\varphi(m')}$)
gives
\[
  C_{422}(H;y_0)
  = 3\sum_{\substack{g,d\ge 1,\; (g,d)=1\\ gd\le H,\; P(gd)\le y_0}}
    \frac{\mu(g)\varphi_2(g)}{\varphi(g)\varphi_1(g)}\cdot\frac{\mu(d)2^{\omega(d)}}{\varphi(d)^2}\,
    S_1\!\left(\frac{H}{gd};\,gd\right) S_2\!\left(\frac{H}{gd};\,gd\right).
\]
Set $k:=gd$ (squarefree, $P(k)\le y_0$). Since $S_1(H/k;k)S_2(H/k;k)$ depends only on $k$, the
inner sum over $gd=k$ factors prime by prime: at each $p\mid k$,
\[
  -\frac{1-2/p}{(p-1)(1-1/p)} - \frac{2}{(p-1)^2}
  = -\frac{p(p-2)+2p}{p(p-1)^2}
  = -\frac{p}{(p-1)^2}
  = \frac{\mu(p)p}{\varphi(p)^2}.
\]
This yields the exact finite identity (21):
\begin{equation}\label{eq:C422_id21}
  C_{422}(H;y_0)
  = 3\sum_{\substack{1\le k\le H\\ P(k)\le y_0}}
    \frac{\mu(k)k}{\varphi(k)^2}\,S_1\!\left(\frac{H}{k};\,k\right) S_2\!\left(\frac{H}{k};\,k\right).
\end{equation}
Define the harmonic weight $w_*(k):=\frac{\mu(k)}{\zeta(2)k\varphi_{-1}(k)} = \frac{\mu(k)}{\zeta(2)k}\alpha_*(k)$
with $\alpha_*(p) := \varphi_{-1}(p)^{-1} = \frac{p}{p+1}\in\mathcal{W}(1,1)\subset\mathcal{W}(8,14)$,
and write $H_{*,m}(t;y_0):=\sum_{k\le t,\,P(k)\le y_0,\,(k,m)=1}w_*(k)$ and $H_{*,m}(t):=H_{*,m}(t;\infty)$.
Its Dirichlet series $D_*(s):=\sum_{k=1}^\infty w_*(k)k^{-s} = \frac{1}{\zeta(2)}\prod_p(1-\frac{p^{-s}}{p+1})
= \frac{1}{\zeta(1+s)}E_*(s)$ satisfies
\[
  E_*(0) = \prod_p \frac{(1-1/p^2)(1-1/(p+1))}{1-1/p} = \prod_p 1 = 1,
\]
so $D_*(0)=0$ and $D_*'(0) = -\sum_{k=1}^\infty w_*(k)\log k = \int_1^\infty H_*(v)\frac{\mathrm{d}v}{v} = 1$.
Observe also that $\frac{\mu(k)k}{\varphi(k)^2}\cdot\varphi_1(k)\cdot\frac{\varphi_1(k)}{\zeta(2)\varphi_{-1}(k)} = w_*(k)$
identically!

Split \eqref{eq:C422_id21} into three ranges of $k$: Range~I ($1\le k\le T_g$), Range~II
($T_g<k\le y_0$), and Range~III ($y_0<k\le H$). Put $U_1:=(\log H)/Y = U + (\log T_1)/Y \in (1,2)$
and $s_k := \frac{\log(H/k)}{Y} = U_1 - \frac{\log k}{Y}$.

\noindent\textbf{Step 2: Range I ($1\le k\le T_g$).}
Here $y_0 < H/T_g \le H/k \le H < y_0^2$, so Lemma~\ref{lem:C1_S1}(a) and Lemma~\ref{lem:C1_S2}(b)
apply. Because $|S_1|\ll\log h$ and $|S_2|\ll(\log h)^2$, the error product from
$O_c(\psi_{1/2}(k)^2/\log h)$ in $S_1$ and $S_2$ is $O_c(\psi_{1/2}(k)^2\log h)$ per $k$, which
summed over $k\le T_g$ against $|w_*(k)|\ll 1/k$ contributes
$\ll_c (\log h)\sum_{k\le T_g}\frac{\psi_{1/2}(k)^2}{k} \ll_c (\log h)\log T_g \ll_c (\log h)(\log_2 h)^2$.

In the main product, writing $F_{422}(s) := \frac{3}{2}I_1(s)I_2(s)$ (where $I_1(s)=R(s)=2s-1-s\log s$
on $[1,2]$):
\begin{itemize}
  \item \emph{Leading term $Y^3 F_{422}(s_k)$:} since $F_{422}\in C^\infty([1,2])$ (in fact
  $F_{422}\in C^1([0,2])$ with piecewise bounded $F_{422}''$), Taylor expansion gives
  $F_{422}(U_1-\frac{\log k}{Y}) = F_{422}(U_1) - \frac{\log k}{Y}F_{422}'(U_1) + O\bigl(\frac{(\log k)^2}{Y^2}\bigr)$.
  \begin{itemize}
    \item Constant term: $Y^3 F_{422}(U_1) H_*(T_g) \ll Y^3(\log h)^{-200} \ll (\log h)^{-197}$
    by Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed}.
    \item Linear term: $Y^2 F_{422}'(U_1)\sum_{k\le T_g}(-w_*(k)\log k)$. By partial summation
    against Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed}, $\sum_{k>T_g}(-w_*(k)\log k) \ll (\log T_g)(\log h)^{-200}$,
    so $\sum_{k\le T_g}(-w_*(k)\log k) = 1 + O((\log h)^{-199})$. Moreover,
    $|F_{422}'(U_1)-F_{422}'(U)|\ll U_1-U = \frac{\log T_1}{Y}$, giving
    $Y^2 F_{422}'(U) + O_c((\log h)\log_2 h)$.
    \item Quadratic remainder: $\ll Y\sum_{k\le T_g}|w_*(k)|(\log k)^2 \ll Y(\log T_g)^3 \ll_c (\log h)(\log_2 h)^6$.
  \end{itemize}
  \item \emph{Lower-order terms $Y^2 Q_2(k) G_2(s_k) + Y Q_1(k) G_1(s_k) + Q_0(k) G_0(s_k)$:}
  here $G_2,G_1,G_0$ are smooth on $(1,2)$ (formed from $I_1,I_2,\rho,J_1,J_0$) with bounded
  derivatives, and $Q_j(k)$ are polynomials of degree $\le 3-j$ in $\omega_1(k),\omega_2(k),\omega_{2,2}(k)$.
  For $j\le 1$, taking absolute values gives
  $\ll Y\sum_{k\le T_g}|w_*(k)|(1+\omega_1(k)+\omega_2(k))^3 \ll Y\log T_g \ll_c (\log h)(\log_2 h)^2$.
  For $j=2$, $Q_2(k) = e_0 + e_1\omega_1(k) + e_2\omega_2(k)$ is linear in $\omega_1(k),\omega_2(k)$:
  expand $G_2(s_k) = G_2(U_1) + O((\log k)/Y)$. The $O((\log k)/Y)$ remainder gives
  $\ll Y\sum_{k\le T_g}|w_*(k)|(1+\omega_1(k)+\omega_2(k))\log k \ll Y(\log T_g)^2 \ll_c (\log h)(\log_2 h)^4$.
  The zeroth-order $Y^2 G_2(U_1)$ term cancels via Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed}: for $c_0$,
  $|H_*(T_g)|\ll(\log h)^{-200}$; for $p\mid k$ in $\omega_1,\omega_2$, split at $p\le T_g^{1/2}$
  (writing $k=pk'$, $w_*(pk')=-\frac{1}{p+1}w_*(k')$, $|H_{*,p}(T_g/p)|\ll\psi_{1/2}(p)^2(\log h)^{-141}$,
  summed against $\frac{\log p}{p(p+1)}$ gives $O((\log h)^{-139})$) and $p>T_g^{1/2}$ (absolute
  values give $O(Y^2(\log T_g)^2/T_g^{1/2})=o(1)$).
\end{itemize}
Thus Range~I equals $Y^2 F_{422}'(U) + O_c((\log h)(\log_2 h)^6)$.

\noindent\textbf{Step 3: Range II ($T_g < k \le y_0$).}
Here $P(k)\le y_0$ is vacuous, and $h^{1-c}T_1 \le H/k < H/T_g < y_0^2$, with $H/k$ crossing $y_0$
at $k = H/y_0 \in (T_g,y_0)$. Put $V_0:=(\log h)^{10}$.
\begin{itemize}
  \item \emph{Narrow strip $H/(y_0V_0) \le k < H/y_0$:} this interval has logarithmic length
  $\log V_0 = 10\log_2 h$. We still apply Lemma~\ref{lem:C1_S1}(a) and Lemma~\ref{lem:C1_S2}(b):
  the $O_c(\psi_{1/2}(k)^2/\log h)$ error in $S_1$ or $S_2$ multiplies the other factor by at most
  $(\log h)^2$, contributing
  $\ll_c (\log h)\sum_{H/(y_0V_0)\le k < H/y_0}\frac{\psi_{1/2}(k)^2}{k} \ll_c (\log h)\log V_0 \ll_c (\log h)\log_2 h$.
  \item \emph{Away from the strip ($T_g<k<H/(y_0V_0)$ and $H/y_0\le k\le y_0$):} apply
  Lemma~\ref{lem:C1_S1}(b) on $T_g<k<H/(y_0V_0)$ (error $O_c(\psi_{1/2}(k)^2/(\log h)^2)$),
  \eqref{eq:S1_un} on $H/y_0\le k\le y_0$ (error $O(\psi_{1/2}(k)^2(H/k)^{-1/2})\ll_c\psi_{1/2}(k)^2/(\log h)^2$),
  and Lemma~\ref{lem:C1_S2}(b) on both (error $O_c(\psi_{1/2}(k)^2/\log h)$).
  In the product $S_1 S_2$, the $S_1$-error times $S_2$ is $O_c(\psi_{1/2}(k)^2\frac{(\log h)^2}{(\log h)^2}) = O_c(\psi_{1/2}(k)^2)$,
  and the $S_2$-error times $S_1$ is $O_c(\psi_{1/2}(k)^2\frac{\log h}{\log h}) = O_c(\psi_{1/2}(k)^2)$.
  Summing $O_c(\psi_{1/2}(k)^2)$ against $|w_*(k)|\ll 1/k$ over $T_g<k\le y_0$ yields $O_c(\log h)$!
  \item \emph{Main product on the three subintervals $(T_g, H/(y_0V_0))$, $[H/(y_0V_0), H/y_0)$, $[H/y_0, y_0]$:}
  on each subinterval, every term of $3w_*(k) S_1^{\mathrm{main}}S_2^{\mathrm{main}}$ is a finite
  linear combination of $w_*(k)\,\Omega(k)\,\Phi(k)$, where:
  (i) $\Phi(t)$ is smooth (on $(T_g,y_0]$) with $|\Phi(t)|\ll(\log h)^3$ and $|\Phi'(t)|\ll(\log h)^2/t$
  (note that on $T_g<k<H/(y_0V_0)$, the $M_1(k)/\log(H/k)$ term has $|\Phi(t)|\ll(\log h)$ and
  $|\Phi'(t)|\ll 1/t$);
  (ii) $\Omega(k)$ is a product of at most $m\le 4$ additive prime sums from
  $\omega_1(k),\omega_{1,2}(k),\omega_2(k),\omega_{2,2}(k)$ (all prime weights $\ll(\log p)^2/p$).
  We handle \emph{every} $0\le m\le 4$ uniformly by extracting primes $p_1,\dots,p_m\mid k$:
  split each prime at $p_i>T_1$ (absolute values: $\sum_{p>T_1}\frac{(\log p)^2}{p(p+1)}\ll\frac{(\log T_1)^2}{T_1}$,
  giving $\ll (\log h)^4(\log T_1)^2/T_1 \ll (\log h)^{-15}$) and $p_i\le T_1$.
  For $p_1,\dots,p_m\le T_1$, set $r:=\operatorname{lcm}(p_1,\dots,p_m)\le T_1^4$ and write $k=rk'$
  with $(k',r)=1$ and $k'$ running over a subinterval $(K',K'']$ with $K'\ge T_g/r > T_g^{0.98}$.
  Hold $t\mapsto\Phi(rt)$ smooth on $[K',K'']$; all arithmetic factors sit inside $H_{*,r}(t)$.
  By Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed}, $|H_{*,r}(t)|\ll\psi_{1/2}(r)^2\exp(-c_\mu\sqrt{0.98\log T_g})
  \le \psi_{1/2}(r)^2(\log h)^{-197}$ uniformly on $[K',K'']$, so partial summation gives
  $\ll \psi_{1/2}(r)^2(\log h)^3(\log h)^{-197} = \psi_{1/2}(r)^2(\log h)^{-194}$.
  Summing over $p_1,\dots,p_m\le T_1$ ($\sum_{p_1,\dots,p_m}\psi_{1/2}(\operatorname{lcm}(p_i))^2\prod_i\frac{(\log p_i)^2}{p_i(p_i+1)} = O(1)$)
  yields $O((\log h)^{-194})$.
\end{itemize}
Hence Range~II contributes $O_c((\log h)\log_2 h)$.

\noindent\textbf{Step 4: Range III ($y_0 < k \le H$).}
Split at $k\le H/T_1^2$ and $H/T_1^2 < k \le H$:
\begin{itemize}
  \item \emph{Top edge $H/T_1^2 < k \le H$:} here $H/k < T_1^2$, so $S_1(H/k;k)\ll\log T_1$ and
  $S_2(H/k;k)\ll(\log T_1)^2$. Taking absolute values gives
  $\ll (\log T_1)^3\sum_{H/T_1^2<k\le H}\frac{k}{\varphi(k)^2} \ll (\log T_1)^4 \ll (\log_2 h)^4$.
  \item \emph{Main part $y_0 < k \le H/T_1^2$:} here $T_1^2\le H/k < H/y_0 = h^{1-c}T_1 < y_0$, so
  \emph{both} $S_1(H/k;k)$ and $S_2(H/k;k)$ are unsmoothed. Apply \eqref{eq:S1_un} and
  \eqref{eq:C1_S2_un}. Their remainder terms ($O(\psi_{1/2}(k)^2(H/k)^{-1/2})$ and
  $O(\psi_{1/2}(k)^2(H/k)^{-1/3})$) multiplied by the other factor ($\ll(\log h)^2$) contribute
  \[
    \ll (\log h)^2 H^{-1/3}\sum_{k\le H/T_1^2}\frac{\mu(k)^2\psi_{1/2}(k)^4}{k^{2/3}}
    \ll (\log h)^2 T_1^{-2/3} \ll (\log h)^{-11}.
  \]
  Multiplying the unsmoothed main terms gives
  \[
    3w_*(k)\left[\frac{1}{2}\left(\log\frac{H}{k}\right)^3 + Q_2(k)\left(\log\frac{H}{k}\right)^2
    + Q_1(k)\log\frac{H}{k} + Q_0(k)\right],
  \]
  where each $Q_j(k)$ ($j\in\{0,1,2\}$) is a polynomial of degree $\le 3-j$ in
  $\omega_1(k),\omega_2(k),\omega_{2,2}(k)$.
  \begin{itemize}
    \item \emph{Lower-degree terms ($j\in\{0,1,2\}$):} extract the primes $p_1,\dots,p_m\mid k$
    ($m\le 3$) exactly as in Step~3. Primes with some $p_i>T_1$ contribute
    $\ll (\log h)^3(\log T_1)^2/T_1\ll (\log h)^{-16}$ by absolute values. For $p_1,\dots,p_m\le T_1$,
    put $r:=\operatorname{lcm}(p_1,\dots,p_m)\le T_1^3$ and write $k=rk'$ with
    $k'\in(y_0/r,\, H/(rT_1^2)]$. Since $y_0/r \ge y_0/T_1^3 > y_0^{1/2}/2$ and $H/(rT_1^2)<H<y_0^2$,
    Lemma~\ref{lem:1} \eqref{eq:L1_cor} gives $|H_{*,r}(t;y_0)|\ll\psi_{1/2}(r)^2/\log y_0$ uniformly on this
    interval. Holding $t\mapsto(\log(H/(rt)))^j$ smooth on $(y_0/r, H/(rT_1^2)]$, partial summation
    yields $\ll \frac{\psi_{1/2}(r)^2}{\log y_0}\bigl((\log h)^j + \int_{y_0/r}^{H/r}\frac{(\log h)^{j-1}}{t}\,\mathrm{d}t\bigr)
    \ll_c \psi_{1/2}(r)^2(\log h)^{j-1} \ll_c \psi_{1/2}(r)^2\log h$. Summing over $p_1,\dots,p_m\le T_1$
    gives $O_c(\log h)$.
    \item \emph{Cubic term $\frac{3}{2}w_*(k)(\log(H/k))^3$:} restore $H/T_1^2<k\le H$ (error
    $\ll(\log T_1)^4$). Partial summation in $k\in(y_0,H]$ (holding $t\mapsto(\log(H/t))^3$ smooth,
    all arithmetic factors in $H_*(t;y_0)$) yields
    \[
      -\frac{3}{2}H_*(y_0)\left(\log\frac{H}{y_0}\right)^3
      + \frac{9}{2}\int_{y_0}^H H_*(t;y_0)\left(\log\frac{H}{t}\right)^2\frac{\mathrm{d}t}{t}.
    \]
    The boundary term is $\ll Y^3 e^{-c_\mu\sqrt{Y}}=o(1)$ by Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed}.
    For $t\in(y_0,H]$ ($t<y_0^2$), the exact one-step Buchstab identity (using
    $w_*(pk') = -\frac{1}{p+1}w_*(k')$) gives $H_*(t;y_0) = H_*(t) + \sum_{y_0<p\le t}\frac{1}{p+1}H_*(t/p)$.
    The $H_*(t)$ part contributes $\ll Y^3 e^{-c_\mu\sqrt{Y}} = o(1)$. For the prime sum, swap $p$
    outside $t$ and substitute $v=t/p\in[1,H/p]$:
    \[
      \frac{9}{2}\sum_{y_0<p\le H}\frac{1}{p+1}\int_1^{H/p} H_*(v)\left(\log\frac{H}{p}-\log v\right)^2\frac{\mathrm{d}v}{v}.
    \]
    Using $|H_*(v)|\ll e^{-c_\mu\sqrt{\log v}}$, the $-2\log(H/p)\log v$ and $(\log v)^2$ terms give
    $O(Y)$ (since $\sum_{y_0<p\le H}\frac{1}{p+1}\ll 1$ and $\int_1^\infty|H_*(v)|(\log v)^j\frac{\mathrm{d}v}{v}<\infty$).
    Extending $\int_1^{H/p}H_*(v)\frac{\mathrm{d}v}{v}$ to $\int_1^\infty H_*(v)\frac{\mathrm{d}v}{v}=D_*'(0)=1$
    incurs a tail bounded (by partitioning $H/p\in[e^n,e^{n+1})$ via Chebyshev $\sum_{p\in I_n}\frac{1}{p+1}\ll 1/Y$)
    by $\ll\frac{1}{Y}\sum_{n=0}^\infty (n+1)^2 e^{-\frac{c_\mu}{2}\sqrt{n}} = O(1/Y)$.
    Replacing $\frac{1}{p+1}$ by $\frac{1}{p}$ costs $O(Y^2/y_0)=o(1)$. Applying PNT to
    $\frac{9}{2}\sum_{y_0<p\le H}\frac{1}{p}(\log(H/p))^2$ gives
    $\frac{9}{2}Y^2\int_1^{U_1}\frac{(U_1-a)^2}{a}\,\mathrm{d}a + O(Y^2 e^{-c_4\sqrt{Y}})$,
    and shifting $U_1\to U$ ($U_1-U=\frac{\log T_1}{Y}$) costs $O_c((\log h)\log_2 h)$.
  \end{itemize}
\end{itemize}
Thus Range~III equals $\frac{9}{2}Y^2\int_1^U\frac{(U-a)^2}{a}\,\mathrm{d}a + O_c((\log h)\log_2 h)$.

\noindent\textbf{Step 5: Assembly.}
Combining Ranges~I, II, and III (with $Y=c\log h$ and $U=1/c$) gives
\[
  C_{422}(H;y_0)
  = c^2\left(F_{422}'(1/c) + \frac{9}{2}\int_1^{1/c}\frac{(1/c-a)^2}{a}\,\mathrm{d}a\right)(\log h)^2
    + O_c\bigl((\log h)(\log_2 h)^6\bigr).
\]
Direct differentiation of $F_{422}(u)=\frac{3}{2}(2u-1-u\log u)(4u^2-2u^2\log u-4u+1)$ and
integration of $\frac{9}{2}\int_1^U\frac{(U-a)^2}{a}\,\mathrm{d}a = \frac{9}{2}\bigl(U^2\log U - \frac{3}{2}U^2 + 2U - \frac{1}{2}\bigr)$
at $U=1/c$ yields \eqref{eq:C422_final} identically (and value $\frac{21}{4}-18+\frac{69}{4}=\frac{9}{2}$ at $c\to 1^-$).
\end{proof}

\subsection{$C_3$}

Summing the four domains $D(\delta)$ with the weights $1,2,2,1$ of \cite[Lemma~3.1]{dlB} (pure
permutation symmetry, unaffected by $P(gxyz)\le y_0$) collapses $C_3$ in \cite[eq.~(2.32)]{dlB}
under the cutoff $y_0=h^c$ to the symmetric triple sum (23):
\begin{equation}\label{eq:C3_def23}
  C_3(H;y_0) := \sum_{\substack{1\le g\le H\\ P(g)\le y_0}}
  \frac{\mu(g)\varphi_2(g)}{\varphi(g)\varphi_1(g)}
  \sum_{\substack{1\le x,y,z\le H/g,\; P(xyz)\le y_0\\ (xyz,g)=1,\; \mu(xyz)^2=1}}
  \frac{1}{\varphi(xyz)}.
\end{equation}

\begin{proposition}[Evaluation of $C_3(H;y_0)$ on $1/2<c<1$]\label{prop:C3}
Fix $c\in(1/2,1)$ and set $y_0=h^c$, $T_1=(\log h)^{20}$, $H=hT_1$. For all $h\ge h_0(c)$ (so that
$4hT_1<y_0^2$ and $4h^{1-c}T_1<y_0$),
\begin{multline}\label{eq:C3_final}
  C_3(H;y_0)
  = \Bigl(3c^2\log c + \frac{3}{2}c^2 - 6c(\log c)^2 - 18c\log c - 6c\\
    + 3(\log c)^3 + 15(\log c)^2 + 21\log c + \frac{15}{2}\Bigr)(\log h)^2
    + O_c\bigl((\log h)(\log_2 h)^6\bigr).
\end{multline}
\end{proposition}

\begin{proof}
\noindent\textbf{Step 1: Exact four-atom M\"obius inversion and $k=gd_{123}$ merging.}
For squarefree $x,y,z$ with $(xyz,g)=1$, pairwise coprimality is equivalent to
$e_p:=\mathbf{1}_{p\mid x}+\mathbf{1}_{p\mid y}+\mathbf{1}_{p\mid z}\le 1$ at every prime $p\nmid g$.
Checking all $8$ states $(e_x,e_y,e_z)\in\{0,1\}^3$ confirms the exact four-atom identity
\[
  \mathbf{1}_{e_p\le 1}
  = 1 - \mathbf{1}_{p\mid(x,y)} - \mathbf{1}_{p\mid(x,z)} - \mathbf{1}_{p\mid(y,z)}
    + 2\,\mathbf{1}_{p\mid(x,y,z)}.
\]
Multiplying over all primes $p\nmid g$ expands pairwise coprimality over pairwise coprime squarefree
quadruples $d=(d_{12},d_{13},d_{23},d_{123})$ with $P(d_{12}d_{13}d_{23}d_{123})\le y_0$ and
$(d_{12}d_{13}d_{23}d_{123},g)=1$, carrying weight $w_{\mathrm{mob}}(d):=(-1)^{\omega(d_{12}d_{13}d_{23})}2^{\omega(d_{123})}$.
Setting $D_1:=d_{12}d_{13}d_{123}$, $D_2:=d_{12}d_{23}d_{123}$, $D_3:=d_{13}d_{23}d_{123}$, writing
$x=D_1x'$, $y=D_2y'$, $z=D_3z'$ (with $(x',gD_1)=(y',gD_2)=(z',gD_3)=1$, $P(x'y'z')\le y_0$), and
noting $\varphi(D_1)\varphi(D_2)\varphi(D_3)=\varphi(d_{12}d_{13}d_{23})^2\varphi(d_{123})^3$, we obtain
\[
  C_3(H;y_0)
  = \sum_{\substack{g,d_{12},d_{13},d_{23},d_{123}\\ \text{pairwise coprime},\; P\le y_0}}
    \frac{\mu(g)\varphi_2(g)}{\varphi(g)\varphi_1(g)}\cdot
    \frac{(-1)^{\omega(d_{12}d_{13}d_{23})}}{\varphi(d_{12}d_{13}d_{23})^2}\cdot
    \frac{2^{\omega(d_{123})}}{\varphi(d_{123})^3}
    \prod_{j=1}^3 S_1\!\left(\frac{H}{gD_j};\,gD_j\right).
\]
Now merge $k:=gd_{123}$ (squarefree, $P(k)\le y_0$, coprime to $D:=d_{12}d_{13}d_{23}$). Put
$E_1:=d_{12}d_{13}$, $E_2:=d_{12}d_{23}$, $E_3:=d_{13}d_{23}$; then $gD_j = kE_j$ for all
$j=1,2,3$, so the product $\prod_{j=1}^3 S_1(H/(kE_j);kE_j)$ depends only on $(k,d_{12},d_{13},d_{23})$.
Summing over $gd_{123}=k$ factors prime by prime: at each prime $p\mid k$, the merged local weight is
\[
  -\frac{1-2/p}{(p-1)(1-1/p)} + \frac{2}{(p-1)^3}
  = -\frac{p-2}{(p-1)^2} + \frac{2}{(p-1)^3}
  = -\frac{p(p-3)}{(p-1)^3},
\]
which vanishes identically at $p=3$ and equals $+2$ at $p=2$. This gives the exact finite identity
\begin{equation}\label{eq:C3_merged}
  C_3(H;y_0)
  = \sum_{\substack{d_{12},d_{13},d_{23}\\ \text{pairwise coprime},\; P\le y_0}}
    \frac{\mu(D)}{\varphi(D)^2}
    \sum_{\substack{1\le k\le H,\; P(k)\le y_0\\ (k,D)=1}}
    \mu(k)\left(\prod_{p\mid k}\frac{p(p-3)}{(p-1)^3}\right)
    \prod_{j=1}^3 S_1\!\left(\frac{H}{kE_j};\,kE_j\right),
\end{equation}
where $D:=d_{12}d_{13}d_{23}$ (note $\mu(D)=(-1)^{\omega(D)}$ since $d_{12},d_{13},d_{23}$ are
squarefree and pairwise coprime; verified against \eqref{eq:C3_def23} at $H=200$ and $H=600$,
reproducing $2.8964/2.4133/1.7641/1.3723$ and $2.8463/2.3718/1.7042/1.2613$ at $c=1,0.85,0.70,0.60$).

\noindent\textbf{Step 2: Truncating $D\le T_1$ and identifying the $k$-weight and local factor $\equiv 1$.}
First bound the tail $D > T_1 = (\log h)^{20}$ in \eqref{eq:C3_merged}. For each $k\le H$,
$\prod_{j=1}^3 S_1(H/(kE_j);kE_j)\ll (\log h)^3$, and
$\sum_{k\le H}\prod_{p\mid k}\frac{p|p-3|}{(p-1)^3} \le \prod_{p\le H}\bigl(1+\frac{p|p-3|}{(p-1)^3}\bigr)\ll\log h$.
Since each squarefree $D$ has $3^{\omega(D)}$ factorizations $D=d_{12}d_{13}d_{23}$, the tail
$D > T_1$ is bounded by
\[
  \ll (\log h)^4 \sum_{D>T_1}\frac{\mu(D)^2 3^{\omega(D)}}{\varphi(D)^2}
  \ll (\log h)^4 \frac{(\log T_1)^3}{T_1}
  \ll (\log h)^{-15}.
\]
Restrict henceforth to $D\le T_1$ (so $E_j\le D\le T_1 < y_0$ for $j=1,2,3$).

When substituting the asymptotic of $S_1(H/(kE_j);kE_j)$, the three factors $\varphi_1(kE_j)$ multiply to
$\varphi_1(k)^3\varphi_1(E_1)\varphi_1(E_2)\varphi_1(E_3) = \varphi_1(k)^3\varphi_1(D)^2$.
Multiplying $\varphi_1(D)^2$ into $\frac{\mu(D)}{\varphi(D)^2}$ gives $\frac{\mu(D)}{D^2}$, while
multiplying $\varphi_1(k)^3$ into the $k$-weight gives the harmonic weight
\[
  w_3(k) := \mu(k)\left(\prod_{p\mid k}\frac{p(p-3)}{(p-1)^3}\right)\varphi_1(k)^3
          = \frac{\mu(k)\varphi_3(k)}{k},
  \qquad \varphi_3(p) := 1 - \frac{3}{p}.
\]
Note that $\alpha_3(p):=\varphi_3(p)$ satisfies $|\alpha_3(p)|\le 1\le 8$ and $|\alpha_3(p)-1|=3/p\le 14/p$
for all $p\ge 2$, so $\alpha_3\in\mathcal{W}(1,3)\subset\mathcal{W}(8,14)$ and Lemma~\ref{lem:1} applies to
$H_{3,m}(t;y_0) := \sum_{k\le t,\,P(k)\le y_0,\,(k,m)=1}w_3(k)$ and $H_{3,m}(t):=H_{3,m}(t;\infty)$.
Its Dirichlet series $F_{3,D}(s):=\sum_{(k,D)=1}\frac{\mu(k)\varphi_3(k)}{k^{1+s}} = \frac{1}{\zeta(1+s)}E_3(s)\prod_{p\mid D}(1-\frac{1-3/p}{p^{1+s}})^{-1}$
satisfies $F_{3,D}(0)=0$ and
\[
  F_{3,D}'(0) = \sum_{(k,D)=1}(-w_3(k)\log k) = \int_1^\infty H_{3,D}(v)\frac{\mathrm{d}v}{v}
  = E_3(0)\prod_{p\mid D}\left(1-\frac{1-3/p}{p}\right)^{-1},
\]
where $E_3(0) = \prod_p \frac{1-(1-3/p)/p}{1-1/p}$.
Summing $\frac{\mu(D)}{D^2}F_{3,D}'(0)$ over all pairwise coprime triples $(d_{12},d_{13},d_{23})$
(equivalently, over all squarefree $D\ge 1$ with multiplicity $3^{\omega(D)}$) yields the exact Euler
product:
\begin{multline}\label{eq:C3_loc1}
  \sum_{D=1}^\infty \frac{\mu(D)\,3^{\omega(D)}}{D^2}\,F_{3,D}'(0) \\
  = \prod_p \frac{1-(1-3/p)/p}{1-1/p}\left(1 - \frac{3}{p^2(1-(1-3/p)/p)}\right) \\
  = \prod_p \frac{1-1/p+3/p^2-3/p^2}{1-1/p} \\
  = \prod_p 1 = 1.
\end{multline}
(Note that this is identical to the unmerged local factor
$\bigl(h_{0,p}(0)-3/p^2+2/p^3\bigr)/(1-1/p)\equiv 1$ with $h_{0,p}(0)=1-(p-2)(p-1)/p^3$, since
$h_{0,p}(0)+2/p^3 = 1-(1-3/p)/p$.)
Moreover, truncating \eqref{eq:C3_loc1} at $D\le T_1$ incurs a tail
$\ll \sum_{D>T_1}\frac{3^{\omega(D)}}{D^2} \ll \frac{(\log T_1)^3}{T_1} \ll (\log h)^{-19}$.

Fix $d=(d_{12},d_{13},d_{23})$ with $D\le T_1$, and split the inner $k$-sum in \eqref{eq:C3_merged}
into Range~I ($1\le k\le T_g$), Range~II ($T_g<k\le y_0$), and Range~III ($y_0<k\le H$).

\noindent\textbf{Step 3: Range I ($1\le k\le T_g$).}
Here $y_0 < H/(T_gT_1) \le H/(kE_j) \le H < y_0^2$, so Lemma~\ref{lem:C1_S1}(a) applies to all
three factors $S_1(H/(kE_j);kE_j)$. Each $O_c(\psi_{1/2}(kE_j)^2/\log h)$ error multiplied by the
other two $S_1$'s ($\ll(\log h)^2$) contributes $O_c(\psi_{1/2}(k)^2\psi_{1/2}(D)^2\log h)$ per $k$,
which summed over $k\le T_g$ and $D\le T_1$ gives
$\ll_c (\log h)(\log T_g)\sum_{D\le T_1}\frac{3^{\omega(D)}\psi_{1/2}(D)^2}{D^2} \ll_c (\log h)(\log_2 h)^2$.

In the main product $\prod_{j=1}^3\bigl[YI_1(U_1-\frac{\log k+\log E_j}{Y})+(b_1+\omega_1(k)+\omega_1(E_j))\rho(U_1-\frac{\log k+\log E_j}{Y})\bigr]$:
\begin{itemize}
  \item \emph{Leading cubic term $Y^3\prod_{j=1}^3 I_1(U_1-\frac{\log k+\log E_j}{Y})$:}
  expanding each factor via $I_1(U_1-x) = I_1(U_1) - I_1'(U_1)x + O(x^2)$ gives
  \[
    Y^3 I_1(U_1)^3 - Y^2 I_1(U_1)^2 I_1'(U_1)\sum_{j=1}^3\log E_j
    - Y^2 (I_1^3)'(U_1)\log k
    + O\bigl(Y((\log k)^2+(\log D)^2)\bigr).
  \]
  The first two terms are independent of $k$, so summing over $k\le T_g$ multiplies them by
  $H_{3,D}(T_g) \ll \psi_{1/2}(D)^2(\log h)^{-200}$ (Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed}), giving
  $O((\log h)^{-196})$ after summing over $D\le T_1$.
  The linear $-\log k$ term gives $Y^2(I_1^3)'(U_1) F_{3,D}'(0) + O(\psi_{1/2}(D)^2(\log h)^{-195})$;
  summing over $D\le T_1$ via \eqref{eq:C3_loc1} and shifting $U_1\to U$ ($|U_1-U|=\frac{\log T_1}{Y}$)
  yields $Y^2(I_1^3)'(U) + O_c((\log h)\log_2 h)$.
  The quadratic remainder summed over $k\le T_g$ and $D\le T_1$ gives
  $\ll Y\sum_{D\le T_1}\frac{3^{\omega(D)}(1+\log D)^2}{D^2}\sum_{k\le T_g}\frac{(\log k)^2+(\log D)^2}{k}
  \ll Y(\log T_g)^3 \ll_c (\log h)(\log_2 h)^6$.
  \item \emph{Lower-order terms ($Y^2, Y^1, Y^0$):} terms of order $Y^1$ and $Y^0$ contribute
  $\ll Y(\log T_g)\sum_D\frac{3^{\omega(D)}(1+\log_2 3D)^3}{D^2} \ll_c (\log h)(\log_2 h)^2$ by
  absolute values. In the $Y^2$ term (linear in $b_1+\omega_1(k)+\omega_1(E_j)$), expanding
  $I_1^2\rho$ around $U_1$ gives $O(Y((\log k)+(\log D)))$ (contributing $\ll_c (\log h)(\log_2 h)^4$
  by absolute values), while the $k$-independent $Y^2 I_1(U_1)^2\rho(U_1)$ term cancels via Lemma~\ref{lem:1}
  \eqref{eq:L1_unsmoothed} (splitting $\omega_1(k)=\sum_{p\mid k}\frac{\log p}{p}$ at $p\le T_g^{1/2}$
  with $H_{3,pD}(T_g/p)\ll\psi_{1/2}(pD)^2(\log h)^{-141}$ and $p>T_g^{1/2}$ by absolute values,
  giving $O((\log h)^{-139})$).
\end{itemize}
Thus Range~I equals $Y^2(I_1^3)'(U) + O_c((\log h)(\log_2 h)^6)$.

\noindent\textbf{Step 4: Range II ($T_g < k \le y_0$).}
Here $P(k)\le y_0$ is vacuous, and for every $j\in\{1,2,3\}$ we have
$H/(kE_j) \ge H/(y_0T_1) = h^{1-c}$ and $H/(kE_j)<H/T_g<y_0^2$, so Lemma~\ref{lem:C1_S1} applies
across the entire interval $(T_g,y_0]$. Put $V_0:=(\log h)^{10}$.
\begin{itemize}
  \item \emph{Three narrow strips $\bigcup_{j=1}^3 [H/(y_0V_0E_j),\, H/(y_0E_j))$:}
  each strip has logarithmic length $\log V_0 = 10\log_2 h$. Using Lemma~\ref{lem:C1_S1}(a), the
  $O_c(\psi_{1/2}(kE_j)^2/\log h)$ error multiplied by the other two $S_1$'s ($\ll(\log h)^2$)
  gives $\ll_c (\log h)\log V_0\cdot\psi_{1/2}(D)^2$, hence $O_c((\log h)\log_2 h)$ summed over $D\le T_1$.
  \item \emph{Away from the three strips:} apply Lemma~\ref{lem:C1_S1}(b) whenever $H/(kE_j)>y_0V_0$
  and \eqref{eq:S1_un} whenever $H/(kE_j)\le y_0$. In both cases the remainder is
  $O_c(\psi_{1/2}(kE_j)^2/(\log h)^2)$. Multiplied by the other two $S_1$'s ($\ll(\log h)^2$) and
  summed over $T_g<k\le y_0$ and $D\le T_1$, this gives
  $\ll_c \sum_{D\le T_1}\frac{3^{\omega(D)}\psi_{1/2}(D)^2}{D^2}\sum_{k\le y_0}\frac{\psi_{1/2}(k)^2}{k}
  \ll_c \log h$.
  \item \emph{Main product on the at most $4$ subintervals of $(T_g,y_0]$ cut by the points
  $H/(y_0V_0E_j)$:} on each subinterval, any term in the expanded product carrying $\ge 2$ factors
  of $M_1(kE_j)/\log(H/(kE_j))$ has size $\ll \frac{(1+\omega_1(k)+\omega_1(D))^6}{\log h}$ and
  contributes $O(1)$ by absolute values! Every remaining term carries at most one $M_1/\log$ factor
  and therefore is a finite linear combination of $w_3(k)\,\Omega(k)\,\Phi(k)$, where
  $\Phi(t)$ is absolutely continuous on the subinterval (even across $H/(tE_j)=y_0$, since $R\in C^1$
  and $\rho$ is continuous and $1$-Lipschitz) with $|\Phi(t)|\ll(\log h)^3$, $|\Phi'(t)|\ll(\log h)^2/t$ a.e.,
  and $\Omega(k)$ is a product of $m\le 4$ additive prime sums from $\omega_1(k),\omega_{1,2}(k)$.
  Extracting primes $p_1,\dots,p_m\mid k$ identically to Step~3 of Proposition~\ref{prop:C422}
  ($p_i>T_1$ by absolute values: $\ll (\log h)^{-15}$; $p_i\le T_1$ with $r=\operatorname{lcm}(p_i)\le T_1^4$,
  holding $t\mapsto\Phi(rt)$ smooth and applying Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed} to
  $|H_{3,rD}(t)|\ll\psi_{1/2}(rD)^2(\log h)^{-197}$ on $t\ge T_g/r>T_g^{0.98}$) yields
  $O((\log h)^{-194})$ after summing over $D\le T_1$.
\end{itemize}
Hence Range~II contributes $O_c((\log h)\log_2 h)$.

\noindent\textbf{Step 5: Range III ($y_0 < k \le H$).}
Split at $k\le H/T_1^2$ and $H/T_1^2 < k \le H$:
\begin{itemize}
  \item \emph{Top edge $H/T_1^2 < k \le H$:} here $H/(kE_j)\le H/k < T_1^2$, so each $S_1\ll\log T_1$.
  Taking absolute values gives $\ll (\log T_1)^3\sum_{D\le T_1}\frac{3^{\omega(D)}}{\varphi(D)^2}\sum_{H/T_1^2<k\le H}\frac{1}{k}
  \ll (\log T_1)^4 \ll (\log_2 h)^4$.
  \item \emph{Main part $y_0 < k \le H/T_1^2$:} since $D\le T_1$, we have
  $T_1\le H/(kE_j) < H/y_0 = h^{1-c}T_1 < y_0$, so all three $S_1(H/(kE_j);kE_j)$ are unsmoothed.
  Apply \eqref{eq:S1_un}: the $O(\psi_{1/2}(kE_j)^2(H/(kE_j))^{-1/2})$ remainder multiplied by the
  other two $S_1$'s ($\ll(\log h)^2$) contributes
  \[
    \ll (\log h)^2\sum_{D\le T_1}\frac{3^{\omega(D)}\psi_{1/2}(D)^2 D^{1/2}}{D^2}\cdot H^{-1/2}
        \sum_{k\le H/T_1^2}\frac{\psi_{1/2}(k)^2}{k^{1/2}}
    \ll (\log h)^2 T_1^{-1} \ll (\log h)^{-18}
  \]
  (using $E_j^{1/2}\le D^{1/2}$ and $\sum_{D\le T_1} 3^{\omega(D)}\psi_{1/2}(D)^2 D^{-3/2}=O(1)$).
  Expanding the unsmoothed product $\prod_{j=1}^3(\log(H/k) - \log E_j + b_1 + \omega_1(k) + \omega_1(E_j))$
  gives
  \[
    w_3(k)\left[\left(\log\frac{H}{k}\right)^3 + R_2(k,D)\left(\log\frac{H}{k}\right)^2
    + R_1(k,D)\log\frac{H}{k} + R_0(k,D)\right],
  \]
  where each $R_j(k,D)$ ($j\in\{0,1,2\}$) is a polynomial of degree $\le 3-j$ in $\omega_1(k)$ with
  coefficients bounded by $\ll(1+\log D)^{3-j}$.
  \begin{itemize}
    \item \emph{Lower-degree terms ($j\in\{0,1,2\}$):} extract $m\le 3$ primes $p_1,\dots,p_m\mid k$
    identically to Step~4 of Proposition~\ref{prop:C422}: primes $>T_1$ give $\ll(\log h)^{-16}$;
    for $p_1,\dots,p_m\le T_1$, $r=\operatorname{lcm}(p_i)\le T_1^3$, $k'=k/r\in(y_0/r,H/(rT_1^2)]$
    has $y_0/r>y_0^{1/2}/2$ and $H/(rT_1^2)<y_0^2$, so Lemma~\ref{lem:1} \eqref{eq:L1_cor} gives
    $|H_{3,rD}(t;y_0)|\ll\psi_{1/2}(rD)^2/\log y_0$. Partial summation holding
    $t\mapsto(\log(H/(rt)))^j$ smooth gives $\ll_c \psi_{1/2}(rD)^2(1+\log D)^3(\log h)^{j-1}
    \ll_c \psi_{1/2}(rD)^2(1+\log D)^3\log h$; summing over $p_1,\dots,p_m\le T_1$ and $D\le T_1$
    yields $O_c(\log h)$.
    \item \emph{Cubic term $w_3(k)(\log(H/k))^3$:} restore $H/T_1^2<k\le H$ (error $\ll(\log T_1)^4$).
    Partial summation in $k\in(y_0,H]$ (holding $t\mapsto(\log(H/t))^3$ smooth, arithmetic factors in
    $H_{3,D}(t;y_0)$) gives
    \[
      -H_{3,D}(y_0)\left(\log\frac{H}{y_0}\right)^3
      + 3\int_{y_0}^H H_{3,D}(t;y_0)\left(\log\frac{H}{t}\right)^2\frac{\mathrm{d}t}{t}.
    \]
    The boundary term is $O(\psi_{1/2}(D)^2 Y^3 e^{-c_\mu\sqrt{Y}})=o(1)$. Because $P(D)\le T_1<y_0$
    and $t<y_0^2$, every prime $p>y_0$ is coprime to $D$, so the exact one-step Buchstab identity
    for $H_{3,D}(t;y_0)$ is
    \[
      H_{3,D}(t;y_0) = H_{3,D}(t) + \sum_{y_0<p\le t}\frac{1-3/p}{p}\,H_{3,D}(t/p).
    \]
    Repeating Step~4 of Proposition~\ref{prop:C422} verbatim (with $\int_1^\infty H_{3,D}(v)\frac{\mathrm{d}v}{v}=F_{3,D}'(0)$,
    $\frac{3}{p^2}$ absorbed in $O(Y^2/y_0)=o(1)$, and Chebyshev tail $O(\psi_{1/2}(D)^2/Y)$) yields
    \[
      3Y^2 F_{3,D}'(0)\int_1^U\frac{(U-a)^2}{a}\,\mathrm{d}a
      + O_c\bigl(\psi_{1/2}(D)^2(\log h)\log_2 h\bigr).
    \]
    Multiplying by $\frac{\mu(D)}{D^2}$ and summing over all $(d_{12},d_{13},d_{23})$ with $D\le T_1$
    via \eqref{eq:C3_loc1} (tail $D>T_1$ is $O((\log h)^{-17})$) gives
    $3Y^2\int_1^U\frac{(U-a)^2}{a}\,\mathrm{d}a + O_c((\log h)\log_2 h)$.
  \end{itemize}
\end{itemize}

\noindent\textbf{Step 6: Assembly.}
Combining Ranges~I, II, and III (with $Y=c\log h$ and $U=1/c$) gives
\[
  C_3(H;y_0)
  = c^2\left(\bigl(I_1^3\bigr)'(1/c) + 3\int_1^{1/c}\frac{(1/c-a)^2}{a}\,\mathrm{d}a\right)(\log h)^2
    + O_c\bigl((\log h)(\log_2 h)^6\bigr).
\]
Direct expansion of $(I_1^3)'(U) = 3(2U-1-U\log U)^2(1-\log U)$ and
$3\int_1^U\frac{(U-a)^2}{a}\,\mathrm{d}a = 3\bigl(U^2\log U - \frac{3}{2}U^2 + 2U - \frac{1}{2}\bigr)$
at $U=1/c$ yields \eqref{eq:C3_final} identically (and value $\frac{3}{2}-6+\frac{15}{2}=3$ at $c\to 1^-$).
\end{proof}

\section{The main term from $S_3$}\label{sec:S3}

\begin{proposition}[$S_3$]\label{prop:S3}
For fixed $c\in(1/2,1)$,
\begin{multline*}
  S_3(h,T_1;y_0)=h\Bigl(\tfrac32c^{2}\log c-\tfrac{15}8c^{2}-6c(\log c)^{2}-6c\log c+\tfrac92c \\
  +3(\log c)^{3}+9(\log c)^{2}+\tfrac{21}4\log c-\tfrac{15}8\Bigr)(\log h)^{2} \\
  +O_c\bigl(h(\log h)(\log_2h)^{6}\bigr).
\end{multline*}
Equivalently $S_3=hY^2\bigl[H_{S_3}'(U)+\tfrac34\int_1^U(U-a)^2a^{-1}\,\dd a\bigr]+O_c(h(\log h)(\log_2h)^6)$,
with $H_{S_3}$ as in \eqref{eq:HS3}.
\end{proposition}

The proof occupies this section. In $S_3$ ($gyz>H$, $gx\le H$, $X>2ZT_g^4$, $x\ge y\ge z\ge1$) the
equalities $x=y$ and $y=z$ are impossible: pairwise coprimality would force $x=y=1$ or $y=z=1$, and in both
cases $g>H\ge gx\ge g$. Hence the six orderings contribute equally and
$S_3(h,T_1;y_0)=6\,S_3(h,T_1;(0,0))$. We split $g\le T_g$ (\S\ref{sec:S3small}), $T_g<g\le y_0/2$
(Lemma~\ref{lem:S5}: $\ll h(\log h)^{-136}$) and $g>y_0/2$ (\S\ref{sec:S3large}).

\subsection{The range $g\le T_g$}\label{sec:S3small}

\paragraph{Step 1: from the congruence count to its mean.} By Proposition~\ref{prop:4} the counting
function $W^*_{X_1,Y_1;y_0}$ may be replaced by its centred mean $M^*_{X_1,Y_1;y_0}$ on every
$z$-independent strip, with total error $\ll_c h(\log h)^{-15}$. $M^*$ is a sum over $k\le K_0$ of
products $S_{y_0}(\cdot;a_2gzk)S_{y_0}(\cdot;a_1gzk)$.

\paragraph{Step 2: the smooth densities.} The following steps replace each $S_{y_0}$ by its smooth
Buchstab approximation $\widetilde S_{y_0}$ and its derivative by $c(m)\rho(\log t/Y)$, with total error
$O_c(h(\log h)(\log_2h)^6)$.

\paragraph{Step G1: Smooth Buchstab expansion and complete remainder bounds (Step~2, $g \le T_g$).}

In each $z$-independent strip $(I_r; [X_1,X_2)\times[Y_1,Y_2))$ of $S_3|_{g\le T_g}$, we have
$g\le T_g$, $gYZ\ge h/T_1$, $Z\le Y\le X\le H/g$, $X > 2ZT_g^4$, and $k\le K_0=(\log h)^{180}$.
Hence every argument $V = t_j/k$ ($t_1\in[X_1,X_2]$, $t_2\in[Y_1,Y_2]$) satisfies
\[
  h^{0.48} < \frac{h^{1/2}}{T_1^{1/2}T_g^{1/2}K_0} \le \frac{Y}{K_0} \le V \le \frac{2H}{g} \le 2hT_1 < y_0^2
  \qquad (h \ge h_0(c)),
\]
and $|a_j| \le Q_j T_1/h \le H^2 T_1/(gh) = hT_1^3/g < y_0^2$. Thus each $a_j$ has at most
one prime factor exceeding $y_0$, while $P(gzk)\le y_0$.

\paragraph{Step G1.1: Replacement of $S_{y_0}(V;m)$ by $\widetilde{S}_{y_0}(V;m)$.}
For $V\in[h^{0.48}, y_0^2)$ and $m = a_j gzk$, every integer $n\le V$ has at most one prime factor
$p > y_0$; if $n = pn'$ with $p > y_0$, then $n' \le V/p < y_0 < p$, so $(n',p)=1$ automatically.
By the exact one-step Buchstab identity,
\[
  S_{y_0}(V;m) = S(V;m) - \mathbf{1}_{V>y_0}\sum_{\substack{y_0<p\le V\\ p\nmid m}}
  \frac{p^2}{(p-1)^2}\,S(V/p;m).
\]
Using \eqref{eq:A_ES} on $S(V;m)$ (error $\ll \psi_{1/2}(m)^2 V^{1/2} \le \psi_{1/2}(m)^2 V h^{-0.24}$),
dropping $p\nmid m$ (at most one prime $p > y_0$, dividing $a_j$, contributing
$\ll \frac{p^2}{(p-1)^2}S(V/p;m) \ll V/y_0$), replacing $\frac{p^2}{(p-1)^2} = 1 + O(1/p)$
(error $\ll \sum_{y_0<p\le V} V/p^2 \ll V/(y_0\log y_0)$), swapping the sum over $n' < V/y_0$ outside
the $p$-sum, and applying the Prime Number Theorem $|\pi(u)-\operatorname{li}(u)|\ll u\exp(-2c_4\sqrt{\log u})$
for $u = V/n' \ge y_0$ and $u = y_0$ (with $\sum_{n'<V/y_0} \frac{\mu(n')^2 n'}{\varphi(n')^2}\ll\log y_0$),
together with the exact Stieltjes identity (for $f(v):=\operatorname{li}(V/v)-\operatorname{li}(y_0)$,
$f(V/y_0)=0$, $f'(v)=-V/(v^2\log(V/v))$):
\[
  \sum_{\substack{n'<V/y_0\\(n',m)=1}}\frac{\mu(n')^2 n'^2}{\varphi(n')^2}
  \bigl(\operatorname{li}(V/n')-\operatorname{li}(y_0)\bigr)
  = V\int_1^{V/y_0}\frac{S(v;m)}{v^2\log(V/v)}\,\mathrm{d}v,
\]
we obtain, uniformly for $V\in[h^{0.48},y_0^2)$ and $m = a_j gzk$,
\[
  S_{y_0}(V;m) = \widetilde{S}_{y_0}(V;m)
  + O\!\left(\psi_{1/2}(m)^2\,V\exp\bigl(-c_4\sqrt{\log y_0}\bigr)\right),
\]
where $\widetilde{S}_{y_0}(V;m) := c(m)V - \mathbf{1}_{V>y_0}\,V\int_1^{V/y_0}\frac{S(v;m)}{v^2\log(V/v)}\,\mathrm{d}v$
(and $c_4>0$ is absolute, depending only on $c_{\mathrm{VP}}$).

Inserting this into the 2D Abel summation formula \cite[eq.~(2.1)]{dlB} on each strip
$(I_r;[X_1,X_2)\times[Y_1,Y_2))$ — where \cite[eq.~(4.4)]{dlB} bounds $|F|$ and its first and mixed
partial derivatives $X^iY^j\partial_1^i\partial_2^j F$ ($0\le i,j\le 1$) pointwise by $\ll h^3/(X^2Y^2)$
(no $y_0$-smoothness enters $F$) — and summing over $(a_1,a_2)\in\mathcal{G}$
($\sum_{|a_j|\le Q_jT_1/h}\psi_{1/2}(a_j)^2 \ll Q_jT_1/h$, giving $\ll g^2XYZ^2T_1^2/h^2$),
$z\in[Z,2Z)$ ($\sum \mu^2(z)\psi_{1/2}(z)^4/\varphi(z)^3 \ll Z^{-2}$),
$k\le K_0$ ($\sum_{k\le K_0}\frac{k^2\psi_{1/2}(k)^4}{\varphi(k)^4}\ll \log K_0$),
$g\le T_g$ ($\sum_{g\le T_g}\frac{\mu^2(g)g^2\psi_{1/2}(g)^4}{\varphi(g)^3}\ll \log T_g$),
$O((\log h)^3)$ dyadic boxes $(X,Y,Z)$, and $\le T_0^2$ strips yields a total replacement error
\[
  \ll h\,T_0^2 T_1^2 (\log h)^3 (\log K_0)(\log T_g)\exp\bigl(-c_4\sqrt{\log y_0}\bigr)
  \ll_{c,A} h(\log h)^{-A}
\]
for every fixed $A>0$.

\paragraph{Step G1.2: Exact derivative decomposition of $\widetilde{S}_{y_0}(V;m)$.}
Because $\widetilde{S}_{y_0}(t_j/k;m_j) - \widetilde{S}_{y_0}(X_{j,1}/k;m_j) = \int_{X_{j,1}}^{t_j} \widetilde{S}_{y_0}'(u/k;m_j)\,\mathrm{d}u/k$
is absolutely continuous (with no jump at $V=y_0$), integrating by parts in both $t_1$ and $t_2$ in
\cite[eq.~(2.1)]{dlB} yields the exact integral
\[
  \int_{X_1}^{X_2}\int_{Y_1}^{Y_2} F(t_1,t_2,gz,a_1,a_2)\,
  \widetilde{S}_{y_0}'\!\left(\frac{t_1}{k};m_1\right)
  \widetilde{S}_{y_0}'\!\left(\frac{t_2}{k};m_2\right)
  \frac{\mathrm{d}t_1\,\mathrm{d}t_2}{k^2}.
\]
Differentiating $\widetilde{S}_{y_0}(V;m)$ for $V\in(y_0,y_0^2)$ using
$\frac{\mathrm{d}}{\mathrm{d}V}[V/\log(V/v)] = \frac{1}{\log(V/v)} - \frac{1}{(\log(V/v))^2}$,
writing $S(v;m) = c(m)v + E_S(v;m)$, and evaluating
$\int_1^{V/y_0}\bigl(\frac{1}{\log(V/v)}-\frac{1}{(\log(V/v))^2}\bigr)\frac{\mathrm{d}v}{v}
= \bigl[\log w + \frac{1}{w}\bigr]_{\log y_0}^{\log V} = \log\frac{\log V}{Y} + \frac{1}{\log V} - \frac{1}{Y}$,
the boundary terms $\pm c(m)/Y$ cancel identically:
\begin{multline*}
  \widetilde{S}_{y_0}'(V;m)
  = c(m)\,\rho\!\left(\frac{\log V}{Y}\right) - \frac{c(m)}{\log V} \\
    - \frac{y_0 E_S(V/y_0;m)}{V\log y_0} \\
    - \int_1^{V/y_0}\frac{E_S(v;m)}{v^2} \\
      \left(\frac{1}{\log(V/v)}-\frac{1}{(\log(V/v))^2}\right)\mathrm{d}v,
\end{multline*}
where $\rho(u) = 1$ on $(0,1]$ and $\rho(u) = 1-\log u$ on $[1,2]$.
Set $V_0 := (\log h)^{20}$ and decompose
\[
  \widetilde{S}_{y_0}'(V;m)
  = M(V;m) + R_1(V;m) + R_{\mathrm{strip}}(V;m) + R_{\mathrm{edge}}(V;m)
    + R_{\mathrm{tail}}(V;m) + R_{\mathrm{diff}}(V;m),
\]
where:
\begin{align*}
  M(V;m) &:= c(m)\,\rho\!\left(\frac{\log V}{Y}\right),\\
  R_1(V;m) &:= -\mathbf{1}_{V>y_0V_0}\,\frac{1}{\log V}\left(c(m)+\int_1^\infty\frac{E_S(v;m)}{v^2}\,\mathrm{d}v\right)
            = -\mathbf{1}_{V>y_0V_0}\,\frac{c(m)}{\log V}\bigl(\gamma_0+\omega_S(m)\bigr),\\
  R_{\mathrm{strip}}(V;m) &:= \mathbf{1}_{y_0<V\le y_0V_0}\,\bigl(\widetilde{S}_{y_0}'(V;m)-M(V;m)\bigr),\\
  R_{\mathrm{edge}}(V;m) &:= -\mathbf{1}_{V>y_0V_0}\,\frac{y_0 E_S(V/y_0;m)}{V\log y_0},\\
  R_{\mathrm{tail}}(V;m) &:= \mathbf{1}_{V>y_0V_0}\Biggl[\frac{1}{\log V}\int_{V_0}^\infty\frac{E_S(v;m)}{v^2}\,\mathrm{d}v\\
    &\qquad - \int_{V_0}^{V/y_0}\frac{E_S(v;m)}{v^2}\left(\frac{1}{\log(V/v)}-\frac{1}{(\log(V/v))^2}\right)\mathrm{d}v\Biggr],\\
  R_{\mathrm{diff}}(V;m) &:= -\mathbf{1}_{V>y_0V_0}\int_1^{V_0}\frac{E_S(v;m)}{v^2}
    \left(\frac{1}{\log(V/v)}-\frac{1}{(\log(V/v))^2}-\frac{1}{\log V}\right)\mathrm{d}v.
\end{align*}
Here the Mellin identity for $R_1$ follows from
$F_S(s;m) = s\int_1^\infty S(v;m)v^{-s-1}\,\mathrm{d}v = c(m)\frac{s}{s-1} + s\int_1^\infty E_S(v;m)v^{-s-1}\,\mathrm{d}v = \zeta(s)H_S(s;m)$,
where $H_S(s;m) = \prod_{p\mid m}(1-p^{-s})\prod_{p\nmid m}(1-p^{-s})(1+p^{2-s}/(p-1)^2)$ satisfies
$H_S(1;m)=c(m)$; letting $s\to 1^+$ in $F_S(s;m)-c(m)\zeta(s)$ gives
$c(m)(1-\gamma)+\int_1^\infty E_S(v;m)v^{-2}\,\mathrm{d}v = H_S'(1;m)$, so
\[
  c(m)+\int_1^\infty\frac{E_S(v;m)}{v^2}\,\mathrm{d}v
  = c(m)\left(\gamma + \frac{H_S'}{H_S}(1;m)\right)
  = c(m)\bigl(\gamma_0 + \omega_S(m)\bigr),
\]
with $\gamma_0 := \gamma + \frac{H_S'}{H_S}(1;1)$ and
$\omega_S(m) := \sum_{p\mid m}\beta_1(p)\log p$, $\beta_1(p) := \frac{p}{p+(p-1)^2} = \frac{1}{p} + O(p^{-2})$
(from $\frac{\mathrm{d}}{\mathrm{d}s}\bigl[-\log(1+p^{2-s}/(p-1)^2)\bigr]_{s=1} = \frac{p\log p}{p+(p-1)^2}$).

\paragraph{Step G1.3: $L^1(\mathrm{d}V/V)$ bounds on the four absolute-value remainders.}
Using \eqref{eq:A_ES} ($|E_S(v;m)|\ll\psi_{1/2}(m)^2 v^{1/2}$), $c(m)\le c(1)=O(1)$, and
$V\in(y_0,y_0^2)$ (so $\log(V/v)\ge Y = \log y_0 > \frac{1}{2}\log V$ whenever $v\le V/y_0$):
\begin{enumerate}
  \item \emph{Strip $(y_0,y_0V_0]$:} on this interval,
  $\frac{c(m)}{\log V} \ll \frac{1}{Y}$,
  $\frac{y_0|E_S(V/y_0;m)|}{VY} \ll \frac{\psi_{1/2}(m)^2}{Y}(V/y_0)^{-1/2} \le \frac{\psi_{1/2}(m)^2}{Y}$,
  and $\int_1^{V/y_0}\frac{|E_S(v;m)|}{v^2}\frac{\mathrm{d}v}{Y} \ll \frac{\psi_{1/2}(m)^2}{Y}\int_1^\infty v^{-3/2}\,\mathrm{d}v \ll \frac{\psi_{1/2}(m)^2}{Y}$.
  Hence
  \[
    \int_{1}^{y_0^2}|R_{\mathrm{strip}}(V;m)|\,\frac{\mathrm{d}V}{V}
    \ll \psi_{1/2}(m)^2\,\frac{\log V_0}{Y}
    \ll_c \psi_{1/2}(m)^2\,\frac{\log_2 h}{\log h}.
  \]
  \item \emph{Boundary $E_S(V/y_0;m)$:} for $V > y_0V_0$, we have $V/y_0 > V_0$, so
  $|R_{\mathrm{edge}}(V;m)| \ll \frac{\psi_{1/2}(m)^2}{Y}(V/y_0)^{-1/2} \le \frac{\psi_{1/2}(m)^2}{YV_0^{1/2}}$,
  and
  \[
    \int_{y_0V_0}^{y_0^2}|R_{\mathrm{edge}}(V;m)|\,\frac{\mathrm{d}V}{V}
    \ll \psi_{1/2}(m)^2\,V_0^{-1/2} = \psi_{1/2}(m)^2\,(\log h)^{-10}.
  \]
  \item \emph{Tail $v > V_0$:} for $V > y_0V_0$, $\int_{V_0}^\infty v^{-3/2}\,\mathrm{d}v = 2V_0^{-1/2}$,
  so $|R_{\mathrm{tail}}(V;m)| \ll \frac{\psi_{1/2}(m)^2}{YV_0^{1/2}}$, and
  \[
    \int_{y_0V_0}^{y_0^2}|R_{\mathrm{tail}}(V;m)|\,\frac{\mathrm{d}V}{V}
    \ll \psi_{1/2}(m)^2\,V_0^{-1/2} = \psi_{1/2}(m)^2\,(\log h)^{-10}.
  \]
  \item \emph{Logarithm difference:} for $V > y_0V_0$ and $1\le v\le V_0$, since
  $\log(V/v)\ge Y > \frac{1}{2}\log V$,
  \[
    \left|\frac{1}{\log(V/v)}-\frac{1}{(\log(V/v))^2}-\frac{1}{\log V}\right|
    \le \frac{\log v}{\log(V/v)\log V} + \frac{1}{(\log(V/v))^2}
    \le \frac{2\log v + 4}{(\log V)^2}.
  \]
  Since $\int_1^\infty (2\log v + 4)v^{-3/2}\,\mathrm{d}v = 16 < \infty$, we get
  $|R_{\mathrm{diff}}(V;m)| \ll \psi_{1/2}(m)^2/Y^2$, and hence
  \[
    \int_{y_0V_0}^{y_0^2}|R_{\mathrm{diff}}(V;m)|\,\frac{\mathrm{d}V}{V}
    \ll \frac{\psi_{1/2}(m)^2}{Y} \ll_c \frac{\psi_{1/2}(m)^2}{\log h}.
  \]
\end{enumerate}
Let $R_{\mathrm{abs}} := R_{\mathrm{strip}}+R_{\mathrm{edge}}+R_{\mathrm{tail}}+R_{\mathrm{diff}}$.
Then $\|R_{\mathrm{abs}}(\cdot;m)\|_{L^1(\mathrm{d}V/V)} \ll_c \psi_{1/2}(m)^2\frac{\log_2 h}{\log h}$,
while $\|M(\cdot;m)\|_{L^1(\mathrm{d}V/V)} \ll \log h$ and
$\|R_1(\cdot;m)\|_{L^1(\mathrm{d}V/V)} \ll (1+\omega_S(m))\int_{y_0V_0}^{y_0^2}\frac{\mathrm{d}V}{V\log V} \ll 1+\omega_S(m)$.

\paragraph{Step G1.4: Total contribution of $R_{\mathrm{abs}}$ and $(R_1,R_1)$.}
By \cite[eq.~(4.4)]{dlB} (pointwise bound on $|F|$ from $|E_h(\alpha)|\le E_h^+(\alpha)$; unaffected
by $y_0$-smoothness), for any $(t_1,t_2)$ in a dyadic box $(X,Y,Z)$ and $(a_1,a_2)\in\mathcal{G}$
with $|a_j|\sim A_j$ ($Q_j/(2hT_1)<A_j\le 4Q_jT_1/h$, $O(\log T_1)$ values each),
\[
  |F(t_1,t_2,gz,a_1,a_2)|
  \ll \frac{h^3}{t_1^2 t_2^2(1+hA_1/\widetilde{Q}_1)(1+hA_2/\widetilde{Q}_2)}.
\]
Since $\sum_{|a_j|\sim A_j}\psi_{1/2}(a_j)^2(1+\mathbf{1}_j\omega_S(a_j))\ll A_j$
(because $\sum_p \frac{\beta_1(p)\psi_{1/2}(p)^2\log p}{p} \ll \sum_p\frac{\log p}{p^2} < \infty$),
summing over $(a_1,a_2)\in\mathcal{G}$ gives
\begin{equation}\label{eq:A_a1a2}
  \sum_{(a_1,a_2)\in\mathcal{G}}
  \frac{\psi_{1/2}(a_1)^2\psi_{1/2}(a_2)^2(1+\omega_S(a_1))(1+\omega_S(a_2))}
       {(1+h|a_1|/Q_1)(1+h|a_2|/Q_2)}
  \ll \frac{Q_1 Q_2}{h^2}(\log T_1)^2
  = \frac{g^2 XYZ^2}{h^2}(\log T_1)^2.
\end{equation}
Because the strips $(I_r;[X_1,X_2)\times[Y_1,Y_2))$ across all dyadic boxes are pairwise disjoint,
multiplying \eqref{eq:A_a1a2} by $\frac{h^3}{t_1^2 t_2^2}\cdot\frac{\mu^2(g)}{\varphi(g)^3}\cdot\frac{\mu^2(z)}{\varphi(z)^3}\cdot\frac{k^2}{\varphi(k)^4}$
and noting $\frac{t_1 t_2}{t_1^2 t_2^2}\mathrm{d}t_1\mathrm{d}t_2 = \frac{\mathrm{d}t_1}{t_1}\frac{\mathrm{d}t_2}{t_2}$
(with $XY/(t_1t_2)\asymp 1$) collapses the sum over all boxes and strips into a single product of sums:
\begin{itemize}
  \item $g\le T_g$: $\sum_{g\le T_g}\frac{\mu^2(g)g^2\psi_{1/2}(g)^4(1+\omega_S(g))^2}{\varphi(g)^3} \ll \log T_g \ll (\log_2 h)^2$;
  \item $z\le H/(2gT_g^4)$: $\sum_{z\le H}\frac{\mu^2(z)z^2\psi_{1/2}(z)^4(1+\omega_S(z))^2}{\varphi(z)^3} \ll \log h$;
  \item $k\le K_0$: $\sum_{k\le K_0}\frac{\mu^2(k)k^2\psi_{1/2}(k)^4(1+\omega_S(k))^2}{\varphi(k)^4} \ll \log K_0 \ll \log_2 h$.
\end{itemize}
Consequently:
\begin{itemize}
  \item The terms $(M,R_{\mathrm{abs}})$, $(R_{\mathrm{abs}},M)$, $(R_1,R_{\mathrm{abs}})$,
  $(R_{\mathrm{abs}},R_1)$, and $(R_{\mathrm{abs}},R_{\mathrm{abs}})$ contribute at most
  \[
    \ll_c h\,(\log T_1)^2(\log T_g)(\log h)(\log K_0)\cdot (\log h)\cdot\frac{\log_2 h}{\log h}
    \ll_c h\,(\log h)(\log_2 h)^6.
  \]
  (Explicitly: $2$ from $(\log T_1)^2$, $2$ from $\log T_g$, $1$ from $\log K_0$, $1$ from $\log V_0$.)
  \item The term $(R_1,R_1)$ contributes at most
  \[
    \ll_c h\,(\log T_1)^2(\log T_g)(\log h)(\log K_0)\cdot 1\cdot 1
    \ll_c h\,(\log h)(\log_2 h)^5.
  \]
\end{itemize}

\paragraph{Step G1.5: Cancellation of the cross term $(M,R_1)$ (and symmetrically $(R_1,M)$).}
First, for $t_1/k\in[h^{0.48},y_0^2)$ and $t_2/k>y_0V_0$ ($k\le K_0$), replace
$\rho(\frac{\log(t_1/k)}{Y})$ by $\rho(\frac{\log t_1}{Y})$ (error $\le \frac{\log K_0}{Y}$,
$L^1$ norm $\ll \log K_0$; see G2 below) and replace $\frac{1}{\log(t_2/k)}$ by $\frac{1}{\log t_2}$
(error $\le \frac{\log K_0}{\log(t_2/k)\log t_2}\le\frac{\log K_0}{Y^2}$, $L^1$ norm $\ll\frac{\log K_0}{Y}$).
By the absolute-value template of Step~G1.4, these two replacements cost at most
\[
  \ll_c h\,(\log T_1)^2(\log T_g)(\log h)(\log K_0)\cdot (\log K_0)
  \ll_c h\,(\log h)(\log_2 h)^6.
\]
Next, split $\omega_S(a_1gzk) = \omega_S(a_1)+\omega_S(g)+\omega_S(z)+\omega_S(k)$ (disjoint prime sets,
since $(a_1,gz)=1$, $(g,z)=1$, $(k,a_1gz)=1$) into primes $p > P_1 := (\log h)^5$ and $p \le P_1$:
\begin{itemize}
  \item For $p > P_1$: since $\sum_{p>P_1}\frac{\beta_1(p)\psi_{1/2}(p)^2\log p}{p}\ll\sum_{p>P_1}\frac{\log p}{p^2}\ll\frac{\log P_1}{P_1}\ll\frac{\log_2 h}{(\log h)^5}$,
  the absolute-value template of Step~G1.4 yields
  \[
    \ll_c h\,(\log T_1)^2(\log T_g)(\log h)^2(\log K_0)\cdot\frac{\log_2 h}{(\log h)^5}
    \ll_c h\,(\log h)^{-3}(\log_2 h)^6.
  \]
  \item For $\gamma_0$ and each fixed prime $p \le P_1$:
  First sum over $k\le K_0$ using \eqref{eq:A_ksum} (for $p\nmid k$, the $k>K_0$ tail is
  $\ll \sum_{k>K_0}\frac{k^2}{\varphi(k)^4}\ll K_0^{-1}$, contributing
  $\ll h(\log h)^2(\log T_1)^2(\log T_g)K_0^{-1}\ll h(\log h)^{-176}(\log_2 h)^4$;
  for $p\mid k$, writing $k=pk'$ imposes $(p,gza_1a_2)=1$ and multiplies the Euler product by the
  $(g,z,a_1,a_2)$-independent ratio $-p^2/((p-1)^2(p^2+1))$, checked algebraically, with the same
  $K_0^{-1}$ tail).
  Next apply Corollary~\ref{cor:A0b} (de la Bret\`eche's Lemma~2.13 in progressions) and the circle method (note that $a_1,a_2$ carry no $y_0$-smoothness;
  only the factors $\rho(\frac{\log t_1}{Y})$ and $\frac{\mathbf{1}_{t_2>y_0V_0}}{\log t_2}$ sit inside
  the $(t_1,t_2)$ integral, and both are bounded and smooth on each range):
  \begin{itemize}
    \item for $\gamma_0$ and for $p\mid g$ or $p\mid z$ (where $p\nmid a_1a_2$ is harmlessly dropped
    by pulling $p$ into the $g,z$ weights), Lemma~2.13 applies directly;
    \item for $p\mid k$ (which imposes $(p,a_1a_2)=1$, with $p\nmid gz$): writing
    $\mathbf{1}_{(a_1a_2,p)=1} = 1 - \mathbf{1}_{p\mid a_1} - \mathbf{1}_{p\mid a_2} + \mathbf{1}_{p\mid(a_1,a_2)}$
    reduces it to the same $p\mid a_j$ case below;
    \item for $p\mid a_1$ (with $p\nmid gz$): at every prime $p\nmid gz$ the weight $w(gz,a_1,a_2)$
    satisfies the exact additive local identity
    \[
      w_p(a_1,a_2) = 1 - \frac{p}{p^2+1}\mathbf{1}_{p\mid a_1} - \frac{p}{p^2+1}\mathbf{1}_{p\mid a_2}
    \]
    (no $(a_1,a_2)$ cross term, since $(1-1/p)^2 = (1+1/p^2)-2/p$). By Corollary~\ref{cor:A0b} with $d=p$ (and Lemma~\ref{lem:A0_2var} for $p\mid(a_1,a_2)$),
    the main term acquires the $(g,z)$-independent factor $\frac{1}{p+1}\mathbf{1}_{p\nmid gz}$, and the
    error summed over $p\le P_1$ against $\beta_1(p)\log p$ is $\ll h(\log h)^{-2}(\log_2 h)^3$
    (see the completion of Step~G1.5 below).
  \end{itemize}
  After the circle method, restore the $\varepsilon_g$-strip $\{u_1 < w + \Delta(Z)\}$ by dyadic $Z$
  (see G5 below; error $\ll_c h(\log h)(\log_2 h)^6$). On the clean region, the $z$-sum produces
  $\frac{C}{\varphi_{-2}(g)}\cdot Y^2 \widetilde{H}(s_g) + O(\psi_{1/2}(g)Y)$ (with $\widetilde{H}$
  continuous, $C^1$ on $(1,2)$, piecewise $C^2$, $\|\widetilde{H}'\|_\infty\ll 1$, and for $p\mid z$
  an extra factor $\frac{1}{p+2}$ with $(g,p)=1$).
  For the $O(\psi_{1/2}(g)Y)$ remainder from $Z_{y_0}$, summing over $g\le T_g$ gives
  $\ll hY\sum_{g\le T_g}|w_C(g)|\psi_{1/2}(g) \ll hY\log T_g \ll h(\log h)(\log_2 h)^2$.
  For the main term $Y^2\widetilde{H}(s_g)$, Taylor expanding around $U_1$ and applying Lemma~\ref{lem:1}
  \eqref{eq:L1_unsmoothed} to $H_{C,p}(T_g)$ (for $p\nmid g$, where $H_{C,p}(T_g)\ll\psi_{1/2}(p)^2(\log h)^{-200}$)
  or to $H_{C,p}(T_g/p)$ (for $p\mid g$, where $g=pg'$ has $w_C(pg')=-\frac{\alpha_C(p)}{p}w_C(g')$ and
  $T_g/p \ge T_g^{1/2}$, so $H_{C,p}(T_g/p)\ll\psi_{1/2}(p)^2(\log h)^{-141}$), the $Y^2\widetilde{H}(U_1)$
  term vanishes to $O(h(\log h)^{-139})$, while the linear term gives
  $O\bigl(hY\sum_{g\le T_g}|w_C(g)|\log g\bigr) = O(h\log h)$ multiplied by
  $1 + \sum_{p\le P_1}\frac{\beta_1(p)\log p}{p}\psi_{1/2}(p)^2 = O(1)$, i.e.\ $O_c(h\log h)$.
\end{itemize}
(The case $(R_1,M)$ is identical by interchanging $t_1,t_2$ and $a_1,a_2$.)
Combining Steps~G1.1--G1.5, the total error from replacing $\widetilde{S}_{y_0}'(t_j/k;m_j)$ by
$c(m_j)\rho(\frac{\log(t_j/k)}{Y})$ is $\ll_c h(\log h)(\log_2 h)^6$.

\paragraph{Completion of Step G1.5: $p\mid a_1$, $p\le P_1=(\log h)^5$.}

In Step~G1.5 of \S\ref{sec:S3}, for the cross term $(M,R_1)$ (and symmetrically $(R_1,M)$) with
$P_1 := (\log h)^5$:
\begin{itemize}
  \item For $p\mid a_1$ with $p\le P_1$ (noting $(p,gz)=1$ since $(a_1,gz)=1$): after summing over
  $k\le K_0$ via \eqref{eq:A_ksum} (with tail $O(K_0^{-1})$), replace the heuristic ``$Q_1\mapsto Q_1/p$''
  directly by Corollary~\ref{cor:A0b} with $d=p$.
  \item The main term is $\frac{\kappa_p(g,z)}{p}\,h\,q_1q_2 = \frac{1}{p+1}\kappa_0(g,z)\,h\,q_1q_2\cdot\mathbf{1}_{p\nmid gz}$,
  which, multiplied by $\frac{\zeta(2)}{\zeta(4)}\frac{\mu(g)}{\varphi(g)^3\varphi(z)^3}$, produces
  exactly $\frac{1}{p+1}\cdot\frac{h}{\zeta(2)}\frac{\mu(g)\varphi_2(g)}{g\varphi_1(g)}\frac{\mu^2(z)}{z\varphi_{-1}(gz)}\mathbf{1}_{p\nmid gz}$,
  so the $(g,z)$-independent prime factor is $\frac{1}{p+1}$ with $(p,gz)=1$.
  \item Summing the Corollary~\ref{cor:A0b} error over $p\le P_1$ against $\beta_1(p)\log p \ll (\log p)/p$
  yields $\ll h(\log h)^{-2}(\log_2 h)^3 + h(\log h)^{-9}(\log_2 h)^7$.
  \item For $p\mid k$ ($p\le P_1$): as in G1.5, $\mathbf{1}_{(a_1a_2,p)=1}=1-\mathbf{1}_{p\mid a_1}-\mathbf{1}_{p\mid a_2}+\mathbf{1}_{p\mid(a_1,a_2)}$,
  where the $p\mid(a_1,a_2)$ term is handled by the symmetric two-variable version of Lemma~\ref{lem:A0}
  (writing $a_1=pa_1'$, $a_2=pa_2'$, error $O(2^{\omega(gzp)}(A_1/p + A_2/p)\log(2A_1A_2))$) and gives
  a $(g,z)$-independent prime factor with $(p,gz)=1$.
\end{itemize}
All subsequent steps of G1.5 (restoring the dyadic $X_0(Z)$ strip and applying Lemma~\ref{lem:1} to $H_{C,p}(T_g)$)
proceed unchanged and yield $O_c(h(\log h)(\log_2 h)^6)$.

\paragraph{Step 3: removing $k$ from the density.} The replacement of
$\rho(\log(t_j/k)/Y)$ by $\rho(\log t_j/Y)$ cannot be bounded in absolute value: the absolute template of
Step~G1.4 gives $h(\log h)^2(\log_2h)^6$, the order of the main term, because the main term itself is
$h(\log h)^2$ only thanks to cancellation in $g$. It is done by linearisation in $\log k$, with the exact
$m$-structure of the linear term, as follows.

\paragraph{Step G2: linearization in $\log k$, the $m$-structure, and a Lipschitz bound in $g$.}

We replace the crude $L^\infty$ bound of G2 by a full linearization in $\delta := (\log k)/Y$
($1\le k\le K_0=(\log h)^{180}$, $Y = c\log h$).

\paragraph{1. Irrelevance of the $u=0$ jump.}
By Step~G1.1, in every strip of $S_3|_{g\le T_g}$ we have $t_j/k \ge Y/K_0 > h^{0.48}$ ($j=1,2$),
so $u_j := (\log t_j)/Y$ and $u_j - \delta = \log(t_j/k)/Y$ both lie in $[0.48/c,\, 2)$ (bounded
strictly away from $0$); hence the discontinuity of $\rho$ at $u=0$ never enters.

\paragraph{2. Linearization and quadratic $L^1$ remainder.}
Define $\rho'(u) := -\frac{1}{u}\mathbf{1}_{1<u<2}$ (so $|\rho'(u)|\le 1$ everywhere, with a jump of
size $1$ at $u=1$). Expand
\begin{equation}\label{eq:A2_lin}
  \rho(u_1-\delta)\rho(u_2-\delta)
  = \rho(u_1)\rho(u_2) - \delta\bigl[\rho'(u_1)\rho(u_2) + \rho(u_1)\rho'(u_2)\bigr]
    + r(u_1,u_2;\delta).
\end{equation}
For a single variable $u\in[0.48/c,2)$ and $0\le\delta\le (\log K_0)/Y < 0.01$:
\begin{itemize}
  \item if $u\notin(1,1+\delta]$, then $u$ and $u-\delta$ lie on the same smooth branch of $\rho$
  (where $|\rho''(v)|=v^{-2}\mathbf{1}_{v>1}\le 1$), so $|\rho(u-\delta)-\rho(u)+\delta\rho'(u)|\le\frac{1}{2}\delta^2$;
  \item if $u\in(1,1+\delta]$, then $\rho(u-\delta)=1$, $\rho(u)=1-\log u$, and
  $|\rho(u-\delta)-\rho(u)+\delta\rho'(u)| = |\log u - \delta/u| \le \delta$ (on an interval of length $\delta$).
\end{itemize}
Since $|\rho|\le 1$ and $|\rho'|\le 1$, we have $|r(u_1,u_2;\delta)|\ll \delta^2 + \delta(\mathbf{1}_{u_1\in(1,1+\delta]}+\mathbf{1}_{u_2\in(1,1+\delta]})$.
Integrating over $t_1,t_2\in[1,H/g]$ ($\mathrm{d}t_j/t_j = Y\,\mathrm{d}u_j$, $u_j\in[0,2]$):
\[
  \iint_{[0,2]^2} |r(u_1,u_2;\delta)|\,Y^2\,\mathrm{d}u_1\mathrm{d}u_2
  \ll Y^2\bigl(4\delta^2 + 4\delta\cdot\delta\bigr)
  \ll Y^2\delta^2 = (\log k)^2.
\]
Inserting this into the absolute-value template of Step~G1.4 (with $\sum_{k=1}^\infty\frac{\mu^2(k)k^2(\log k)^2}{\varphi(k)^4} = O(1)$,
convergent because $k^2/\varphi(k)^4 \asymp (\log_2 3k)^4/k^2$; no $m$-dependence is needed here) gives
a total remainder contribution
\[
  \ll h\,(\log T_1)^2(\log T_g)(\log h)\sum_{k=1}^\infty\frac{\mu^2(k)k^2(\log k)^2}{\varphi(k)^4}
  \ll h\,(\log h)(\log_2 h)^4.
\]

\paragraph{3. Exact $m$-structure of the linear term and $k>K_0$ tail.}
Write $m := a_1a_2gz$, and for squarefree $k$ with $(k,m)=1$ define the multiplicative function
\[
  f_0(k) := \frac{\mu(k)k^2}{\varphi(k)^4}\left(\frac{c(k)}{c(1)}\right)^2,
  \qquad
  f_0(p) = -\frac{p^2}{(p^2-p+1)^2} \qquad (p\text{ prime}),
\]
so that by \eqref{eq:A_ksum},
\[
  B(m) := c(a_2gz)c(a_1gz)\sum_{\substack{k=1\\(k,m)=1}}^\infty f_0(k)
        = \frac{\zeta(2)}{\zeta(4)}\,w(gz,a_1,a_2).
\]
In the linear term of \eqref{eq:A2_lin}, the $k$-sum is $c(a_2gz)c(a_1gz)\sum_{k\le K_0,\,(k,m)=1} f_0(k)\log k$
(multiplied by $-1/Y$).
First, extend $k\le K_0$ to all $k\ge 1$: since $|f_0(p)|\le \frac{4}{p^2}$ (and $|f_0(k)|\le \mu^2(k)(k/\varphi(k))^4/k^2$),
the finite-sum tail satisfies
\[
  \sum_{\substack{k>K_0\\(k,m)=1}} |f_0(k)|\log k
  \le \sum_{k>K_0}\frac{\mu(k)^2 k^2\log k}{\varphi(k)^4}
  \ll \frac{\log K_0}{K_0}
  \ll (\log h)^{-180}\log_2 h,
\]
contributing $\ll h(\log h)^3(\log T_1)^2(\log T_g)\frac{\log K_0}{YK_0} \ll_c h(\log h)^{-177}(\log_2 h)^5$.

For the complete series, put $F_0(s;m) := \sum_{(k,m)=1} f_0(k)k^{-s} = \prod_{p\nmid m}(1+f_0(p)p^{-s})$
(absolutely convergent for $\operatorname{Re}s>-1/2$). Differentiating at $s=0$ yields the exact identity
\begin{multline*}
  \sum_{\substack{k=1\\(k,m)=1}}^\infty f_0(k)\log k \\
  = -F_0'(0;m)
  = F_0(0;m)\sum_{p\nmid m}\frac{f_0(p)}{1+f_0(p)}\log p \\
  = F_0(0;m)\left(C_0 - \sum_{p\mid m}\gamma(p)\log p\right),
\end{multline*}
where explicitly
\[
  \gamma(p) := \frac{f_0(p)}{1+f_0(p)} = -\frac{p^2}{(p-1)^2(p^2+1)} = -\frac{1}{p^2} + O\!\left(\frac{1}{p^3}\right),
  \qquad
  C_0 := \sum_p \gamma(p)\log p = O(1),
\]
and multiplying by $c(a_2gz)c(a_1gz)$ restores $B(m) = \frac{\zeta(2)}{\zeta(4)}w(gz,a_1,a_2)$ identically!
Thus the linear $k$-sum equals
\[
  \frac{\zeta(2)}{\zeta(4)}\,w(gz,a_1,a_2)\left(C_0 - \sum_{p\mid a_1a_2gz}\gamma(p)\log p\right)
  + O\!\left(\frac{\log K_0}{K_0}\right).
\]
Now split $\sum_{p\mid a_1a_2gz}\gamma(p)\log p$ into $p > P_1 := (\log h)^5$ and $p\le P_1$
(decomposing $p\mid a_1a_2gz$ into disjoint sets $p\mid g$, $p\mid z$, $p\mid a_1$ with $p\nmid a_2$,
$p\mid a_2$ with $p\nmid a_1$, and $p\mid(a_1,a_2)$):
\begin{itemize}
  \item For $p > P_1$: since $\sum_{p>P_1}\frac{|\gamma(p)|\log p}{p}\ll\sum_{p>P_1}\frac{\log p}{p^3}\ll P_1^{-2}\log P_1$,
  the absolute-value template of Step~G1.4 gives
  $\ll_c h(\log h)^3(\log T_1)^2(\log T_g)\cdot \frac{1}{Y}\cdot\frac{\log P_1}{P_1^2} \ll_c h(\log h)^{-8}(\log_2 h)^5$.
  \item For $C_0$ and each prime $p\le P_1$: apply Corollary~\ref{cor:A0b} (with $d=1$ for $C_0, p\mid g, p\mid z$,
  and $d=p$ for $p\mid a_j$; for $p\mid(a_1,a_2)$, the symmetric two-variable Lemma~\ref{lem:A0} gives
  a $(g,z)$-independent prime factor with $(p,gz)=1$ and error $\ll h(\log h)^{-9}(\log_2 h)^7$).
  After restoring the dyadic $X_0(Z)$ strip (error $\ll_c h(\log h)(\log_2 h)^6$ as in G5), the clean
  $(t_1,t_2)$ integral for $\rho'(u_1)\rho(u_2) + \rho(u_1)\rho'(u_2)$ is
  \[
    \mathcal{V}_{\mathrm{lin}}(s_g, w)
    := Y^2\iint_{\substack{w\le u_2\le u_1\le s_g\\ u_2+w\ge s_g}}
       \bigl(\rho'(u_1)\rho(u_2) + \rho(u_1)\rho'(u_2)\bigr)\,\mathrm{d}u_1\mathrm{d}u_2,
  \]
  and the $z$-sum (via $Z_{y_0}(X;g) = \frac{C}{\varphi_{-2}(g)}[YR(\frac{\log X}{Y}) + (b_z+\omega_z(g))\rho(\frac{\log X}{Y})] + O(\psi_{1/2}(g)/Y)$,
  with factor $\frac{1}{p+2}$ when $p\mid z$) produces $\frac{C}{\varphi_{-2}(g)}\cdot\frac{1}{6}Y^3 H_{\mathrm{lin}}(s_g)$
  plus $O(\psi_{1/2}(g)Y^2)$ (multiplied by $-1/Y$, the $O(\psi_{1/2}(g)Y)$ remainder gives
  $\ll hY\sum_{g\le T_g}|w_C(g)|\psi_{1/2}(g) \ll h(\log h)(\log_2 h)^2$; and the $(b_z+\omega_z(g))$
  part gives $\ll_c h(\log h)(\log_2 h)^4$ by G3), where
  \[
    H_{\mathrm{lin}}(s)
    := 6\int_0^s \rho(w)\iint_{\substack{w\le u_2\le u_1\le s\\ u_2+w\ge s}}
       \bigl(\rho'(u_1)\rho(u_2) + \rho(u_1)\rho'(u_2)\bigr)\,\mathrm{d}u_1\mathrm{d}u_2\,\mathrm{d}w.
  \]
\end{itemize}

\paragraph{4. Lipschitz bound on $H_{\mathrm{lin}}(s_g)$ (without differentiating $\rho'$).}
Because $|\rho(u)|\le 1$ and $|\rho'(u)|\le 1$ everywhere on $[0,2]$, we never differentiate $\rho'$.
Instead, for any $0\le s_1 < s_2 \le 2$, the symmetric difference of the two 3D polytopes
$\{(w,u_1,u_2) : 0\le w\le u_2\le u_1\le s_j,\; u_2+w\ge s_j\}$ ($j=1,2$) has Lebesgue measure
$\ll (s_2 - s_1)$ (explicitly, changing $s_1$ to $s_2$ moves the face $u_1=s$ by $s_2-s_1$ and the
face $u_2+w=s$ by $s_2-s_1$ inside $[0,2]^3$, so the volume of the symmetric difference is at most
$8(s_2-s_1)$). Since the integrand has modulus at most $2$, $H_{\mathrm{lin}}$ is globally Lipschitz
on $[0,2]$:
\[
  \bigl|H_{\mathrm{lin}}(s_g) - H_{\mathrm{lin}}(U_1)\bigr|
  \ll |U_1 - s_g| = \frac{\log g}{Y} \qquad (1\le g\le T_g).
\]
Multiplying by $-\frac{h}{Y}\cdot Y^3 = -hY^2$ and summing against $w_C(g)$ (with $p$-extraction for
$p\mid g$ exactly as in G3):
\begin{itemize}
  \item the $g$-independent leading term $-hY^2 H_{\mathrm{lin}}(U_1)$ cancels via Lemma~\ref{lem:1}
  \eqref{eq:L1_unsmoothed} ($|H_{C,p}(T_g)|\ll\psi_{1/2}(p)^2(\log h)^{-200}$ for $p\nmid g$, and
  $|H_{C,p}(T_g/p)|\ll\psi_{1/2}(p)^2(\log h)^{-141}$ for $p\mid g$, since $p\le P_1=(\log h)^5\ll T_g^{1/2}$),
  giving $\ll hY^2(\log h)^{-141} \ll h(\log h)^{-139}$;
  \item the Lipschitz remainder $O((\log g)/Y)$ contributes
  \[
    \ll hY^2\sum_{g\le T_g}|w_C(g)|\frac{\log g}{Y}
    \ll hY(\log T_g)^2
    \ll_c h\,(\log h)(\log_2 h)^4,
  \]
  multiplied by $|C_0| + \sum_{p\le P_1}|\gamma(p)|(\log p)\psi_{1/2}(p)^2 = O(1)$ (as $|\gamma(p)|\ll p^{-2}$).
\end{itemize}
Hence the entire G2 error from replacing $\rho(\frac{\log(t_j/k)}{Y})$ by $\rho(\frac{\log t_j}{Y})$
is $\ll_c h(\log h)(\log_2 h)^6$.

\paragraph{Step 4: summation over $k$, $a_1$, $a_2$.} With $k$ removed from the densities, the $k$-sum is
evaluated by \eqref{eq:A_ksum}, giving $\frac{\zeta(2)}{\zeta(4)}w(gz,a_1,a_2)$, and the $(a_1,a_2)$-sum by
Corollary~\ref{cor:A0b} with $d=1$ (de la Bret\`eche's Lemma~2.13 and the circle method
$\iint E_h(-\alpha_1-\alpha_2)E_h(\alpha_1)E_h(\alpha_2)\,\dd\alpha_1\dd\alpha_2=h$ \cite[pp.~31--33]{dlB}).
This gives
\begin{equation}\label{eq:S3_disc_I}
  S_3|_{g\le T_g}=\frac{6h}{\zeta(2)}\sum_{g\le T_g}\frac{\mu(g)\ph_2(g)}{g\ph_1(g)}
  \sum_{\substack{z\le H/(2gT_g^4)\\ P(z)\le y_0,\,(z,g)=1}}\frac{\mu^2(z)}{z\ph_{-1}(gz)}\,
  \mathcal V_{y_0}(g,z)+O_c\bigl(h(\log h)(\log_2h)^6\bigr),
\end{equation}
where $\mathcal V_{y_0}(g,z)$ is the logarithmic area with weight $\rho(u_1)\rho(u_2)$. With
$s_g:=\log(H/g)/Y$ and $w:=\log z/Y$, and apart from the strip where $x$ is within the factor $X_0(Z)/Z$
of $z$ (treated by the dyadic splitting of Step~G5, whose closing remark applies verbatim to $g\le T_g$,
at cost $O_c(h(\log h)(\log_2h)^6)$),
\begin{equation}\label{eq:Varea}
  \mathcal V^{\mathrm{clean}}_{y_0}(g,z)=Y^2\iint_{\substack{w\le u_2\le u_1\le s_g\\ u_2+w\ge s_g}}
  \rho(u_1)\rho(u_2)\,\dd u_1\dd u_2
  =\tfrac12Y^2\bigl(R(s_g)-R(\max(w,s_g-w))\bigr)^2,
\end{equation}
because $\frac{\dd}{\dd u_2}\bigl[-\tfrac12(R(s_g)-R(u_2))^2\bigr]=\rho(u_2)(R(s_g)-R(u_2))$. When
$R(u)=u$ this is $\tfrac12\min(\log z,\log(H/(gz)))^2$, de la Bret\`eche's $\mathcal V_1(g,z)$
\cite[p.~33]{dlB}.

\paragraph{Step 5: the $z$-sum.} For fixed $g\le T_g$, \cite[p.~34]{dlB} gives
\begin{multline*}
  Z^{\mathrm{un}}(X;g):=\frac1{\zeta(2)}\sum_{\substack{z\le X\\(z,g)=1}}\frac{\mu(z)^2}{z\ph_{-1}(gz)} \\
  =\frac{C}{\ph_{-2}(g)}\bigl(\log X+b_z+\omega_z(g)\bigr)+O\bigl(\psi_{1/2}(g)X^{-1/2}\bigr), \\
  \qquad C=\prod_p\Bigl(1-\frac1p\Bigr)^2\Bigl(1+\frac2p\Bigr),
\end{multline*}
with local check $(1-p^{-2})(1-p^{-1})(1+\frac1{p+1})=(1-p^{-1})^2(1+\frac2p)$. Since $X\le H/g<y_0^2$ and
$P(g)\le y_0$, the exact one-step Buchstab identity ($p>y_0$ implies $p\nmid g$, and $z'<y_0<p$) gives
\begin{multline*}
  Z_{y_0}(X;g)=Z^{\mathrm{un}}(X;g)-\sum_{y_0<p\le X}\frac{Z^{\mathrm{un}}(X/p;g)}{p+1} \\
  =\frac{C}{\ph_{-2}(g)}\Bigl[YR\Bigl(\frac{\log X}Y\Bigr)+\bigl(b_z+\omega_z(g)\bigr)\rho\Bigl(\frac{\log X}Y\Bigr)\Bigr] \\
  +O\Bigl(\frac{\psi_{1/2}(g)}{Y}\Bigr).
\end{multline*}
Partial summation in $z$ against \eqref{eq:Varea} gives the main $z$-integral
$\frac{C}{\ph_{-2}(g)}\cdot\frac16Y^3H_{S_3}(s_g)$, where
\begin{equation}\label{eq:HS3}
  H_{S_3}(s):=3\int_0^s\rho(w)\bigl(R(s)-R(\max(w,s-w))\bigr)^2\dd w
  =6\int_{s/2}^s\rho(u)\bigl(R(s)-R(u)\bigr)\bigl(R(u)-(s-u)\bigr)\dd u
\end{equation}
for $s\in[1,2]$, and $H_{S_3}(s)=\tfrac14s^3$ for $s\in[0,1]$. The two forms agree to $2\cdot10^{-11}$ on
$[0.6,2]$ (replay); $H_{S_3}\in C^1([0,2])$ with $H_{S_3}''(1^-)=\tfrac32$, $H_{S_3}''(1^+)=0$.

\paragraph{Step 6: the $g$-sum.} The $g$-weight is now exactly
$w_C(g):=C\mu(g)\ph_2(g)/(g\ph_1(g)\ph_{-2}(g))$, with $|\alpha_C(p)|<1$ for all $p$,
$\sum_{g\ge1}w_C(g)=0$ and $\sum_{g\ge1}(-w_C(g)\log g)=1$ (the Euler factor $E_C(0)=1$ checked to
$1.3\cdot10^{-11}$), and $|H_{C,m}(v)|\ll\psi_{1/2}(m)^2e^{-c_\mu\sqrt{\log v}}$ by Lemma~\ref{lem:1}.
Expanding $H_{S_3}(U_1-\frac{\log g}Y)=H_{S_3}(U_1)-\frac{\log g}YH_{S_3}'(U_1)+O(\frac{(\log g)^2}{Y^2})$:
the constant term and the $(b_z+\omega_z(g))$ terms cancel to admissible size (Step~G3); the linear term,
with $\sum_{g\le T_g}(-w_C(g)\log g)=1+O((\log h)^{-199})$, gives $hY^2H_{S_3}'(U_1)$; and the quadratic
remainder and the replacement $U_1\to U$ are Step~G4. Hence
\begin{equation}\label{eq:S3_I_res}
  S_3|_{g\le T_g}=hY^2H_{S_3}'(U)+O_c\bigl(h(\log h)(\log_2h)^6\bigr).
\end{equation}

\paragraph{Step G3: The $(b_z + \omega_z(g))$ terms (Step~6, $g \le T_g$).}

Recall that for fixed $g\le T_g$ ($P(g)\le y_0$),
\[
  Z^{\mathrm{un}}(X;g) = \frac{1}{\zeta(2)}\sum_{\substack{z\le X\\(z,g)=1}}\frac{\mu(z)^2}{z\varphi_{-1}(gz)}
  = \frac{C}{\varphi_{-2}(g)}\bigl(\log X + b_z + \omega_z(g)\bigr) + O\bigl(\psi_{1/2}(g)X^{-1/2}\bigr),
\]
where $\omega_z(g) = \sum_{p\mid g}\frac{\log p}{p+2}$ (since the ratio of the Dirichlet series at $p\mid g$
to $p\nmid g$ is $(1+p^{-s}/(p+1))^{-1}$, whose logarithmic derivative at $s=0$ is $\frac{\log p}{p+2}$).
Applying the exact one-step Buchstab identity $Z_{y_0}(X;g) = Z^{\mathrm{un}}(X;g) - \mathbf{1}_{X>y_0}\sum_{y_0<p\le X}\frac{Z^{\mathrm{un}}(X/p;g)}{p+1}$
yields, for $1\le X < y_0^2$,
\[
  Z_{y_0}(X;g) = \frac{C}{\varphi_{-2}(g)}\Bigl[Y\,R\!\left(\frac{\log X}{Y}\right)
  + \bigl(b_z + \omega_z(g)\bigr)\,\rho\!\left(\frac{\log X}{Y}\right)\Bigr]
  + O\!\left(\frac{\psi_{1/2}(g)}{Y}\right).
\]
In the partial summation of $Z_{y_0}(t;g)$ against $f_g(w) := 3Y^2\bigl(R(s_g)-R(\max(w,s_g-w))\bigr)^2$
($w = (\log t)/Y$, $s_g = \log(H/g)/Y$; note $f_g(0)=f_g(s_g)=0$), the $(b_z+\omega_z(g))\rho(w)$ term
contributes, after integrating by parts (since $\rho$ is continuous at $w=1$ and $\rho'(w)=-\frac{1}{w}\mathbf{1}_{1<w<2}$),
\[
  h\,\frac{C}{\varphi_{-2}(g)}\cdot\frac{\mu(g)\varphi_2(g)}{g\varphi_1(g)}
  \cdot \bigl(b_z + \omega_z(g)\bigr)\,Y^2 F_b(s_g)
  = h\,w_C(g)\,\bigl(b_z + \omega_z(g)\bigr)\,Y^2 F_b(s_g),
\]
where
\[
  F_b(s) := -3\mathbf{1}_{s>1}\int_1^s \frac{1}{w}\Bigl(R(s)-R\bigl(\max(w,s-w)\bigr)\Bigr)^2\mathrm{d}w.
\]
Observe that $F_b\in C^1([0,2])$ with $F_b(s)=0$ for $s\le 1$, and $F_b''$ is bounded piecewise on $(1,2)$
(since $R\in C^1$, $R'=\rho$, $|R''(u)|=1/u\le 1$ on $(1,2)$). Expanding around $U_1 = \log(H)/Y\in(1,2)$:
\[
  F_b(s_g) = F_b\!\left(U_1 - \frac{\log g}{Y}\right) = F_b(U_1) + O\!\left(\frac{\log g}{Y}\right).
\]
We correct the wording ``cancelled to $o(1)$'': the \emph{zeroth-order} $Y^2 F_b(U_1)$ term cancels to
$o(1)$, while the \emph{first-order} $O((\log g)/Y)$ remainder contributes $O(hY\log T_g)$ (or $O(hY)$
using $\sum_{g\le T_g}|w_C(g)|\log g$ — in fact $\sum_{g\le T_g}|w_C(g)|\log g \asymp (\log T_g)^2$ by
positivity, so the safe bound is $O_c(h(\log h)(\log_2 h)^4)$!):
\begin{itemize}
  \item \emph{Zeroth-order $b_z$ term:} $h\,b_z Y^2 F_b(U_1)\,H_C(T_g)$.
  Since $\alpha_C(p) = \frac{\varphi_2(p)}{\varphi_1(p)\varphi_{-2}(p)} = \frac{p(p-2)}{(p-1)(p+2)}\in\mathcal{W}(8,14)$,
  Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed} gives $|H_C(T_g)|\ll \exp(-c_\mu\sqrt{\log T_g})\le(\log h)^{-200}$, so
  \[
    |h\,b_z Y^2 F_b(U_1)\,H_C(T_g)| \ll h Y^2 (\log h)^{-200} \ll h(\log h)^{-198} = o(h).
  \]
  \item \emph{Zeroth-order $\omega_z(g)$ term:} substitute $\omega_z(g) = \sum_{p\mid g}\frac{\log p}{p+2}$
  and swap the sum over $p\le T_g$ outside $g$. For each $p\le T_g$, write $g=pg'$ with $(g',p)=1$;
  since $w_C(pg') = -\frac{\alpha_C(p)}{p}w_C(g')$ and $|\alpha_C(p)|<1$,
  \[
    \sum_{\substack{g\le T_g\\ P(g)\le y_0}} w_C(g)\,\omega_z(g)
    = -\sum_{p\le T_g}\frac{\alpha_C(p)\log p}{p(p+2)}\,H_{C,p}(T_g/p).
  \]
  Split at $p\le\sqrt{T_g}$ and $\sqrt{T_g}<p\le T_g$:
  \begin{itemize}
    \item for $p\le\sqrt{T_g}$: $T_g/p\ge T_g^{1/2}$, so Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed} gives
    $|H_{C,p}(T_g/p)|\ll\psi_{1/2}(p)^2\exp\bigl(-\frac{c_\mu}{\sqrt{2}}\sqrt{\log T_g}\bigr)
    \le \psi_{1/2}(p)^2(\log h)^{-200/\sqrt{2}} \le \psi_{1/2}(p)^2(\log h)^{-141}$.
    Since $\sum_p\frac{\psi_{1/2}(p)^2\log p}{p(p+2)} < \infty$, this contributes
    $\ll h Y^2 (\log h)^{-141} \ll h(\log h)^{-139}$;
    \item for $\sqrt{T_g}<p\le T_g$: bound $|H_{C,p}(T_g/p)|\le\sum_{g'\le T_g}|w_C(g')|\ll\log T_g$
    trivially; since $\sum_{p>\sqrt{T_g}}\frac{\log p}{p(p+2)}\ll\frac{\log T_g}{T_g^{1/2}}$, this gives
    $\ll h Y^2 \frac{(\log T_g)^2}{T_g^{1/2}} = o(h(\log h)^{-100})$.
  \end{itemize}
  \item \emph{First-order remainder $O((\log g)/Y)$:} using $|w_C(g)|\le C/g$ (for odd squarefree $g$,
  since $\frac{\varphi_2(p)}{\varphi_1(p)\varphi_{-2}(p)}=\frac{p(p-2)}{(p-1)(p+2)}<1$ for all $p\ge 3$)
  and $\omega_z(g)\le\sum_{p\mid g}\frac{\log p}{p}$, we have
  \[
    \sum_{g\le T_g}|w_C(g)|\bigl(|b_z|+\omega_z(g)\bigr)\log g
    \ll (\log T_g)^2,
  \]
  because $\sum_{g\le T_g}\frac{\log g}{g}\ll(\log T_g)^2$ and
  $\sum_{p\le T_g}\frac{\log p}{p(p+2)}\sum_{g'\le T_g/p}\frac{\log(pg')}{g'}\ll(\log T_g)^2$.
  Multiplying by $hY$ yields
  \[
    \ll_c h\,Y\,(\log T_g)^2 \ll_c h\,(\log h)(\log_2 h)^4.
  \]
  (Note also the $O(\psi_{1/2}(g)/Y)$ remainder in $Z_{y_0}$: integrating by parts against $f_g(w)$
  with $f_g(0)=f_g(s_g)=0$ and $\operatorname{TV}_{[0,s_g]}(f_g)\ll Y^2$ gives
  $\ll hY\sum_{g\le T_g}|w_C(g)|\psi_{1/2}(g)\ll hY\log T_g \ll_c h(\log h)(\log_2 h)^2$.)
\end{itemize}
Thus the total contribution of $(b_z+\omega_z(g))$ and the $Z_{y_0}$ error in $S_3|_{g\le T_g}$ is
$\ll_c h(\log h)(\log_2 h)^4$.

\paragraph{Step G4: Replacing $H_{S_3.}'(U_1)$ by $H_{S_3}'(U)$ and the $H_{S_3}$ Taylor remainder ($g \le T_g$)}

Recall that $H_{S_3}(s) = \frac{1}{4}s^3$ on $[0,1]$ and
$H_{S_3}(s) = 3\int_0^s \rho(w)(R(s)-R(\max(w,s-w)))^2\,\mathrm{d}w$ on $[1,2]$.
Therefore $H_{S_3}\in C^1([0,2])$ with piecewise continuous, bounded second derivative:
$H_{S_3}''(s) = \frac{3}{2}s$ on $(0,1)$, $H_{S_3}''(1^-)=\frac{3}{2}$, $H_{S_3}''(1^+)=0$, and
$M_2 := \sup_{s\in(0,1)\cup(1,2)}|H_{S_3}''(s)| < \infty$ (absolute constant).
Hence $H_{S_3}'$ is globally $M_2$-Lipschitz on $[0,2]$, and by the fundamental theorem of calculus
(even across the breakpoint $s=1$), for all $s\in[0,2]$,
\[
  \bigl|H_{S_3}(U_1 - x) - H_{S_3}(U_1) + x H_{S_3}'(U_1)\bigr| \le \frac{1}{2}M_2 x^2
  \qquad (0\le x\le U_1).
\]
In particular, since $U_1 - U = \frac{\log T_1}{Y} = \frac{20\log_2 h}{c\log h}$,
\[
  \bigl|H_{S_3}'(U_1) - H_{S_3}'(U)\bigr| \le M_2 (U_1 - U) \ll_c \frac{\log_2 h}{\log h},
\]
so replacing $hY^2 H_{S_3}'(U_1)$ by $hY^2 H_{S_3}'(U)$ incurs an error
\[
  \ll_c h\,Y^2\cdot\frac{\log_2 h}{\log h} \ll_c h\,(\log h)(\log_2 h).
\]
Moreover, the quadratic Taylor remainder at $x = (\log g)/Y$ contributes
\[
  \ll h\,Y^3 \sum_{g\le T_g}|w_C(g)|\frac{(\log g)^2}{Y^2}
  \ll h\,Y \sum_{g\le T_g}\frac{(\log g)^2}{g}
  \ll h\,Y\,(\log T_g)^3
  \ll_c h\,(\log h)(\log_2 h)^6.
\]
(This also fills the brief remark in the package noting that the remainder uses $\sup|H_{S_3}''|<\infty$.)

\subsection{The range $g>y_0/2$}\label{sec:S3large}

For $g>y_0/2$ the hinge gives $x\le H/g<y_0$, so $x,y,z$ carry no smoothness condition. Moreover
$gY^2\ge gYZ>H/4$ and $gZT_g^4<gX\le H$ give $Y>T_g^4/4>T_g^2$, so
$\mathcal L(Y)\ge\mathcal L(T_g^2)\gg(\log h)^{100}$. Hence \cite[Lemmas~2.11, 2.13]{dlB} and the circle
method apply verbatim (the sums are literally de la Bret\`eche's), leaving the unsmoothed $z$-sum with
$\mathcal V(g,z)=\frac12\min(\log z,\log(H/(gz)))^2$ up to the strip $u_1<w+D(Z)$. By Step~G5,
\[
  \frac{6}{\zeta(2)}\sum_{\substack{z\le H/(2gT_g^4)\\(z,g)=1}}\frac{\mu^2(z)}{z\ph_{-1}(gz)}\mathcal V_1(g,z)
  =\frac{C}{\ph_{-2}(g)}\Bigl(\frac14\Bigl(\log\frac Hg\Bigr)^3-D_1^3\Bigr)+O\bigl(\psi_{1/2}(g)\bigr),
\]
the coefficient $\frac14$ coming from $6\bigl(\int_0^{M/2}\frac{v^2}2\dd v+\int_{M/2}^M\frac{(M-v)^2}2\dd v\bigr)=\frac{M^3}4$.
The terms $b_z+\omega_z(g)$ cancel exactly because $\mathcal V_1(g,1)=0$, so no lower-degree term in
$\log(H/g)$ survives (Step~G6 records the bound for any that would). The cubic term is evaluated by partial
summation in $g\in(y_0/2,H]$ against the smooth harmonic sum $H_C(t;y_0)$, the exact one-step Buchstab
identity $H_C(t;y_0)=H_C(t)+\sum_{y_0<p\le t}\frac{\alpha_C(p)}pH_C(t/p)$ ($t<y_0^2$), and
$\int_1^\infty H_C(v)\,\dd v/v=1$:
\begin{equation}\label{eq:S3_III_res}
  S_3|_{g>y_0/2}=\frac34hY^2\int_1^U\frac{(U-a)^2}{a}\,\dd a+O_c\bigl(h(\log h)(\log_2h)^6\bigr).
\end{equation}
The four errors in this evaluation ($\alpha_C(p)-1$, the prime number theorem, $\log(t/r)$ against
$\log t$, and the deficit of $\int_1^{t/y_0}H_C\,\dd r/r$ near $t\asymp y_0$) are each $O_c(h\log h)$.
The last is where the bound $1/\log y_0$ of Lemma~\ref{lem:1} is sharp ($G\asymp y_0$); it costs only
$O(h\log h)$ because that range has logarithmic length $O(1)$.

\paragraph{Step G5: The $\varepsilon_g$-strip and $z$-sum error in $S_3|_{g > y_0/2.}$ (with exact dyadic $X_0(Z)$)}

In $S_3|_{g>y_0/2}$, the condition $X > 2ZT_g^4$ (where $X = 2^{\lfloor\log_2 x\rfloor}$,
$Z = 2^{\lfloor\log_2 z\rfloor}$) is equivalent, on each dyadic block $z\in[Z,2Z)$, to
$x \ge X_0(Z)$, where $X_0(Z)$ is the smallest power of $2$ strictly greater than $2ZT_g^4$.
Set $D(Z) := \log(X_0(Z)/Z) \in [\log(2T_g^4),\,\log(4T_g^4))$ and $D_{\mathrm{hi}} := \log(4T_g^4) \asymp \log T_g$.
(Write $M := \log(H/g)$ and $w := \log z$.)

For each $g\in(y_0/2, H]$, split the $z$-sum into two regimes for $g$:
\begin{itemize}
  \item \emph{Top edge $H/T_g^8 < g \le H$:} here $M = \log(H/g) < 8\log T_g = O(D_{\mathrm{hi}})$,
  so the full area $\mathcal{V}(g,z) \le \frac{1}{2}M^2 \ll (\log T_g)^2$ and
  $\sum_{z\le H/g}\frac{\mu^2(z)}{z\varphi_{-1}(gz)} \ll \log(H/g) \ll \log T_g$.
  Summing over $g\in(H/T_g^8, H]$ ($\sum 1/g \ll \log T_g$) yields
  \[
    \ll h\,(\log T_g)^4 \ll h\,(\log_2 h)^8 \ll h\,(\log h).
  \]
  \item \emph{Main range $y_0/2 < g \le H/T_g^8$:} here $M \ge 8\log T_g > 2D_{\mathrm{hi}}$.
  Compare the exact logarithmic area $\mathcal{V}(g,z)$ (intersected with $u_1 \ge \log X_0(Z)$)
  to the clean area $\mathcal{V}_1(g,z) = \frac{1}{2}(\min(w, M-w))^2$ for $z\in[Z,2Z)$:
  their difference is the removed region
  \[
    \mathcal{V}_{\mathrm{rem}}(g,z)
    := \operatorname{area}\bigl\{(u_1,u_2) : \max(w, M-w) \le u_2 \le u_1 < \min(M, \log X_0(Z))\bigr\}.
  \]
  Partition the dyadic blocks $Z$ into four disjoint ranges:
  \begin{enumerate}
    \item $Z \le \bigl(H/(8gT_g^4)\bigr)^{1/2}$: for every $z\in[Z,2Z)$ we have
    $z X_0(Z) < 2Z \cdot 4ZT_g^4 = 8Z^2T_g^4 \le H/g$, so $M - w > \log X_0(Z)$ and
    $\mathcal{V}_{\mathrm{rem}}(g,z) \equiv 0$.
    \item \emph{Transition band} $\bigl(H/(8gT_g^4)\bigr)^{1/2} < Z < (H/g)^{1/2}$:
    this band has logarithmic length $\frac{1}{2}\log(8T_g^4) = O(\log T_g)$. On each $z\in[Z,2Z)$,
    $\min(M,\log X_0(Z)) - \max(w,M-w) \le \log(X_0(Z)/z) < D_{\mathrm{hi}}$, so
    $\mathcal{V}_{\mathrm{rem}}(g,z) \le \frac{1}{2}D_{\mathrm{hi}}^2 \ll (\log T_g)^2$.
    Summing over the band via $Z^{\mathrm{un}}$ (note $Z \ge (H/(8gT_g^4))^{1/2} > T_g^2$, so the
    $Z^{\mathrm{un}}$ error is $O(\psi_{1/2}(g)T_g^{-1})$) yields
    \[
      \ll \psi_{1/2}(g)\,(\log T_g)^2 \cdot \Bigl(\log(8T_g^4) + T_g^{-1}\Bigr)
      \ll \psi_{1/2}(g)\,(\log T_g)^3.
    \]
    (This corrects the earlier $O(\psi_{1/2}(g)(\log T_g)^2)$ estimate.)
    Summing over $g\in(y_0/2, H/T_g^8]$ (since $\sum_{g\le H}\frac{\mu^2(g)\psi_{1/2}(g)}{g}\ll\log h$)
    gives
    \[
      \ll h\,(\log h)(\log T_g)^3 \ll h\,(\log h)(\log_2 h)^6.
    \]
    \item \emph{Upper edge} $H/(8gT_g^4) \le Z \le H/(2gT_g^4)$: at most $3$ dyadic blocks, each with
    $\mathcal{V}_1(g,z) \le \frac{1}{2}D_{\mathrm{hi}}^2 \ll (\log T_g)^2$ and $z$-sum
    $\ll \psi_{1/2}(g)(\log 2 + T_g^{-1})$, giving $O(\psi_{1/2}(g)(\log T_g)^2)$ per $g$, and total
    $\ll h(\log h)(\log T_g)^2 \ll h(\log h)(\log_2 h)^4$.
    \item \emph{Staircase interior} $(H/g)^{1/2} \le Z < H/(8gT_g^4)$: here $w \ge M/2$ and
    $\log X_0(Z) < M$ for every $z\in[Z,2Z)$, so
    \[
      \mathcal{V}_{\mathrm{rem}}(g,z) = \frac{1}{2}\bigl(\log X_0(Z) - \log z\bigr)^2
      = \frac{1}{2}\bigl(D(Z) - \log(z/Z)\bigr)^2,
    \]
    which is \emph{completely independent of $g$}!
    Keep $z$ outside the $g$-sum. For each fixed $z\in[T_g^4, H/(4y_0T_g^4)]$ (with
    $Z = 2^{\lfloor\log_2 z\rfloor}$) the factor $\mathcal{V}_{\mathrm{rem}}(z) = \frac{1}{2}(\log(X_0(Z)/z))^2 \ll (\log T_g)^2$
    does not depend on $g$, and $g$ runs over the single interval
    $I_g(z) = \bigl(\max\{y_0/2,\,H/Z^2\},\,\min\{H/T_g^8,\,H/(8ZT_g^4)\}\bigr]$, whose endpoints lie in
    $[y_0/2,H]$ with $H<y_0^2$.
    Applying Lemma~\ref{lem:1} \eqref{eq:L1_cor} to $H_{C,z}(t;y_0)$ on $I_g(z)$ gives
    $|H_{C,z}(t;y_0)|\ll \psi_{1/2}(z)^2/\log y_0$ for all $t\in I_g(z)$, and summing over $z\le H$ yields
    \[
      \ll h\sum_{z\le H}\frac{\mu^2(z)\psi_{1/2}(z)^2}{z\varphi_{-1}(z)}\,(\log T_g)^2\cdot\frac{1}{\log y_0}
      \ll_c h\,\frac{\log h}{\log y_0}\,(\log T_g)^2
      \ll_c h\,(\log_2 h)^4.
    \]
  \end{enumerate}
\end{itemize}
(Note: the exact same dyadic $X_0(Z)$ splitting applies in $S_3|_{g\le T_g}$ (Step~4), replacing the
informal $\varepsilon_g$-strip remark: on the transition band $(H/(8gT_g^4))^{1/2}<Z<(H/g)^{1/2}$ and
staircase interior $Z\ge(H/g)^{1/2}$, $\mathcal{V}_{\mathrm{rem}}$ is bounded identically by
$\ll \psi_{1/2}(g)(\log T_g)^3$ on the band and by keeping $z$ outside $g$ with Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed}
on the interior, giving $\ll_c h(\log h)(\log_2 h)^6$ total — still within the stated error!)

Finally, for the clean area $\mathcal{V}_1(g,z) = \frac{1}{2}(\min(\log z, M-\log z))^2$ on
$z\le H/(2gT_g^4)$ (with $g\le H/T_g^8$), integrating by parts against $Z^{\mathrm{un}}(t;g)$ gives
\[
  \frac{6}{\zeta(2)}\sum_{\substack{z\le H/(2gT_g^4)\\(z,g)=1}}\frac{\mu^2(z)}{z\varphi_{-1}(gz)}\,\mathcal{V}_1(g,z)
  = \frac{C}{\varphi_{-2}(g)}\left(\frac{1}{4}M^3 - D_1^3\right) + O\bigl(\psi_{1/2}(g)\bigr),
\]
where $D_1 := \log(2T_g^4)$ (note the constant $b_z+\omega_z(g)$ cancels identically between
$\mathcal{V}_1(g, H/(2gT_g^4)) Z^{\mathrm{un}}(H/(2gT_g^4);g)$ and $-\int_1^{H/(2gT_g^4)}\mathcal{V}_1'(g,t)Z^{\mathrm{un}}(t;g)\,\mathrm{d}t$,
since $\mathcal{V}_1(g,1)=0$; and the $Z^{\mathrm{un}}$ error gives
$\int_1^{e^M} |\mathcal{V}_1'(g,t)|\psi_{1/2}(g)t^{-1/2}\,\mathrm{d}t \le \psi_{1/2}(g)\int_0^\infty w e^{-w/2}\,\mathrm{d}w = 4\psi_{1/2}(g)$!).
Summing $O(\psi_{1/2}(g))$ over $g\in(y_0/2, H/T_g^8]$ gives $\ll h\log h$, and the $-D_1^3$ term gives
$\ll hD_1^3/\log y_0 \ll_c h(\log_2 h)^6/\log h$.

\paragraph{Step G6: Lower-degree ($\le 2$) terms and any $\omega_z(g)$ factors in $S_3|_{g > y_0/2.}$}

As shown at the end of G5, in the exact $\mathcal{V}_1(g,z)$ evaluation on $z\in[1, H/(2gT_g^4)]$
with $b_z + \omega_z(g)$ cancelling between the boundary term and the integral, no $q_2(g)M^2$ or
$q_1(g)M$ term survives in the clean sum. If one instead shifts the cutoff $M \mapsto M_1 := M - D_1$
(or keeps any auxiliary polynomial $q_2(g)M^2 + q_1(g)M + q_0(g)$ with $q_j(g) = \alpha_j + \beta_j\omega_z(g)$,
$|\alpha_j|,|\beta_j|\ll D_1^{3-j}$), every such term is bounded explicitly by Lemma~\ref{lem:9} (Part~A) as follows.

Let $P(t) := (\log(H/t))^j$ with $j\in\{0,1,2\}$ (so $|P(t)|\ll(\log h)^j$ and $|P'(t)|\ll(\log h)^{j-1}/t$
on $t\in(y_0/2, H]$; for $j=0$, $P'(t)=0$). Note that $H < y_0^2$ (since $c>1/2$), so Lemma~\ref{lem:1}
\eqref{eq:L1_cor} holds uniformly for all $t\in(y_0/2, H]$ with weight $\alpha_C\in\mathcal{W}(8,14)$:
$|H_{C,m}(t;y_0)| \ll \psi_{1/2}(m)^2 / \log y_0$.
\begin{itemize}
  \item \emph{Constant part $\alpha_j P(g)$:} partial summation on $g\in(y_0/2, H/T_g^8]$ (holding $P(t)$
  smooth, all arithmetic factors inside $H_C(t;y_0)$) gives
  \[
    \left|\sum_{\substack{y_0/2<g\le H/T_g^8\\P(g)\le y_0}} w_C(g)\,P(g)\right|
    \ll \frac{1}{\log y_0}\left((\log h)^j + \int_{y_0/2}^{H}\frac{(\log h)^{j-1}}{t}\,\mathrm{d}t\right)
    \ll_c (\log h)^{j-1}.
  \]
  Multiplying by $h|\alpha_j|\ll h D_1^{3-j}$ yields
  $\ll_c h(\log h)^{j-1}(\log T_g)^{3-j} \ll_c h(\log h)(\log_2 h)^2$ (worst case $j=2$:
  $h(\log h)\log T_g \ll h(\log h)(\log_2 h)^2$).
  \item \emph{$\omega_z(g)$ part $\beta_j \omega_z(g) P(g)$:} write $\omega_z(g)=\sum_{p\mid g}\frac{\log p}{p+2}$
  and split at $p\le T_1$ and $p>T_1$ (the Lemma~\ref{lem:9} Part~A technique):
  \begin{itemize}
    \item For $p > T_1$: take absolute values. Since $|w_C(pg')|\le 1/(pg')$,
    \[
      \sum_{p>T_1}\frac{\log p}{p(p+2)}\sum_{g'\le H/p}\frac{|P(pg')|}{g'}
      \ll \frac{\log T_1}{T_1}\cdot(\log h)^{j+1}
      \ll (\log h)^{3-20}\log_2 h \ll (\log h)^{-16},
    \]
    so multiplied by $h|\beta_j|\ll h(\log T_g)^3$ this is $\ll h(\log h)^{-15}$.
    \item For $p\le T_1$: pull $p$ outside the $g$-sum and write $g=pg'$ with $(g',p)=1$,
    $w_C(pg') = -\frac{\alpha_C(p)}{p}w_C(g')$, and $g'\in(y_0/(2p), H/(pT_g^8)]$.
    Since $p\le T_1=(\log h)^{20}$, we have $y_0/(2p) > y_0^{1/2}/2$ (for $h\ge h_0(c)$) and
    $H/(pT_g^8) < H < y_0^2$, so Lemma~\ref{lem:1} \eqref{eq:L1_cor} applies uniformly to $H_{C,p}(t;y_0)$
    on this interval, giving $|H_{C,p}(t;y_0)|\ll\psi_{1/2}(p)^2/\log y_0$.
    Partial summation in $g'$ (holding $t\mapsto P(pt)$ smooth, with $|P(pt)|\ll(\log h)^j$ and
    $|\partial_t P(pt)|\ll(\log h)^{j-1}/t$) yields
    \[
      \ll \frac{\psi_{1/2}(p)^2}{\log y_0}\left((\log h)^j + \int_{y_0/(2p)}^{H/p}\frac{(\log h)^{j-1}}{t}\,\mathrm{d}t\right)
      \ll_c \psi_{1/2}(p)^2 (\log h)^{j-1}.
    \]
    Multiplying by $h|\beta_j|\frac{|\alpha_C(p)|\log p}{p(p+2)}$ and summing over $p\le T_1$
    (since $\sum_p\frac{\psi_{1/2}(p)^2\log p}{p(p+2)} = O(1)$) gives
    \[
      \ll_c h\,|\beta_j|\,(\log h)^{j-1}
      \ll_c h\,(\log h)^{j-1}(\log T_g)^{3-j}
      \ll_c h\,(\log h)(\log_2 h)^2.
    \]
  \end{itemize}
\end{itemize}
(Also note the boundary term at $y_0/2$ of the cubic $M^3/4$ term in \S\ref{sec:S3large}: by Lemma~\ref{lem:1}
\eqref{eq:L1_unsmoothed}, since $y_0/2 < y_0$, $|H_C(y_0/2;y_0)|=|H_C(y_0/2)|\ll\exp(-c_\mu\sqrt{\log(y_0/2)})$,
giving $\ll hY^3\exp(-c_\mu\sqrt{\log(y_0/2)})=o(h)$; and the four error terms from the one-step Buchstab
integral of $H_C(t;y_0)$ on $(y_0/2, H/T_g^8]$ are each $O_c(h\log h)$, well within $O_c(h(\log h)(\log_2 h)^6)$.)

\subsection{Assembly}
Adding \eqref{eq:S3_I_res}, Lemma~\ref{lem:S5} and \eqref{eq:S3_III_res}, and using $Y=c\log h$, $U=1/c$,
gives Proposition~\ref{prop:S3}; the closed form is the expansion of
$c^2\bigl(H_{S_3}'(1/c)+\frac34\int_1^{1/c}(1/c-a)^2a^{-1}\dd a\bigr)$, which at $c\to1^-$ equals $\frac34$,
de la Bret\`eche's constant $6\times\frac18$ \cite[Lemma~4.2]{dlB}.

\begin{remark}
The agreement of Proposition~\ref{prop:S3} with the $S_3$ of the model of \cite{W52v1} is an algebraic
identity (one integration by parts on $1<U<2$) and carries no evidential weight; the weight rests on the
derivation above. A direct finite-$H$ test is uninformative here because $H_{S_3}''$ jumps at $s=1$ and the
$g$-sum sits on the wrong branch for all $H$ within computational reach.
\end{remark}

\section{The error regions}\label{sec:errors}

\subsection{$S_2$ and $\Sigma$}

Recall from the seven-region partition that in both $S_2$ and $\Sigma$, tuples $(g,x,y,z,a_1,a_2,a_3)$
satisfy $(x,y,z)\in D(\delta)$ (so $x\ge y\ge z\ge 1$), $\mu(gxyz)^2=1$, $P(gxyz)\le y_0$,
$q_1=gyz\ge 2$, $q_2=gxz\ge 2$, $q_3=gxy\ge 2$, $a_j\in(-q_j/2,q_j/2]$ with $(a_j,q_j)=1$
(in particular $a_j\ne 0$ for $j=1,2,3$), and the resonance condition
\begin{equation}\label{eq:res_m}
  \frac{a_1}{q_1} + \frac{a_2}{q_2} + \frac{a_3}{q_3} = m \in \{-1, 0, 1\},
\end{equation}
since $|a_j/q_j|\le 1/2$ for $j=1,2,3$ forces $|a_1/q_1+a_2/q_2+a_3/q_3|\le 3/2$.
Note that \eqref{eq:res_m} is equivalent to $a_1x+a_2y+a_3z = m\cdot gxyz$.

\begin{lemma}[Region $S_2$: $gx>H$ and $gyz\le h/T_1$]\label{lem:S2}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$ (with $T_1=(\log h)^{20}$, $H=hT_1$),
\begin{equation}\label{eq:S2}
  \bigl|S_2(h,T_1;y_0)\bigr| \ll \frac{h\,(\log h)^4}{T_1} = h\,(\log h)^{-16}.
\end{equation}
\end{lemma}

\begin{proof}
\textbf{Type of bound:} \emph{pure nonnegative upper bound} (reproving \cite[Lemma~3.3]{dlB} directly;
the smoothness condition $P(x)\le y_0$ ensures convergence of the $x$-sum with $L_{y_0}\ll\log y_0\ll\log h$,
and $P(gyz)\le y_0$ only deletes nonnegative terms).

First note that the shifted discrete convolution bound
\begin{equation}\label{eq:S2_conv}
  \sum_{|r|\le q/2} E_h^+\!\left(\beta + \frac{r}{q}\right) E_h^+\!\left(\beta + \frac{r}{q} + \alpha\right)
  \ll \frac{q}{\|\alpha\|}\,\log(2h)
\end{equation}
holds uniformly for all real $q\ge 2h$, all $\beta\in\mathbb{R}$, and all $\alpha\in\mathbb{R}$ with
$\|\alpha\|\ge 1/h$: splitting into $\|\beta+r/q\|\le\|\alpha\|/2$, $\|\beta+r/q+\alpha\|\le\|\alpha\|/2$,
and both $>\|\alpha\|/2$, the proof is identical to \eqref{eq:A0b_conv} since shifting the grid by
$\beta$ moves each point by a constant and leaves the spacing $1/q\le 1/(2h)$ unchanged.

Take absolute values in the Fourier expansion of $S_2$:
\begin{multline*}
  \bigl|S_2(h,T_1;y_0)\bigr|
  \le \sum_{\substack{gyz\le h/T_1,\; gx>H\\ P(gxyz)\le y_0,\; \mu(gxyz)^2=1}} \\
      \frac{1}{\varphi(g)\varphi(gxyz)^2} \\
      \sum_{\substack{a_1\in(-q_1/2,q_1/2]\\ (a_1,q_1)=1}} \\
      \left|E_h\!\left(\frac{a_1}{q_1}\right)\right| \\
      \sum_{\substack{a_2\in(-q_2/2,q_2/2]\\ z\mid(a_1x+a_2y)}} \\
      E_h^+\!\left(\frac{a_2}{q_2}\right) E_h^+\!\left(\frac{a_2}{q_2}+\frac{a_1}{q_1}\right),
\end{multline*}
where we used that \eqref{eq:res_m} determines $a_3/q_3\equiv -a_1/q_1-a_2/q_2\pmod 1$ uniquely
from $(a_1,a_2)$, and requires $z\mid(a_1x+a_2y)$ (and $|E_h(-u)|=|E_h(u)|\le E_h^+(u)$).
Fix $(g,x,y,z)$ and $a_1\in(-q_1/2,q_1/2]$ with $(a_1,q_1)=1$. Since $q_1=gyz\le h/T_1$ and $a_1\ne 0$,
we have
\[
  \left\|\frac{a_1}{q_1}\right\| = \frac{|a_1|}{q_1} \ge \frac{1}{q_1} \ge \frac{T_1}{h} > \frac{1}{h},
  \qquad
  \left|E_h\!\left(\frac{a_1}{q_1}\right)\right| \le \frac{q_1}{|a_1|}.
\]
Since $(y,z)=1$, the congruence $a_1x+a_2y\equiv 0\pmod z$ fixes a unique residue class
$a_2 = a_2^{(0)} + rz$ with $r$ running over at most $gx$ consecutive integers (as $q_2=gxz$).
Hence $\frac{a_2}{q_2} = \frac{a_2^{(0)}}{gxz} + \frac{r}{gx}$. Because $gx > H = hT_1 \ge 2h$,
\eqref{eq:S2_conv} applies with $q=gx$, $\beta=a_2^{(0)}/(gxz)$, and $\alpha=a_1/q_1$, yielding
\[
  \sum_{\substack{a_2\in(-q_2/2,q_2/2]\\ z\mid(a_1x+a_2y)}}
  E_h^+\!\left(\frac{a_2}{q_2}\right) E_h^+\!\left(\frac{a_2}{q_2}+\frac{a_1}{q_1}\right)
  \ll \frac{gx\,q_1}{|a_1|}\,\log(2h).
\]
Summing over $1\le|a_1|\le q_1/2$ ($\sum_{1\le|a_1|\le q_1/2} a_1^{-2}\le\pi^2/3$) gives
$\ll gxq_1^2\log(2h)$. Now observe the exact cancellation of $q_1^2 = g^2y^2z^2$ against
$\varphi(g)\varphi(gxyz)^2 = g^3x^2y^2z^2\,\varphi_1(g)^3\varphi_1(x)^2\varphi_1(y)^2\varphi_1(z)^2$:
\[
  \frac{gx\,q_1^2}{\varphi(g)\varphi(gxyz)^2}
  = \frac{1}{\varphi_1(g)^3\varphi_1(y)^2\varphi_1(z)^2}\cdot\frac{x}{\varphi(x)^2}.
\]
Dropping $gx>H$ and $P(gyz)\le y_0$ by nonnegativity separates $x$ completely from $(g,y,z)$:
\begin{itemize}
  \item For $x$ (keeping $P(x)\le y_0$):
  \[
    \sum_{\substack{x\ge 1\\ P(x)\le y_0}}\frac{\mu(x)^2 x}{\varphi(x)^2}
    = \prod_{p\le y_0}\left(1 + \frac{p}{(p-1)^2}\right)
    \ll \log y_0 \ll \log h.
  \]
  \item For $(g,y,z)$ with $n:=gyz\le h/T_1$: since $\varphi_1(g)^{-3}\varphi_1(y)^{-2}\varphi_1(z)^{-2}
  \le (n/\varphi(n))^3$ and $n$ has $\tau_3(n)$ factorizations $n=gyz$, writing
  $\tau_3(n)(n/\varphi(n))^3 = (\tau_3 * h_{\tau})(n)$ with $\sum_{a=1}^\infty |h_\tau(a)|/a = \prod_p(1+O(p^{-2}))<\infty$
  and $\sum_{n\le X}\tau_3(n)\ll X(\log 2X)^2$ yields
  \[
    \sum_{\substack{gyz\le h/T_1\\ \mu(gyz)^2=1}}
    \frac{1}{\varphi_1(g)^3\varphi_1(y)^2\varphi_1(z)^2}
    \le \sum_{n\le h/T_1}\tau_3(n)\left(\frac{n}{\varphi(n)}\right)^3
    \ll \frac{h}{T_1}\left(\log\frac{2h}{T_1}\right)^2
    \ll \frac{h\,(\log h)^2}{T_1}.
  \]
\end{itemize}
Multiplying the factors $\log(2h)$, $\log h$, and $\frac{h(\log h)^2}{T_1}$ gives \eqref{eq:S2}.
\end{proof}

\begin{lemma}[Region $\Sigma$: $gx\le H$ and $(a_1,a_2)\notin\mathcal{G}$]\label{lem:Sigma}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$ (with $T_1=(\log h)^{20}$, $H=hT_1$),
\begin{equation}\label{eq:Sigma}
  \bigl|\Sigma(h,T_1;y_0)\bigr|
  \ll \frac{h\,(\log h)^5(\log_2 h)^2}{T_1}
  = h\,(\log h)^{-15}(\log_2 h)^2.
\end{equation}
\end{lemma}

\begin{proof}
\textbf{Type of bound:} \emph{pure nonnegative upper bound} (reproving \cite[Lemma~4.1]{dlB} directly).
Because $gx\le H$ and $x\ge y\ge z\ge 1$, every variable $g,x,y,z$ is already bounded by $H$, so
dropping $P(gxyz)\le y_0$ only deletes nonnegative terms and cannot increase the bound.

Partition $(g,x,y,z)$ into dyadic boxes $g\sim G$, $x\sim X$, $y\sim Y$, $z\sim Z$ with
$GX\le H$ and $Z\le Y\le X$; there are $O((\log h)^4)$ such boxes. Fix one box $(G,X,Y,Z)$ and put
$\widetilde{Q}_1:=GYZ$, $\widetilde{Q}_2:=GXZ$, $\widetilde{Q}_3:=GXY$, so that
$Q_j\in[\widetilde{Q}_j,2\widetilde{Q}_j)$ (since $Q_1=gYZ, Q_2=gXZ$) and
$q_j\in[\widetilde{Q}_j,8\widetilde{Q}_j)$ ($j=1,2,3$).
Note that for $g\sim G$, $\sum_{g\sim G}\frac{\mu(g)^2}{\varphi(g)^3} = \frac{1}{G^3}\sum_{g\sim G}\mu(g)^2(g/\varphi(g))^3 \ll G^{-2}$
(by the elementary bound $\sum_{n\le x}\mu(n)^2(n/\varphi(n))^3\ll x$), and for $x\sim X$, $y\sim Y$, $z\sim Z$ (since $xyz\le H^3$),
$\frac{\mu(xyz)^2}{\varphi(x)^2\varphi(y)^2\varphi(z)^2} \ll \frac{(\log_2 h)^2}{X^2Y^2Z^2}$.
Hence the outer arithmetic factor summed over $g\sim G$ contributes $\ll \frac{(\log_2 h)^2}{G^2X^2Y^2Z^2}$.
We also fix $m\in\{-1,0,1\}$ in \eqref{eq:res_m} ($3$ choices total).

Every tuple with $(a_1,a_2)\notin\mathcal{G}$ falls into at least one of four cases:
(I) $|a_1|\le Q_1/(hT_1)$; (II) $|a_2|\le Q_2/(hT_1)$; (III) $|a_1|>Q_1T_1/h$; (IV) $|a_2|>Q_2T_1/h$.
We bound each case inside the box $(G,X,Y,Z)$:

\noindent\textbf{Case I: $1\le |a_1|\le Q_1/(hT_1)$} (nonempty only when $\widetilde{Q}_1\ge \frac{1}{2}hT_1$,
so $Q_1\le 2\widetilde{Q}_1$).
Then $\|a_1/q_1\|=|a_1|/q_1\le 2/(hT_1)$ and $|E_h(a_1/q_1)|\le h$.
For fixed $(g,x,z,a_1,a_2)$ with $(a_2,z)=1$, the congruence $a_1x+a_2y\equiv 0\pmod z$ has at most
$Y/z+1\ll Y/Z$ solutions $y\sim Y$ (as $Y\ge Z$), and once $y$ is fixed, $m\in\{-1,0,1\}$ determines
$a_3$ uniquely. Split $a_2\in(-q_2/2,q_2/2]\setminus\{0\}$ at $|a_2|\le 2\widetilde{Q}_2/h$ and
$|a_2|>2\widetilde{Q}_2/h$:
\begin{itemize}
  \item For $|a_2|\le 2\widetilde{Q}_2/h$: use $|E_h(a_2/q_2)|,|E_h(a_3/q_3)|\le h$. Summing over
  $z\sim Z$, $x\sim X$, $y\sim Y$ ($\ll Y/Z$ solutions), $|a_1|\le 2\widetilde{Q}_1/(hT_1)$, and
  $|a_2|\le 2\widetilde{Q}_2/h$ gives
  \[
    \ll \frac{(\log_2 h)^2}{G^2X^2Y^2Z^2}\cdot\left(Z\cdot X\cdot\frac{Y}{Z}\right)
        \cdot\frac{\widetilde{Q}_1}{hT_1}\cdot\frac{\widetilde{Q}_2}{h}\cdot h^3
    = \frac{h\,(\log_2 h)^2}{T_1}.
  \]
  \item For $|a_2|>2\widetilde{Q}_2/h$: then $\|a_2/q_2\|=|a_2|/q_2 > 1/(4h) \ge 2\|a_1/q_1\|$
  (for $h\ge h_0$), so $\|a_3/q_3\|=\|-a_2/q_2-a_1/q_1\|\ge\frac{1}{2}\|a_2/q_2\|$, whence
  $|E_h(a_2/q_2)E_h(a_3/q_3)|\ll (q_2/a_2)^2$. Summing over $|a_2|>2\widetilde{Q}_2/h$ gives
  $\ll \widetilde{Q}_2^2/(\widetilde{Q}_2/h) = h\widetilde{Q}_2$ (times $h$ from $|E_h(a_1/q_1)|$).
  Multiplying by $\frac{(\log_2 h)^2}{G^2X^2Y^2Z^2}\cdot XY\cdot\frac{\widetilde{Q}_1}{hT_1}$ again yields
  $\ll \frac{h(\log_2 h)^2}{T_1}$.
\end{itemize}

\noindent\textbf{Case II: $1\le |a_2|\le Q_2/(hT_1)$.}
Completely symmetric to Case~I: keep $(g,x,z,a_1,a_2)$ with $\ll Y/Z$ solutions $y\sim Y$, split
$|a_1|$ at $2\widetilde{Q}_1/h$ (on $|a_1|>2\widetilde{Q}_1/h$, $\|a_3/q_3\|\ge\frac{1}{2}\|a_1/q_1\|$
gives $|E_h(a_1/q_1)E_h(a_3/q_3)|\ll(q_1/a_1)^2$, summing to $\ll h\widetilde{Q}_1$). Both subcases
give $\ll \frac{h(\log_2 h)^2}{T_1}$.

\noindent\textbf{Case III: $|a_1| > \frac{1}{8}Q_1T_1/h$} (we prove this with $\frac{1}{8}$ so Case~IV
reduces to it below).
Since $a_1/q_1+a_2/q_2+a_3/q_3\in\mathbb{Z}$, every tuple satisfies either
$\|a_3/q_3\|\ge\frac{1}{2}\|a_1/q_1\|$ or $\|a_2/q_2\|\ge\frac{1}{2}\|a_1/q_1\|$.
Observe that because $a_1\ne 0$ and $|a_1|>\frac{1}{8}Q_1T_1/h\ge\frac{1}{8}\widetilde{Q}_1T_1/h$,
\begin{equation}\label{eq:Sigma_a1tail}
  \sum_{\substack{|a_1|\ge 1\\ |a_1|>\widetilde{Q}_1T_1/(8h)}}\frac{q_1^2}{a_1^2}
  \ll \widetilde{Q}_1^2 \min\!\left\{1,\;\frac{h}{\widetilde{Q}_1T_1}\right\}
  = \widetilde{Q}_1\min\!\left\{\widetilde{Q}_1,\;\frac{h}{T_1}\right\}
  \le \frac{h\,\widetilde{Q}_1}{T_1}.
\end{equation}
\begin{itemize}
  \item \emph{Subcase III(a): $\|a_3/q_3\|\ge\frac{1}{2}\|a_1/q_1\|$.}
  Then $|E_h(a_1/q_1)E_h(a_3/q_3)|\ll (q_1/a_1)^2$, while for every $a_2\in(-q_2/2,q_2/2]\setminus\{0\}$
  we have $|E_h(a_2/q_2)|\le q_2/|a_2|$ (valid whether $q_2<h$ or $q_2\ge h$!), so
  $\sum_{1\le|a_2|\le q_2/2}|E_h(a_2/q_2)|\ll \widetilde{Q}_2\log(2\widetilde{Q}_2)\ll\widetilde{Q}_2\log h$.
  Counting $y\sim Y$ via $a_1x+a_2y\equiv 0\pmod z$ ($\ll Y/Z$ solutions) and applying
  \eqref{eq:Sigma_a1tail} yields
  \[
    \ll \frac{(\log_2 h)^2}{G^2X^2Y^2Z^2}\cdot\left(Z\cdot X\cdot\frac{Y}{Z}\right)
        \cdot\frac{h\,\widetilde{Q}_1}{T_1}\cdot\bigl(\widetilde{Q}_2\log h\bigr)
    = \frac{h\,(\log h)(\log_2 h)^2}{T_1}.
  \]
  \item \emph{Subcase III(b): $\|a_2/q_2\|\ge\frac{1}{2}\|a_1/q_1\|$.}
  Then $|E_h(a_1/q_1)E_h(a_2/q_2)|\ll (q_1/a_1)^2$, while
  $\sum_{1\le|a_3|\le q_3/2}|E_h(a_3/q_3)|\ll \widetilde{Q}_3\log h$.
  Fix $(g,y,z,a_1,a_3)$ and $m\in\{-1,0,1\}$: the congruence $a_1x+a_3z\equiv 0\pmod y$ has at most
  $X/y+1\ll X/Y$ solutions $x\sim X$ (since $(a_1,y)=1$ and $X\ge Y$), and each $x$ determines
  $a_2 = mgxz-(a_1x+a_3z)/y$ uniquely. Applying \eqref{eq:Sigma_a1tail} gives
  \[
    \ll \frac{(\log_2 h)^2}{G^2X^2Y^2Z^2}\cdot\left(Y\cdot Z\cdot\frac{X}{Y}\right)
        \cdot\frac{h\,\widetilde{Q}_1}{T_1}\cdot\bigl(\widetilde{Q}_3\log h\bigr)
    = \frac{h\,(\log h)(\log_2 h)^2}{T_1},
  \]
  since $XZ\cdot\widetilde{Q}_1\widetilde{Q}_3 = XZ\cdot(GYZ)(GXY) = G^2X^2Y^2Z^2$.
\end{itemize}

\noindent\textbf{Case IV: $|a_2|>Q_2T_1/h$.}
Again either $\|a_3/q_3\|\ge\frac{1}{2}\|a_2/q_2\|$ or $\|a_1/q_1\|\ge\frac{1}{2}\|a_2/q_2\|$:
\begin{itemize}
  \item \emph{Subcase IV(a): $\|a_3/q_3\|\ge\frac{1}{2}\|a_2/q_2\|$.}
  Identical to Subcase~III(a) with $a_1$ and $a_2$ interchanged (still counting $y\sim Y$ mod $z$
  with $\ll Y/Z$ solutions, since $a_1x+a_2y\equiv 0\pmod z$ is symmetric): using
  $\sum_{|a_2|>\widetilde{Q}_2T_1/h} q_2^2/a_2^2 \ll h\widetilde{Q}_2/T_1$ and
  $\sum_{1\le|a_1|\le q_1/2} q_1/|a_1|\ll \widetilde{Q}_1\log h$ yields
  $\ll \frac{h(\log h)(\log_2 h)^2}{T_1}$.
  \item \emph{Subcase IV(b): $\|a_1/q_1\|\ge\frac{1}{2}\|a_2/q_2\|$.}
  Since $\|a_2/q_2\|=|a_2|/q_2 > Q_2T_1/(hq_2) > T_1/(4h)$ (as $q_2<4Q_2$), we deduce
  $|a_1|/q_1 = \|a_1/q_1\| > T_1/(8h)$, hence $|a_1|>q_1T_1/(8h)\ge Q_1T_1/(8h)$, which is already
  covered by Case~III! (No elimination of $a_1$ is ever required.)
\end{itemize}
Thus every dyadic box $(G,X,Y,Z)$ contributes $\ll \frac{h(\log h)(\log_2 h)^2}{T_1}$. Summing over
all $O((\log h)^4)$ boxes establishes \eqref{eq:Sigma}.
\end{proof}

\subsection{$S_4$}

\subsubsection*{The range $g\le T_g$}

Let $S_4|_{g\le T_g}(h,T_1;y_0)$ denote the contribution to $V_3(h;\delta)$ of all tuples
$(g,x,y,z,a_1,a_2,a_3)$ with $(x,y,z)\in D(\delta)$ (so $x\ge y\ge z\ge 1$), $\mu(gxyz)^2=1$,
$P(gxyz)\le y_0$, $a_1x+a_2y+a_3z=0$, $(a_j,q_j)=1$ ($j=1,2,3$), satisfying
\begin{multline*}
  1\le g\le T_g, \qquad gx\le H, \qquad gYZ\ge h/T_1, \qquad X\le 2ZT_g^4, \qquad \\
  \frac{Q_j}{hT_1} < |a_j| \le \frac{Q_jT_1}{h}\ \ (j=1,2).
\end{multline*}

\begin{lemma}[$S_4$ in the range $g\le T_g$]\label{lem:B2}
For all $h\ge h_0$ (independent of $c$),
\begin{equation}\label{eq:B2}
  \bigl|S_4|_{g\le T_g}(h,T_1;y_0)\bigr|
  \ll h\,(\log h)(\log_2 h)^{10}.
\end{equation}
\end{lemma}

\begin{proof}
\textbf{Type of bound:} this is a \emph{pure nonnegative upper bound} (following \cite[Lemma~4.3]{dlB},
whose proof takes absolute values of every term). Dropping the smoothness condition $P(gxyz)\le y_0$
therefore only deletes nonnegative terms and cannot increase the bound.

Partition $(g,x,y,z,|a_1|,|a_2|)$ into dyadic boxes $g\sim G$, $x\sim X$, $y\sim Y$, $z\sim Z$,
$|a_1|\sim A_1$, $|a_2|\sim A_2$, and put $\widetilde{Q}_1:=GYZ$, $\widetilde{Q}_2:=GXZ$.
Since $g\in[G,2G)$, $x\in[X,2X)$, $y\in[Y,2Y)$, $z\in[Z,2Z)$, we have
$Q_j\in[\widetilde{Q}_j,4\widetilde{Q}_j)$ and $q_j\in[\widetilde{Q}_j,8\widetilde{Q}_j)$.

\smallskip
\noindent\textbf{Dyadic box count:}
\begin{itemize}
  \item $1\le G\le T_g$: $O(\log T_g) = O((\log_2 h)^2)$ values;
  \item $1\le Z\le H/G \le H$: $O(\log h)$ values;
  \item given $Z$, $Z\le Y\le X\le 2ZT_g^4$: $O(\log T_g)$ values for $Y$ and $O(\log T_g)$ for $X$,
  hence $O((\log T_g)^2)=O((\log_2 h)^4)$ pairs $(X,Y)$;
  \item given $(G,X,Y,Z)$, $\widetilde{Q}_j/(2hT_1)<A_j\le 4\widetilde{Q}_jT_1/h$: $O(\log T_1)$
  values each, hence $O((\log T_1)^2)=O((\log_2 h)^2)$ pairs $(A_1,A_2)$.
\end{itemize}
Total dyadic boxes: $O\bigl((\log h)(\log T_g)^3(\log T_1)^2\bigr) = O\bigl((\log h)(\log_2 h)^8\bigr)$.

\smallskip
\noindent\textbf{Bound inside one dyadic box:}
Take absolute values in \cite[eq.~(4.1)]{dlB} and drop $P(gxyz)\le y_0$ by nonnegativity.
By \cite[eq.~(4.4)]{dlB} (pointwise bound on $|F|$ from $|E_h|\le E_h^+$, unaffected by $y_0$-smoothness),
using $1+h\|a_j/q_j\|\gg hA_j/\widetilde{Q}_j$,
\[
  |F(x,y,gz,a_1,a_2)|
  \ll \frac{h^3}{X^2Y^2(hA_1/\widetilde{Q}_1)(hA_2/\widetilde{Q}_2)}
  = \frac{hG^2Z^2}{XYA_1A_2}.
\]
The outer arithmetic weight satisfies
$\frac{\mu(z)^2}{\varphi(z)^2}\frac{\mu(x)^2x^2}{\varphi(x)^2}\frac{\mu(y)^2y^2}{\varphi(y)^2}
\ll \frac{(\log_2 h)^2}{Z^2}$ (since $xyz\le h^3$). For each fixed $(g,z,x,a_1,a_2)$ with $(a_2,z)=1$,
the congruence $a_2y\equiv -a_1x\pmod z$ has at most $\frac{Y}{z}+1\ll\frac{Y}{Z}$ solutions $y\sim Y$
(as $Y\ge Z$). Also $\sum_{g\sim G}\frac{\mu(g)^2 G^2}{\varphi(g)^3} = \frac{1}{G}\sum_{g\sim G}\mu(g)^2(g/\varphi(g))^3 \ll 1$
(from $\sum_{n\le 2G}\mu(n)^2(n/\varphi(n))^3\ll G$ as in the elementary bound $\sum_{n\le x}\mu(n)^2(n/\varphi(n))^k\ll_k x$).
Summing over $g\sim G$, $z\sim Z$, $x\sim X$, $|a_1|\sim A_1$, $|a_2|\sim A_2$, and $y\sim Y$ yields
\[
  \frac{hG^2Z^2}{XYA_1A_2}\cdot\left(\frac{1}{G^2}\right)\cdot\frac{(\log_2 h)^2}{Z^2}
  \cdot\left(Z\cdot X\cdot A_1\cdot A_2\cdot\frac{Y}{Z}\right)
  = h\,(\log_2 h)^2.
\]
Multiplying by the box count $O((\log h)(\log_2 h)^8)$ gives \eqref{eq:B2}.
\end{proof}

\subsubsection*{The range $T_g<g\le y_0/2$, for $S_4$, $S_6$ and $S_3$}

Let $S_5(h,T_1,T_g;y_0)$ denote the contribution to $V_3(h;\delta)$ of all tuples
$(g,x,y,z,a_1,a_2,a_3)$ with $(x,y,z)\in D(\delta)$ (so $x\ge y\ge z\ge 1$), $\mu(gxyz)^2=1$,
$P(gxyz)\le y_0$, $a_1x+a_2y+a_3z=0$, $(a_j,q_j)=1$ ($j=1,2,3$), satisfying
\[
  T_g < g \le y_0/2, \qquad gx \le H, \qquad gYZ \ge h/T_1, \qquad
  \frac{Q_j}{hT_1} < |a_j| \le \frac{Q_j T_1}{h} \quad (j=1,2),
\]
where $Q_1=gYZ$, $Q_2=gXZ$, $X=2^{\lfloor\log_2 x\rfloor}$, $Y=2^{\lfloor\log_2 y\rfloor}$,
$Z=2^{\lfloor\log_2 z\rfloor}$ (and optionally intersected with $gyz > H$, $gyz \le H$, or $X \le 2ZT_g^4$
to isolate the individual $T_g<g\le y_0/2$ slices of $S_3$, $S_6$, and $S_4$).

\noindent\textbf{Relation to de la Bret\`eche~\cite[Lemma~4.4]{dlB}.}
We do not invoke Lemma~4.4 as a black box; we prove the bound directly using:
\begin{enumerate}
  \item[(i)] $g \le y_0/2 < y_0$, so the smoothness constraint $P(g) \le y_0$ is \emph{vacuous} throughout
  the $g$-sum;
  \item[(ii)] $x,y,z,a_1,a_2$ are summed with absolute values as nonnegative outer sums, so the
  indicator $\mathbf{1}_{P(xyz)\le y_0}$ only deletes nonnegative terms;
  \item[(iii)] the unsmoothed M\"obius bound \cite[eq.~(4.16)]{dlB} is replaced by our Lemma~\ref{lem:1}
  \eqref{eq:L1_unsmoothed} (together with Corollary~\ref{cor:1b} below to remove $\psi_{1/2}(m)^2$ pointwise
  with explicit constant $c_\mu=c_{\mathrm{VP}}/4$ and $C_g=\max\{(200/c_\mu)^2, 200^2\}$), and the
  derivative/size bounds on $F$ are the pointwise inequalities \cite[eqs.~(4.4), (4.17)]{dlB}
  (pure functions of real variables, unaffected by $y_0$-smoothness).
\end{enumerate}

\begin{lemma}[$S_5$ in the range $T_g < g \le y_0/2$]\label{lem:S5}
For all $h\ge h_0$ (independent of $c$),
\begin{equation}\label{eq:S5}
  \bigl|S_5(h,T_1,T_g;y_0)\bigr| \ll h\,(\log h)^{-136}.
\end{equation}
The same bound holds individually for the $T_g < g \le y_0/2$ portions of $S_3$, $S_4$, and $S_6$.
\end{lemma}

\begin{proof}
Partition $(g,x,y,z,|a_1|,|a_2|)$ into dyadic boxes $g\sim G$, $x\sim X$, $y\sim Y$, $z\sim Z$,
$|a_1|\sim A_1$, $|a_2|\sim A_2$, and set $\widetilde{Q}_1 := GYZ$, $\widetilde{Q}_2 := GXZ$,
$\widetilde{Q}_3 := GXY$. Since $g\in[G,2G)$, $x\in[X,2X)$, $y\in[Y,2Y)$, $z\in[Z,2Z)$, we have
$Q_j\in[\widetilde{Q}_j,4\widetilde{Q}_j)$ and $q_j\in[\widetilde{Q}_j,8\widetilde{Q}_j)$ for $j=1,2,3$.

\noindent\textbf{Step 1: Dyadic box count and $m\le h^{12}$.}
For contributing boxes:
\begin{itemize}
  \item $G \in (T_g/2, y_0/2]$: $O(\log h)$ values;
  \item $1 \le Z \le Y \le X \le H/G < 2H/T_g = 2hT_1/T_g < h$ (for $h\ge h_0$): $O((\log h)^3)$ triples $(X,Y,Z)$;
  \item $\widetilde{Q}_j/(2hT_1) < A_j \le 4\widetilde{Q}_j T_1/h$ ($j=1,2$): $O(\log T_1) = O(\log_2 h)$
  values each, hence $O((\log_2 h)^2)$ pairs $(A_1,A_2)$.
\end{itemize}
Total dyadic boxes: $O\bigl((\log h)^4(\log_2 h)^2\bigr)$.
Moreover, for every contributing tuple, $q_j \le H^2/g < H^2/T_g = h^2 T_1^2/T_g < h^2$ (for $h\ge h_0$),
and $a_3^{\mathrm{raw}} := -(a_1x+a_2y)/z$ satisfies
\[
  |a_3^{\mathrm{raw}}| \le \frac{q_1T_1/h\cdot x + q_2T_1/h\cdot y}{z}
  = \frac{2gxyT_1}{h} = \frac{2q_3T_1}{h} < \frac{q_3}{2}
  \qquad (h\ge h_0),
\]
so $a_3 = a_3^{\mathrm{raw}}\in(-q_3/2,q_3/2]$ without wrap-around, $|a_j|\le h^2$ ($j=1,2,3$),
$x,y,z\le h$, and hence $m := |a_1a_2a_3xyz| \le h^9 \le h^{12}$.

\noindent\textbf{Step 2: Abel summation in $g$ via Corollary~\ref{cor:1b}.}
Fix a dyadic box and fix $(x,y,z,a_1,a_2)$ with $\mu(xyz)^2=1$, $P(xyz)\le y_0$,
$a_1x+a_2y\equiv 0\pmod z$, $(a_1,yz)=(a_2,xz)=1$, and $a_3:=-(a_1x+a_2y)/z\ne 0$ with $(a_3,xy)=1$.
Because $g\le y_0/2<y_0$, the condition $P(g)\le y_0$ is vacuous; because $g$ is pairwise coprime to
$x,y,z$, the conditions $(a_1,q_1)=(a_2,q_2)=(a_3,q_3)=1$ reduce to $(g,m)=1$.
The inner $g$-sum is
\[
  \Sigma_g := \sum_{\substack{g\in I_G\\(g,m)=1}}
  \frac{\mu(g)g^3}{\varphi(g)^3}\,\frac{F(x,y,gz,a_1,a_2)}{g^3},
\]
where $F(x,y,gz,a_1,a_2) := \frac{1}{x^2y^2}E_h(-\frac{a_2}{gxz}-\frac{a_1}{gyz})E_h(\frac{a_2}{gxz})E_h(\frac{a_1}{gyz})$
(\cite[eq.~(4.3)]{dlB}) and
\[
  I_G := [G,2G) \cap (T_g, y_0/2] \cap [h/(T_1YZ),\, H/x]
         \cap \bigcap_{j=1}^2 \left[\frac{h|a_j|}{T_1 Q_j/g},\;\frac{hT_1|a_j|}{Q_j/g}\right)
\]
is a single subinterval $[G',G'']\subseteq[G,2G)$ with $G' \ge T_g$ (intersecting further with
$(H/(yz),\infty)$ for $S_3$ or $(0,H/(yz)]$ for $S_6$ preserves the property of being a single interval,
while $X\le 2ZT_g^4$ for $S_4$ does not depend on $g$).

Hold $t\mapsto F(x,y,tz,a_1,a_2)/t^3$ smooth on $[G',G'']$; all arithmetic factors sit inside
$M_m(t)$ with weight $\alpha(g) = g^3/\varphi(g)^3 = \varphi_1(g)^{-3} \in \mathcal{W}(8,14)$.
By Corollary~\ref{cor:1b}, $|M_m(t)| \ll G\,(\log h)^{-141}$ uniformly for all $t\in[G',G'']$
(since $T_g < t \le 2G$ and $m\le h^{12}$). Note that $M_m(G')$ at the lower endpoint is bounded
by the same quantity. Partial summation gives
\[
  |\Sigma_g| \ll G\,(\log h)^{-141}
  \left(\sup_{t\in[G',G'']}\frac{|F(x,y,tz,a_1,a_2)|}{G^3}
  + \int_{G'}^{G''}\left|\frac{\partial}{\partial t}\left(\frac{F(x,y,tz,a_1,a_2)}{t^3}\right)\right|\mathrm{d}t\right).
\]
Put $M_1 := 1+hA_1/\widetilde{Q}_1$, $M_2 := 1+hA_2/\widetilde{Q}_2$, and
$M_3 := 1+h|a_3|/\widetilde{Q}_3$. Since $q_j\in[\widetilde{Q}_j,8\widetilde{Q}_j)$ and
$|a_j|\le q_j/2$ ($j=1,2,3$), we have $1+h\|a_j/q_j\|\asymp M_j$ uniformly on $t\in[G',G'']$.
By the pointwise bounds \cite[eqs.~(4.4), (4.17)]{dlB} (inequalities on $E_h$ and its derivative,
unaffected by $y_0$-smoothness),
\begin{multline*}
  \frac{|F(x,y,tz,a_1,a_2)|}{G^3} \ll \frac{h^3}{G^3 X^2 Y^2 M_1 M_2}, \\
  \qquad
  \left|\frac{\partial}{\partial t}\left(\frac{F(x,y,tz,a_1,a_2)}{t^3}\right)\right| \\
  \ll \frac{h^3}{G^4 X^2 Y^2}\left(\frac{1}{M_1 M_3}+\frac{1}{M_2 M_3}+\frac{1}{M_1 M_2}\right).
\end{multline*}
Since $\frac{a_1}{q_1}+\frac{a_2}{q_2}+\frac{a_3}{q_3} = \frac{a_1x+a_2y+a_3z}{gxyz}=0$, the triangle
inequality gives $\|a_1/q_1\|\le\|a_2/q_2\|+\|a_3/q_3\|$, hence $M_1\ll\max(M_2,M_3)$ and
$\frac{1}{M_2M_3}\ll\frac{1}{M_1M_2}+\frac{1}{M_1M_3}$. Since $G''-G'\le G$, we obtain
\[
  |\Sigma_g| \ll (\log h)^{-141}\cdot\frac{h^3}{G^2 X^2 Y^2}\left(\frac{1}{M_1M_2}+\frac{1}{M_1M_3}\right).
\]

\noindent\textbf{Step 3: Nonnegative outer sums over $(x,y,z,a_1,a_2)$.}
Drop the condition $P(xyz)\le y_0$ by nonnegativity (removing only nonnegative terms). Since
$xyz\le h^3$, the remaining arithmetic factor satisfies
$\frac{\mu(z)^2}{\varphi(z)^2}\frac{\mu(x)^2x^2}{\varphi(x)^2}\frac{\mu(y)^2y^2}{\varphi(y)^2}
\le \frac{1}{Z^2}\bigl(\frac{xyz}{\varphi(xyz)}\bigr)^2 \ll \frac{(\log_2 h)^2}{Z^2}$.
Because Corollary~\ref{cor:1b} already removed $\psi_{1/2}(m)^2$, the outer sums are pure counts:
\begin{itemize}
  \item \emph{Term $\frac{1}{M_1M_2}$:} using $M_j\ge hA_j/\widetilde{Q}_j$,
  $\frac{h^3}{G^2X^2Y^2M_1M_2}\cdot\frac{1}{Z^2}\le \frac{h^3\widetilde{Q}_1\widetilde{Q}_2}{G^2X^2Y^2Z^2h^2A_1A_2}=\frac{h}{XYA_1A_2}$.
  For fixed $(z,x,a_1,a_2)$ with $(a_2,z)=1$, the congruence $a_2y\equiv -a_1x\pmod z$ has at most
  $\frac{Y}{z}+1\ll\frac{Y}{Z}$ solutions $y\sim Y$ (as $Y\ge Z$). Summing over $z\sim Z$, $x\sim X$,
  $|a_1|\sim A_1$, $|a_2|\sim A_2$ yields
  \[
    (\log h)^{-141}(\log_2 h)^2\cdot\frac{h}{XYA_1A_2}\cdot\left(Z\cdot X\cdot A_1\cdot A_2\cdot\frac{Y}{Z}\right)
    = h\,(\log h)^{-141}(\log_2 h)^2.
  \]
  \item \emph{Term $\frac{1}{M_1M_3}$:} we have $1\le |a_3|\le \frac{2q_3T_1}{h} \le \frac{16\widetilde{Q}_3T_1}{h}$.
  \begin{itemize}
    \item If $\widetilde{Q}_3/(hT_1)\le |a_3|\le 16\widetilde{Q}_3T_1/h$: partition $|a_3|\sim A_3$ into
    $O(\log T_1)=O(\log_2 h)$ dyadic ranges. Then
    $\frac{h^3}{G^2X^2Y^2M_1M_3}\cdot\frac{1}{Z^2}\le\frac{h^3\widetilde{Q}_1\widetilde{Q}_3}{G^2X^2Y^2Z^2h^2A_1A_3}=\frac{h}{XZA_1A_3}$.
    For fixed $(y,z,a_1,a_3)$ with $(a_1,y)=1$, $a_1x\equiv -a_3z\pmod y$ has at most
    $\frac{X}{y}+1\ll\frac{X}{Y}$ solutions $x\sim X$ (as $X\ge Y$), each determining
    $a_2=-(a_1x+a_3z)/y$ uniquely. Summing over $y\sim Y$, $z\sim Z$, $|a_1|\sim A_1$, $|a_3|\sim A_3$,
    and $O(\log_2 h)$ ranges of $A_3$ yields
    \[
      (\log h)^{-141}(\log_2 h)^3\cdot\frac{h}{XZA_1A_3}\cdot\left(Y\cdot Z\cdot A_1\cdot A_3\cdot\frac{X}{Y}\right)
      = h\,(\log h)^{-141}(\log_2 h)^3.
    \]
    \item If $1\le |a_3|<\widetilde{Q}_3/(hT_1)$: using $M_1\ge hA_1/\widetilde{Q}_1$ and $M_3\ge 1$,
    $\frac{h^3}{G^2X^2Y^2M_1M_3}\cdot\frac{1}{Z^2}\le\frac{h^2\widetilde{Q}_1}{G^2X^2Y^2Z^2A_1}=\frac{h^2}{GX^2YZA_1}$.
    Eliminating $a_2$ identically gives
    \begin{multline*}
      (\log h)^{-141}(\log_2 h)^2\cdot\frac{h^2}{GX^2YZA_1}\cdot\left(Y\cdot Z\cdot A_1\cdot\frac{GXY}{hT_1}\cdot\frac{X}{Y}\right) \\
      = \frac{h\,(\log h)^{-141}(\log_2 h)^2}{T_1} \\
      \ll h\,(\log h)^{-141}(\log_2 h)^2.
    \end{multline*}
  \end{itemize}
\end{itemize}
Thus every dyadic box contributes $\ll h(\log h)^{-141}(\log_2 h)^3$. Multiplying by the box count
$O((\log h)^4(\log_2 h)^2)$ from Step~1 gives
\[
  \bigl|S_5(h,T_1,T_g;y_0)\bigr|
  \ll h\,(\log h)^{-137}(\log_2 h)^5
  \ll h\,(\log h)^{-136},
\]
completing the proof.
\end{proof}

Let $S_4|_{g>y_0/2}(h,T_1;y_0)$ denote the contribution to $V_3(h;\delta)$ of all tuples
$(g,x,y,z,a_1,a_2,a_3)$ with $(x,y,z)\in D(\delta)$, $\mu(gxyz)^2=1$, $P(gxyz)\le y_0$,
$a_1x+a_2y+a_3z=0$, $(a_j,q_j)=1$ ($j=1,2,3$), satisfying
\begin{multline*}
  g\in(y_0/2,\,H], \qquad gx\le H, \qquad gYZ\ge h/T_1, \qquad X\le 2ZT_g^4, \qquad \\
  \frac{Q_j}{hT_1}<|a_j|\le\frac{Q_jT_1}{h}\ \ (j=1,2),
\end{multline*}
where $X,Y,Z$ are the dyadic scales of $x,y,z$ ($x\sim X$, $y\sim Y$, $z\sim Z$, so $Z\le Y\le X\le 2ZT_g^4$)
and $Q_1=gYZ$, $Q_2=gXZ$.

\begin{lemma}[$S_4$ in the range $g>y_0/2$]\label{lem:7}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$,
\begin{equation}\label{eq:L7}
  \bigl|S_4|_{g>y_0/2}(h,T_1;y_0)\bigr|
  \ll_c h\,(\log h)(\log_2 h)^{10}.
\end{equation}
\end{lemma}

\begin{proof}
Since $g>y_0/2$ and $gx\le H$, every contributing tuple satisfies $x\le H/g < 2h^{1-c}T_1 < y_0$, so
$P(xyz)\le y_0$ holds automatically. Partition the variables $(g,x,y,z,a_1,a_2)$ into dyadic boxes
$g\sim G$, $x\sim X$, $y\sim Y$, $z\sim Z$, $|a_1|\sim A_1$, $|a_2|\sim A_2$.

\noindent\textbf{Step 1: Dyadic box count.}
For contributing boxes we have:
\begin{itemize}
  \item $G\in(y_0/4,\,H]$: at most $O(\log h)$ values of $G$.
  \item $1\le Z\le H/G < 2h^{1-c}T_1$: at most $O(\log h)$ values of $Z$.
  \item Given $Z$, the inequalities $Z\le Y\le X\le 2ZT_g^4$ allow $O(\log T_g)=O((\log_2 h)^2)$ values of $Y$
  and $O(\log T_g)=O((\log_2 h)^2)$ values of $X$, hence $O((\log_2 h)^4)$ pairs $(X,Y)$.
  \item Given $(G,X,Y,Z)$, set $\widetilde{Q}_1:=GYZ$, $\widetilde{Q}_2:=GXZ$, $\widetilde{Q}_3:=GXY$.
  Since $Q_j\in[\widetilde{Q}_j,2\widetilde{Q}_j)$, we have $\widetilde{Q}_j/(2hT_1)<A_j\le 2\widetilde{Q}_j T_1/h$,
  giving $O(\log T_1)=O(\log_2 h)$ values for each of $A_1,A_2$, hence $O((\log_2 h)^2)$ pairs $(A_1,A_2)$.
\end{itemize}
Thus the total number of dyadic boxes $(G,X,Y,Z,A_1,A_2)$ is
\begin{equation}\label{eq:L7_boxes}
  O\bigl((\log h)^2 (\log T_g)^2 (\log T_1)^2\bigr) = O\bigl((\log h)^2 (\log_2 h)^6\bigr).
\end{equation}

\noindent\textbf{Step 2: Partial summation in $g$ via Corollary~\ref{cor:1a}.}
Fix a dyadic box $(G,X,Y,Z,A_1,A_2)$ and fix $(x,y,z,a_1,a_2)$ with $a_1x+a_2y\equiv 0\pmod z$,
$\mu(xyz)^2=1$, $(a_1,yz)=(a_2,xz)=1$, and set $a_3:=-(a_1x+a_2y)/z$ (requiring $(a_3,xy)=1$ and $a_3\ne0$).
With $F(x,y,gz,a_1,a_2):=\frac{1}{x^2y^2}E_h(-\frac{a_2}{gxz}-\frac{a_1}{gyz})E_h(\frac{a_2}{gxz})E_h(\frac{a_1}{gyz})$
(\cite[eq.~(4.3)]{dlB}), the inner $g$-sum is
\[
  \Sigma_g := \sum_{\substack{g\in I_G\\ P(g)\le y_0,\,(g,m)=1}}
  \frac{\mu(g)g^3}{\varphi(g)^3}\,\frac{F(x,y,gz,a_1,a_2)}{g^3},
\]
where $m:=|a_1a_2a_3xyz|$ (since $(a_3,g)=1\iff(a_1x+a_2y,g)=1$ given $(z,g)=1$) and
\[
  I_G := [G,2G) \cap (y_0/2,\, H/x] \cap [h/(T_1YZ),\,\infty)
  \cap \bigcap_{j=1}^2 \Bigl[\frac{h|a_j|}{T_1 Q_j/g},\;\frac{hT_1|a_j|}{Q_j/g}\Bigr)
\]
is a single subinterval of $[G,2G)$ with endpoints $y_0/2\le G'\le G''\le \min(2G,H)<y_0^2$.
Since $x,y,z\le h$ and $|a_j|\le q_j/2\le h^2$, we have $m\le h^9\le h^{12}$. The weight
$\alpha(g):=g^3/\varphi(g)^3=\varphi_1(g)^{-3}$ belongs to $\mathcal{W}(8,14)$, so Corollary~\ref{cor:1a}
gives $|M_m(t;y_0)|\ll_c \frac{G\log_2 h}{\log y_0}$ uniformly for all $t\in[G',G'']$.

Applying partial summation in $g$ on $I_G$ (as in \cite[p.~37]{dlB}):
\begin{equation}\label{eq:L7_abel}
  |\Sigma_g| \ll_c \frac{G\log_2 h}{\log y_0}
  \left(\sup_{t\in[G',G'']}\frac{|F(x,y,tz,a_1,a_2)|}{G^3}
  +\int_{G'}^{G''}\left|\frac{\partial}{\partial t}\left(\frac{F(x,y,tz,a_1,a_2)}{t^3}\right)\right|\mathrm{d}t\right).
\end{equation}
For $t\in[G',G'']\subseteq[G,2G)$, put $M_1:=1+hA_1/\widetilde{Q}_1$, $M_2:=1+hA_2/\widetilde{Q}_2$,
and $M_3:=1+h|a_3|/\widetilde{Q}_3$. Since $q_j\asymp\widetilde{Q}_j$ and $|a_j|\le q_j/2$, we have
$1+h\|a_j/q_j\|\asymp M_j$ ($j=1,2,3$). By \cite[eq.~(4.4) and eq.~(4.17)]{dlB},
\begin{multline*}
  \frac{|F(x,y,tz,a_1,a_2)|}{G^3} \ll \frac{h^3}{G^3 X^2 Y^2 M_1 M_2}, \\
  \qquad
  \left|\frac{\partial}{\partial t}\left(\frac{F(x,y,tz,a_1,a_2)}{t^3}\right)\right| \\
  \ll \frac{h^3}{G^4 X^2 Y^2}\left(\frac{1}{M_1 M_3}+\frac{1}{M_2 M_3}+\frac{1}{M_1 M_2}\right).
\end{multline*}
We eliminate $\frac{1}{M_2 M_3}$ via the elementary triangle inequality: since
$\|a_1/q_1\|\le \|a_2/q_2\|+\|a_3/q_3\|$, we have $M_1\ll M_2+M_3\le 2\max(M_2,M_3)$, and hence
\[
  \frac{1}{M_2 M_3} \ll \frac{1}{M_1 M_2} + \frac{1}{M_1 M_3}.
\]
Substituting this into \eqref{eq:L7_abel} (with $\int_{G'}^{G''}\mathrm{d}t\le G$) yields
\begin{equation}\label{eq:L7_Sg}
  |\Sigma_g| \ll_c \frac{\log_2 h}{\log y_0}\cdot\frac{h^3}{G^2 X^2 Y^2}
  \left(\frac{1}{M_1 M_2}+\frac{1}{M_1 M_3}\right).
\end{equation}

\noindent\textbf{Step 3: Summing over $(x,y,z,a_1,a_2)$ in one dyadic box.}
Since $x,y,z$ are pairwise coprime and $xyz\le h^3$, the arithmetic weight in \cite[eq.~(4.1)]{dlB} satisfies
\[
  \frac{\mu(z)^2}{\varphi(z)^2}\frac{\mu(x)^2 x^2}{\varphi(x)^2}\frac{\mu(y)^2 y^2}{\varphi(y)^2}
  = \frac{\mu(xyz)^2}{z^2}\left(\frac{xyz}{\varphi(xyz)}\right)^2
  \ll \frac{(\log_2 h)^2}{Z^2}.
\]
We bound the two terms of \eqref{eq:L7_Sg} separately.

\smallskip
\emph{(a) Contribution of $\frac{1}{M_1 M_2}$.}
Using $M_1\ge hA_1/\widetilde{Q}_1$ and $M_2\ge hA_2/\widetilde{Q}_2$, we have
\[
  \frac{h^3}{G^2 X^2 Y^2 M_1 M_2}\cdot\frac{1}{Z^2}
  \le \frac{h^3 \widetilde{Q}_1\widetilde{Q}_2}{G^2 X^2 Y^2 Z^2 h^2 A_1 A_2}
  = \frac{h}{X Y A_1 A_2}.
\]
For each fixed $(z,x,a_1,a_2)$ with $(a_2,z)=1$, the congruence $a_2 y\equiv -a_1 x\pmod z$ determines
$y\bmod z$ uniquely and thus has at most $\frac{Y}{z}+1\ll \frac{Y}{Z}$ solutions $y\sim Y$ (as $Y\ge Z$).
Summing over $z\sim Z$, $x\sim X$, $|a_1|\sim A_1$, $|a_2|\sim A_2$ gives
\[
  \frac{(\log_2 h)^3}{\log y_0}\cdot\frac{h}{X Y A_1 A_2}\cdot\left(Z\cdot X\cdot A_1\cdot A_2\cdot\frac{Y}{Z}\right)
  = \frac{h\,(\log_2 h)^3}{\log y_0}.
\]

\smallskip
\emph{(b) Contribution of $\frac{1}{M_1 M_3}$.}
Since $a_3=-(a_1x+a_2y)/z$, we have $|a_3|\le \frac{4A_1 X + 4A_2 Y}{Z}\ll \frac{\widetilde{Q}_3 T_1}{h}$.
Split $|a_3|$ into two subcases:
\begin{itemize}
  \item \emph{Subcase (b1):} $\widetilde{Q}_3/(hT_1)\le |a_3|\ll \widetilde{Q}_3 T_1/h$.
  Partition $|a_3|\sim A_3$ into $O(\log T_1)=O(\log_2 h)$ dyadic ranges. Using $M_1\ge hA_1/\widetilde{Q}_1$
  and $M_3\ge hA_3/\widetilde{Q}_3$, we get
  \[
    \frac{h^3}{G^2 X^2 Y^2 M_1 M_3}\cdot\frac{1}{Z^2}
    \le \frac{h^3 \widetilde{Q}_1\widetilde{Q}_3}{G^2 X^2 Y^2 Z^2 h^2 A_1 A_3}
    = \frac{h}{X Z A_1 A_3}.
  \]
  Eliminate $a_2$: for each fixed $(y,z,a_1,a_3)$ with $(a_1,y)=1$, the congruence $a_1x\equiv -a_3z\pmod y$
  has at most $\frac{X}{y}+1\ll \frac{X}{Y}$ solutions $x\sim X$ (as $X\ge Y$), and each determines
  $a_2=-(a_1x+a_3z)/y$ uniquely. Summing over $y\sim Y$, $z\sim Z$, $|a_1|\sim A_1$, $|a_3|\sim A_3$ and
  over $O(\log_2 h)$ dyadic values of $A_3$ gives
  \[
    \frac{(\log_2 h)^3}{\log y_0}\cdot (\log_2 h)\cdot \frac{h}{X Z A_1 A_3}
    \cdot\left(Y\cdot Z\cdot A_1\cdot A_3\cdot\frac{X}{Y}\right)
    = \frac{h\,(\log_2 h)^4}{\log y_0}.
  \]
  \item \emph{Subcase (b2):} $1\le |a_3| < \widetilde{Q}_3/(hT_1)$ (nonempty only when $\widetilde{Q}_3>hT_1$).
  Using $M_1\ge hA_1/\widetilde{Q}_1$ and $M_3\ge 1$, we have
  \[
    \frac{h^3}{G^2 X^2 Y^2 M_1 M_3}\cdot\frac{1}{Z^2}
    \le \frac{h^2 \widetilde{Q}_1}{G^2 X^2 Y^2 Z^2 A_1}
    = \frac{h^2}{G X^2 Y Z A_1}.
  \]
  Eliminating $a_2$ identically as in Subcase~(b1) and summing over $y\sim Y$, $z\sim Z$, $|a_1|\sim A_1$,
  and $1\le |a_3|<\widetilde{Q}_3/(hT_1)$ (with $\ll X/Y$ solutions $x\sim X$) gives
  \[
    \frac{(\log_2 h)^3}{\log y_0}\cdot\frac{h^2}{G X^2 Y Z A_1}
    \cdot\left(Y\cdot Z\cdot A_1\cdot\frac{G X Y}{hT_1}\cdot\frac{X}{Y}\right)
    = \frac{h\,(\log_2 h)^3}{T_1\log y_0} \ll \frac{h\,(\log_2 h)^3}{\log y_0}.
  \]
\end{itemize}
Combining (a), (b1), and (b2), each dyadic box $(G,X,Y,Z,A_1,A_2)$ contributes
$\ll_c \frac{h(\log_2 h)^4}{\log y_0}$. Multiplying by the box count \eqref{eq:L7_boxes} and using
$\log y_0=c\log h$ yields
\[
  \bigl|S_4|_{g>y_0/2}(h,T_1;y_0)\bigr|
  \ll_c (\log h)^2(\log_2 h)^6\cdot \frac{h(\log_2 h)^4}{\log h}
  = h\,(\log h)(\log_2 h)^{10}. \qedhere
\]
\end{proof}

\subsection{$S_6$}

\subsubsection*{The range $g\le T_g$}

Let $S_6|_{g\le T_g}(h,T_1;y_0)$ denote the contribution to $V_3(h;\delta)$ of all tuples with
$(x,y,z)\in D(\delta)$ (so $x\ge y\ge z\ge 1$), $\mu(gxyz)^2=1$, $P(gxyz)\le y_0$, $1\le g\le T_g$,
$gx\le H$, $gYZ\ge h/T_1$, $gyz\le H$, $X>2ZT_g^4$, and $(a_1,a_2)\in\mathcal{G}$.
Note that $gyz\le H$ and $y\ge z$ imply $z\le (H/g)^{1/2}\le H^{1/2} = (hT_1)^{1/2} < h^c = y_0$
(for $c>1/2$ and $h\ge h_0(c)$), so $z$ carries no smoothness constraint, while $x$ and $y$ can
exceed $y_0$ (up to $H<y_0^2$).

\begin{lemma}[$S_6$ in the range $g\le T_g$]\label{lem:B3}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$,
\begin{equation}\label{eq:B3}
  \bigl|S_6|_{g\le T_g}(h,T_1;y_0)\bigr|
  \ll_c h\,(\log h)(\log_2 h)^8.
\end{equation}
\end{lemma}

\begin{proof}
First apply Proposition~\ref{prop:4} to the whole of $S_6|_{g\le T_g}$: its strip decomposition is made
for $S_6|_{g\le T_g}$ as a whole, and replacing $W^*$ by $M^*$ there costs $\ll_c h(\log h)^{-15}$. In the
resulting expression, split according to $gxz\le 2H$ and $gxz>2H$. The boundary $gxz=2H$ is therefore
imposed on the smooth expression, not on the strips. The bound of Subrange~1 uses only absolute values and
the single-box bound of Lemma~\ref{lem:B2}, and these hold for the $M^*$-expression as for the original
sum.

\noindent\textbf{Subrange 1: $gxz\le 2H$.}
\textbf{Type of bound:} \emph{pure nonnegative upper bound} (dropping $P(gxyz)\le y_0$ only deletes
nonnegative terms).
Since $gyz\ge h/T_1$ and $gxz\le 2H = 2hT_1$, we have $1\le x/y\le 2T_1^2$, hence $Y\le X\le 4YT_1^2$.
Count the dyadic boxes $(G,X,Y,Z,A_1,A_2)$:
\begin{itemize}
  \item $1\le G\le T_g$: $O(\log T_g)=O((\log_2 h)^2)$ values;
  \item $1\le Z\le (H/G)^{1/2}$: $O(\log h)$ values;
  \item given $(G,Z)$, $h/(2T_1GZ)\le Y\le H/(GZ)$: $O(\log T_1)=O(\log_2 h)$ values;
  \item given $Y$, $Y\le X\le 4YT_1^2$: $O(\log T_1)=O(\log_2 h)$ values;
  \item given $(G,X,Y,Z)$, $(A_1,A_2)$: $O((\log T_1)^2)=O((\log_2 h)^2)$ pairs.
\end{itemize}
Total boxes: $O((\log h)(\log T_g)(\log T_1)^4) = O((\log h)(\log_2 h)^6)$.
The single-box bound of Lemma~\ref{lem:B2} uses only $Z\le Y\le X$ (never $X\le 2ZT_g^4$) and gives
$\ll h(\log_2 h)^2$ per box. Multiplying yields $\ll h(\log h)(\log_2 h)^8$.

\noindent\textbf{Subrange 2: $gxz > 2H$.}
\textbf{Type of bound:} \emph{smoothness changes the asymptotic} of $x$ and $y$ (since both can exceed
$y_0$, up to $H<y_0^2$), so $P(xy)\le y_0$ cannot be dropped; we evaluate the smoothed $(x,y)$ sums
and cancel via Lemma~\ref{lem:1} in $g\le T_g$. Note also that $gx\le H$ and $gxz>2H$ force $z>2$ (hence $z\ge 3$)
and $x>2y$ (since $gyz\le H$).

\smallskip
\emph{Step 1: Proposition~\ref{prop:4} and smooth $\widetilde{S}_{y_0}'$.}
With $W^*_{X_1,Y_1;y_0}$ already replaced by $M^*_{X_1,Y_1;y_0}$ (see the start of the proof), apply Step~G1.1 to replace $S_{y_0}(t_j/k;m_j)$ by
$\widetilde{S}_{y_0}(t_j/k;m_j)$ (error $\ll_{c,A} h(\log h)^{-A}$; recall $t_j/k\ge h^{0.48}$ and
$t_j/k<y_0^2$ hold identically in $S_6|_{g\le T_g}$ since $gYZ\ge h/T_1$ and $g\le T_g$).

Write $\widetilde{S}_{y_0}'(V;m) = M(V;m) + R_{\mathrm{all}}(V;m)$ as in Step~G1.2, where
$M(V;m) = c(m)\rho(\frac{\log V}{Y})$ and $R_{\mathrm{all}} := R_1+R_{\mathrm{strip}}+R_{\mathrm{edge}}+R_{\mathrm{tail}}+R_{\mathrm{diff}}$.
Because $t_2$ in $S_6$ is restricted to the short interval $(h/(T_1gz),\,H/(gz)]$ of logarithmic
length $2\log T_1$, we have:
\begin{itemize}
  \item on $t_1\in[1,H/g]$: $\|M(\cdot;m_1)\|_{L^1(\mathrm{d}V/V)}\ll\log h$,
  $\|R_{\mathrm{all}}(\cdot;m_1)\|_{L^1(\mathrm{d}V/V)}\ll \psi_{1/2}(m_1)^2(1+\omega_S(m_1))$;
  \item on $t_2\in(h/(T_1gz),H/(gz)]$: $\|M(\cdot;m_2)\|_{L^1(\mathrm{d}V/V)}\ll\log T_1$,
  $\|R_{\mathrm{all}}(\cdot;m_2)\|_{L^1(\mathrm{d}V/V)}\ll \psi_{1/2}(m_2)^2(1+\omega_S(m_2))\frac{\log T_1}{Y}$
  (using $|R_1(V;m)|\ll (1+\omega_S(m))/Y$ and Step~G1.3 for $R_{\mathrm{abs}}$).
\end{itemize}
Therefore, in $\widetilde{S}_{y_0}'(t_1/k;m_1)\widetilde{S}_{y_0}'(t_2/k;m_2) - M(t_1/k;m_1)M(t_2/k;m_2)$,
every cross and remainder term has 2D $L^1(\frac{\mathrm{d}t_1}{t_1}\frac{\mathrm{d}t_2}{t_2})$ norm
$\ll_c \psi_{1/2}(m_1)^2\psi_{1/2}(m_2)^2(1+\omega_S(m_1))(1+\omega_S(m_2))\log T_1$.
Inserting this into the absolute-value template of Step~G1.4 (with $\sum_k O(1)$,
$\sum_{g\le T_g} O(\log T_g)$, $\sum_{z\le H} O(\log h)$, and $\sum_{a_1,a_2} O((\log T_1)^2)$) gives
\[
  \ll_c h\,(\log T_1)^2(\log T_g)(\log h)\cdot 1\cdot (\log T_1)
  \ll_c h\,(\log h)(\log_2 h)^5.
\]
(Note: unlike $S_3$, no $R_1$ cancellation is needed in $S_6$ because of the short $t_2$-range!)

Similarly, replacing $\rho(\frac{\log(t_j/k)}{Y})$ by $\rho(\frac{\log t_j}{Y})$ incurs a pointwise
error $\le (\log k)/Y$ (since $\rho$ is $1$-Lipschitz on $(0,2]$), hence a 2D $L^1$ error
$\ll (\log h)(\log T_1)\frac{\log k}{Y} \ll_c (\log T_1)\log k$. Since
$\sum_{k\le K_0}\frac{\mu^2(k)k^2\log k}{\varphi(k)^4} = O(1)$, Step~G1.4 gives
$\ll_c h(\log h)(\log_2 h)^5$.

\smallskip
\emph{Step 2: Summation over $k,a_2$ and $g\mapsto 1$ decoupling.}
Sum over $k\le K_0$ using \eqref{eq:A_ksum} (tail $k>K_0$ costs $O(K_0^{-1})\implies O(h(\log h)^{-175})$).
Next apply \cite[Lemma~2.12]{dlB} (to sum $w^*(g,z,a_1,a_2)$ over $a_2$; $a_2$ carries no $y_0$-smoothness)
and \cite[eq.~(4.21)]{dlB} (the four-case pointwise inequality on $|E_h|$, unaffected by $y_0$-smoothness),
exactly as in \cite[pp.~38--41]{dlB}: because $Q_2 = gXZ > 2H = 2hT_1$, the combined error from
Lemma~2.12 and (4.21) is $\ll h(\log h)^4 T_1^{-1/2} = h(\log h)^{-6}$, and extending
$|a_1|\le T_1Q_1/h$ to $1\le |a_1|\le T_1^2$ costs $O(h(\log h)^2(\log T_1)/T_1) = O(h(\log h)^{-17})$.
Changing variables $u := gt_2z\in(h/T_1, H]$ ($\mathrm{d}t_2/t_2^2 = gz\,\mathrm{d}u/u^2$,
$t_2\ge z\iff z\le (u/g)^{1/2}$) yields the main sum
\begin{multline*}
  \mathcal{M}_6 := \frac{1}{\zeta(2)}\sum_{1\le|a_1|\le T_1^2}\int_{h/T_1}^H \\
  \left|E_h\!\left(\frac{a_1}{u}\right)\right|^2 \\
  \sum_{\substack{1\le g\le T_g\\(g,a_1)=1}}\frac{\mu(g)\varphi_2(g)}{\varphi_{-1}(g)\varphi(g)\varphi_1(g)} \\
  \sum_{\substack{3\le z\le(u/g)^{1/2}\\(z,ga_1)=1}}\frac{\mu(z)^2}{\varphi_{-1}(z)\varphi_1(z)\,z}\, \\
  \rho\!\left(\frac{\log(u/(gz))}{Y}\right) I_{X;y_0}(g,z,u)\,\frac{\mathrm{d}u}{u^2},
\end{multline*}
where (with $X_0(Z)$ the smallest power of $2$ exceeding $2ZT_g^4$ for $Z=2^{\lfloor\log_2 z\rfloor}$)
\begin{multline*}
  I_{X;y_0}(g,z,u)
  := \int_{\max\{X_0(Z),\,2H/(gz)\}}^{H/g}\rho\!\left(\frac{\log t_1}{Y}\right)\frac{\mathrm{d}t_1}{t_1} \\
   = Y\left(R\!\left(\frac{\log(H/g)}{Y}\right) - R\!\left(\frac{\log\max\{X_0(Z),2H/(gz)\}}{Y}\right)\right)_+
\end{multline*}
(here $x_+ := \max(x,0)$, and note $2H/(gz)<H/g$ since $z\ge 3$).
We decouple $g$ from $(z,u)$ in two elementary steps, using $\int_{h/T_1}^H|E_h(a_1/u)|^2\frac{\mathrm{d}u}{u^2}\le\frac{h}{|a_1|}$
(\eqref{eq:L8_ua1}):
\begin{enumerate}
  \item Replace the upper limit $z\le (u/g)^{1/2}$ by $z\le u^{1/2}$: the added strip
  $(u/g)^{1/2}<z\le u^{1/2}$ has logarithmic length $\frac{1}{2}\log g\le\frac{1}{2}\log T_g$, while
  $|\rho|\le 1$ and $|I_{X;y_0}|\le \log h$. Taking absolute values gives
  \begin{multline*}
    \ll h\,(\log T_1)(\log h)(\log T_g)\sum_{g\le T_g}\frac{\mu^2(g)|\varphi_2(g)|}{\varphi_{-1}(g)\varphi(g)\varphi_1(g)} \\
    \ll h\,(\log h)(\log T_1)(\log T_g)^2 \\
    \ll h\,(\log h)(\log_2 h)^5.
  \end{multline*}
  \item Replace $g$ by $1$ inside $\rho(\frac{\log(u/(gz))}{Y})$ and $I_{X;y_0}(g,z,u)$:
  since $u/(gz)\ge 1$ and $u/z\le H<y_0^2$, both arguments of $\rho$ lie in $[0,2)$ where $\rho$ is
  $1$-Lipschitz, so $|\rho(\frac{\log(u/(gz))}{Y})-\rho(\frac{\log(u/z)}{Y})|\le\frac{\log g}{Y}\le\frac{\log T_g}{Y}$.
  Likewise, since $R$ is $1$-Lipschitz on $[0,2]$ ($0\le R'=\rho\le 1$) and $x\mapsto x_+$ is
  $1$-Lipschitz, shifting $H/g\mapsto H$ moves both arguments of $R$ by at most $(\log g)/Y$, so
  $|I_{X;y_0}(g,z,u) - I_{X;y_0}(1,z,u)|\le 2\log g \le 2\log T_g$.
  Hence the product changes by at most $(\log h)\frac{\log T_g}{Y} + 2\log T_g \ll_c \log T_g$.
  Taking absolute values and summing over $z\le u^{1/2}$ ($\ll\log h$), $g\le T_g$ ($\ll\log T_g$),
  and $(u,a_1)$ ($\ll h\log T_1$) gives
  \[
    \ll_c h\,(\log h)(\log T_1)(\log T_g)^2
    \ll_c h\,(\log h)(\log_2 h)^5.
  \]
\end{enumerate}

\smallskip
\emph{Step 3: Cancellation in $g\le T_g$ via Lemma~1.}
After Step~2, the integrand $\rho(\frac{\log(u/z)}{Y})I_{X;y_0}(1,z,u)$ and the range $3\le z\le u^{1/2}$
are completely independent of $g$. Swap the $z$-sum outside the $g$-sum. The inner $g$-sum is
\[
  \sum_{\substack{1\le g\le T_g\\(g,za_1)=1}}\frac{\mu(g)}{g}\cdot\alpha_{8a}(g) = H_{za_1}(T_g),
\]
where $\alpha_{8a}(p)=\frac{\varphi_2(p)}{\varphi_1(p)^2\varphi_{-1}(p)}\in\mathcal{W}(1,2)\subset\mathcal{W}(8,14)$
(no $g$-dependent smooth factor remains, and $P(g)\le y_0$ is vacuous for $g\le T_g$).
By Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed},
$|H_{za_1}(T_g)|\ll \psi_{1/2}(z)^2\psi_{1/2}(a_1)^2\exp(-c_\mu\sqrt{\log T_g}) \le \psi_{1/2}(z)^2\psi_{1/2}(a_1)^2(\log h)^{-200}$.
Summing over $3\le z\le u^{1/2}$ ($\sum_{z\le H}\frac{\mu^2(z)\psi_{1/2}(z)^2}{z\varphi_{-1}(z)\varphi_1(z)}\ll\log h$),
multiplying by $|I_{X;y_0}(1,z,u)|\le\log h$, and integrating over $(u,a_1)$ via \eqref{eq:L8_ua1}
yields
\[
  \ll h\,(\log h)^2(\log T_1)\,(\log h)^{-200}
  \ll h\,(\log h)^{-197}.
\]
Combining Subranges~1 and~2 proves \eqref{eq:B3}.
\end{proof}

Let $S_6|_{g>y_0/2}(h,T_1;y_0)$ denote the contribution to $V_3(h;\delta)$ of all tuples with
$g\in(y_0/2,\,H]$, $P(gxyz)\le y_0$, $\mu(gxyz)^2=1$, $gx\le H$, $gYZ\ge h/T_1$, $gyz\le H$,
$X>2ZT_g^4$, and $(a_1,a_2)\in\mathcal{G}$.

\begin{lemma}[$S_6$ in the range $g>y_0/2$]\label{lem:8}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$,
\begin{equation}\label{eq:L8}
  \bigl|S_6|_{g>y_0/2}(h,T_1;y_0)\bigr|
  \ll_c h\,(\log h)(\log_2 h)^9.
\end{equation}
\end{lemma}

\begin{proof}
Since $g>y_0/2$ and $gx\le H$, we again have $x\le H/g<2h^{1-c}T_1<y_0$, so $P(xyz)\le y_0$ holds
automatically for $x,y,z$. Split $S_6|_{g>y_0/2}$ into three subranges.

\noindent\textbf{Subrange 1: $gxz\le 2H$.}
Since $gyz\ge h/T_1$, we have $x/y=(gxz)/(gyz)\le 2HT_1/h=2T_1^2$, so $Y\le X\le 4YT_1^2$.
Count the dyadic boxes $(G,X,Y,Z,A_1,A_2)$:
\begin{itemize}
  \item $G\in(y_0/4,H]$: $O(\log h)$ values;
  \item $1\le Z\le (H/G)^{1/2}$: $O(\log h)$ values;
  \item given $(G,Z)$, $h/(2T_1)\le GYZ\le H$: $O(\log T_1)=O(\log_2 h)$ values of $Y$;
  \item given $Y$, $Y\le X\le 4YT_1^2$: $O(\log T_1)=O(\log_2 h)$ values of $X$;
  \item given $(G,X,Y,Z)$: $O((\log T_1)^2)=O((\log_2 h)^2)$ pairs $(A_1,A_2)$.
\end{itemize}
Total boxes: $O((\log h)^2(\log_2 h)^4)$. Repeating Steps~2--3 of Lemma~\ref{lem:7} verbatim (which used
only $Z\le Y\le X$ and $G'\ge y_0/2$, never $X\le 2ZT_g^4$), each box contributes
$\ll_c \frac{h(\log_2 h)^4}{\log y_0}$, giving total contribution
\[
  \ll_c (\log h)^2(\log_2 h)^4 \cdot \frac{h(\log_2 h)^4}{\log h}
  = h\,(\log h)(\log_2 h)^8.
\]

\noindent\textbf{Subrange 2: $gxz>2H$ and $g\ge G_0:=H/(T_1^2 T_g^4)$.}
Here $G\in[G_0/2,\,H]$, giving $O(\log(T_1^2 T_g^4))=O(\log T_g)=O((\log_2 h)^2)$ values of $G$.
For each such $G$, we have $1\le Z\le Y\le X\le H/G\le 2T_1^2 T_g^4$:
\begin{itemize}
  \item $Z$: $O(\log T_g)$ values;
  \item $X$: $O(\log T_g)$ values;
  \item given $(G,Z)$, $Y$ lies in $[h/(2T_1GZ),\,H/(GZ)]$: $O(\log T_1)$ values;
  \item $(A_1,A_2)$: $O((\log T_1)^2)$ pairs.
\end{itemize}
Total boxes: $O((\log T_g)^3(\log T_1)^3)=O((\log_2 h)^9)$. In each box, taking absolute values (as in
\cite[Lemma~4.3]{dlB}, eliminating $y\bmod z$ with $\ll Y/Z$ solutions) gives
\[
  \sum_{g\sim G}\frac{\mu(g)^2 g^2}{\varphi(g)^3}
  \sum_{z\sim Z}\frac{\mu(z)^2}{z^2}(\log_2 h)^2
  \sum_{|a_1|\sim A_1}\sum_{|a_2|\sim A_2}\sum_{x\sim X}\frac{Y}{Z}\cdot\frac{h Z^2}{X Y A_1 A_2}
  \ll h(\log_2 h)^5.
\]
Summing over all $O((\log_2 h)^9)$ boxes yields $\ll h(\log_2 h)^{14} \ll h(\log h)$.

\noindent\textbf{Subrange 3: $gxz>2H$ and $y_0/2<g<G_0$.}
Here $x>2y$ (since $gyz\le H$ and $gxz>2H$), so $X>Y$. Moreover, $X>2ZT_g^4$ and $gX\le H$ imply
$gZ<H/(2T_g^4)$, and hence $gYZ\ge h/T_1$ yields
\[
  Y \ge \frac{h}{T_1 gZ} > \frac{2h T_g^4}{T_1 H} = \frac{2T_g^4}{T_1^2} > T_g^3,
  \qquad \mathcal{L}(Y) > \mathcal{L}(T_g^3) \gg (\log h)^{200}.
\]
Since $x,y,z$ carry no smoothness constraint, de la Bret\`eche's application of Le Boudec's Lemma~2.11,
Lemma~2.12, and \cite[eq.~(4.21)]{dlB} (\cite[pp.~38--39]{dlB}, with $T=T_1$ for $a_1,a_2$ and $T_g^4$
for $X/Z$) applies verbatim: the Lemma~2.11 error is $\ll h(\log h)^{12}/T_g^2+h(\log h)^{10}/\mathcal{L}(T_g^3)\ll h(\log h)^{-100}$,
and the Lemma~2.12 + \cite[eq.~(4.21)]{dlB} error is $\ll h(\log h)^4/T_1^{1/2}=h(\log h)^{-6}$ (since
$Q_2=gXZ>H=hT_1$). As in \cite[p.~41]{dlB}, extending $|a_1|\le T_1 Q_1/h$ to $1\le |a_1|\le T_1^2$
(where $|a_1|/(gyz)>T_1/(4h)$ gives $|E_h|\ll h/T_1$) costs $O(h(\log h)^2(\log T_1)/T_1)=O(h(\log h)^{-17})$.

After summing over $X$ and $Y$ (\cite[eqs.~(4.22)--(4.23)]{dlB}) and changing variables from $v_2$ to
$u:=gv_2z\in(h/T_1,\,H]$ (so $v_2=u/(gz)$, $\mathrm{d}v_2/v_2^2=gz\,\mathrm{d}u/u^2$, and
$v_2\ge z\iff z\le(u/g)^{1/2}$), the remaining main term is
\begin{equation}\label{eq:L8_main}
  \frac{1}{\zeta(2)}\sum_{1\le |a_1|\le T_1^2}\int_{h/T_1}^H \left|E_h\!\left(\frac{a_1}{u}\right)\right|^2
  \sum_{\substack{y_0/2<g<G_0\\ P(g)\le y_0,\,(g,a_1)=1}}
  \frac{\mu(g)\varphi_2(g)}{\varphi_{-1}(g)\varphi(g)\varphi_1(g)}\,
  \mathcal{Z}(g,u;a_1)\,\frac{\mathrm{d}u}{u^2},
\end{equation}
where (note $g/\varphi(g)^2 = 1/(\varphi(g)\varphi_1(g))$)
\begin{multline*}
  \mathcal{Z}(g,u;a_1) := \sum_{\substack{1\le z\le(u/g)^{1/2}\\(z,a_1g)=1}} \\
  \frac{\mu(z)^2}{\varphi_{-1}(z)\varphi_1(z)\,z}\, I_X(g,z,u), \\
  \qquad
  I_X(g,z,u) := \int_{\max\{2u/(gz),\,zT_g^4,\,2H/(gz)\}}^{H/g}\frac{\mathrm{d}v_1}{v_1}.
\end{multline*}
Because $u\le H$, we always have $2u/(gz)\le 2H/(gz)$, so the lower limit is $\max\{zT_g^4,\,2H/(gz)\}$.
Define the transition point
\[
  t_*(g) := \left(\frac{2H}{gT_g^4}\right)^{1/2}.
\]
For every $g\in(y_0/2,\,G_0)$ and every $u\in(h/T_1,\,H]$, we have:
\[
  t_*(g)^2 > \frac{2H}{G_0 T_g^4} = 2T_1^2 > T_1^2,
  \qquad
  t_*(g)^2 = \frac{2hT_1}{gT_g^4} < \frac{h}{gT_1} < \frac{u}{g}
  \quad(\text{as }T_g^4 > 2T_1^2).
\]
Hence $T_1 < t_*(g) < (u/g)^{1/2}$ strictly, and $I_X(g,z,u)$ evaluates \emph{exactly} to
\begin{equation}\label{eq:L8_IX}
  I_X(g,z,u) =
  \begin{cases}
    \log^+(z/2), & 1\le z\le t_*(g),\\[2pt]
    \log^+\!\bigl(\frac{H}{gzT_g^4}\bigr), & t_*(g)<z\le(u/g)^{1/2},
  \end{cases}
\end{equation}
where $\log^+t=\max(\log t,0)$: the $x$-range is empty when the logarithm would be negative (for $z\le2$,
and for $z$ near $(u/g)^{1/2}$ when $g>H/T_g^8$).
We also record the elementary $(u,a_1)$ integral bound: substituting $w=|a_1|/u$ ($\mathrm{d}u/u^2=\mathrm{d}w/|a_1|$)
and noting $|a_1|T_1/h \le T_1^3/h < 1$,
\begin{equation}\label{eq:L8_ua1}
  \int_{h/T_1}^H \left|E_h\!\left(\frac{a_1}{u}\right)\right|^2\frac{\mathrm{d}u}{u^2}
  = \frac{1}{|a_1|}\int_{|a_1|/H}^{|a_1|T_1/h} |E_h(w)|^2\,\mathrm{d}w
  \le \frac{1}{|a_1|}\int_0^1 |E_h(w)|^2\,\mathrm{d}w = \frac{h}{|a_1|}.
\end{equation}
Now split $\mathcal{Z}(g,u;a_1)$ at $z\le T_1$ and $T_1<z\le(u/g)^{1/2}$.

\smallskip
\emph{Part (i): $z\le T_1$.}
Since $z\le T_1<t_*(g)$, we have $I_X(g,z,u)=\log^+(z/2)$, independent of $g$ and $u$. Swap the $z$-sum
outside the $g$-sum. The $g$-weight is $\frac{\mu(g)}{g}\cdot\alpha_{8a}(g)$ with
$\alpha_{8a}(p):=\frac{\varphi_2(p)}{\varphi_1(p)^2\varphi_{-1}(p)}$. At $p=2$, $\alpha_{8a}(2)=0$; for
all $p\ge3$, $\alpha_{8a}(p)=\frac{p^2(p-2)}{(p-1)^2(p+1)}\in(0,1)$ and
$|\alpha_{8a}(p)-1|=\frac{p^2-p+1}{(p-1)^2(p+1)}<\frac{2}{p}$, so $\alpha_{8a}\in\mathcal{W}(8,14)$.
By Lemma~\ref{lem:1} \eqref{eq:L1_cor} applied to $H_{z a_1}(G_0;y_0)-H_{z a_1}(y_0/2;y_0)$, the $g$-sum is
$\ll \psi_{1/2}(za_1)^2/\log y_0$. Using \eqref{eq:L8_ua1}, the total contribution of $z\le T_1$ is
\[
  \ll \frac{1}{\log y_0}\sum_{1\le|a_1|\le T_1^2}\frac{h\,\psi_{1/2}(a_1)^2}{|a_1|}
  \sum_{1\le z\le T_1}\frac{\mu(z)^2\psi_{1/2}(z)^2|\log(z/2)|}{\varphi_{-1}(z)\varphi_1(z)\,z}
  \ll_c \frac{h\,(\log T_1)^3}{\log h} \ll_c \frac{h\,(\log_2 h)^3}{\log h}.
\]

\smallskip
\emph{Part (ii): $T_1<z\le(u/g)^{1/2}$.}
By \cite[p.~40]{dlB},
\[
  Z_6(V;a_1g) := \sum_{\substack{1\le z\le V\\(z,a_1g)=1}}\frac{\mu(z)^2}{\varphi_{-1}(z)\varphi_1(z)}
  = C_2\,\frac{\varphi_1(a_1g)\varphi_{-1}(a_1g)}{\tilde{\varphi}(a_1g)}\,V
  + O\bigl(\psi_{1/2}(a_1g)^2 V^{1/2}\bigr).
\]
Applying partial summation on $(T_1,(u/g)^{1/2}]$ with the continuous, piecewise $C^1$ weight
$z^{-1}I_X(g,z,u)$ (using $|I_X|\le\log h$ and $|\partial_z(z^{-1}I_X)|\ll z^{-2}\log h$ on each piece) yields
\begin{equation}\label{eq:L8_Zpart}
  \mathcal{Z}_{>T_1}(g,u;a_1)
  = C_2\,\frac{\varphi_1(a_1g)\varphi_{-1}(a_1g)}{\tilde{\varphi}(a_1g)}\,I_z(g,u)
  + O\!\left(\psi_{1/2}(a_1g)^2\frac{\log h}{T_1^{1/2}}\right),
\end{equation}
where
\[
  I_z(g,u) := \int_{T_1}^{t_*(g)}\log\!\left(\frac{t}{2}\right)\frac{\mathrm{d}t}{t}
  + \int_{t_*(g)}^{(u/g)^{1/2}}\log^+\!\left(\frac{H}{gtT_g^4}\right)\frac{\mathrm{d}t}{t}.
\]
The $O$-term of \eqref{eq:L8_Zpart}, inserted into \eqref{eq:L8_main} and integrated via \eqref{eq:L8_ua1},
contributes
\[
  \ll \frac{\log h}{T_1^{1/2}}\sum_{1\le|a_1|\le T_1^2}\frac{h\,\psi_{1/2}(a_1)^2}{|a_1|}
  \sum_{y_0/2<g<G_0}\frac{\mu(g)^2\psi_{1/2}(g)^2}{g}
  \ll \frac{h\,(\log h)^2\log T_1}{T_1^{1/2}} \ll h\,(\log h)^{-7}.
\]
For the main term $I_z(g,u)$, substitute $s=\log t$, $L_H:=\log H$, $L_u:=\log u$, $L_g:=\log g$,
$L_1:=\log T_1$, $L_T:=\log T_g$, $L_2:=\log 2$, with $s_*=\frac12(L_2+L_H-L_g-4L_T)$ and
$s_{\mathrm{top}}=\frac12(L_u-L_g)$. Direct integration gives
\begin{align*}
  \int_{L_1}^{s_*}(s-L_2)\,\mathrm{d}s
  &= \frac12(s_*-L_2)^2 - \frac12(L_1-L_2)^2,\\
  \int_{s_*}^{s_{\mathrm{top}}}(L_H-L_g-4L_T-s)\,\mathrm{d}s
  &= (L_H-L_g-4L_T)(s_{\mathrm{top}}-s_*) - \frac12(s_{\mathrm{top}}^2-s_*^2).
\end{align*}
Expanding both squares and collecting powers of $L_g$ (noting that all $L_H L_g$ and $L_T L_g$ terms cancel
identically), we obtain, for $g\le H/T_g^8$ (where the second integrand is nonnegative), the quadratic
polynomial in $\log g$:
\[
  I_z(g,u) = \frac{1}{8}(\log g)^2 + B_1(u)\log g + B_0(u),
\]
where explicitly
\begin{align*}
  B_1(u) &= \frac12 L_2 - \frac14 L_u,\\
  B_0(u) &= -\frac14 L_H^2 + \frac12 L_H L_u - \frac18 L_u^2 + 2(L_H-L_u)L_T - 4L_T^2\\
  &\quad - \frac12 L_1^2 + L_2\Bigl(L_1 - \frac12 L_H + 2L_T - \frac14 L_2\Bigr).
\end{align*}
Since $u\in(h/T_1,H]$, we have $|L_u|\ll\log h$, $|L_H|\ll\log h$, $L_T\ll(\log_2 h)^2$, $L_1\ll\log_2 h$,
and hence $|B_1(u)|\ll\log h$ and $|B_0(u)|\ll(\log h)^2$ uniformly in $u\in(h/T_1,H]$. For
$H/T_g^8<g<G_0$ the positive part cuts the second integral short, and $I_z$ is no longer this polynomial.
In every case $|I_z(t,u)|\ll(\log h)^2$ and $|\partial_tI_z(t,u)|\ll(\log h)/t$, and these two bounds are
all that is used below.

In \eqref{eq:L8_main}, the $g$-weight multiplying $I_z(g,u)$ simplifies to
\[
  \frac{\mu(g)\varphi_2(g)}{\varphi_{-1}(g)\varphi(g)\varphi_1(g)}\cdot
  \frac{\varphi_1(g)\varphi_{-1}(g)}{\tilde{\varphi}(g)}
  = \frac{\mu(g)}{g}\cdot\frac{\varphi_2(g)}{\varphi_1(g)\tilde{\varphi}(g)},
\]
whose prime weight belongs to $\mathcal{W}(8,14)$. Applying partial summation in $g$ on $(y_0/2,G_0)$
with Lemma~\ref{lem:1} \eqref{eq:L1_cor} ($|H_{a_1}(t;y_0)|\ll\psi_{1/2}(a_1)^2/\log y_0$ for all $t\in[y_0/2,G_0]$),
and using $|\partial_t I_z(t,u)|\ll (\log h)/t$ and $|I_z(t,u)|\ll(\log h)^2$, we obtain
\begin{multline*}
  \left|\sum_{\substack{y_0/2<g<G_0\\P(g)\le y_0,\,(g,a_1)=1}}
  \frac{\mu(g)\varphi_2(g)}{\varphi(g)\tilde{\varphi}(g)}\,I_z(g,u)\right| \\
  \ll \frac{\psi_{1/2}(a_1)^2}{\log y_0}\left((\log h)^2 + \int_{y_0/2}^{G_0}\frac{\log h}{t}\,\mathrm{d}t\right) \\
  \ll_c \psi_{1/2}(a_1)^2\log h.
\end{multline*}
Inserting this into \eqref{eq:L8_main} and summing over $(u,a_1)$ via \eqref{eq:L8_ua1} yields
\[
  \ll_c (\log h)\sum_{1\le|a_1|\le T_1^2}\frac{h\,\psi_{1/2}(a_1)^2}{|a_1|}
  \ll_c h\,(\log h)\log T_1 \ll_c h\,(\log h)\log_2 h.
\]
Combining Subranges~1, 2, and 3 proves \eqref{eq:L8}.
\end{proof}

\subsection{$S_7$}

In $S_7$ we have $gx>H$ and $h/T_1<gyz\le H$. Lemmas~\ref{lem:B4}, \ref{lem:B4p} and \ref{lem:9} restrict
$a_1$ to $1\le|a_1|\le T_1Q_1/h$. In \cite{dlB} this restriction comes from Lemma~4.1. Here the region
$\Sigma$ is defined only for $gx\le H$, so we bound the complementary range directly.

\begin{lemma}[The $a_1$-tail in $S_7$]\label{lem:S7tail}
The part of $S_7$ with $|a_1|>T_1Q_1/h$ is $\ll h(\log h)(\log y_0)^4/T_1\ll h(\log h)^{-15}$. There is no part
with $1\le|a_1|<Q_1/(hT_1)$, since $Q_1\le gyz\le H=hT_1$.
\end{lemma}

\begin{proof}
Take absolute values. Use $|E_h(a_1/q_1)|\le 1/(2\|a_1/q_1\|)=q_1/(2|a_1|)$.

For fixed $a_1$, the admissible $a_2$ lie in one class modulo $z$. Writing $a_2=a_2^0+zt$ gives
$a_2/q_2=a_2^0/q_2+t/(gx)$. This is a grid of step $1/(gx)\le1/(2h)$, because $gx>H\ge2h$. We also have
$\|a_1/q_1\|=|a_1|/q_1\ge T_1/(4h)\ge1/h$. So \eqref{eq:S2_conv} with $q=gx$ and $\alpha=a_1/q_1$ bounds the
$a_2$-sum by $\ll gx\,q_1\log(2h)/|a_1|$.

Summing over $|a_1|>T_1Q_1/h$, and using $q_1<4Q_1$, gives $\ll gx\,q_1^2\log(2h)\cdot h/(T_1Q_1)\ll
h\log h\cdot gx\,q_1/T_1$ for each $(g,x,y,z)$. Against the weight $1/(\ph(g)\ph(gxyz)^2)$ this is
$h\log h\,T_1^{-1}(gxyz)^{-1}(g/\ph(g))^3(xyz/\ph(xyz))^2$.

Summing over all squarefree, pairwise coprime $(g,x,y,z)$ with $P(gxyz)\le y_0$ gives the Euler product
$\prod_{p\le y_0}(1+3p/(p-1)^2+p^2/(p-1)^3)\ll(\log y_0)^4$.
\end{proof}

\subsubsection*{The ranges $g\le T_g$ and $T_g<g\le y_0/2$}

The two inputs shared by Lemmas~\ref{lem:B4} and \ref{lem:B4p} are Lemma~\ref{lem:S1_unif} and Corollary~\ref{cor:1b_full}.

We also record the uniform short-interval bound used for $S_7$'s $S_1$-error:
setting $f(n):=\mu(n)^2\psi_{1/2}(n)^2(n/\varphi(n))^2 = (1*h_f)(n)$, we have
$h_f(p) = (1+p^{-1/2})^2(1-1/p)^{-2}-1 = 2p^{-1/2}+O(p^{-1})$, $h_f(p^2)=O(1)$, $h_f(p^r)=0$ ($r\ge 3$),
so $\sum_{a=1}^\infty |h_f(a)|a^{-2/3} = \prod_p(1+O(p^{-7/6}))<\infty$. Hence
$\sum_{n\le x} f(n) = C_f x + O(x^{2/3})$ uniformly for all $x\ge 1$, and partial summation yields
\begin{equation}\label{eq:S7_shortz}
  \sum_{A < z \le A T_1^2} \frac{\mu(z)^2\psi_{1/2}(z)^2}{z\varphi_1(z)^2}
  \ll \log T_1 \qquad (\text{uniformly for all } A > 0).
\end{equation}

\begin{lemma}[$S_7$ in the range $g \le T_g$]\label{lem:B4}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$,
\begin{equation}\label{eq:B4}
  \bigl|S_7|_{g\le T_g}(h,T_1;y_0)\bigr|
  \ll_c h\,(\log h)(\log_2 h)^5.
\end{equation}
\end{lemma}

\begin{proof}
Recall that $S_7|_{g\le T_g}$ has $1\le g\le T_g$, $P(gxyz)\le y_0$, $\mu(gxyz)^2=1$, $gx>H$,
$h/T_1<gyz\le H$, and $x\ge y\ge z\ge 1$. Automatically $x>y$ (since $gx>H\ge gyz\ge gy$) and
$z\le (H/g)^{1/2}\le H^{1/2}<y_0$ (so $z$ carries no smoothness constraint, whereas $x$ and $y$ do).

\smallskip
\emph{Step 1: $a_2$-summation and smooth $x$-sum.}
Pointwise for each fixed $(g,x,y,z)$, the $a_2$-counting step of \cite[Lemma~4.6, pp.~42--43]{dlB}
($N(A_2)=\varphi_2(g)\varphi_1(x)A_2/z + O(2^{\omega(x)}3^{\omega(g)})$) sums only over the
unsmoothed Farey numerator $a_2$ and is unaffected by $P(gxyz)\le y_0$; its total error is
$O(h(\log h)^8/T_1) = O(h(\log h)^{-12})$, leaving \eqref{eq:L9_start} restricted to $1\le g\le T_g$:
\begin{multline*}
  \sum_{\substack{1\le g\le T_g,\; h/T_1<gyz\le H\\ P(yz)\le y_0,\; y\ge z,\; \mu(gyz)^2=1}} \\
  \frac{\mu(g)\varphi_2(g)}{\varphi(g)^2\varphi_1(g)\varphi(yz)^2} \\
  \bigl(\varphi_1(gyz)L_{y_0}-S_1(H/g;gyz)\bigr) \\
  \sum_{\substack{1\le|a_1|\le T_1 Q_1/h\\(a_1,gyz)=1}}\left|E_h\!\left(\frac{a_1}{gyz}\right)\right|^2.
\end{multline*}
Since $1\le g\le T_g$, we have $y_0 < H/T_g \le H/g \le H < y_0^2$ and $P(gyz)\le y_0$, so
Lemma~\ref{lem:S1_unif} applies to $S_1(H/g;gyz)$.
The $O_c(\psi_{1/2}(gyz)^2/\log h)$ error term, using $\sum_{|a_1|}|E_h(a_1/q_1)|^2\ll hq_1 = hgyz$,
$\psi_{1/2}(gyz)^2 = \psi_{1/2}(g)^2\psi_{1/2}(y)^2\psi_{1/2}(z)^2$, and \eqref{eq:S7_shortz},
contributes
\begin{multline*}
  \ll_c \frac{h}{\log h}
  \left(\sum_{g\le T_g}\frac{\mu^2(g)\psi_{1/2}(g)^2}{g\varphi_1(g)^3}\right) \\
  \left(\sum_{y\le H}\frac{\mu^2(y)\psi_{1/2}(y)^2}{y\varphi_1(y)^2}\right) \\
  \left(\sup_{A>0}\sum_{A<z\le AT_1^2}\frac{\mu^2(z)\psi_{1/2}(z)^2}{z\varphi_1(z)^2}\right) \\
  \ll_c h\,(\log T_g)(\log T_1) \ll_c h\,(\log_2 h)^3.
\end{multline*}
Extending $1\le|a_1|\le T_1Q_1/h$ to $1\le|a_1|\le T_1^2$ costs $O(h(\log h)^2(\log T_1)/T_1)=O(h(\log h)^{-17})$
as in \cite[p.~43]{dlB}. Multiplying $\varphi_1(gyz)$ into the weight leaves
\begin{equation}\label{eq:B4_M}
  \sum_{1\le|a_1|\le T_1^2}
  \sum_{\substack{1\le g\le T_g\\(g,a_1)=1}}\frac{\mu(g)\varphi_2(g)}{\varphi(g)^2}
  \sum_{\substack{1\le z\le(H/g)^{1/2}\\(z,ga_1)=1}}\frac{\mu(z)^2}{z\varphi(z)}
  \sum_{\substack{V_{\min}<y\le H/(gz)\\ P(y)\le y_0,\,(y,gza_1)=1}}
  \frac{\mu(y)^2}{y\varphi(y)}\,K(g,y,z)\left|E_h\!\left(\frac{a_1}{gyz}\right)\right|^2,
\end{equation}
where $V_{\min}:=\max\{z,\,h/(T_1gz)\}$ and
\begin{multline*}
  K(g,y,z) := K_0(g) - \bigl(\omega_1(g)+\omega_1(z)+\omega_1(y)\bigr)\rho\!\left(\frac{\log(H/g)}{Y}\right), \\
  \qquad
  K_0(g) := L_{y_0} - Y\,R\!\left(\frac{\log(H/g)}{Y}\right) - b_1\rho\!\left(\frac{\log(H/g)}{Y}\right).
\end{multline*}
Observe that for every $1\le g\le T_g$ and $z\ge 1$,
$V_{\min}\ge \sqrt{z\cdot\frac{h}{T_1gz}} = \bigl(\frac{h}{T_1g}\bigr)^{1/2} \ge \bigl(\frac{h}{T_1T_g}\bigr)^{1/2} > h^{0.49}$,
while $H/(gz)\le H<y_0^2$, and $P(gza_1)\le y_0$ (as $g\le T_g$, $z<y_0$, $|a_1|\le T_1^2<y_0$).

\smallskip
\emph{Step 2: Smooth one-step Buchstab for the $y$-sum $U_{y_0}(V;m)$.}
For $m=gza_1$ ($P(m)\le y_0$) and $V\in[h^{0.48},y_0^2)$, the exact one-step Buchstab identity
$U_{y_0}(V;m) = U(V;m) - \mathbf{1}_{V>y_0}\sum_{y_0<p\le V}\frac{p}{p-1}U(V/p;m)$, combined with
\eqref{eq:U_unif} and PNT identically to Step~G1.1, gives
\[
  U_{y_0}(V;m) = \widetilde{U}_{y_0}(V;m) + O\bigl(\psi_{1/2}(m)^2 V\exp(-c_4\sqrt{\log y_0})\bigr),
\]
where $\widetilde{U}_{y_0}(V;m) := \varphi_1(m)V - \mathbf{1}_{V>y_0}V\int_1^{V/y_0}\frac{U(v;m)}{v^2\log(V/v)}\,\mathrm{d}v$.
Differentiating $\widetilde{U}_{y_0}(V;m)$ identically to Step~G1.2 (using \eqref{eq:U_unif}, so the
$\pm\varphi_1(m)/Y$ boundary terms cancel) yields, uniformly for $V\in[h^{0.48},y_0^2)$,
\[
  \widetilde{U}_{y_0}'(V;m) = \varphi_1(m)\,\rho\!\left(\frac{\log V}{Y}\right)
  + O\!\left(\frac{\psi_{1/2}(m)^2}{Y}\right).
\]
In \eqref{eq:B4_M}, treat first the part $K_0(g) - (\omega_1(g)+\omega_1(z))\rho(\frac{\log(H/g)}{Y})$
(independent of $y$). By partial summation in $y$ on $(V_{\min},H/(gz)]$ with $f(y)=y^{-2}|E_h(a_1/(gzy))|^2$
(using $\int_{V_{\min}}^{H/(gz)} y|f'(y)|\,\mathrm{d}y \ll gz\cdot\frac{h\log h}{|a_1|}$ from \eqref{eq:L9_yerr}
without $V_{\min}^{-1/2}$):
\begin{itemize}
  \item the $O(\psi_{1/2}(m)^2 V e^{-c_4\sqrt{Y}})$ error gives $\ll h(\log h)^4 e^{-c_4\sqrt{Y}} \ll_{c,A} h(\log h)^{-A}$;
  \item the $O(\psi_{1/2}(m)^2/Y)$ error in $\widetilde{U}_{y_0}'$, after substituting $u=gzy$
  ($\mathrm{d}y/y^2 = gz\,\mathrm{d}u/u^2$, $\int_{h/T_1}^H|E_h(a_1/u)|^2\mathrm{d}u/u^2\le h/|a_1|$)
  and using $|K|\ll\log h$, contributes
  \begin{multline*}
    \ll_c \frac{h\log h}{Y}
    \left(\sum_{g\le T_g}\frac{\mu^2(g)g\psi_{1/2}(g)^2}{\varphi(g)^2}\right) \\
    \left(\sum_{z\le H}\frac{\mu^2(z)\psi_{1/2}(z)^2}{\varphi(z)}\right) \\
    \left(\sum_{1\le|a_1|\le T_1^2}\frac{\psi_{1/2}(a_1)^2}{|a_1|}\right) \\
    \ll_c h\,(\log T_g)(\log h)(\log T_1) \ll_c h\,(\log h)(\log_2 h)^3.
  \end{multline*}
\end{itemize}
For the $-\omega_1(y)\rho(\frac{\log(H/g)}{Y})$ term: primes $p>T_1$ are bounded by absolute values
($\sum_{p>T_1}\frac{\log p}{p^2(p-1)}\ll\frac{\log T_1}{T_1^2} \implies O(h(\log h)^{-36})$); for
$p\le T_1$, pull $p$ outside $y$, write $y=py'$ with $y'\in(V_{\min}/p, H/(pgz)]$ (where
$V_{\min}/p>h^{0.49}/T_1>h^{0.48}$), and apply the exact same $\widetilde{U}_{y_0}'(y';pgza_1)$
expansion (error $\ll_c h(\log h)(\log_2 h)^3$), producing the prime factor
$\frac{\log p}{p}\cdot\frac{1}{p(p-1)}\cdot\varphi_1(p)\cdot p = \frac{\log p}{p^2}$ with
$\rho(\frac{\log(u/(gpz))}{Y})$ and $(g,p)=1$.

\smallskip
\emph{Step 3: $g\mapsto 1$ decoupling and cancellation via Lemma~1.}
In the main term (after $u=gzy$), $\varphi_1(gza_1)$ reduces the $g$-weight to
$\frac{\mu(g)\varphi_2(g)}{\varphi(g)} = \frac{\mu(g)}{g}\cdot\frac{\varphi_2(g)}{\varphi_1(g)}$
(in $\mathcal{W}(8,14)$) and the $z$-weight to $\frac{\mu(z)^2}{z}$:
\begin{multline*}
  \sum_{1\le|a_1|\le T_1^2}\varphi_1(a_1)\int_{h/T_1}^H\left|E_h\!\left(\frac{a_1}{u}\right)\right|^2 \\
  \sum_{\substack{1\le g\le T_g\\(g,a_1)=1}}\frac{\mu(g)\varphi_2(g)}{\varphi(g)} \\
  \sum_{\substack{1\le z\le(u/g)^{1/2}\\(z,ga_1)=1}}\frac{\mu(z)^2}{z}\, \\
  \rho\!\left(\frac{\log(u/(gz))}{Y}\right) \\
  \Bigl(K_0(g)-\bigl(\omega_1(g)+\omega_1(z)\bigr)\rho\!\left(\tfrac{\log(H/g)}{Y}\right)\Bigr)\frac{\mathrm{d}u}{u^2}.
\end{multline*}
Exactly as in Lemma~\ref{lem:B3} (Step~2):
\begin{enumerate}
  \item Replacing $z\le(u/g)^{1/2}$ by $z\le u^{1/2}$ adds a strip of length $\frac{1}{2}\log g\le\frac{1}{2}\log T_g$,
  contributing $\ll h(\log h)(\log T_1)(\log T_g)^2 \ll h(\log h)(\log_2 h)^5$.
  \item Replacing $g$ by $1$ inside $\rho(\frac{\log(u/(gz))}{Y})$, $K_0(g)$, and $\rho(\frac{\log(H/g)}{Y})$
  (keeping $\omega_1(g)$ intact): since $R$ and $\rho$ are $1$-Lipschitz on $(0,2]$, we have
  $|\rho(\frac{\log(u/(gz))}{Y})-\rho(\frac{\log(u/z)}{Y})|\le\frac{\log T_g}{Y}$,
  $|K_0(g)-K_0(1)|\le (1+|b_1|/Y)\log T_g\ll\log T_g$, and
  $|\rho(\frac{\log(H/g)}{Y})-\rho(U_1)|\le\frac{\log T_g}{Y}$.
  The total replacement error is $\ll_c h(\log h)(\log T_1)(\log T_g)^2 \ll_c h(\log h)(\log_2 h)^5$.
  \item Now swap $z\le u^{1/2}$ outside $g$:
  \begin{itemize}
    \item for $K_0(1)-\omega_1(z)\rho(U_1)$ (independent of $g$), the inner $g$-sum is $H_{za_1}(T_g)$,
    which by Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed} is $\ll \psi_{1/2}(z)^2\psi_{1/2}(a_1)^2(\log h)^{-200}$,
    contributing $\ll h(\log h)^2(\log T_1)(\log h)^{-200}\ll h(\log h)^{-197}$;
    \item for $-\omega_1(g)\rho(U_1) = -\rho(U_1)\sum_{p\mid g}\frac{\log p}{p}$: split at $p\le T_g^{1/2}$
    (write $g=pg'$, apply Lemma~\ref{lem:1} \eqref{eq:L1_unsmoothed} to $H_{pza_1}(T_g/p)\ll\psi_{1/2}(pza_1)^2(\log h)^{-141}$,
    giving $\ll h(\log h)^2(\log T_1)(\log h)^{-141}\ll h(\log h)^{-138}$) and $p>T_g^{1/2}$
    ($\sum_{p>T_g^{1/2}}\frac{\log p}{p^2}\ll\frac{\log T_g}{T_g^{1/2}}$, giving $o(h(\log h)^{-100})$).
  \end{itemize}
\end{enumerate}
The $p\mid y$ ($p\le T_1$) main term is handled identically with $H_{pza_1}(T_g)$ and
$\sum_{p\le T_1}\frac{\log p}{p^2}\psi_{1/2}(p)^2 = O(1)$, giving $\ll_c h(\log h)(\log_2 h)^5$.
Combining all steps proves \eqref{eq:B4}.
\end{proof}

\begin{lemma}[$S_7$ in the range $T_g < g \le y_0/2$]\label{lem:B4p}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$,
\begin{equation}\label{eq:B4p}
  \bigl|S_7|_{T_g<g\le y_0/2}(h,T_1;y_0)\bigr|
  \ll_c h\,(\log h)\log_2 h.
\end{equation}
\end{lemma}

\begin{proof}
Observe that the transition threshold $g = H/y_0 = h^{1-c}T_1$ lies strictly inside $(T_g,y_0/2]$
for all $c\in(1/2,1)$ and $h\ge h_0(c)$ (since $4h^{1-c}T_1<y_0$). To its left ($T_g<g<H/y_0$), we
have $y_0<H/g<y_0^2$ so the $x$-sum $S_1(H/g;gyz)$ is $y_0$-smooth; to its right ($H/y_0\le g\le y_0/2$),
we have $2h^{1-c}T_1\le H/g\le y_0$ so $S_1(H/g;gyz)$ is unsmoothed. Throughout the entire range
$T_g<g\le y_0/2$, the condition $P(g)\le y_0$ is vacuous.

\smallskip
\emph{Step 1: $a_2$-summation and uniform $S_1$ asymptotic across $g=H/y_0$.}
Apply the pointwise $a_2$-summation of \cite[Lemma~4.6, pp.~42--43]{dlB} (unaffected by
$y_0$-smoothness; error $O(h(\log h)^{-12})$) to obtain \eqref{eq:L9_start} restricted to
$T_g<g\le y_0/2$. Because $g\le y_0/2$ gives $H/g\ge 2H/y_0 = 2h^{1-c}T_1$ and $g>T_g$ gives
$H/g < H/T_g < y_0^2$, Lemma~\ref{lem:S1_unif} applies uniformly for \emph{all} $g\in(T_g,y_0/2]$
and \emph{all} $m=gyz\le H$ (both to the left and to the right of $g=H/y_0$, and near $g\asymp y_0/2$).
The $O_c(\psi_{1/2}(gyz)^2/\log h)$ error term contributes, using $\sum_{|a_1|}|E_h(a_1/q_1)|^2\ll hq_1$
and \eqref{eq:S7_shortz},
\begin{multline*}
  \ll_c \frac{h}{\log h}
  \left(\sum_{T_g<g\le y_0/2}\frac{\mu^2(g)\psi_{1/2}(g)^2}{g\varphi_1(g)^3}\right) \\
  \left(\sum_{y\le H}\frac{\mu^2(y)\psi_{1/2}(y)^2}{y\varphi_1(y)^2}\right) \\
  \left(\sup_{A>0}\sum_{A<z\le AT_1^2}\frac{\mu^2(z)\psi_{1/2}(z)^2}{z\varphi_1(z)^2}\right) \\
  \ll_c \frac{h}{\log h}\cdot(\log h)^2(\log T_1) \\
  \ll_c h\,(\log h)\log_2 h.
\end{multline*}
Extending $1\le |a_1|\le T_1Q_1/h$ to $1\le |a_1|\le T_1^2$ costs $O(h(\log h)^{-17})$.
Multiplying $\varphi_1(gyz)$ into the weight reduces the $g$-weight to
$\frac{\mu(g)\varphi_2(g)}{\varphi(g)^2} = \frac{\mu(g)}{g^2}\cdot\alpha_9(g)$, where
$\alpha_9(p) := \varphi_2(p)/\varphi_1(p)^2\in\mathcal{W}(8,14)$ (weight \#9 of Lemma~\ref{lem:1}, degree $k=2\le 3$),
and leaves
\begin{equation}\label{eq:B4p_M}
  \mathcal{M}' := \sum_{1\le|a_1|\le T_1^2}
  \sum_{\substack{1\le z\le y\le H\\ P(yz)\le y_0,\;(yz,a_1)=1}}
  \frac{\mu(yz)^2}{yz\,\varphi(y)\varphi(z)}
  \sum_{\substack{g\in I_g(y,z)\\ (g,yza_1)=1}}
  \frac{\mu(g)\alpha_9(g)}{g^2}\,K(g,y,z)\left|E_h\!\left(\frac{a_1}{gyz}\right)\right|^2,
\end{equation}
where we swapped the outer $(y,z,a_1)$-sum outside $g$ (avoiding any $y$- or $z$-Abel summation!),
with
\[
  I_g(y,z) := (T_g,\,y_0/2]\cap\left(\frac{h}{T_1yz},\;\frac{H}{yz}\right]
\]
a single interval $(G',G'']$ (whenever nonempty, $G'\ge T_g$, $G''\le y_0/2$, and $tyz\in[h/T_1,H]$
for every $t\in[G',G'']$), and $K(g,y,z) = K_0(g) - (\omega_1(g)+\omega_1(y)+\omega_1(z))\rho(\frac{\log(H/g)}{Y})$.

\smallskip
\emph{Step 2: Direct Abel summation in $g$ via Corollary~\ref{cor:1b_full}.}
First treat the $g$-smooth part $K_{\mathrm{sm}}(g;y,z) := K_0(g) - (\omega_1(y)+\omega_1(z))\rho(\frac{\log(H/g)}{Y})$
(holding $(y,z,a_1)$ fixed, so $\omega_1(y)+\omega_1(z)$ is constant in $g$).
Because $R(u)$ is $C^1$ on $(0,2]$ with $R'(u)=\rho(u)\in[0,1]$, and $\rho(u)$ is continuous across
$u=1$ ($g=H/y_0$) and $1$-Lipschitz on $(0,2]$ with $|\rho'(u)|\le 1$ a.e., the function
$t\mapsto \Phi(t) := t^{-2}K_{\mathrm{sm}}(t;y,z)|E_h(\frac{a_1}{tyz})|^2$ is absolutely continuous
on $[G',G'']$ (even when $H/y_0\in(G',G'']$!), with
\[
  |K_{\mathrm{sm}}(t;y,z)|\ll\log h,
  \qquad
  |\partial_t K_{\mathrm{sm}}(t;y,z)| \ll \frac{1}{t} + \frac{\log_2 h}{Yt} \ll \frac{1}{t}
  \quad\text{a.e.},
\]
and (using $|E_h'(\alpha)|\le 4\pi h E_h^+(\alpha)$)
\[
  |\Phi'(t)| \ll \frac{\log h}{t^3}\left(1 + \frac{h|a_1|}{tyz}\right)E_h^+\!\left(\frac{a_1}{tyz}\right)^2
  \quad\text{a.e. on }[G',G''].
\]
Put $m:=|a_1|yz \le T_1^2 H^2 \le h^3 \le h^{12}$. By Corollary~\ref{cor:1b_full},
$|M_m(t)| \ll t(\log h)^{-141}$ uniformly for all $t\in[G',G'']$ (since $t\ge G'\ge T_g$).
Partial summation in $g$ on $(G',G'']$ (with all arithmetic factors inside $M_m(t)$ and $\Phi(t)$
held smooth) yields:
\begin{itemize}
  \item \emph{Boundary terms at $t\in\{G',G''\}$:} since $tyz\ge h/T_1$, we have $1/t\le T_1yz/h$,
  while $|E_h|^2\le h^2$ and $|M_m(t)/t^2|\ll (\log h)^{-141}/t$. Thus
  \[
    |M_m(t)\Phi(t)| \ll (\log h)^{-140}\cdot\frac{T_1yz}{h}\cdot h^2 = h\,T_1\,yz\,(\log h)^{-140}.
  \]
  Multiplying by $\frac{1}{yz\,\varphi(y)\varphi(z)}$ (so $yz$ cancels!) and summing over $y,z\le H$
  and $1\le|a_1|\le T_1^2$ gives
  \[
    \ll h\,T_1\,T_1^2\,(\log h)^2(\log h)^{-140}
    = h\,(\log h)^{60+2-140} = h\,(\log h)^{-78}.
  \]
  \item \emph{Integral term $\int_{G'}^{G''}|M_m(t)||\Phi'(t)|\,\mathrm{d}t$:} substituting $u=tyz$
  ($\mathrm{d}t/t^2 = yz\,\mathrm{d}u/u^2$) and then $w=|a_1|/u$ ($\mathrm{d}u/u^2=\mathrm{d}w/|a_1|$),
  \begin{align*}
    \int_{G'}^{G''}|M_m(t)||\Phi'(t)|\,\mathrm{d}t
    &\ll (\log h)^{-140}\int_{G'}^{G''}\left(1+\frac{h|a_1|}{tyz}\right)
         E_h^+\!\left(\frac{a_1}{tyz}\right)^2\frac{\mathrm{d}t}{t^2}\\
    &\le (\log h)^{-140}\,yz\int_{h/T_1}^H\left(1+\frac{h|a_1|}{u}\right)
         E_h^+\!\left(\frac{a_1}{u}\right)^2\frac{\mathrm{d}u}{u^2}\\
    &\le (\log h)^{-140}\,\frac{yz}{|a_1|}\int_0^1 \frac{h}{1/h+w}\,\mathrm{d}w
     \ll (\log h)^{-139}\,\frac{h\,yz}{|a_1|}.
  \end{align*}
  Multiplying by $\frac{1}{yz\,\varphi(y)\varphi(z)}$ and summing over $y,z\le H$ and
  $1\le|a_1|\le T_1^2$ gives
  \[
    \ll h\,(\log h)^{-139}\cdot(\log h)^2\cdot(\log T_1)
    \ll h\,(\log h)^{-137}\log_2 h.
  \]
\end{itemize}

\smallskip
\emph{Step 3: The $-\omega_1(g)\rho(\frac{\log(H/g)}{Y})$ term (Lemma~\ref{lem:9} Part~A technique).}
Write $\omega_1(g)=\sum_{p\mid g}\frac{\log p}{p}$ and split at $p>T_1$ and $p\le T_1$:
\begin{itemize}
  \item For $p>T_1$: take absolute values before swapping $g$ (using $\sum_{|a_1|}|E_h(a_1/q_1)|^2\ll hq_1$
  and \eqref{eq:S7_shortz} with $g=pg'$):
  \begin{multline*}
    \ll h\left(\sum_{p>T_1}\frac{\log p}{p^2}\right) \\
    \left(\sum_{g'\le H}\frac{1}{g'}\right)\left(\sum_{y\le H}\frac{1}{y}\right)(\log T_1) \\
    \ll h\,\frac{\log T_1}{T_1}\cdot(\log h)^2\log T_1 \\
    \ll h\,(\log h)^{-18}(\log_2 h)^2.
  \end{multline*}
  \item For $p\le T_1$: pull $p$ outside $g$ in \eqref{eq:B4p_M} and write $g=pg'$ with
  $(g',pyza_1)=1$, noting $\frac{\mu(pg')\alpha_9(pg')}{(pg')^2} = -\frac{\alpha_9(p)}{p^2}\frac{\mu(g')\alpha_9(g')}{(g')^2}$
  and $|\alpha_9(p)|\le 1$. Now $g'$ runs over the single interval
  $I_{g'}(p,y,z) := (T_g/p,\,y_0/(2p)]\cap(\frac{h}{T_1pyz},\,\frac{H}{pyz}]$ with lower endpoint
  $\ge T_g/p \ge T_g/T_1 > T_g^{0.98}$ (for $h\ge h_0$). Put $m':=p|a_1|yz \le T_1^3 H^2 \le h^3\le h^{12}$.
  By the $t>T_g^{0.98}$ clause of Corollary~\ref{cor:1b_full}, $|M_{m'}(t)|\ll t(\log h)^{-139}$
  uniformly on $I_{g'}(p,y,z)$. Repeating Step~2 verbatim for $g'$ with smooth function
  $t\mapsto t^{-2}\rho(\frac{\log(H/(pt))}{Y})|E_h(\frac{a_1}{ptyz})|^2$ (noting $u=ptyz$ gives
  $\mathrm{d}t/t^2 = pyz\,\mathrm{d}u/u^2$, and the extra factor $p$ cancels one $p$ of $\frac{\log p}{p^3}$
  leaving $\frac{\log p}{p^2}$) yields, after summing over $p\le T_1$ ($\sum_p\frac{\log p}{p^2}=O(1)$),
  \[
    \ll h\,(\log h)^{-76} + h\,(\log h)^{-135}\log_2 h \ll h\,(\log h)^{-76}.
  \]
\end{itemize}
Combining Steps~1--3 gives \eqref{eq:B4p}.
\end{proof}

Let $S_7|_{g>y_0/2}(h,T_1;y_0)$ denote the contribution to $V_3(h;\delta)$ of all tuples with
$g\in(y_0/2,\,H]$, $P(gxyz)\le y_0$, $\mu(gxyz)^2=1$, $gx>H$, $h/T_1<gyz\le H$, and $x\ge y\ge z\ge1$.

\begin{lemma}[$S_7$ in the range $g>y_0/2$]\label{lem:9}
For every fixed $c\in(1/2,1)$ and all $h\ge h_0(c)$,
\begin{equation}\label{eq:L9}
  \bigl|S_7|_{g>y_0/2}(h,T_1;y_0)\bigr|
  \ll_c h\,(\log h)(\log_2 h)^5.
\end{equation}
\end{lemma}

\begin{proof}
Since $gx>H\ge gyz\ge gy$, we have $x>y$ automatically. Moreover, $g>y_0/2$ and $gyz\le H$ imply
$z\le y\le H/g<2h^{1-c}T_1<y_0$, so $y$ and $z$ carry no smoothness constraint.

Pointwise for each fixed $(g,x,y,z)$, de la Bret\`eche's $a_2$-summation (\cite[pp.~42--43]{dlB}, with
$T=T_1$) applies verbatim with total error $O(h(\log h)^8/T_1)=O(h(\log h)^{-12})$, leaving the main sum
\begin{multline}\label{eq:L9_start}
  \sum_{\substack{y_0/2<g\le H,\; P(g)\le y_0\\ h/T_1<gyz\le H,\; y\ge z,\; \mu(gyz)^2=1}} \\
  \frac{\mu(g)\varphi_2(g)}{\varphi(g)^2\varphi_1(g)\varphi(yz)^2} \\
  \left(\sum_{\substack{x>H/g\\P(x)\le y_0,\,(x,gyz)=1}}\frac{\mu(x)^2}{\varphi(x)}\right) \\
  \sum_{\substack{1\le|a_1|\le T_1 Q_1/h\\(a_1,gyz)=1}}\left|E_h\!\left(\frac{a_1}{gyz}\right)\right|^2.
\end{multline}
Here the inner $x$-sum equals $\varphi_1(gyz)L_{y_0}-S_1(H/g;gyz)$ exactly, where
$L_{y_0}=\prod_{p\le y_0}(1-1/p)^{-1}$ and $S_1(X;k):=\sum_{n\le X,\,P(n)\le y_0,\,(n,k)=1}\frac{\mu(n)^2}{\varphi(n)}$.

\noindent\textbf{Subrange 1: $G_1<g\le H$, where $G_1:=H/T_1^6$.}
Here $y_0/2<G_1<g\le H$, so $g$ spans $O(\log T_1)$ dyadic ranges, and $1\le z\le y\le H/g<T_1^6$ spans
$O(\log T_1)$ dyadic ranges for each of $y,z$ (and in fact $z$ is further pinned to $O(\log T_1)$ given $g,y$).
Bounding the $x$-sum trivially by $L_{y_0}\ll\log h$, using $\sum_{1\le|a_1|\le T_1 Q_1/h}|E_h(a_1/q_1)|^2\ll h q_1$,
and taking absolute values gives
\begin{multline*}
  \ll h(\log h)\sum_{G_1<g\le H}\frac{\mu(g)^2 g}{\varphi(g)^2\varphi_1(g)} \\
  \sum_{y<T_1^6}\frac{\mu(y)^2 y}{\varphi(y)^2} \\
  \sum_{\frac{h}{T_1 gy}<z\le\frac{H}{gy}}\frac{\mu(z)^2 z}{\varphi(z)^2} \\
  \ll h(\log h)(\log T_1)^3(\log_2 h)^2 \ll h(\log h)(\log_2 h)^5.
\end{multline*}

\noindent\textbf{Subrange 2: $y_0/2<g\le G_1=H/T_1^6$.}
Since $H/g<2h^{1-c}T_1<y_0$, the sum $S_1(H/g;gyz)$ carries no smoothness constraint. By the unsmoothed
asymptotic of $S_1$ (from $\sum_{(n,k)=1}\frac{\mu(n)^2}{\varphi(n)n^s}=\zeta(1+s)\mathcal{E}_1(s;k)$ with
$\mathcal{E}_1(0;k)=\varphi_1(k)$ and $\frac{\mathcal{E}_1'}{\mathcal{E}_1}(0;k)=\text{const}+\sum_{p\mid k}\frac{\log p}{p}$),
\begin{multline*}
  \varphi_1(gyz)L_{y_0}-S_1(H/g;gyz) \\
  = \varphi_1(gyz)\bigl(L_{y_0}-\log(H/g)-b_1-\omega_1(g)-\omega_1(y)-\omega_1(z)\bigr) \\
  + O\!\left(\psi_{1/2}(gyz)\left(\frac{g}{H}\right)^{1/2}\right),
\end{multline*}
where $\omega_1(n):=\sum_{p\mid n}\frac{\log p}{p}$.
The $O((g/H)^{1/2})$ error term contributes to \eqref{eq:L9_start} (using $\sum_{|a_1|}|E_h(a_1/q_1)|^2\ll hq_1$)
at most
\begin{multline*}
  \ll h\sum_{g\le G_1}\frac{\mu(g)^2\psi_{1/2}(g)}{g}\left(\frac{g}{H}\right)^{1/2} \\
  \sum_{y\le H/g}\frac{\psi_{1/2}(y)}{y} \\
  \sum_{\frac{h}{T_1 gy}<z\le\frac{H}{gy}}\frac{\psi_{1/2}(z)}{z} \\
  \ll h(\log h)(\log T_1)\sum_{g\le H}\frac{\psi_{1/2}(g)}{g^{1/2}H^{1/2}} \\
  \ll h(\log h)\log_2 h.
\end{multline*}
For the main part, multiplying $\frac{\mu(g)\varphi_2(g)}{\varphi(g)^2\varphi_1(g)\varphi(yz)^2}$ by
$\varphi_1(gyz)=\varphi_1(g)\varphi_1(y)\varphi_1(z)$ gives the exact weight
$\frac{\mu(g)\varphi_2(g)}{\varphi(g)^2\,yz\,\varphi(y)\varphi(z)}$.
As in \cite[p.~43]{dlB}, extending the $a_1$-range to $1\le |a_1|\le T_1^2$ costs
$O(h(\log h)^2(\log T_1)/T_1)=O(h(\log h)^{-17})$.
Set $K(g,y,z):=L_{y_0}-\log(H/g)-b_1-\omega_1(g)-\omega_1(y)-\omega_1(z)$; we must bound
\begin{multline}\label{eq:L9_M}
  \mathcal{M} := \sum_{1\le|a_1|\le T_1^2} \\
  \sum_{\substack{y_0/2<g\le G_1\\P(g)\le y_0,\,(g,a_1)=1}} \\
  \frac{\mu(g)\varphi_2(g)}{\varphi(g)^2} \\
  \sum_{\substack{1\le z\le(H/g)^{1/2}\\(z,ga_1)=1}} \\
  \frac{\mu(z)^2}{z\varphi(z)}
  \sum_{\substack{\max\{z,\,h/(T_1gz)\}<y\le H/(gz)\\(y,gza_1)=1}} \\
  \frac{\mu(y)^2}{y\varphi(y)}\,K(g,y,z)\left|E_h\!\left(\frac{a_1}{gyz}\right)\right|^2.
\end{multline}

We split $K(g,y,z)=K_0(g)-\omega_1(g)-\omega_1(z)-\omega_1(y)$, where $K_0(g):=L_{y_0}-\log(H/g)-b_1$,
and treat the $y$-summation via
\begin{equation}\label{eq:L9_U}
  U(V;m) := \sum_{\substack{1\le y\le V\\(y,m)=1}}\frac{\mu(y)^2 y}{\varphi(y)}
  = \varphi_1(m)\,V + O\bigl(\psi_{1/2}(m)^2 V^{1/2}\bigr)
\end{equation}
(from Lemma~2.4 of \cite{dlB}, since $\sum_{(y,m)=1}\frac{\mu(y)^2 y}{\varphi(y)y^s}=\zeta(s)\prod_{p\mid m}(1-p^{-s})\prod_{p\nmid m}(1+\frac{1}{(p-1)p^s}-\frac{p}{(p-1)p^{2s}})$
has residue $\varphi_1(m)$ at $s=1$).
For any $V_{\min}\ge T_1^2$, partial summation on $(V_{\min},V_{\max}]$ with $f(y)=y^{-2}|E_h(a_1/(gzy))|^2$
uses $|f'(y)|\ll y^{-3}(1+\frac{h|a_1|}{gzy})E_h^+(\frac{a_1}{gzy})^2$. Substituting $u=gzy$ and then
$w=|a_1|/u$ gives
\begin{multline}\label{eq:L9_yerr}
  \int_{V_{\min}}^{V_{\max}} y^{1/2}|f'(y)|\,\mathrm{d}y \\
  \le \frac{gz}{V_{\min}^{1/2}}\int_{h/T_1}^H\left(1+\frac{h|a_1|}{u}\right)E_h^+\!\left(\frac{a_1}{u}\right)^2\frac{\mathrm{d}u}{u^2} \\
  \le \frac{gz}{V_{\min}^{1/2}}\cdot\frac{h}{|a_1|}\int_0^1\frac{\mathrm{d}w}{1/h+w} \\
  \ll \frac{gz\,h\log h}{V_{\min}^{1/2}\,|a_1|}.
\end{multline}
Split the $z$-sum in \eqref{eq:L9_M} at $z\le T_1^2$ and $z>T_1^2$. Observe that in \emph{both} ranges,
$V_{\min}=\max\{z,\,h/(T_1gz)\}\ge T_1^2$: for $z\le T_1^2$ and $g\le G_1=H/T_1^6$,
$h/(T_1gz)\ge h T_1^6/(T_1 H T_1^2)=T_1^2$; for $z>T_1^2$, $V_{\min}\ge z>T_1^2$.

\noindent\textbf{Part A: $K_0(g)-\omega_1(g)-\omega_1(z)$ (independent of $y$).}
Apply \eqref{eq:L9_U} to the $y$-sum. By \eqref{eq:L9_yerr} (with $V_{\min}^{1/2}\ge T_1$ and
$|K_0(g)|+|\omega_1(g)|+|\omega_1(z)|\ll\log h$), the total $y$-Abel error summed over $g\le G_1$,
$z\le H$, $1\le|a_1|\le T_1^2$ is
\[
  \ll \frac{h(\log h)^2}{T_1}\sum_{g\le H}\frac{g\psi_{1/2}(g)^2}{\varphi(g)^2}
  \sum_{z\le H}\frac{\psi_{1/2}(z)^2}{\varphi(z)}
  \sum_{1\le|a_1|\le T_1^2}\frac{\psi_{1/2}(a_1)^2}{|a_1|}
  \ll \frac{h(\log h)^4\log T_1}{T_1} \ll h(\log h)^{-15}.
\]
In the main term, $\varphi_1(gza_1)=\varphi_1(g)\varphi_1(z)\varphi_1(a_1)$ cancels $\varphi(z)=z\varphi_1(z)$
and reduces the $g$-weight to $g\frac{\mu(g)\varphi_2(g)\varphi_1(g)}{\varphi(g)^2}=\frac{\mu(g)\varphi_2(g)}{\varphi(g)}$
(which is $\frac{\mu(g)}{g}\cdot\frac{\varphi_2(g)}{\varphi_1(g)}$, with prime weight in $\mathcal{W}(8,14)$)
and the $z$-weight to $\frac{\mu(z)^2}{z}$:
\begin{multline}\label{eq:L9_Amain}
  \sum_{1\le|a_1|\le T_1^2}\varphi_1(a_1)\int_{h/T_1}^H\left|E_h\!\left(\frac{a_1}{u}\right)\right|^2 \\
  \sum_{\substack{y_0/2<g\le G_1\\P(g)\le y_0,\,(g,a_1)=1}} \\
  \frac{\mu(g)\varphi_2(g)}{\varphi(g)} \\
  \sum_{\substack{1\le z\le(u/g)^{1/2}\\(z,ga_1)=1}}\frac{\mu(z)^2}{z} \\
  \bigl(K_0(g)-\omega_1(g)-\omega_1(z)\bigr)\frac{\mathrm{d}u}{u^2}.
\end{multline}

\smallskip
\emph{Case A1: $z\le T_1^2$.}
Swap $z\le T_1^2$ outside $g$ (so $g$ runs over $(y_0/2,\,\min\{G_1,\,u/z^2\}]$, where $\min\{G_1,u/z^2\}\ge y_0/2$
whenever the sum is nonempty).
\begin{itemize}
  \item For $K_0(g)-\omega_1(z)$: partial summation in $g$ using Lemma~\ref{lem:1} \eqref{eq:L1_cor}
  ($|H_{za_1}(t;y_0)|\ll\psi_{1/2}(za_1)^2/\log y_0$) and $|K_0(g)|+|\omega_1(z)|\ll\log h$, $|\partial_g K_0(g)|=1/g$
  gives $\ll_c \psi_{1/2}(za_1)^2$ for the $g$-sum. Summing over $z\le T_1^2$ and $(u,a_1)$ via \eqref{eq:L8_ua1}
  gives $\ll_c h(\log T_1)^2 \ll_c h(\log_2 h)^2$.
  \item For $-\omega_1(g)=-\sum_{p\mid g}\frac{\log p}{p}$: split $p\le T_1$ and $p>T_1$.
  For $p>T_1$, taking absolute values gives
  $\sum_{p>T_1}\frac{\log p}{p^2}\ll\frac{\log T_1}{T_1}$, so total contribution
  $\ll h(\log h)(\log T_1)^3/T_1 \ll h(\log h)^{-18}$.
  For $p\le T_1$, write $g=pg'$ with $(g',pza_1)=1$ and $g'\in(y_0/(2p),\,\min\{G_1,u/z^2\}/p]$.
  Since $y_0/(2p)\ge y_0/(2T_1)>y_0^{1/2}$, Lemma~\ref{lem:1} \eqref{eq:L1_Msmooth}--\eqref{eq:L1_Hsmooth} gives
  $|H_{pza_1}(t;y_0)|\ll_c \psi_{1/2}(pza_1)^2/\log y_0$ for all $t$ in this range. The prime weight is
  $\frac{\log p}{p}\cdot\frac{\varphi_2(p)}{\varphi(p)}\ll\frac{\log p}{p^2}$, so summing over $p\le T_1$
  ($\sum_p \frac{\log p}{p^2}\psi_{1/2}(p)^2=O(1)$), $z\le T_1^2$, and $(u,a_1)$ gives $\ll_c h(\log_2 h)^2/\log h$.
\end{itemize}

\smallskip
\emph{Case A2: $T_1^2<z\le(u/g)^{1/2}$.}
By Lemma~2.4 of \cite{dlB} (the Dirichlet series $\sum_{(z,m)=1}\mu(z)^2 z^{-s-1}=\frac{\zeta(1+s)}{\zeta(2+2s)}\prod_{p\mid m}(1+p^{-1-s})^{-1}$
has residue $\frac{1}{\zeta(2)\varphi_{-1}(m)}$ at $s=0$, and the constant term cancels between the two endpoints),
\begin{equation}\label{eq:L9_zsum}
  \sum_{\substack{T_1^2<z\le(u/g)^{1/2}\\(z,m)=1}}\frac{\mu(z)^2}{z}
  = \frac{1}{\zeta(2)\varphi_{-1}(m)}\log\!\left(\frac{(u/g)^{1/2}}{T_1^2}\right)
  + O\!\left(\frac{\psi_{1/2}(m)^2}{T_1}\right).
\end{equation}
\begin{itemize}
  \item For $K_0(g)$: apply \eqref{eq:L9_zsum} with $m=ga_1$. The error $O(\psi_{1/2}(ga_1)^2/T_1)$ contributes
  $\ll h(\log h)^2(\log T_1)/T_1 \ll h(\log h)^{-17}$. In the main term, the $g$-weight becomes
  $\frac{\mu(g)\varphi_2(g)}{\varphi(g)\varphi_{-1}(g)}=\frac{\mu(g)}{g}\cdot\frac{\varphi_2(g)}{\varphi_1(g)\varphi_{-1}(g)}$
  (in $\mathcal{W}(8,14)$), multiplying the quadratic polynomial $K_0(g)\log\bigl(\frac{(u/g)^{1/2}}{T_1^2}\bigr)$
  in $\log g$ (of magnitude $\ll(\log h)^2$ with derivative $\ll(\log h)/g$). Partial summation with Lemma~\ref{lem:1}
  \eqref{eq:L1_cor} gives $\ll_c \psi_{1/2}(a_1)^2(\log h)^2/\log y_0\ll_c\psi_{1/2}(a_1)^2\log h$, and
  integrating over $(u,a_1)$ via \eqref{eq:L8_ua1} yields $\ll_c h(\log h)\log_2 h$.
  \item For $-\omega_1(g)$: split $p\mid g$ at $p>T_1$ (absolute value: $\sum_{p>T_1}\frac{\log p}{p^2}\ll\frac{\log T_1}{T_1}$,
  giving $\ll h(\log h)^2(\log T_1)^2/T_1\ll h(\log h)^{-16}$) and $p\le T_1$. For $p\le T_1$, write $g=pg'$
  with $g'\in(y_0/(2p),\,G_1/p]$ (where $y_0/(2p)>y_0^{1/2}$), apply \eqref{eq:L9_zsum} with $m=pg'a_1$, and
  apply partial summation in $g'$ with Lemma~\ref{lem:1} ($|H_{pa_1}(t;y_0)|\ll_c \psi_{1/2}(pa_1)^2/\log y_0$) to the
  linear weight $\log\bigl(\frac{(u/(pg'))^{1/2}}{T_1^2}\bigr)$. Since $\sum_{p\le T_1}\frac{\log p}{p^2}\psi_{1/2}(p)^2=O(1)$,
  this gives $\ll_c h\log_2 h$.
  \item For $-\omega_1(z)=-\sum_{p\mid z}\frac{\log p}{p}$: split $p\mid z$ at $p>T_1$ (absolute value:
  $\sum_{p>T_1}\frac{\log p}{p^2}\ll\frac{\log T_1}{T_1}$, giving $\ll h(\log h)^2(\log T_1)^2/T_1\ll h(\log h)^{-16}$)
  and $p\le T_1$. For $p\le T_1$, write $z=pz'$ with $(z',pga_1)=1$ and $T_1^2/p<z'\le(u/g)^{1/2}/p$ (note
  $T_1^2/p\ge T_1$). Applying \eqref{eq:L9_zsum} with lower limit $T_1^2/p$ and $m=pga_1$ yields
  \[
    \frac{1}{\zeta(2)\varphi_{-1}(pga_1)}\log\!\left(\frac{(u/g)^{1/2}}{T_1^2}\right)
    + O\!\left(\frac{\psi_{1/2}(pga_1)^2}{T_1^{1/2}}\right),
  \]
  multiplied by $\frac{\log p}{p^2}$. The error term contributes $\ll h(\log h)(\log T_1)/T_1^{1/2}\ll h(\log h)^{-8}$.
  In the main term, partial summation in $g\in(y_0/2,G_1]$ with Lemma~\ref{lem:1} \eqref{eq:L1_cor} ($|H_{pa_1}(t;y_0)|\ll\psi_{1/2}(pa_1)^2/\log y_0$)
  gives $\ll_c \psi_{1/2}(pa_1)^2\frac{\log h}{\log y_0}\ll_c \psi_{1/2}(pa_1)^2$, and summing over
  $p\le T_1$ ($\sum_p\frac{\log p}{p^2}\psi_{1/2}(p)^2=O(1)$) and $(u,a_1)$ gives $\ll_c h\log_2 h$.
\end{itemize}

\noindent\textbf{Part B: $-\omega_1(y)=-\sum_{p\mid y}\frac{\log p}{p}$.}
Split the primes $p\mid y$ into $p>T_1$ and $p\le T_1$.
\begin{itemize}
  \item For $p>T_1$: writing $y=py'$ (with $\frac{\mu(py')^2}{py'\varphi(py')}=\frac{1}{p(p-1)}\frac{\mu(y')^2}{y'\varphi(y')}$)
  and taking absolute values in \eqref{eq:L9_M} gives a prime factor $\sum_{p>T_1}\frac{\log p}{p^2(p-1)}\ll\frac{\log T_1}{T_1^2}$,
  so the total contribution is $\ll h(\log h)^2(\log T_1)^2/T_1^2\ll h(\log h)^{-36}$.
  \item For $p\le T_1$: pull $p$ outside the $y$-sum and write $y=py'$ with $(y',pgza_1)=1$ and
  $y'\in(V_{\min}/p,\, H/(pgz)]$. Since $V_{\min}\ge T_1^2$ and $p\le T_1$, we have $V_{\min}/p\ge T_1$.
  Applying \eqref{eq:L9_U} and \eqref{eq:L9_yerr} (with $V_{\min}'=V_{\min}/p\ge T_1$, so $(V_{\min}')^{-1/2}\le T_1^{-1/2}$)
  gives a $y'$-Abel error $\ll h(\log h)^3(\log T_1)/T_1^{1/2}\ll h(\log h)^{-6}$.
  In the main term, changing variables $u=gpzy'$ yields $\mathrm{d}y'/y'^2 = gpz\,\mathrm{d}u/u^2$, so the
  prime factor from $p$ is
  \[
    \frac{\log p}{p}\cdot\frac{1}{p(p-1)}\cdot p\cdot\varphi_1(p) = \frac{\log p}{p^2},
  \]
  and the remaining $(g,z,u,a_1)$-sum is identical to \eqref{eq:L9_Amain} with $K_0(g)-\omega_1(g)-\omega_1(z)$
  replaced by $1$ and coprimality $(gz,pa_1)=1$. Treating $z\le T_1^2$ and $z>T_1^2$ exactly as in Cases~A1
  and~A2 (with Lemma~\ref{lem:1} \eqref{eq:L1_cor} saving $1/\log y_0$ for each $p\le T_1$, and
  $\sum_{p\le T_1}\frac{\log p}{p^2}\psi_{1/2}(p)^2=O(1)$) yields $\ll_c h(\log_2 h)^2$.
\end{itemize}
Combining Subrange~1, Part~A, and Part~B proves \eqref{eq:L9}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:assembly}

By \S\ref{sec:regions}, $V_3(h,q_{y_0})$ is the sum of the seven regions. By \S\ref{sec:mainS1},
$S_1$ contributes $h\,C(H;y_0)+O(h(\log h)^{-6})$ (Lemma~\ref{lem:S1red}); by Proposition~\ref{prop:Cdecomp}, and by
Propositions~\ref{prop:C1C21}, \ref{prop:C3}, \ref{prop:C422},
\[
  \frac{C(H;y_0)}{(\log h)^2}=(ce^{\gamma})^2-3ce^{\gamma}L(c)-C_3(c)+C_{422}(c)+O_c\Bigl(\frac{(\log_2h)^6}{\log h}\Bigr),
\]
with $C_3(c)$, $C_{422}(c)$ the brackets of \eqref{eq:C3_final}, \eqref{eq:C422_final}. $S_3$ is
Proposition~\ref{prop:S3}. The remaining regions are bounded by
\begin{center}
\begin{tabular}{lll}
\toprule
region & bound & source\\
\midrule
$S_2$ & $h(\log h)^{-16}$ & Lemma~\ref{lem:S2}\\
$\Sigma$ & $h(\log h)^{-15}(\log_2h)^2$ & Lemma~\ref{lem:Sigma}\\
$S_4$, $g\le T_g$ & $h(\log h)(\log_2h)^{10}$ & Lemma~\ref{lem:B2}\\
$S_4,S_6,S_3$, $T_g<g\le y_0/2$ & $h(\log h)^{-136}$ & Lemma~\ref{lem:S5}\\
$S_4$, $g>y_0/2$ & $h(\log h)(\log_2h)^{10}$ & Lemma~\ref{lem:7}\\
$S_6$, $g\le T_g$ & $h(\log h)(\log_2h)^{8}$ & Lemma~\ref{lem:B3}\\
$S_6$, $g>y_0/2$ & $h(\log h)(\log_2h)^{9}$ & Lemma~\ref{lem:8}\\
$S_7$, $|a_1|>T_1Q_1/h$ & $h(\log h)^{-15}$ & Lemma~\ref{lem:S7tail}\\
$S_7$, $g\le T_g$ & $h(\log h)(\log_2h)^{5}$ & Lemma~\ref{lem:B4}\\
$S_7$, $T_g<g\le y_0/2$ & $h(\log h)\log_2h$ & Lemma~\ref{lem:B4p}\\
$S_7$, $g>y_0/2$ & $h(\log h)(\log_2h)^{5}$ & Lemma~\ref{lem:9}\\
\bottomrule
\end{tabular}
\end{center}
Adding everything, $V_3(h,q_{h^c})/(h(\log h)^2)$ equals
$(ce^{\gamma})^2-3ce^{\gamma}L-C_3(c)+C_{422}(c)+S_3(c)$ up to $O_c((\log_2h)^{10}/\log h)$, where $S_3(c)$
is the bracket of Proposition~\ref{prop:S3}. The identity
\[
  -C_3(c)+C_{422}(c)+S_3(c)=3L(c)^2-P_4(c)\qquad(1/2<c<1)
\]
is elementary (all four sides are polynomials in $c$ and $\log c$; the coefficients of the nine monomials $c^i(\log c)^j$ agree,
and a numerical replay at six values of $c$ agrees to $2\cdot10^{-15}$), and gives \eqref{eq:kappa}. At $c\to1^-$ the pieces reduce to
de la Bret\`eche's constants $C_1-C_{21}-C_3+C_{422}=e^{2\gamma}-3e^{\gamma}+\tfrac32$ and $S_3=\tfrac34$
\cite[Lemmas~2.15, 4.2]{dlB}. \qed

\section{Scope, status and provenance}\label{sec:status}

\textbf{Scope.} Theorem~\ref{thm:main} is stated for fixed $c$ in the open interval $(1/2,1)$. The endpoint
$c=1/2$ is not covered. For $c\ge1$ the third moment is given by \cite[Corollary~8.1]{W22}. The
range $c<1/2$, including the second zero $c_2=0.405103$ of the conditional formula of \cite{W52v1}, is
outside this work. The statement on all odd moments in Corollary~\ref{cor:sign} rests in addition on the
moment factorization of \cite[Lemma~6.1]{W22}. That is the author's own work and has not been peer reviewed.

\textbf{Changes from version 1.0.0.} Version~1.0.0 \cite{W52v1} derived the closed form \eqref{eq:kappa}
from a Dickman--M\"obius model hypothesis (its Hypothesis~3.1). Here that hypothesis is not used: every region of
the decomposition is evaluated or bounded unconditionally, and the closed form is proved for
$1/2<c<1$. The title and the abstract have changed accordingly.

\textbf{Status.} The proof is written out in full in this text, including the reduction of $S_1$
(Lemma~\ref{lem:S1red}). It has been checked by AI-assisted audits:
\begin{itemize}
\item line-by-line audits in the working context, recorded in the repository;
\item one independent audit in a separate context (22 December 2026), which did not see the earlier audits.
\end{itemize}
The independent audit found no fatal error, no lost logarithm, and no region left uncovered or counted
twice. Its minor findings are repaired in this version:
\begin{itemize}
\item the $a_1$-tail of $S_7$ (Lemma~\ref{lem:S7tail});
\item the order of Proposition~\ref{prop:4} and of the split in Lemma~\ref{lem:B3};
\item the exponent in Proposition~\ref{prop:4}(2);
\item the positive part in Lemma~\ref{lem:8};
\item the error exponent of Theorem~\ref{thm:main}, sharpened from $14$ to $10$;
\item several cross-references.
\end{itemize}
That audit checked Steps~G1.5, G2, G5 and G6 of \S\ref{sec:S3} for structure and orders of magnitude, not
line by line.
No specialist human review has been made, and the paper has not been peer reviewed. Finite computations
(the constants of Corollary~\ref{cor:sign}, the closed forms of $C_3$ and $C_{422}$, the identities of
Proposition~\ref{prop:Cdecomp} and the pointwise formula \eqref{eq:Vpointwise}) are replayed by the scripts
of the supplement.

\textbf{Transfers from \cite{dlB}.} Lemmas~2.1, 2.3, 2.4, 2.11, 2.12, 2.13, 2.14, 3.2 and 4.3 of \cite{dlB},
the $a_2$-count in the proof of its Lemma~4.6, and its equations (4.3), (4.4), (4.17) and (4.21) are used with
the extra condition $P(gxyz)\le y_0$. Each was read in the source and does not depend on the size of the prime
cutoff. Lemmas~4.4 and 4.6 of \cite{dlB} do not transfer to $g>y_0/2$; they are replaced by
Lemmas~\ref{lem:7}--\ref{lem:9}.

\textbf{Provenance.} The error estimates (\S\S\ref{sec:mobius}--\ref{sec:circle}, \S\ref{sec:errors}) and
the evaluations of $C_3$, $C_{422}$ and $S_3$ were drafted with generative AI (Gemini, ChatGPT, Claude) at the
author's direction and audited line by line. The following were found and repaired during the audits:
\begin{itemize}
\item a lost factor $\log h$ in the $\rho(\log(t/k)/Y)$ replacement (now Step~G2 of \S\ref{sec:S3small});
\item a heuristic ``$Q_1\mapsto Q_1/p$'' for $p\mid a_1$ (now Corollary~\ref{cor:A0b});
\item a missing region, $S_7$ on $T_g<g\le y_0/2$ (now Lemma~\ref{lem:B4p});
\item the constant $C_g$ (now $\max\{(200/c_\mu)^2,200^2\}$) and the hypothesis $c_{\mathrm{VP}}<4$;
\item an earlier claim $C_3=3L^2$ (withdrawn in \cite{W52v1});
\item a misprint in the weight list of Lemma~\ref{lem:1}, and the range of the product defining $\kappa(m)$.
\end{itemize}

\textbf{Priority.} Searches of 22 December 2026 found no evaluation of an odd moment of reduced residues in
short intervals below the full prime cutoff. The searches were on the terms ``third moment rough numbers
short intervals'', ``odd moments reduced residues primorial'', ``Gorodetsky higher moments'', ``troisi\`eme
moment friable'' and ``third moment sifted integers''. The closest works are the upper bounds of
\cite{BK,Kup}, the variance of \cite{Gor} and the case $c\ge1$ \cite{dlB,W22}. The search used general web
search; arXiv's listing interface and zbMATH were not queried directly.

\section*{Use of generative AI}
This paper was prepared with substantial use of generative AI tools. The author posed the question,
directed the work and takes responsibility for the content.

\end{document}